\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage[margin=27mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{anchorA}{HTML}{145859}
\definecolor{anchorB}{HTML}{99542A}
\definecolor{anchorC}{HTML}{5266A1}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,array,color,fancyhdr,url,longtable}
\definecolor{navy}{rgb}{0.09,0.21,0.30}
\newcommand{\href}[2]{\leavevmode\pdfstartlink attr {/Border [0 0 0]} user {/Subtype /Link /A << /S /URI /URI (#1) >>}\textcolor{navy}{#2}\pdfendlink}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{bandtheorem}{Theorem}[section]\newtheorem{corollary}[theorem]{Corollary}\newtheorem*{lemma}{Reservation lemma}\newtheorem*{headlinecor}{Theorem A (a sextet and a quintet)}\newtheorem*{fourheadlinecor}{Theorem B (at least four quintets)}\newtheorem*{threeheadlinecor}{Theorem C (at least three quintets)}\newtheorem*{historicaltheorem}{Historical result}\newtheorem*{historicalprop}{Historical calculation}\newtheorem*{historicalcor}{Historical exclusion}

\newcommand{\sh}[1]{\unskip\par\nobreak\noindent\mbox{\footnotesize\ttfamily #1}}
\title{\textbf{Line Colouring of 15-Point Linear Spaces: Structural Reductions and Verified Cases}}

\author{Nicol\'{a}s Iglesias Garc\'{i}a\\\small\href{https://github.com/nicogarrr}{github.com/nicogarrr}}
\date{25 December 2026\\[2pt]\small Version 0.32 (preprint revision)}
\providecommand{\texorpdfstring}[2]{#1}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\begin{document}
\maketitle\thispagestyle{fancy}
\begin{abstract}
We study proper line colourings of finite linear spaces on 15 points. We prove that 15 colours suffice when there are at least three quintets, or both a sextet and a quintet. We also establish colourability in several bands with long lines restricted to triples, including the established cases with two, three or four points outside the triple support. The remaining support sizes with at least five outside points are covered by Hindman's published theorem. For thirteen triples we separate the existence of a seven--eight cut from the conditions that allow a colouring to extend across it. Every such family has a cut with at most one crossing triple meeting the seven-point side twice, by analytic arguments and independently checked computations. Lean verifies the universal bound of two. Existence of a cut alone does not ensure the palette and matching hypotheses required for a full colouring; the transition to an exact-two cut separates these obligations. We give further 15-colour extensions for specified cuts with zero, one or two crossings of this type. For exactly one point outside the triple support, finite certificates give a cut with exactly two such crossings and at least eight crossing triples meeting the seven-point side once. We also give colourability results for a unique sextet, for one quintet and ten quadruples, and for all lift profiles at a unique quintet with at most two heavy rows, and further profiles including the five-row profile $(5,4,4,4,4)$. Further formal obligations and mixed one-quintet configurations remain outside the results stated here. This revision establishes the analytic zero-to-positive transition with optimal worst-case radius four, records hybrid one-to-two transitions for two further bands, and adds one kernel-checked exact-two colouring band. A separate finite verification covers the exact secant configuration with sixteen three-point transversals. The public companion update records a computer-assisted proof for the pure thirteen-triple profile, a conditional Lean bridge for that proof, and separate partial certificate coverage for eight quadruples. This revision reports additional audited pure-triple cases: 22, 23 and 24 triples with one outside point, 27 triples with either possible support size, and 28 triples with full support. It also records independently audited direct 15-colourings for the full-support 79-line profile of maximum triple degree six, as well as the separate maximum-degree-seven profile. The general order-15 case and Erd\H{o}s Problem 19 remain open.
\end{abstract}

\paragraph{Authorship and AI disclosure.} Nicol\'{a}s Iglesias Garc\'{i}a is the sole named author, directed the research, and reviewed its milestones. The text was primarily drafted with generative AI. Separate AI-assisted audits checked proofs and computations. The author is responsible for the content. External mathematical sources and data are cited separately.

\paragraph{Scope of the two-point extension result.} The theorem covers every pure full-support 13-point core for $n=15$ and $z=2$. It does not settle all 15-point spaces. Separate mixed and conditional extension results are stated with their own scopes in Sections~\ref{sec:newlift} and~\ref{sec:order15register}. An earlier counterexample to a generic lift for $\ell=11$ is not a counterexample to colourability; the proof here uses only the strict $r=9$ form. Part~\ref{part:analytic} presents the analytic tools and anchor constructions; Part~\ref{part:hybrid} groups the hybrid proof and register. This manuscript separates the finite-linear-space material from the earlier combined report~\cite{combined}.

\section{Main results and notation}
\subsection*{Main results}
\begin{headlinecor}
Every finite linear space on 15 points containing both a line of size six and a line of size five admits a proper colouring of its lines with 15 colours.
\end{headlinecor}
\begin{proof}
If there is a line of size at least seven, apply Theorem~\ref{thm:arbitrary-long}(4). Otherwise the maximum line size is six. If there are at least two sextets, apply Theorem~\ref{thm:two-sextets}. For a unique sextet, at least three quintets are covered by Theorem~\ref{thm:sat-anchors-a} and exactly two by Theorem~\ref{thm:655-family}. If there is exactly one quintet, the two anchors are either disjoint, in which case Theorem~\ref{thm:65-disjoint} applies, or intersect in one point, in which case Theorem~\ref{thm:65-secant} applies. The last theorem is computer-assisted; its public replay route is given in Appendix~\ref{sec:v06-new}.
\end{proof}

\begin{fourheadlinecor}
Every finite linear space on 15 points containing at least four quintets admits a proper line colouring with 15 colours.
\end{fourheadlinecor}
\begin{proof}
Theorem~\ref{thm:arbitrary-long}(4) treats a line of size at least seven; Theorem A treats a sextet. With maximum line size five, Theorem~\ref{thm:sat-anchors-b} treats at least five quintets and Theorem~\ref{thm:four-quintet-roots} treats exactly four.
\end{proof}

\begin{threeheadlinecor}
Every finite linear space on 15 points containing at least three quintets admits a proper colouring of its lines with 15 colours, with no restriction on how the quintets meet.
\end{threeheadlinecor}
\begin{proof}
If a line has size at least seven, use the checked long-line threshold in Theorem~\ref{thm:arbitrary-long}(4). At maximum size six, use the written branches of Theorem~A for multiple sextets or for one sextet with at least three quintets. At maximum size five, Theorem~B covers at least four quintets. For exactly three, the disjoint and single-intersection cases have direct proofs (Theorems~\ref{thm:three-disjoint-quintets} and~\ref{thm:three-one-intersection}); the path has written reductions and finite local checks (Theorem~\ref{thm:three-quintet-path}); concurrence uses the finite template verification (Theorem~\ref{thm:three-quintet-concurrence}); and Theorem~\ref{thm:triangle-full} covers the distinct-intersection triangle by a written argument and finite checks of 39 private-core orbits, with no exterior census. Figure~\ref{fig:three-quintet-incidences} gives the five possibilities.
\end{proof}

\subsection*{Scope and notation}
A linear block family has at most one block containing any given pair of points. A \emph{long} block is a line of size at least three. Two lines may share a colour only when disjoint. In the Erd\H{o}s--Faber--Lov\'asz setting a finite linear space on $n$ points has a unique line through every pair. Let $z$ be the number of points on no long line. For $n=15$ and $z=2$, deleting these two points leaves a 13-point core. Its \emph{genuine pairs} are the pairs not owned by a long line; they are themselves lines of the core. Write $\ell$ for the number of long lines, $q$ for the number of genuine pairs, and $\nu(G)$ for the matching number of the genuine-pair graph $G$. In pure-core statements $\nu$ abbreviates $\nu(G)$. Write $\nu(D)$ for the matching number of the long-block disjointness graph $D$; its vertices are lines, not points. Full long support means that every point of the stated core is on a long line. For historical accounts see Erd\H{o}s and the problem indexes~\cite{erdos1981,erdos1993,erdos19}. The EFL conjecture is known for all sufficiently large orders~\cite{eflannals}; the colouring results here concern specific small orders. In a pure core every long line is a triple. These parameters count different objects and are not interchangeable with the number of all lines of the full space.

\begin{center}
\begin{tabular}{@{}ll@{}}
$m$ & total number of lines in a full space (register convention)\\
$z$ & number of points outside the support of all long lines\\
$\ell$ & number of long lines, hence the number of triples in a pure core\\
$q$ & number of genuine pairs in a two-outside-point core, unless qualified locally\\
$\tau$ & number of private transversal triples in the marked anchor setup\\
$\nu(G)$ & maximum size of a matching in $G$
\end{tabular}
\end{center}

\paragraph{Version history.} Appendix~\ref{sec:v013} preserves the exact additions from version 0.13. The working manuscript 0.12 was not separately deposited. Version 0.14 recorded an external review of the exact 21-transversal case and an independent reconciliation of the mask 10 triangle band. Version 0.16 includes full written proofs for the two previously external roots and corrects the scope and evidence tables. Version 0.17 proves the distinct-intersection triangle root both by union with archived bands and by a second route that needs no exterior census. Both routes use finite private-core certificates; the second includes direct proofs of the list-colouring lemmas it uses. Version 0.18 states the resulting theorem for at least three quintets and makes the proof without an exterior census the primary proof of the triangle case. The later results and remaining scope are set out in Appendix~\ref{sec:v019-new}. Working versions 0.25 and 0.26 separated cut transitions, fixed-cut premises and general-order sufficient conditions in Appendix~\ref{sec:v025-new}. Version 0.27 is the preceding public preprint. The unpublished review copy 0.28 recorded the sharp analytic zero-to-positive bridge, two hybrid one-to-two bands and two separately scoped colouring results. Version 0.29 resolves the proof-status wording, supplies and identifies the analytic proof, locates the exact secant case with the two-quintet results and checks the bibliography and editorial errata.

\paragraph{Verification conventions.}
An \emph{analytic proof} gives the deduction without enumerating a large finite catalogue; a stated finite case table still needs an explicit derivation. A \emph{literal certificate} gives an explicit line colouring. An \emph{exhaustive literal check} also needs a proof that its input covers the stated domain. A \emph{Burnside count} counts orbits in a specified domain under the indicated group; it does not check colours. A \emph{sampled control} tests instances of a construction without proving coverage. An \emph{arithmetic key} records a line-count and support specification, which need not be realised. A \emph{marked profile} includes distinguished choices such as anchors; it is not an isomorphism class of unmarked spaces. Independence of a proof review, of domain generation and of a literal verifier are separate claims.

\clearpage
\part{Analytic constructions}\label{part:analytic}
This part gives the pairing and fixed-colouring tools and the direct anchor proofs that use them or local list colouring. Independent checks support the proofs but are not an exhaustive global census. The three headline theorems in the opening overview use results in Part~\ref{part:hybrid}; in particular the intersecting sextet--quintet theorem is computational.

\section{Two colours free on all long blocks}
\begin{theorem}\label{thm:free}
Let $\mathcal L$ be a linear family of $\ell$ blocks of size at least three on a set of at most 13 points. There is a proper colouring of $\mathcal L$ with at most 13 colours, using at most two blocks in any colour. Equivalently, the disjointness graph admits a matching of size at least $\max(0,\ell-13)$.
\end{theorem}
\begin{proof}
If $\ell\le13$, give the blocks distinct colours. Otherwise match disjoint blocks and assign a separate colour to each matched pair and each unmatched block. It suffices to prove the matching bound. Assume it fails. By the Tutte--Berge formula~\cite{tutte,berge}, there is a deletion set $S$ of vertices in the disjointness graph $D$. Write $u=\ell-|S|$ for the number of blocks left and $s$ for the number of odd components of the remaining graph. Then $s>26-u$. Indeed, for a deletion set of size $\ell-u$, failure of $\nu(D)\ge\ell-13$ makes the matching deficiency exceed $26-\ell$. The parity of $s$ is the parity of $u$, so $s\ge28-u$. In particular $u\ge14$. The blocks left have $\sum_{L}\binom{|L|}{2}\le\binom{13}{2}=78$ by linearity. Each contributes at least three, so $3u\le78$.

If $14\le u\le16$, then $u-s\le4$. An even component contributes its full size (at least two) to $u-s$; an odd nonsingleton component contributes its size minus one (also at least two). Since $u-s\le4$, every nonsingleton component has size at most five. Consequently there are at most $u-14$ nonsingleton components. Regard each block as its incidence vector in $\mathbb R^{13}$. Any set of at most five such vectors is independent: in a nontrivial relation, choose a block with a positive coefficient. Each of its at least three points must also occur in a negative block, and no negative block can account for two of them. The same argument from a negative block forces at least three positive blocks, a contradiction. Thus a component of size $m\le5$ has an $(m-1)$-dimensional difference space. Across components all blocks meet in exactly one point, so different component difference spaces are orthogonal and also orthogonal to the singleton vectors. Those singleton vectors are independent: their Gram matrix is $\operatorname{diag}(|L|-1)+J$, the sum of a positive definite diagonal matrix and the positive semidefinite all-ones matrix $J$. Therefore the sum of dimensions is $u$ minus the number of nonsingleton components, hence at least 14, impossible in $\mathbb R^{13}$.

If $u\ge17$, a singleton triple could meet at most $3\lfloor(13-3)/2\rfloor=15$ other long blocks, but a singleton must meet all $u-1$. So singleton components are nontriples. Further, a nonsingleton component of size $m<u-9$ cannot consist only of triples. Such a component contains two disjoint triples and every outside block meets both. Each outside block would use a different pair across the two triples, of which there are only nine. At most one component has size at least $u-9$: two such components plus at least $s-2$ additional components would require $u\ge2(u-9)+s-2\ge u+8$. Thus at least $s-1$ components each contain a block of size at least four. Their pair cost is at least $3u+3(s-1)\ge81$, contradicting the budget of 78.
\end{proof}
The small-component incidence lemma used in the proof was available in an earlier partial argument; the contribution stated here is the removal of the earlier cutoff. Theorem~\ref{thm:free} leaves two colours free \emph{on long blocks}. It does not by itself assign colours to genuine pairs, produce a balanced core colouring, or extend a colouring over the outside points.

\section{Extending over two outside points}
\begin{theorem}\label{thm:outside}
If a 13-point core of a 15-point space with exactly $z=2$ has a proper 15-colouring with at most three core lines in each colour, that colouring extends to the full space without changing any core line. In particular, a proper colouring exists whenever $q\le6$, regardless of $\ell$ or maximum line size.
\end{theorem}
\begin{proof}[Extension across the two outside points]
Every core point lies on a long line, so its twelve core neighbours are partitioned by at most eleven incident lines. It therefore has at least three free colours after reserving one colour $c$ for the pair joining the outside points. The covered point sets of any two colours intersect in at most nine: each colour contains at most three disjoint lines and a line of one colour meets each line of the other in at most one point. If a colour covers at least twelve points, reserve it, so that every other colour covers at most ten. Otherwise reserve any colour; every nonreserved colour then covers at most eleven points.

For a $k$-set $S$ of core points, let $d_j(S)$ count the points where nonreserved colour $j$ is free. Use a bipartite network with source capacity two to each point, unit capacity on each available point--colour edge, and sink capacity two from each colour. The minimum cut with source-side point set $S$ has capacity $2(13-k)+\sum_j\min(2,d_j(S))$. This follows by putting each colour on the side giving the cheaper of its capacity-two sink edge and its $d_j(S)$ incoming edges. Thus it suffices to show $\sum_j\min(2,d_j(S))\ge2k$ for all $S$.

The cases $k=0,1$ are immediate. For $k=2,3$, the inequality $\min(2,d_j)\ge2d_j/k$ and total availability at least $3k$ give capacity at least six. For $4\le k\le11$, let $a,b$ count colours available at zero or one point. Failure requires $2a+b\ge29-2k$ and $a+b\le14$. A colour covering $h$ points of $S$ in at most three lines owns at least $f(h)$ of its pairs, where $f(h)=\sum_{i=0}^2\binom{\lfloor(h+i)/3\rfloor}{2}$ is the minimum for a balanced split into three groups. Balancing follows by moving a point from a group at least two larger into the smaller group. Pairs owned by different colours are distinct. Minimizing $a f(k)+b f(k-1)$ for the stated integer constraints gives:
\[
\begin{array}{c|rrrrrrrr}
 k &4&5&6&7&8&9&10&11\\\hline
 \text{Minimum owners if cut fails}&7&19&26&38&47&52&57&57\\
 \text{Available pairs in } S&6&10&15&21&28&36&45&55
\end{array}
\]
For each row it suffices to let $a$ run from 0 to 14 and take $b=\max(0,29-2k-2a)$ when $a+b\le14$. Each row exceeds the available pair budget, excluding failure. At $k=12$ every colour is free at least once; two colours free exactly once would each cover eleven points of $S$ and intersect in at least ten, which is impossible. Capacity is at least 27. At $k=13$ each nonreserved colour is free at least twice, giving capacity 28.

Integral flow now chooses two distinct colours at each point and uses each colour at most twice. The bipartite graph of chosen incidences splits into two matchings by alternation along its paths and even cycles. Colour the two exterior stars by these matchings and their connecting pair by $c$. No core colour changes.
\end{proof}

\begin{proof}[Existence for $q\le6$]
Apply Theorem~\ref{thm:free} to the long lines. A genuine-pair endpoint is on at most five long lines: the pair uses one of its twelve core neighbours and each long line uses at least two others. Thus every genuine pair has at least five colours free at both endpoints. Hall gives distinct colours for all pairs when $q\le5$; when $q=6$, the only possible failure is six identical five-element lists.

For each genuine edge $uv$ the union of the two occupied long-colour sets is the ten-colour complement of its list. Each set has size at most five, as shown above, so each has size exactly five and they are disjoint. This applies at every active vertex. If $b_v$ is the incident long-line count and $\epsilon_v=\sum_{L\ni v}(|L|-3)$ over those lines, its genuine degree is $p_v=12-2b_v-\epsilon_v=2-\epsilon_v$. In particular any long nontriple meeting an active point is a quadruple, has degree-one active vertices, and is the only nontriple through each such vertex.

If no quadruple meets the active points, their genuine graph is 2-regular on six edges. Alternation of occupied palettes rules out two triangles. On a 6-cycle three alternating vertices have the same five occupied colours. Each such colour has at most two long lines, so owns a pair among the three vertices. Five distinct colours cannot own five different pairs among three vertices.

Otherwise choose a quadruple meeting an active point and call its colour $j$. It meets at most four genuine edges, since its active vertices have degree one. The common ten-colour complement contains $j$, so every genuine edge has exactly one endpoint on a line of colour $j$. Thus a second long line of colour $j$ exists, and the two lines meet disjoint nonempty groups of genuine edges. Move one of the lines to a colour $c_0$ unused on long lines. On its group $j$ enters and $c_0$ leaves each pair list, while the other group's lists are unchanged. All lists still have size five and are no longer identical. Hall now applies. There are at most two long lines and one genuine pair in each colour, so the extension just proved finishes the colouring.
\end{proof}

\section{Fixed-colouring extension on thirteen core points}
The strengthened extension criterion concerns a fixed core colouring. It does not replace any construction or enumeration of core colourings. The proof below uses submodularity to choose the reserved colour after examining all cuts. Two independent cut checks are identified in Section~\ref{sec:evidence}.

\begin{proposition}\label{prop:puregate}
Let a linear space on a set $V$ of thirteen points have only pairs and triples as lines, with every point on a triple. Fix a proper colouring of its lines from a palette of fifteen colours. Each colour has at most four lines, at most two of them triples. Call a four-line colour special.
\begin{enumerate}
\item If at most ten colours are special, the colouring extends unchanged over two new points and all 27 new pairs.
\item With exactly eleven special colours, extension fails if and only if there is a five-set covered in full by ten special colours and at exactly four points by the remaining special colour.
\end{enumerate}
\end{proposition}

\paragraph{Flow formulation.}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[node distance=1.4cm,>=Latex,font=\small,
 point/.style={circle,draw=anchorA,thick,minimum size=7mm},colour/.style={circle,draw=anchorB,thick,minimum size=7mm}]
\node (s) {$s$};
\node[point,above right=0.48cm and 1.55cm of s] (p) {$v$};
\node[point,below right=0.48cm and 1.55cm of s] (q) {$u$};
\node[colour,right=2.4cm of p] (j) {$j$};
\node[colour,right=2.4cm of q] (k) {$k$};
\node[right=1.72cm of j,yshift=-0.82cm] (t) {$t$};
\draw[->] (s)--node[above left] {$2$} (p);
\draw[->] (s)--node[below left] {$2$} (q);
\draw[->] (p)--node[above] {$1$} (j);
\draw[->] (p)--node[above right,pos=.42] {$1$} (k);
\draw[->] (q)--node[below] {$1$} (k);
\draw[->] (j)--node[above right] {$2$} (t);
\draw[->] (k)--node[below right] {$2$} (t);
\node[anchorA,above=1mm of p] {core points};\node[anchorB,above=1mm of j] {nonreserved colours};
\end{tikzpicture}
\caption{A schematic of the two-point extension network. A point--colour arc is present only when the colour is free at the point. The reserved colour is omitted.}\label{fig:extension-flow}
\end{figure}
For $S\subseteq V$ and colour $j$, let $d_j(S)$ count the points of $S$ missed by $j$, and put
\[
 h_j(S)=\min(2,d_j(S)),\qquad g(S)=\sum_{j=1}^{15} h_j(S)-2|S|.
\]
All fifteen colours enter this definition \emph{before} reserving any colour. A colour $r$ can be assigned to the pair joining the two new points precisely when $h_r(S)\le g(S)$ for every $S$. Indeed, to assign the other pairs, send two units from the source to each core point, up to one unit on each available incidence with a colour other than $r$, and up to two units from each colour to the sink. For source-side point set $S$, the cheapest cut has capacity
$2(13-|S|)+\sum_{j\ne r}h_j(S)$. Integral flow of value 26 gives disjoint alternating matchings on paths and even cycles, one matching for each new point. The converse follows by reading the incidences of any extension.

\begin{lemma}
Suppose $g(S)\ge0$ for every $S$, and on every tight set $T$ (meaning $g(T)=0$) at most $|T|+1$ colours have $h_j(T)>0$. Then a single colour can be reserved for all cuts.
\end{lemma}
\begin{proof}
Each $h_j$ is submodular since adding a missed point contributes one until the cap is reached and zero thereafter. Thus $g$ is submodular. Tight sets are closed under union and intersection by nonnegativity. Let $T$ be their union, including the empty set. Exclude all colours with $h_j(T)>0$.

Only sets of slack one can now cause trouble. For such an $S$, submodularity and $g(S\cap T)\ge0$ give $g(S\cup T)\le1$. If $S\subseteq T$, every colour still eligible has $h_j(S)=0$. Otherwise $S\cup T\supsetneq T$, so this union is not tight by maximality of $T$ and has slack one. It therefore suffices to check the inclusion-maximal slack-one supersets of $T$. For two distinct such supersets $U_1,U_2$, their union strictly contains both and has neither slack zero (maximality of $T$) nor slack one (maximality of $U_1,U_2$). By submodularity $g(U_1\cap U_2)=0$, so $U_1\cap U_2=T$.
For each maximal $U$, the increments $h_j(U)-h_j(T)$ are nonnegative and sum to $2|U\setminus T|+1$. Every newly excluded colour has increment two. Hence at most $|U\setminus T|$ new colours are excluded. The differences are disjoint, so altogether at most
\[
 |T|+1+\sum_U |U\setminus T|\le14
\]
colours are excluded. A remaining colour works.\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:puregate}]
Write $k=|S|$, and let $a,b,c$ count colours missing zero, one, or at least two points of $S$, respectively. Every point misses at least four colours since it is on a triple. Hence
\[
 4k\le b+kc,\qquad g(S)=b+2c-2k=30-2a-b-2k.
\]
For $k=1,2,3$ the slack is positive by $h_j\ge\min(1,2/k)d_j$. For $k=4$, $16\le b+4c$ implies $b+2c\ge8$, with equality only at $b=0,c=4$.

For $k=5$ let $A,B$ count special colours among $a,b$. Each fully covering ordinary colour owns at least two pairs in $S$, each ordinary colour missing one point owns at least one, and each fully covering special owns at least one. These minima follow by distributing the covered points among at most three lines for an ordinary colour and at most four for a special colour. Distinct colours own disjoint pairs, so
\[
 2a+b\le \binom52+A+B\le10+\#\{\text{special colours}\}.
\]
If $g(S)=0$, then $b+2c=10$ and $b+5c\ge20$, so $c\ge4$ and $b+c\le6$. If $g(S)<0$ with eleven specials, then $2a+b\le21$ implies $b+2c\ge9$, so equality $b+2c=9$ is forced. The bound $b+5c\ge20$ then gives $c=4$, $b=1$, $a=10$. Equality requires $A+B=11$. Conversely the stated five-set obstruction gives $\sum h_j\le9<10$.

For $k\ge6$ a colour covering $u$ points owns at least $f(u)$ pairs in $S$, obtained by splitting $u$ as evenly as possible among four lines. Thus $af(k)+bf(k-1)\le\binom{k}{2}$. The following bounds use $f(5),\ldots,f(10)=1,2,3,4,6,8$.
\begin{center}
\begin{tabular}{ccl}
\hline
$k$ & Upper bound on $2a+b$ & Reason\\
\hline
6 & 15 & $2a+b\le15$\\
7 & 14 & $3a+2b\le21$\\
8 & 14 & $4a+3b\le28$, equality in the bound forces $b=0$\\
9 & 12 & $6a+4b\le36$, equality in the bound forces $b=0$\\
10 & 10 & $4(2a+b)+2b\le45$, tightness forces $b\le2$\\
11 & 6 & $a=0$ by support size, $8b\le55$\\
12,13 & 0 & Each support has size at most ten\\
\hline
\end{tabular}
\end{center}
For $k=10$, if $2a+b=11$ then $b$ is odd and the left side of the displayed bound is at least 46; values at least 12 are ruled out even without parity. In each tight case $b\le2$, so $b+c=k+b/2\le k+1$. The reservation lemma proves the sufficiency when no negative cut occurs.\end{proof}

The obstruction at eleven specials forbids extending the fixed colouring, not recolouring the core or colouring the full space by another route. The proof above is for pure cores; Section~\ref{sec:newlift} gives separate hypotheses for two mixed extensions.

\section{Two-point extension beyond pure order 15}\label{sec:newlift}

\subsection{The dimension-free reservation test}
Let a fixed proper colouring of a core on $v$ points use a palette of $p\ge v+2$ colours, including any unused colours. We adjoin two points on no long line, so that the new lines are the two stars to the core and the pair joining the new points. For $S$ in the core, put $h_j(S)=\min(2,d_j(S))$, where $d_j(S)$ is the number of points of $S$ missed by colour $j$, and $g(S)=\sum_jh_j(S)-2|S|$. These definitions use all $p$ colours.
\begin{proposition}\label{prop:reserve-general}
A colour $r$ can be used on the new pair with all old colours unchanged if and only if $h_r(S)\le g(S)$ for all $S$. If $g$ is nonnegative, let $T$ be the union of all tight sets and let $\mathcal U$ consist of the inclusion-maximal slack-one sets containing $T$. The forbidden reserve colours are exactly the colours with $h_j(T)>0$ and the colours with $h_j(U)=2$ for at least one $U\in\mathcal U$. In particular, if at most $|T|+p-v-1$ colours have $h_j(T)>0$, a reserve exists.
\end{proposition}
\begin{proof}
The network in the proof of Proposition~\ref{prop:puregate}, with $v$ in place of 13 and the same capacity two, has a flow of value $2v$ precisely under the displayed cut inequalities. An integral flow yields a bipartite incidence graph with degree two at every core point and degree at most two at each colour. Alternating edges on its paths and even cycles splits it into two matchings, one per new star. The converse reads the flow from the extension.

Submodularity and nonnegativity give tightness of $T$. A slack-one set not contained in $T$ extends to a slack-one superset of $T$, by taking its union with $T$. Slack at least two imposes no further restriction. Two different maximal slack-one supersets meet exactly in $T$: their union has slack at least two, so their intersection is tight by submodularity. Each $U$ adds total capped availability $2|U\setminus T|+1$ relative to $T$. A newly forbidden colour contributes two of those units. Thus the number of forbidden colours is at most $|T|+p-v-1+\sum_U|U\setminus T|\le p-1$ under the stated bound.
\end{proof}

\subsection{Up to three quadruples, or one exceptional colour}
\begin{proposition}\label{prop:mixedgate}
Keep the fixed-colouring setting and the limit of four lines and two long lines per colour. Assume full long support.
\begin{enumerate}
\item At total order 15, Proposition~\ref{prop:puregate}, including its exact eleven-special obstruction, holds for cores with only pairs, triples and quadruples and at most three quadruples in total.
\item Allow lines of size greater than three in at most one colour, with arbitrary rank there. At total order 15 the same ten-special guarantee and exact eleven-special obstruction hold. At every total order $n\ge16$, in a palette of $n$ colours, the colouring extends regardless of the number of special colours. The latter also applies to pure cores under the same caps.
\end{enumerate}
\end{proposition}
\begin{proof}
Every core point misses at least four colours, since a long line through it replaces at least two incident pairs with one line. Write $k=|S|$ and let $a,b,c$ count colours missing zero, one, and at least two points of $S$. The raw miss bound is $4k\le b+kc$. For $k\le10$, the small-set and pair-ownership arguments of Proposition~\ref{prop:puregate} do not use a bound on long rank. At $n=15$ a negative five-cut with eleven specials is precisely the obstruction stated there. At $n\ge16$, a negative five-cut would force $c=4$ and $b\le1$ by $b+2c\le9$ and $b+5c\ge20$. This gives $a\ge11$, impossible: a colour covering five points with at most four lines owns at least one of ten distinct pairs. Tight five-cuts still satisfy $b+c\le6$. For $6\le k\le10$ the same pair bounds give at least two additional slack units when the palette increases from 15 to 16.

In the three-quadruple case, for $k=11$ a fully covering colour spends at least one quadruple and owns at least 11 pairs in $S$ (the minimal covering sizes are $4,3,2,2$). A colour covering ten points owns at least eight pairs. Hence $a\le3$ and $11a+8b\le55$. These give $2a+b\le8$, with equality only for $(a,b)=(2,4)$ or $(3,2)$. For $k=12$, a full colour spends two quadruples and a near-full colour spends at least one, giving $2a+b\le3$ and $g(S)\ge3$. For $k=13$, no colour is full and at most one reaches 12 points, giving $g(S)\ge3$. If the maximal tight union $T$ has size eleven, it has a fully covering colour. By submodularity a slack-one set extending outside $T$ would give a slack-one superset of size at least twelve, which is impossible. A colour covering $T$ therefore works as reserve. Otherwise the smaller tight sets satisfy the reserve bound in Proposition~\ref{prop:reserve-general} as in the pure proof.

In the single-exceptional-colour case, for $k=11$ at most one colour is full. A full colour owns at least ten pairs, and a near-full colour owns at least eight; hence $10a+8b\le55$ and $2a+b\le7$. Thus this cut has strictly positive slack even for $n=15$. For $k\ge12$ only the exceptional colour can be full or near-full. Since $k\le n-2$, this gives $g(S)\ge2$. The remaining tight cuts satisfy the reserve bound already checked for $k\le10$. This proves both claims, including the stated scope of the obstruction.
\end{proof}

These results are about extending a \emph{fixed} colouring; they do not produce it. The pure fixed-cap statement has no instances at $n\ge21$: the $n$ colours can own at most $8n$ pairs, while the core needs $\binom{n-2}{2}$. The arbitrary-rank exceptional colour need not satisfy that bound. The single-exceptional-colour proof and its $n\ge16$ sharpening have two scoped independent checks. The native proof and the sharpening note are pinned, respectively, by:
\sh{74658a95277399abde8be469712038241955a0736654d9942350386aa25c9103}
\sh{1cf2e0c4146ea05fa204e0ca59b6c6f954e77703b7f83cb8f3656b26e200c010}

\section{Pairing and colour loads in pure cores}\label{sec:pure-tools}
\subsection{Pairing the long triples for $17\le\ell\le26$}\label{sec:paired-triples}
Let $D$ be the disjointness graph of the $\ell$ triples of a full-support pure core on 13 points. We show that $D$ has a matching of size $\lfloor\ell/2\rfloor$. Write $d=\ell\bmod2$. If the matching fails, Tutte--Berge gives a deletion set of size $s$ leaving $u=\ell-s$ vertices and at least $s+d+2$ odd components.

A singleton triple meets every other surviving triple, and can meet at most $3\lfloor(13-3)/2\rfloor=15$ of them. Two singleton triples meet at one point. At most four other triples go through that common point, using two of the eight exterior points each; at most four others can meet both triples away from it, one for each cross-pair of their two exclusive sets. This gives $u\le10$. Since $u\ge s+d+2$, the only possibilities in the stated range are $\ell=17,18$ with $u=10$ and all ten components singleton. A pairwise-intersecting family of triples has at most seven members: a common point supports at most six; otherwise relative to one triple each of its three branches contains at most two other members, since a member missing its branch point has at most two points off the reference triple. Thus there is at most one singleton.

Every nonsingleton component contains two disjoint triples. Any triple outside that component meets both, using a distinct one of their nine cross-pairs, so its size is at least $u-9$. If $\epsilon\in\{0,1\}$ is the singleton count, set $b$ to the least odd integer at least $\max(3,u-9)$. Necessarily $u\ge\epsilon+(s+d+2-\epsilon)b$, with $u\le16$ if $\epsilon=1$. One can restrict to $4s\le\ell-3d-4$ using $b\ge3$. Substituting these nonnegative $s$ and the two values of $\epsilon$ leaves only $(\ell,s,\epsilon,u,b)=(18,0,0,18,9)$. There are then two components of nine triples. Let $a(v),b(v)$ count their incidences at point $v$. Each triple in one component meets every triple in the other, so $\sum_v a(v)b(v)=81$, while $\sum_v(a(v)+b(v))=54$. At each point $a+b\le6$, by pair uniqueness, hence $ab\le(a+b)^2/4\le3(a+b)/2$. Equality throughout forces every active point to have $a=b=3$. The 18 triples would then own 54 distinct pairs on nine points, impossible. This proves the matching claim for the entire range.

\subsection{Pure cores with 21 through 26 triples}\label{sec:pure21plus}
For $24\le\ell\le26$, there are at most six genuine pairs and Theorem~\ref{thm:outside} applies. We give a direct proof for $21\le\ell\le23$. Let $p(v)=12-2t(v)$ be the genuine degree, with $t(v)$ the number of triples at $v$, and write $q=78-3\ell$. The degrees are even. Removing a point of degree $p$ leaves $p$ odd-degree neighbours; hence $q\ge p+p/2$. After pairing the triples as above, an edge $uv$ is eligible for at least $\lceil\ell/2\rceil-t(u)-t(v)$ occupied colours, namely at least $(p(u)+p(v))/2-1$ for $\ell=21,22$, and $(p(u)+p(v))/2$ for $\ell=23$. The four/three unused colours ($\ell=21,22$ / $\ell=23$) will colour the final genuine residue; the common load reduction in Section~\ref{sec:pure-load} finishes unchanged because $q\le4(15-\lceil\ell/2\rceil)$.

We use two elementary checks. First, up to three edges with lists of size at least three can receive distinct occupied colours. For four such edges, Hall fails only if all four lists coincide and have size three; then any disjoint pair among the selected edges can share a colour, and each of the other two edges takes a different remaining colour. The resulting occupied colours have no more than four lines. Second, a simple graph of maximum degree at most $f$ with a forest on its degree-$f$ vertices is $f$-edge-colourable for $f\in\{3,4\}$. Otherwise Vizing's theorem and the adjacency lemma~\cite{vizing,vizing-adjacency} give a critical subgraph of maximum degree $f$ whose degree-$f$ vertices have at least two degree-$f$ neighbours in that subgraph, contradicting the forest. We use these checks after colouring a few selected genuine edges from their occupied-colour lists.

\paragraph{$\ell=23$, $q=9$, three free colours.}
If a vertex has degree six, the bound $q\ge3p/2$ is tight. On deleting that vertex the remaining edges form a matching on its six neighbours: they have odd remaining degree and there are only three edges. Remove three spokes at the vertex using distinct occupied colours (lists of size at least four); only the centre can now have degree three. Otherwise the degree is at most four. If $H$ is the set of degree-four vertices, then $4|H|\le9+\binom{|H|}{2}$, and $|H|\le4$ by degree sum, so $|H|\le3$. Choose one edge incident to each vertex of $H$, retaining a shared edge only once. If $H$ is a triangle, choose one of its edges to satisfy two requests and break the triangle. Every selected edge has list size at least three. The resulting degree-three core is a forest, as required.

\paragraph{$\ell=22$, $q=12$, four free colours.}
If the maximum degree is eight, equality in $q\ge3p/2$ gives a matching after removal of that centre. Colour four spokes distinctly from their lists of size at least four. Only the centre can now have degree four. Otherwise there are at most two degree-six vertices, since $3\cdot6-\binom32>12$.
\begin{itemize}
\item Two degree-six vertices. There is at most one degree-four vertex: with two there would be at most six active vertices by the degree sum, impossible with degree six. If the high vertices are adjacent, colour their edge and one other edge at each, using three distinct occupied colours. If nonadjacent, all 12 edges touch one of them. Every neighbour then has degree two and is adjacent to both, giving $K_{2,6}$. Select two spokes at each centre using four different leaves. The lists have size at least three and the four-edge check applies. Both high vertices finish at degree four, nonadjacent, so no degree-four cycle is possible.
\item One degree-six vertex. There are at most three degree-four vertices: four would leave at most one additional active vertex, again too few. Colour three edges at the high vertex to lower its degree to three. If the degree-four vertices form a triangle, also colour one edge of that triangle. All lists have size at least three; the triangle edge is disjoint from at least one of the chosen spokes. The four-edge check applies if needed.
\item No degree-six vertex. Write $h=|H|$ for the number of degree-four vertices. There is no cycle if $h\le2$, and for $h=3$ remove a triangle edge only if necessary. For $h=4,5$, the induced edge count is at least $4h-12$, so there are two disjoint edges in $H$ (a graph with no two disjoint edges is a star or a triangle). For $h=6$ the six active vertices form $K_6$ minus a matching, so a three-edge matching exists. Colour these selected edges distinctly (lists of size at least three). In all cases the degree-four core is a forest.
\end{itemize}

\paragraph{$\ell=21$, $q=15$, four free colours.}
Two additional assignment observations will be useful. When we select $k$ spokes from a single degree-$p$ vertex, the spoke lists have size at least $p/2$; if $k=p/2+1$ and the union has size only $p/2$, all the lists coincide and the distinct leaves have degree two. Their five occupied triple colours must then be identical: the $t(v)$ colours at the centre and the five at a leaf have disjoint union of size $11-p/2$, fixed by the common list. If there are at least five such leaves this is impossible, since a singleton support has size three and two distinct double supports overlap in at most four points. Thus for $p=8,10$ we can colour $p/2+1$ chosen spokes distinctly. Also, when selecting spokes at two centres, if their leaves are disjoint between centres their assignments may be done separately: a colour repeated across the two sets is used on disjoint edges. A preselected edge joining the centres, if used, is given a colour reserved from both spoke sets.

If there is a degree-ten vertex, the remaining edges after deleting it are a matching on its ten neighbours. Colour six spokes as above; the centre is the only possible degree-four vertex.

If there are two degree-eight vertices, their common edge is forced because otherwise 16 distinct edges would be incident to them. There are no edges outside the two centres, and even degrees then force seven common leaves of degree two. (Three degree-eight vertices would require at least $24-3>15$ edges.) Give the common edge its own compatible colour, then choose three spokes at each centre with distinct leaves between the two sets. After reserving the common-edge colour, each list still has at least three colours. The residual degree-four core has at most these two vertices.

If there is exactly one degree-eight vertex and one degree-six vertex, the remaining degree-four vertices number at most one: two would force $8+6+4+4-\binom42>15$ incident edges. There cannot be two degree-six vertices alongside degree eight, since $8+6+6-\binom32>15$. If the centres are adjacent, take their common edge plus three more spokes at the degree-eight vertex and one more at the degree-six vertex. If they are not adjacent, take four and two spokes respectively. In either case the leaves of the two spoke sets can be chosen disjointly: choose the smaller set first and the larger vertex has at least seven non-centre neighbours. The minimum list sizes are four and three before the possible one-colour reservation, sufficient for both sets. Both centres have residual degree at most four, are nonadjacent in the residue and cannot lie on a degree-four cycle with at most one other such vertex.

If there is exactly one degree-eight vertex and no degree-six vertex, at most three vertices can have degree four: with four, even degrees leave at most eight active vertices, too few for degree eight; still more degree-four vertices leave no more active vertices. Colour five spokes at the high vertex by the single-centre observation. If the other degree-four vertices formed a triangle, also colour one triangle edge. Its list contains at least three occupied colours, and among the five assigned spoke colours at most two conflict at its endpoints, so this additional edge is possible. A compatible colour already assigned to a spoke can be reused when that spoke is disjoint from the triangle edge: the class then contains at most two triples and two disjoint pairs. The high centre now has degree three and the degree-four core is a forest.

Finally suppose that the maximum degree is at most six. There are at most three degree-six vertices. If there are three, they form a triangle, since $18-15=3$ internal edges are forced by degree sum. All remaining edges touch them, so every other vertex has degree at most two by evenness. Use distinct occupied colours on the triangle, leaving an independent degree-four core. For two degree-six vertices, reduce both to three: if adjacent use the common edge and two spokes at each, otherwise three spokes at each. Choose disjoint leaves between spoke sets; after the possible reservation the lists suffice. There are at most four original degree-four vertices. If there are four, each is adjacent to both high vertices, since at most four edges avoid the high vertices and at least eight incidences are needed from them into the degree-four set. If $W$ denotes that four-point set and $u,v$ are the degree-six vertices, then $|W|\,|\{u,v\}|=8$ is also the maximum possible. Thus all cross-edges are present. Include a distinct degree-four leaf at each centre. If the original degree-four vertices form a triangle and there are only three of them, at least one is adjacent to a high vertex: otherwise the triangle and its six degree-completing edges avoid the high vertices, exceeding the at most four edges there. Include a spoke to such a vertex. With either prescribed choice the disjoint leaves can still be picked: in the adjacent case each has at least five non-centre neighbours and wants two; in the nonadjacent case each has six and wants three (choose the set with the prescribed leaf first). In the four-leaf case preselect one distinct prescribed leaf in each set, then avoid the other prescribed leaf when completing the first set. The residual degree-four core is therefore a forest.

With one degree-six vertex, first plan to colour three spokes. If there are five or more degree-four vertices, at least four of them are neighbours of the centre by degree sum (the remaining points have at most four total degrees when there are five, and none when there are six). Choose three such spokes. In the case of six degree-four vertices, all are neighbours of the centre, and the graph on them is 3-regular. Choose the three spokes so the three untouched degree-four vertices contain a nonedge. If there are four degree-four vertices at least two are neighbours of the centre, so include two. If there are three and they form a triangle, include a spoke to one if possible; otherwise also colour one triangle edge, which is disjoint from the spokes and allows the four-edge check. This leaves a degree-four forest.

With no degree-six vertex, let $H$ be the degree-four set. For $|H|\in\{5,6\}$ use two disjoint internal edges: $|E(H)|\ge4|H|-15$ rules out a star or triangle on $|H|$ vertices. For $|H|=7$, every member has at least three neighbours in $H$ (there is at most one other active point), so $H$ has a three-edge matching: if a maximum matching had only two edges, each edge's endpoints could have at most three contacts to the three unmatched vertices, or there would be an augmenting path of length three, contradicting at least nine contacts. A matching of size at most one is excluded already by the degree bound. Colour the selected matching distinctly (lists of size at least three), leaving at most two degree-four vertices. When $|H|=4$ an internal edge exists by the same edge-count bound, and when $|H|=3$ remove an edge only if they form a triangle. Again the degree-four core is a forest. This completes the pure cases $21\le\ell\le23$ independently of the separate mixed structural band.

\subsection{A common load reduction for $17\le\ell\le26$}\label{sec:pure-load}
Let the full-support pure core have $\ell$ triples and $q=78-3\ell$ genuine pairs. After pairing disjoint triples, there are $f=15-\lceil\ell/2\rceil$ colours unused on triples. Suppose $r$ genuine pairs have already been properly assigned to occupied colours without exceeding four lines in any class, and the remaining genuine graph is $f$-edge-colourable. When $q-r\le4f$, balance the free classes by alternating-path swaps: if their sizes differ by at least two, one component of the two-colour subgraph has one extra edge of the larger class. Its swap strictly decreases the sum of squares of the sizes. In the resulting equitable colouring each free class has at most four lines.

For $\ell\ge18$, the entire core has $\ell+q=78-2\ell\le42$ lines, so at most ten colours can have four lines. At $\ell=17$ there are 44 lines, but one occupied double colour with at least two and at most three lines still rules out eleven classes of size four. In particular $r\le9$ guarantees such a colour among the eight paired-triple colours, as filling those eight classes requires sixteen pairs. Proposition~\ref{prop:puregate} then extends the colouring unchanged. The required lower bound $r\ge\max(0,q-4f)$ is three for $\ell=17$, one for $\ell=19$, and zero at all other counts in this range. This reduction dispenses with a separate bound of five load-four classes; the residual edge-colouring and the per-class cap of four must still be proved.

\section{Analytic colourings from anchors}\label{sec:anchor-analytic}
The following constructions colour by explicit stages and local list bounds. A computational check named after a proof is supplementary unless stated as a proof dependency. The separate long-line threshold and its finite proof records are in Part~\ref{part:hybrid}.

\subsection{Direct colouring at a point of line degree at most three}\label{sec:degreefront}
\begin{theorem}\label{thm:degree15}
Let $S$ be a finite linear space on $n$ points. If a point of $S$ lies on at most three lines, then $S$ admits a proper line colouring from a palette of $n$ colours. In particular, any counterexample to EFL has minimum total line degree at least four.
\end{theorem}
\begin{proof}
For $n=1$ there are no lines. A point of degree one lies on a line containing the whole space. If the degree is two, the two lines through the point leave nonempty parts $A$ and $B$ on deleting it, and every other line is a genuine $A$--$B$ pair. Assign distinct colours to the two lines through the point and colour the complete bipartite graph of pairs with $\max(|A|,|B|)$ further colours by K\"onig's line-colouring theorem. Since both parts are nonempty, the total is at most $|A|+|B|+1=n$.

Suppose now that the distinguished point has degree three. Its lines leave parts $A,B,C$ of sizes $1\le a\le b\le c$ and $n=a+b+c+1$. Call the three lines through that point the \emph{row lines}. Every other line uses at most one point in each part, by uniqueness of pair owners. Such a line is either a transversal triple or a genuine cross pair. For a point $X$ in a part let $t(X)$ count its transversal triples. Pair uniqueness gives $t(X)\le b$ in $A$ and $t(X)\le a$ in $B$ and in $C$. Assign three distinct row colours. A transversal triple meets at most $(b-1)+(a-1)+(a-1)$ other triples, so greedily colouring the triples while avoiding the three row colours forbids at most $b+2a\le n-1$ colours at each step.

\paragraph{Prepare points on no transversal.} Call such a point a zero. It is joined to every point of either other part by a genuine pair. If $b=a$, match the zeros of $B$ injectively to $A$ and assign the matching the $C$-row colour. If $c=a$, match the zeros of $C$ injectively to $A$ and assign that matching the $B$-row colour. Each matching is disjoint from the row line whose colour it receives. No triple uses either colour, and when both matchings are used their colours differ.

\paragraph{Process the stars at $A$.} Take each $u\in A$ in turn. Write $s=t(u)$ and let $p$ be the number of genuine pairs at $u$ coloured in the preparation. There are $b+c-2s-p$ uncoloured pairs at $u$. For each such pair $uX$, let $q$ be the number of already coloured genuine pairs at $X$. Those pairs and the $t(X)$ triples through $X$ use distinct contacts in $A$, all different from $u$. Thus $t(X)+q\le a-1$. The forbidden colours at $u$ number at most $1+s+p$, and those at $X$ at most $1+t(X)+q\le a$. The list for $uX$ therefore has at least $b+c-s-p$ colours before the star is processed. This is at least the size of the star, so greedily assigning distinct colours to its edges preserves the proper colouring.

\paragraph{Finish the pairs between $B$ and $C$.} Each point in $B$ or $C$ now sees its row line and exactly one coloured line for each of its $a$ contacts in $A$. These are all its already coloured lines. A remaining pair has a list of at least $n-2(a+1)=b+c-a-1$ colours. In the bipartite graph of remaining genuine pairs, the degree of $X\in B$ is $c-t(X)$, and that of $Y\in C$ is $b-t(Y)$. If $b>a$, the list bound is at least $c$. If $b=a<c$, it is $c-1$ and covers both endpoint degrees except at a zero in $B$. At that endpoint the preparation made the $C$-row colour forbidden at both ends, increasing the list bound by one. If $a=b=c$, the bound is $a-1$; a zero at either end receives the same improvement from its preparatory pair. In all cases the list size is at least the larger of the two residual endpoint degrees. The bipartite local list-edge-colouring theorem of Borodin, Kostochka and Woodall~\cite{bkw} finishes the colouring.
\end{proof}

The construction requires neither EFL at a smaller order nor preservation of a given colouring. It is not an application of either the $n-7$ or $n-8$ long-line criterion in Theorem~\ref{thm:arbitrary-long}: at $n=25$, three rests of size eight give three rows of size nine, while every other line has at most three points. Taking all cross pairs as genuine pairs gives an explicit space of that shape.

\paragraph{Checks and provenance.} In one check the proof was paired with 2,181 symbol-normalized small configurations and 3,000 deterministic sampled controls. The independent literal replay checked all 17,972 labelled transversal configurations for $n\le10$ across 23 nondecreasing rest-size triples, and explicitly coloured the residual pairs in every case. It separately checked the star and endpoint list bounds on 1,000 deterministic larger configurations. These are proof controls, not unmarked-space counts, and the proof does not rely on their coverage. The unified proof and the independent checker and receipt are pinned respectively by
\sh{4bfedb2a519b7b74c1f57dc7b8b59631fd762712ded08257b3d4da153256c1c0}
\sh{9387b3d15e87b3dcecbc7d6e7e09e01b44f4c7541040abbb89b437c4f27b4fac}
\sh{d0aabc9170743d3faabbbc2a3822bc4afec59e871fbbde258e376f177d71b443}

The earlier conditional order-15 argument for the earlier local-degree reduction and its 40,344 checked final-branch configurations are a separate historical proof route, not input to the theorem. The order-15 register records the direct theorem as provenance, without whole-cell credit: the stable key does not encode point degree. There is no claim of literature priority.

\subsection{Three covering lines with balanced private parts}\label{sec:three-sextets}
\begin{proposition}\label{prop:balanced-cover}
Suppose three lines of a finite linear space cover its point set, their pairwise intersections are singletons at three distinct points, and the sizes of their private parts are $1\le a\le b\le c\le a+1$. Then the space has a proper line colouring from a palette of $n=a+b+c+3$ colours.
\end{proposition}
\begin{proof}
Let $A,B,C$ be the private parts. Reserve one distinct colour for each covering line and put $P=a+b+c$ for the size of the remaining palette. Any other line meets each covering line at most once. Among private points the remaining lines are transversal triples and genuine cross pairs. A line through an intersection point can contain only one more point, in the opposite private part. The uncoloured lines through the three intersection points therefore form three vertex-disjoint stars, one with each private part as its leaf set.

For a private point $v$, let $t(v)$ count transversal triples through it. Pair uniqueness gives bounds $b,a,a$ in the three parts, respectively. A triple consequently meets at most $(b-1)+2(a-1)<P$ other triples, so the triples can be coloured greedily from the $P$ nonreserved colours. Now take the tripartite graph of genuine pairs between private parts. If $v$ is in a part of size $s$, its degree there is $d(v)=P-s-2t(v)$: each triple at $v$ uses two of its distinct opposite-part contacts. The list for a genuine pair $uv$ has size at least $P-t(u)-t(v)$.

For an edge between two different parts, before the triple deductions the larger endpoint degree is at most $b+c$ and the smaller at most $a+c$. Thus the larger of the two directed demands $d(u)+\lfloor d(v)/2\rfloor$ and $d(v)+\lfloor d(u)/2\rfloor$ starts at most
\[
 (b+c)+\left\lfloor\frac{a+c}{2}\right\rfloor\le P.
\]
Each directed expression drops by at least $t(u)+t(v)$ when the triples reduce the two degrees by $2t(u)$ and $2t(v)$. The bound for the lists is therefore sufficient by the general local list-edge-colouring theorem of Borodin, Kostochka and Woodall~\cite[Theorem~4, p.~189]{bkw}.

Finally, each star centre has seen no nonreserved colour. A leaf in a part of size $s$ has seen exactly $t(v)+d(v)=P-s-t(v)$ nonreserved colours. Its star-edge list has at least $s+t(v)\ge s$ colours, enough to assign the $s$ edges of that star distinct colours greedily. The stars have disjoint vertex sets, so this completes the colouring.
\end{proof}

\begin{theorem}[Three sextets at order 15]\label{thm:three-sextets}
Every 15-point finite linear space containing at least three lines of size six is 15-colourable. No hypothesis on the longest line or on a smaller order is needed.
\end{theorem}
\begin{proof}
The union of three sextets has at least $18-3=15$ points by pair uniqueness. Equality forces all three pair intersections to occur at distinct points, so the three lines cover the space and their private parts have size four. Apply Proposition~\ref{prop:balanced-cover}. In these parameters a private point has residual degree $8-2t(v)$, the greedy triple step has at most nine conflicts, and the final star-edge lists have at least $4+t(v)$ colours.
\end{proof}

In fact every other line has size at most three. Thus exactly three sextets occur, $z=0$, and the only possible profiles are three sextets and $t$ transversal triples, $0\le t\le16$, with $m=63-2t$. Each is realized: use any $t$ triples from a Latin square of order four on the three private parts and complete the unused pairs. The two proof checks certify the colourability result without a census of realizations. The registry's broader candidate filter retains 95 exact three-sextet rows with maximum six; 78 are impossible by the same covering argument, and 17 are the realizable profiles just described. The seven further candidate rows with four sextets are also empty, since any four sextets would use at least $24-6=18$ points. The accepted profile audit is pinned by
\sh{8ba4f7e9a509dac502efcb206372a7adce4aa573e744ff8ecee4d511fb8c2011}

This argument does not settle exactly two sextets or arbitrary order-15 spaces.

\subsection{Two sextets at order 15}\label{sec:two-sextets}
\begin{theorem}[Maximum six with at least two sextets]\label{thm:two-sextets}
Every 15-point finite linear space of maximum line size six and with at least two sextets has a proper 15-line-colouring, without assuming the conjecture at order 14 or any smaller order.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:three-sextets} gives the case of at least three sextets. Suppose there are exactly two, $L_1,L_2$. Put $A=L_1\setminus L_2$, $B=L_2\setminus L_1$, and $W=V\setminus(L_1\cup L_2)$, with $b=|W|$. The two sextets are disjoint when $b=3$, with $|A|=|B|=6$. When $b=4$ they meet in a single point $x$, and $|A|=|B|=5$. Every other line missing $W$ is a genuine $A$--$B$ pair; every other line meeting $W$ has at most two outside points. These facts follow from pair uniqueness. Give the sextets distinct colours $\alpha,\beta$, even if disjoint.

\paragraph{Long lines through $W$.}
Colour these from the other 13 colours, greedily by decreasing size and, among triples, decreasing number of $W$ points. For a line of size $r\ge4$ with $h$ points of $W$, the number of earlier neighbours is at most
\[
 h\left\lfloor\frac{15-r}{r-1}\right\rfloor+(r-h)(b-h).
\]
Through a point of $W$, each earlier neighbour spends at least $r-1$ of the $15-r$ points off the current line, with no repetitions by pair uniqueness. Through any outside point an earlier neighbour spends a distinct point of $W$ off the line. Since $r-h\le2$, the displayed bound is at most 12 for $r=4$ and at most eight for $r=5$; there is no further sextet in this branch. A triple with $h=1$ has at most six earlier neighbours through its $W$ point and at most three through each outside point. A triple with $h=3$ cannot share $W$ with an earlier triple wholly in $W$ without repeating a pair, since $b\le4$; at most four longer lines pass through each of its three points. For a triple with $h=2$, at a $W$ point at most two earlier triples pass through it, each spending a different $W$ point off the current line. If there are $j\le2$ such triples, there are at most $\lfloor(12-2j)/3\rfloor$ longer neighbours there, for a total at most four. The one outside point has at most $b-2\le2$ earlier neighbours. Thus every greedy step avoids at most 12 colours.

\paragraph{Pairs in $W$.}
Restrict the three matchings of a 1-factorization of $K_4$ to $W$ (adjoin a dummy point if $b=3$), then keep only genuine pairs. Colour the first two matchings $\alpha,\beta$. Each edge of the third matching has an available unreserved colour: its endpoints each have at most six previously coloured long lines, since their genuine pair leaves only 13 of their 14 neighbours to spend, at least two per long line. The third matching edges have disjoint endpoints, so their colours can be chosen independently.

\paragraph{Stars from $W$ to the outside.}
Process one centre $w\in W$ at a time. Let $q$ be its number of long lines, $g$ its genuine $W$-pairs, and $\delta=\sum_{e\ni w,\,|e|\ge3}(|e|-2)$. Pair ownership gives the star size $D=14-q-g-\delta$. Its centre has a colour pool $K$ of size $15-q-g=D+\delta+1$. At a star endpoint $v$ outside $W$, each already coloured line other than the sextets uses a distinct available point of $W\setminus\{w\}$; it cannot use $w$ since $wv$ is a genuine pair. Therefore each private endpoint forbids at most $b$ colours from $K$, and $x$ forbids at most $b+1$. The private and $x$ list bounds are, respectively, $D+\delta+1-b$ and $D+\delta-b$.

For a nonreserved colour in $K$, the already coloured lines that could forbid it are pairwise disjoint, use at least one point of $W\setminus\{w\}$ each, and have at most two outside points each. Thus such a colour is forbidden at no more than $2(b-1)$ star endpoints. Every subset of more than $2(b-1)$ edges has all the nonreserved colours of $K$ in its list union. This bound need not hold for $\alpha$ or $\beta$.

If $b=3$, there is no $x$. For $\delta\ge2$, each list has size at least $D$. For $\delta=1$, $q=1$, $g\le2$, and $D\ge10$; lists have size at least $D-1$ and the full union has size at least $|K|-2=D$. For $\delta=0$, $q=0$, $g=2$, and $D=12$. The precoloured $W$-pairs at $w$ belong to different factorization matchings, so at least one of $\alpha,\beta$ is absent from $K$. The lists have size at least $D-2$ and every subset of more than four edges has union size at least $|K|-1=D$. These bounds give Hall's condition.

If $b=4$, $\delta\ge4$ gives lists of size at least $D$. For $\delta=3$, $D\ge5$ by $q\le\delta$ and $g\le3$; only the edge to $x$ can have a list as small as $D-1$, enough for its singleton, while any subset touching a private endpoint has union size at least $D$. For $\delta=2$, $D\ge7$; all lists have size at least $D-2$, every $(D-1)$-subset contains a private endpoint and sees at least $D-1$ colours, and the full union has size at least $|K|-2=D+1$. For $\delta=1$, $D\ge9$; lists have size at least six and each subset larger than six sees at least $|K|-2=D$ colours. Finally, for $\delta=0$, $g=3$ and $D=11$; both reserved colours are used at $w$, every list has size at least seven, and every subset larger than six sees all of $K$. Hall's condition holds in each case (an empty star needs no colours). Assign distinct available colours at $w$ and continue.

\paragraph{Finish the $A$--$B$ pairs.}
Each private point sees at most $b$ previously coloured lines touching $W$, and one sextet. Each residual edge has at least $15-2(b+1)$ available colours, seven for $b=3$ and five for $b=4$. The residual bipartite graph has maximum degree at most six or five, respectively. The bipartite local list-edge-colouring theorem~\cite[Theorem~3]{bkw} completes the colouring.
\end{proof}

The result neither enumerates spaces nor settles profiles with at most one sextet. The separate $z\le1$ candidate-profile matrix contains 299 exact two-sextet keys and 17 exact three-sextet keys, all located in the register. The universal statement also covers the wider necessary envelope: 388 exact two-sextet candidates newly double-verified, including 89 outside the earlier 299-key candidate list, and 40 previously double-verified exact two-sextet candidates. Only the previously verified three-sextet proof asserts realizations for its 17 specific profiles. The independent arithmetic check covered 3,254 cuts in 726 relaxed profiles; a separate producer check verified 1,050 fixed-seed test geometries. Neither is a census or a premise. The proof, independent checker and receipt are pinned by
\sh{d41a60b7bf263cfaa75f269da944c5e49badcb6c686c8f35a08c38d2653c4da7}
\sh{f10da35e4caacc0582a28acff2c6cbab715bd0cf72002f61d1fcf9244b7ef274}
\sh{89bdcef63a5057afddc46ea66c7f054fb8edf8662bc20c570b7a9c74dccb3f2e}

\subsection{Two saturated anchor families}\label{sec:saturated-anchors}
\begin{theorem}[One sextet and three quintets]\label{thm:sat-anchors-a}
Every 15-point finite linear space containing a sextet and three quintets is 15-colourable.
\end{theorem}
\begin{proof}
The four anchors have 21 incidences and their six possible pairwise intersections can save at most six. Their union therefore contains all 15 points; equality forces all six intersections to be distinct, with no triple intersection ($t$ anchors through one point save $t-1$ incidences while using $\binom{t}{2}$ possible intersections). Private points are those in a single anchor, forming groups of sizes $3,2,2,2$. A non-anchor line uses mutually disjoint anchor-index sets (one index at a private point, two at an intersection). In particular there is no additional quintet or sextet. Non-anchor long lines are private transversals of size three or four, or triples through one intersection and two complementary private groups. At an intersection at most two such triples are possible, as one complementary group has size two. A private point has nine companions outside the sextet if it lies in it, and ten outside its own anchor otherwise.

Give the anchors four distinct colours. Colour private quadruples first. At each point at most two quadruples occur, since they use distinct companions in a given other two-point group. Thus a quadruple has at most four earlier conflicts, and 11 initial colours. Colour next the private triples omitting the three-point group. There are at most four, by pair ownership on two of their two-point groups, so at most three earlier conflicts of this type plus six from quadruples. Next colour the other private triples. Through their point in the three-point group, there are at most $\lfloor(9-2)/2\rfloor=3$ other long neighbours; through each other point there are at most $\lfloor(10-2)/2\rfloor=4$. The total is at most 11 conflicts against 12 anchor-compatible colours. Finally colour the triples through intersections: at most one earlier long neighbour at the intersection and at most four at each of the two private points, against 11 colours.

For residual private--private pairs, let $q(v)\le5$ count the non-anchor long lines at $v$. Each uses a different private companion. The degree is at most $7-q(v)$ and the edge list at least $13-q(u)-q(v)$. In either degree ordering, $q+\lfloor(7-q)/2\rfloor\le6$ gives the local BKW bound~\cite[Theorem~4]{bkw}. Colour these pairs.

For residual intersection--private pairs, an intersection $x$ has two anchor colours and $q(x)\le2$ triple colours. A private endpoint has used at most eight colours (its anchor and at most seven lines using different private companions). The list bound $5-q(x)$ covers the degrees at both ends: at most $5-2q(x)$ at the intersection and at most three at the private end. Apply bipartite BKW~\cite[Theorem~3]{bkw}. The three pairs joining opposite intersections form a matching. For each such pair the sets of private companions partition the nine private points, so its endpoints have used together at most four anchor colours plus nine other colours. Give each pair any available colour.
\end{proof}

\begin{theorem}[At least five quintets at maximum five]\label{thm:sat-anchors-b}
Every 15-point finite linear space of maximum line size five with at least five quintets is 15-colourable.
\end{theorem}
\begin{proof}
Five anchor quintets have 25 incidences; at most ten can be saved, so their union covers all 15 points, with ten distinct pairwise intersections and five private points, one per anchor. A sixth quintet could only be the line of the five private points, since its five points must use five disjoint nonempty sets of the original anchor indices. In that case every point is the intersection of two of the six anchors and a seventh quintet is impossible.

\paragraph{Six quintets.} Points are pairs of anchor indices, so non-anchor lines have size at most three, using disjoint index pairs. Each point has six companions not on its two anchors. Colour the anchors distinctly and the triples greedily from the other nine colours, since each triple has at most two other triple neighbours per point. If $q(v)$ counts triples at $v$, the residual degree is $6-2q(v)$. For $q(u)\le q(v)$ the list bound $11-q(u)-q(v)$ dominates the BKW demand $9-2q(u)-q(v)$. Finish by Theorem~4 of~\cite{bkw}.

\paragraph{Five quintets.} Write $P$ for the five private points and $I$ for the intersections. A $P$ point has ten non-anchor companions (four in $P$, six in $I$); an $I$ point has six (three and three). Disjoint index sets force each non-anchor long line to contain a $P$ point. Mixed long lines are quadruples of type $PPPI$ or triples of type $PPI$ or $PII$.

Colour the anchors distinctly. Colour the long lines contained in $P$ first: there are at most $\lfloor\binom52/3\rfloor=3$, each with at least ten anchor-compatible colours. Next colour mixed quadruples. Their $I$ endpoint has at most one earlier long neighbour (each spends three of the three unused companions there). At a $P$ endpoint at most one earlier $P$-only line is possible, using at least two companions; each other earlier line uses three, and at most seven companions are unused. Thus there are at most two earlier long neighbours per $P$ endpoint, and at most seven altogether against ten colours. For mixed triples, a $P$ endpoint contributes at most four earlier long conflicts and an $I$ endpoint at most two, by the companion counts. A $PPI$ triple has at most ten conflicts versus 11 anchor-compatible colours, and a $PII$ triple at most eight versus ten.

For remaining $P$--$P$ pairs the degree is at most four. The endpoints of a genuine pair $uv$ have $q(u),q(v)\le4$ non-anchor long lines each. The list bound $13-q(u)-q(v)$ is at least six except when both counts are four. In that case at least eight of ten non-anchor companions are spent at each endpoint, so the degrees are at most two and the list bound five is enough. Apply general BKW.

For remaining $P$--$I$ pairs, write $a(v)\le3$ for the number of $PII$ triples at the $P$ point $v$. It forbids at most $5+a(v)$ colours: its anchor, the lines using its four private companions, and these triples. The $I$ endpoint $x$ forbids at most $2+q(x)$, where $q(x)\le2$ because the genuine pair leaves only five of its six non-anchor companions for long lines. The list bound $8-a(v)-q(x)$ covers both degrees, at most $6-2a(v)$ at $v$ and three at $x$. Apply bipartite BKW.

At each $I$ point, all previously coloured non-anchor lines use distinct private companions, at most three, so at most five colours are forbidden there including its two anchors. The residual $I$--$I$ graph has maximum degree three: adjacency is allowed only between disjoint pairs of indices from five. Each list has size at least five, enough by general BKW.
\end{proof}

Neither theorem needs a smaller-order colouring result. Saturation forces $z=0$ in both families. The broader register retains 96 candidate keys for the first theorem (26 necessarily empty) and 215 for the second (113 necessarily empty). These are arithmetic keys, not realized geometries. The independent review checked both proofs, including the local BKW bounds. A separate fixed-seed producer check verified 350 literal colourings for each of the three anchor types. The checks are neither premises nor censuses. Proof, independent checker and receipt:
\sh{e7f7b7d4a39efdb135a67d9764ed1a9a26f5bbcea58fc0f8f9e6e927f5095f1a}
\sh{28c62a899b8661213c1b097c21ceb1bb845920459f1ac1fee28ce79798170e49}
\sh{8eca29978b9973cdcd54b200e3f1f84a0c2e31fc04a5f22bb3db334f687c0796}

\subsection{Three analytic cases for the $(6,5,5)$ anchors}\label{sec:655-three-roots}
\begin{theorem}
Let $W$ be the set outside one sextet and two quintet anchors in a 15-point finite linear space. The space is 15-colourable if $W$ is empty, or if $|W|=1$ and one quintet meets the other two anchors at distinct points while those other anchors are disjoint.
\end{theorem}
\begin{proof}
Use distinct anchor colours $\alpha,\beta,\gamma$ for the anchors with private parts $A,B,C$. A non-anchor line uses disjoint anchor-index sets at its points and may also use points of $W$.

\paragraph{Both roots with $W$ empty.} The one intersection $x$ is between the anchors of $A$ and $B$. For root $QQ$, $(|A|,|B|,|C|)=(4,4,6)$; for root $6Q$ the sizes are $(4,5,5)$ with $B$ the sextet part. Non-anchor long lines are private transversal triples, and the only other lines through $x$ are its pairs to $C$. Greedily colour the triples avoiding the three reserved colours. Each triple has at most ten conflicts, since at a point of $A$ at most $|B|$ triples can meet it, and at a point of $B$ or $C$ at most four. Call a private point zero if it belongs to no triple. In $QQ$, match all zero points in $B$ to distinct points in $A$ by genuine pairs of colour $\gamma$. In $6Q$ with a triple, similarly match the at most four zero points in $C$ to distinct points of $A$ with colour $\beta$. The matched points are outside the corresponding reserved anchor. For $6Q$ with no triples, the non-anchor graph has maximum degree ten; Vizing's theorem gives at most 11 colours~\cite[Introduction]{bkw}, available among the 12 unreserved colours.

Process each star of residual genuine pairs from $u\in A$ to $B\cup C$. If $u$ sees $s$ triples and $p$ prepared pairs, its star size is $D=10-2s-p$. Its edge lists have at least $10-s-p$ colours: $u$ sees at most $1+s+p$ colours and its leaf at most four (anchor and at most three other contacts with $A$). Colour the stars successively. In the remaining bipartite graph on $B\cup\{x\}$ and $C$, each private endpoint sees one anchor colour and four lines contacting $A$. Thus the list bound is five for $B$--$C$. In $QQ$ the only such edges that can need six have a zero $B$ endpoint, and its prepared pair shares colour $\gamma$ with the $C$ anchor. In $6Q$ the only such edges that can need six have a zero $C$ endpoint, which shares $\beta$ with the $B$ anchor. Both lists then have at least six colours. The edges at $x$ have at least $15-2-5=8$ colours and endpoint degrees at most six. Bipartite BKW~\cite[Theorem~3]{bkw} finishes.

\paragraph{One outside point, with central quintet.} Let $W=\{y\}$, $A$ belong to the central quintet, $B$ to the other quintet and $C$ to the sextet, with private sizes $(3,4,5)$. The two intersections $x_{AB},x_{AC}$ are distinct. Non-anchor long lines missing $y$ are private transversal triples. Call a point in $B$ problematic if it lies on none of those triples and its line through $y$ is a genuine pair. If all four are problematic, precolour one such $y$-pair with $\gamma$; otherwise none is precoloured. Exclude $\gamma$ from every remaining $y$-line. Their lists contain at least 12 of the 14 non-$\gamma$ colours. Any set of more than 12 such lines sees all 14 colours, because neither $\alpha$ nor $\beta$ can be forbidden on more lines than points of its anchor. Hall's theorem colours the $y$-lines distinctly.

Colour private triples greedily with the 12 unreserved colours: each has at most seven private-triple conflicts and at most three $y$ colours to avoid. Match the problematic points not already seeing $\gamma$ (at most three) to distinct private points in $A$ by genuine pairs of colour $\gamma$. These pairs avoid the $C$ anchor and neither endpoint has used $\gamma$. Process residual $A$ stars. If a centre sees $s$ private triples and $p$ prepared pairs, and its $y$-line uses $k$ contacts with $B\cup C$, the star size is $D=9-2s-p-k$. Its edge lists have size at least $9-s-p$: the centre uses at most $2+s+p$ colours and the other endpoint at most four (anchor, $y$-line, and at most two other $A$ contacts).

The remaining genuine pairs form a bipartite graph on $B\cup\{x_{AB}\}$ and $C\cup\{x_{AC}\}$. Private points see at most five previous colours, so $B$--$C$ lists have size at least five. A $C$ point has residual degree at most five; a $B$ point can have degree six only if it retains all five $C$ contacts and its $x_{AC}$ contact. Such a point has no private triple. If its $y$-line uses an $A$ contact, its colour was already counted among the three $A$ contacts and the $B$ point sees at most four colours. Otherwise its $y$-line is a genuine pair, the point is problematic, and it sees $\gamma$ in common with $C$. In either case the list has size at least six. For intersection--private pairs the list bound is $15-3-5=7$, sufficient since both endpoint degrees are at most six. Apply bipartite BKW.
\end{proof}

Both empty-$W$ roots are covered for every $t$, including zero. The rooted pilot (Appendix~\ref{sec:655-history}) is independent evidence, not a premise. The single-outside-point sextet-centred and concurrent roots, and the two-outside-point root, are outside this theorem. A separate producer test verified 350 literal colourings per proved root, including each count of problematic points in the central-quintet case; it is not a census. The proof and this supplementary test receipt are pinned by
\sh{e633308d7c6c59d659cd4eac96722c0f5cdcd5938edd8556290c41aea17e69c9}
\sh{0cc780b826e09843a8722effac0c7087201fb52f8fa01b9dbed6d7d3b7dbeaac}

\subsection{The full two-outside-point root}\label{sec:655-full-w2}
\begin{theorem}
Suppose that a sextet and two quintets in a 15-point finite linear space meet pairwise in three distinct points and that there are no other lines of size at least five. The space is 15-colourable, without any restriction on lines through the two outside points.
\end{theorem}
\begin{proof}
Use $A,B,C$ for the private parts of sizes $4,3,3$, with distinct anchor colours $\alpha,\beta,\gamma$, and $y_1,y_2$ for the points outside the anchors. The only non-anchor long lines avoiding both outside points are private transversal triples. Let $t(v)$ count these triples at $v$, with $t(v)\le3$. A genuine non-exterior pair at an intersection connects it to its opposite private group.

\paragraph{Reservations and critical points.}
Let $d$ count the genuine pairs from $x_{BC}$ to $A$; these will be coloured last. A nongenuine such contact is consumed by an exterior line through $x_{BC}$. If the two exterior lines there coincide, the centre will see at most three prior colours. If they are distinct and each contains an $A$ point, then $d\le2$. Otherwise one of the two lines avoids $A$ and is a genuine pair: it can meet neither small group nor the other outside point. Call its outside point $y_2$ and give the pair colour $\alpha$. When $d=4$, choose $a_0\in A$ whose line to $y_2$ avoids the $B$ anchor and give that line $\beta$. This is possible because the four lines contacting $A$ at $y_2$ are distinct, at most three contact a private $B$ point, and neither $B$ intersection can be present (one already shares $A$, and the other is excluded by $d=4$).

Call a small private point critical if $t(v)=0$ and its pairs to the four $A$ points and its opposite intersection are all genuine. Form $H$ from $K_{3,3}$ on $B,C$ by deleting the edges owned by lines through $y_1$ or $y_2$. Each exterior point deletes a matching, so $H$ has minimum degree at least one. If it has a perfect matching, choose it. Otherwise Hall gives two vertices with a common unique neighbour. The four blocked pairs to the other two vertices form a rectangle, with alternating exterior blockers (one of each kind in every row and column). The third vertex on the first side neighbours both columns of the rectangle by the positive minimum degree. Thus a size-two matching can leave unmatched exactly the endpoints of a $y_1$-blocked edge: match the other row to the common neighbour and the third vertex to the other column. If either unmatched endpoint is critical, assign $\alpha$ to their $y_1$-line. The line avoids $A$ by criticality and disjoint anchor memberships, and avoids $y_2$ by alternation. It meets only the two unmatched small vertices and $y_1$, so it also avoids any prior $\alpha$ pair at $x_{BC}$. Later assign $\alpha$ to the chosen matching edges incident to a critical endpoint. Those edges are genuine because exterior owners were deleted and critical endpoints lie in no private triples. These reservations cover all critical points and the $\alpha$ lines are pairwise disjoint.

\paragraph{Outside lines and private triples.}
If the line through $y_1,y_2$ has not been assigned $\beta$, give it a non-anchor colour $\delta$. It did not receive $\alpha$. Colour the unfixed lines at $y_2$, then at $y_1$, excluding $\alpha$ and the fixed colours at the centre. At $y_2$ the palette has at least 12 colours and at least as many as the unfixed lines. Each list removes at most two more colours, and any subset larger than ten sees all palette colours since each allowed anchor colour is excluded by at most five lines. At $y_1$ the palette has 13 colours, and every list has size at least eight: at most two anchor colours and three previous exterior colours are forbidden. Any palette colour can be forbidden on at most eight lines, five by an anchor and three by the one line of that colour through $y_2$. Thus sets larger than eight see the full palette, and Hall applies at both centres.

The twelve non-anchor colours give each private triple a list of size at least six after excluding the exterior colours seen at its points. Its conflict graph has degree at most six and clique size at most four: relative to one triple, other clique members form three branches according to the point shared with it. In a single branch there are at most two other triples, by pair uniqueness and the private part sizes $(4,3,3)$. If two branches are occupied, a triple in one can meet at most one in the other, through the third private part, so each occupied branch has at most one member. A degree-list obstruction would be a 6-regular Gallai tree, impossible at a non-cut vertex of a leaf block. Use BKW~\cite[Theorem~5]{bkw}.

\paragraph{Two bipartite finishes and a star.}
Use $\alpha$ on the prepared matching edges, then finish the remaining $B$--$C$ pairs by bipartite BKW: each edge $uv$ has $t(u),t(v)\le2$ and its list has size at least $7-t(u)-t(v)\ge3$, enough for degrees at most three. Now leave the $x_{BC}$--$A$ star alone. Each small private point sees at most six colours, each intersection at most four and each $A$ point at most $3+t(A)$. In the residue on $A\cup\{x_{AB},x_{AC}\}$ versus $B\cup C$, the intersection--small lists have at least five colours. The $A$--small lists have at least $6-t(A)$, while degrees are at most $6-2t(A)$ and $5-t(\mathrm{small})$. If $t(A)=3$ there is no such genuine pair. The only possible deficit otherwise is $t(A)=2$ and small degree five; the small point is critical and shares $\alpha$ with the $A$ anchor. The extra colour makes BKW applicable.

A leaf of the last star has at most $9-t(A)$ prior colours. If the exterior lines at the centre coincide, lists have size at least $3+t(A)$; if they are distinct and both reach $A$, lists have size at least $2+t(A)$ for at most two edges. Otherwise the common $\alpha$ gives lists of size at least $3+t(A)$. When $d=4$ the distinguished leaf $a_0$ shares $\beta$ as an additional common colour and hence has at least four available colours. Hall finishes the star.
\end{proof}

This proof covers the full triangular $w=2$ root, for register $z=0,1,2$, independently of the two rooted waves and without a smaller-order hypothesis. The matching check enumerated 1,156 ordered pairs of blocking matchings in $K_{3,3}$: 1,084 have a perfect complement matching, and all 72 deficient pairs have a valid repair (288 oriented witnesses). These are local proof controls, not geometries. The independent proof check and a separate producer test of 503 literal colourings are pinned below. The concurrent and sextet-centred roots with one outside point are handled separately in the full family theorem below.
\sh{7adb80f910b417930d55faa5f01b855a3ebf4e730c85ab1d1d2cf8f03fe2d99a}
\sh{2945e85664a08cc37ed7fc012632fa75e5c26b4577679f31ff85015268cad154}
\sh{3d01c6ac78239444c56e8d2a9655141af740d12d4affff60974b10ccdafc07dd}
\sh{b1c4edaf742596b2dd029a1a284becd2c94a206235227c515f5290bfdbbbb781}

\subsection{Analytic closure of the exact $(6,5,5)$ family}\label{sec:655-family}
\begin{theorem}[Complete $(6,5,5)$ family]\label{thm:655-family}
Every 15-point finite linear space with one sextet, two quintets and no other line of size at least five is 15-colourable. There is no restriction on additional triples, quadruples or the long support. The proof assumes no smaller-order instance of the conjecture and uses no census.
\end{theorem}
\begin{proof}
The anchors have 16 incidences. By pair uniqueness their union has at least 13 points. If concurrent they leave exactly one outside point. Otherwise their nonempty intersection graph has one, two or three edges, giving respectively two, two or one types after the quintets are identified up to interchange. Section~\ref{sec:655-three-roots} proves both roots with no outside point and the one-outside-point quintet-centred root. Section~\ref{sec:655-full-w2} proves the triangular root with two outside points. It remains to prove the concurrent and sextet-centred roots with a single outside point $y$, now with no threshold on the number of private triples.

\paragraph{Precolouring.}
Let $A$ be the private sextet part and $B,C$ the private quintet parts, with sizes $(5,4,4)$ in the concurrent case and $(4,4,4)$ otherwise. Use distinct anchor colours $\alpha,\beta,\gamma$. Colour the $y$-lines distinctly, omitting $\alpha$. Lists among the other 14 colours have size at least 12; sets of more than 12 lines share no forbidden palette colour because each anchor meets at most six such lines. Colour the private transversal triples from the 12 unreserved colours with lists at least nine and maximum conflict degree nine. The conflict graph has clique number at most four: if two branches meet a reference triple in different coordinates, a triple in either branch can meet at most one from the other branch in its third coordinate, and in one branch alone there are at most three neighbours. As before, a 9-regular Gallai tree with these block sizes is impossible, so BKW Theorem~5 applies. Let $t(v)$ count private triples at $v$, call $v$ zero if $t(v)=0$, and let $k$ count the zeros in $A$.

\paragraph{When there is a genuine $B$--$C$ pair, or $k=0$.}
Let $G$ consist of the genuine $B$--$C$ pairs. Choose a maximum matching $N$ covering all zeros of $B,C$: start with the edges touching zeros of a perfect matching of $K_{4,4}$ minus the matching blocked by the $y$-lines. These selected edges are genuine, since a zero lies in no private triple. Augment without unmatching any selected vertex. Give $N$ colour $\alpha$. Then BKW colours the other $B$--$C$ pairs: at $v$ with preparation indicator $p(v)$, the degree is at most $4-t(v)-p(v)$, and an edge has at least $11-t(u)-t(v)-p(u)-p(v)$ colours, sufficient for both endpoint degrees.

There remain bipartite pairs from $A$ (and the two intersections in the nonconcurrent case) to the small points $B\cup C$. A small point sees at most six colours (anchor, $y$-line and four opposite small contacts). An $A$ point sees at most $2+t(A)$; hence an $A$--small edge has at least $7-t(A)$ colours, or $8-t(A)$ if the small point sees $\alpha$. Degrees are at most $8-2t(A)$ and $5-t(\mathrm{small})$. For $t(A)=1,2$ the lists suffice; for $t(A)=3$ the only possible shortfall occurs at a zero small point, which sees $\alpha$ through $N$; for $t(A)=4$ no such pairs remain. Intersection--small lists have size at least six against degrees at most five. This finishes the $k=0$ case.

Assume $k>0$ and $G\ne\varnothing$. Match the zero points of $A$ by genuine pairs to endpoints of $N$, obtaining a matching $M$. Each zero misses at most two leaves, from its one $y$-line. Two zeros miss disjoint leaf sets, and no zero misses both endpoints of an edge of $N$ because that edge is genuine. For $k\le2$ the endpoints of one edge of $N$ already suffice by Hall. For $k\ge3$ it suffices that $2|N|\ge k$. There are at least $16-4(|A|-k)-4$ edges of $G$: each active $A$ point accounts for at most four private triples, and at most four $B$--$C$ contacts can be blocked by the $y$-lines. With $|A|=4$ and $k\ge3$ this gives at least eight edges, so $|N|\ge2$. With $|A|=5$, $k=4,5$ give at least eight and twelve, forcing $|N|\ge2,3$ (a maximum matching of size $j$ gives a vertex cover of size $j$, incident to at most $4j$ edges). For $|A|=5,k=3$, if $|N|=1$ there must be a four-edge star, by equality in the bound. Equality also forces four $y$ blockers constituting a perfect matching, so every degree is at most three, a contradiction.

Apply the reference colouring in the proof of BKW Theorem~3 to the final bipartite graph after deleting $M$. Choose the order so small vertices see lower reference colours and the other side sees higher colours. For each edge the reference seen-edge count is strictly below the maximum of its two current degrees. Restore $M$ in one new lowest reference colour. Old edges gain at most one seen edge, only if their small endpoint is matched in $M$. At a zero $A$ point the degree after deletion is at most seven; lists are at least seven, and at least eight at matched small endpoints by the shared $\alpha$. At active $A$ points with $t(A)=1,2,3$, lists at matched small endpoints have size at least $7,6,5$, respectively, strictly above the post-deletion degree bounds $6,4,4$ there. For intersection edges the list bound six exceeds the analogous degree bound four. At unmatched small endpoints no seen edge is gained. Each restored edge sees at most seven edges, all at its zero $A$ endpoint, and has at least eight available colours. Thus the strict reference inequalities hold and BKW Corollary~1.1 completes the colouring.

\paragraph{When $G$ is empty and $k>0$.}
All 16 small contacts are covered by private triples or the $y$-lines, so there are at least 12 private triples and every small point has $t\ge3$. A first zero $A$ star has lists at least seven. For a full eight-edge star, an anchor colour of a leaf cannot be forbidden at every leaf (at most one opposite-group leaf sees it before the star, on its $y$-line). At most five colours are common forbidden colours in the 13-colour centre palette, so the full list union has size at least eight. Hall colours this first star.

In the sextet-centred case $k=1$, all three active $A$ points have $t=4$, and the remaining intersection pairs have lists of size at least five against degrees at most four. Use BKW. In the concurrent case $k\le2$. If $k=2$, the three active $A$ points all have $t=4$, and the $y$-lines cover a perfect matching of the small groups. The second zero star has lists at least six. For seven leaves the row colour of one $B$ leaf cannot be common, since at most two $C$ points see it through $y$ or the first star. For all eight leaves, take a leaf used in the first star. Its row colour and first-star colour are both noncommon colours. If the first-star colour is a row colour, use the opposite-group bound again; otherwise its earlier distribution was balanced between the small groups, because all prior lines providing it there join both groups. Its one use in the first star cannot make it occur everywhere in both groups. Thus at most five colours are common forbidden for eight leaves, and Hall finishes.

If $k=1$ and all active $A$ points have $t\ge2$, colour the zero star first. Remaining lists have size at least $6-t(A)$, covering their $A$ degrees and small degrees at most one, since the zero star's contact is now coloured or was already occupied by a $y$-line. If an active $u$ has $t(u)=1$, the three other active points have $t\ge3$. Colour the $u$ star first from lists of size at least six on at most six edges. At least two small points are untouched (the two companions in its sole triple). The zero star now has lists at least six; every set of seven leaves contains an untouched leaf with a list of size at least seven. For eight leaves use the row colour of an untouched leaf, which cannot occur at all opposite leaves (at most two see it from $y$ and the $u$ star). There are at most five colours forbidden in common, so Hall colours the zero star. The residual lists have at least $5-t(A)$ colours for degrees at most $8-2t(A)$ on the active side and one on the small side. BKW finishes.
\end{proof}

The earlier rooted waves, dense cuts, pair-only special case and exclusion corollary are retained as historical checks in Appendix~\ref{sec:655-history}; none is a premise. It does not prove the conjecture for unrelated order-15 line profiles. The three proof records and the supplementary full-$W=1$ literal-check receipt are pinned below; the latter covers 704 seeded or explicit examples and is not a premise.
\sh{e633308d7c6c59d659cd4eac96722c0f5cdcd5938edd8556290c41aea17e69c9}
\sh{5deeeb3f94125ec6596b8ac1e36d951c8b88eb4e3cc0c20a98e15cee0155a9fc}
\sh{7adb80f910b417930d55faa5f01b855a3ebf4e730c85ab1d1d2cf8f03fe2d99a}
\sh{08ca999eed0cf0511afaed8aafaa3265f9351981fae3d64126258e0d1012b81b}

\subsection{A sextet and a disjoint quintet}\label{sec:65-disjoint}
\begin{theorem}[Disjoint $(6,5)$ anchors]\label{thm:65-disjoint}
A linear space on 15 points with a sextet $A$, a disjoint quintet $B$, and all other lines of size at most four is 15-colourable. The support parameter $z$ is unrestricted.
\end{theorem}
\begin{proof}
Write $W$ for the four points outside $A\cup B$. Assign colours $\alpha,\beta$ to $A,B$ respectively. Every other line, except genuine $A$--$B$ pairs, meets $W$ and uses at most one point of each anchor. First colour the remaining long lines from the 13 non-anchor colours, in decreasing line size and, among triples, decreasing number of $W$ points. For a quadruple with $h$ exterior points, $h\ge2$. A previous neighbour at a $W$ point spends at least three of the eleven available companions, and previous neighbours at an anchor point need distinct $W$ companions outside the quadruple. The bound is $3h+(4-h)^2\le12$. For a triple with one $W$ point the bound is $6+2\cdot3=12$. For three $W$ points no previous triple is possible and the bound is $3\cdot4=12$. For two $W$ points, at each such point the $j$ previous triples have $j\le2$ and there are at most $\lfloor(12-2j)/3\rfloor$ previous quadruples, making at most four previous neighbours there. The third point contributes at most two. This gives the greedy colouring.

Call a point of $B$ critical if all its contacts with $A\cup W$ are genuine pairs, and let $d$ be their number. Use $\alpha$ on a matching of $\min(d,4)$ critical points to $W$. If $d=5$, no long line meeting $W$ touches $B$, and at each $w\in W$ at most three $A$ contacts can occur on long lines, using distinct other $W$ points. Pick one genuine $w$--$A$ pair and give it $\beta$. Let $p(w)$ count these preparations at $w$, and $q(w),g(w)$ count its long torso lines and genuine $W$ neighbours, respectively.

Next colour the genuine $W$ pairs. If $d=5$, use only non-anchor colours. Here $q(w)\le\lfloor(9-g(w))/2\rfloor\le4$, so the lists have at least five colours and greedy colouring works. If $d\le4$, allow all colours except $\alpha$. The lists contain $\beta$ and have size at least two; at a degree-three endpoint they have at least three colours, since $q(w)\le6$ when $g(w)>0$ and $q(w)\le5$ when $g(w)=3$. We can ensure each degree-three point receives $\beta$. In $K_4$ use $\beta$ on a perfect matching and in the diamond on the edge joining the two degree-three points; the remaining cycle is even with lists of size at least two. In the paw use $\beta$ on the pendant edge and the opposite triangle edge. In the star put it on one edge. If the maximum degree is two, colour paths and even cycles from the two-element lists or larger. A triangle can fail only with three identical two-element lists, necessarily $\{\beta,c\}$. That would require three pairwise disjoint six-element long-colour sets among the 13 non-anchor colours, which is impossible.

Now process the remaining pair-stars centred at $w\in W$ in any order. Set $\delta=\sum_{e\ni w}(|e|-2)$ over the long torso lines, so $q\le\delta$. The current size is $D=14-q-g-\delta-p$ and the available palette $K$ has size $D+\delta+1$. Each leaf forbids at most one anchor colour and at most three other colours, for lists of size at least $D+\delta-3$. Every subfamily of more than six edges has all non-anchor colours of $K$ in its union: any missing non-anchor colour would have to occur on more than six leaves, but its disjoint lines each spend one of the other three $W$ points and contain at most two anchor points.

For $d\le4$ and $\delta\ge3$, the individual bound suffices for Hall. If $\delta=1$ then $D\ge8$, so the individual bound covers subsets of size at most six and larger subsets have union at least $|K|-2=D$. If $\delta=2$, $D\ge6$ and only the full set remains to check. The large-subfamily bound works if $D>6$; if $D=6$ then $p=1$, $\alpha$ is used at $w$, and some leaf lies in $A$, giving that list at least $D$ colours. If $\delta=0$ then $D\ge10$ and $g=3$, so the $W$-pair step has already used $\beta$ at $w$ and unions of more than six lists have at least $|K|-1=D$ colours. For $d=5$, $\alpha$ is already used at each $w$. There are four unprepared $B$ leaves, and a non-anchor colour occurs on at most three of them, one per other $W$ point, because no long torso line touches $B$. Hence the full union omits at most $\beta$. This handles $\delta=2$, and $\delta\ge3$ is immediate from the individual bound. For $\delta=1$ we have $D\ge7$ and unions of more than six suffice. If $D=7$, a six-edge subfamily contains an $A$ leaf whose list has at least $D-1=6$ colours since $\alpha$ is already used at $w$. If $\delta=0$ then $D\ge9$, individual lists have size at least six and larger unions have at least $|K|-1=D$. Hall's theorem completes the torso.

Finally the residual genuine $A$--$B$ edges have lists of size at least five: each endpoint sees at most five colours (its anchor and at most four lines through $W$). The degrees on the two sides are at most five and six respectively. At a degree-six $B$ point, a list has size at least six if it meets fewer than four $W$ lines or already sees $\alpha$ (forbidden also at its opposite $A$ point). The only possible exception is an original critical point not meeting the preparation matching. Without an exception, the local bipartite list bound of Borodin, Kostochka and Woodall \cite[Theorem~3]{bkw} applies. With an exception $b$ we have $d=5$; take the $A$ endpoint $a$ of the prepared $\beta$ pair and withhold the genuine edge $ab$. Use their reference ordering on the residual graph without $ab$, with smaller colours seen at $A$ and larger at $B$. Reinsert $ab$ with the least reference colour; the only old edges seeing one more neighbour are incident with $a$. Their lists have the extra unit from shared forbidden colour $\beta$: for a degree-six $B$ endpoint other than $b$, the original slack from fewer than four torso lines or shared forbidden $\alpha$ is separate. At $ab$ itself the list has at least six colours (shared $\beta$); it sees at most five edges at $b$ and none at $a$. Their orientation criterion \cite[Corollary~1.1]{bkw} colours all the residual edges.
\end{proof}

The independent check of Theorem~\ref{thm:65-disjoint} verified 680 partial and 460 full Hall size bounds together with the internal $W$ graphs. The theorem makes no census claim. If the anchors meet, the exterior has five points and the argument does not cover that root. For the candidate cell $(m,z,T,Q)=(77,0,0,1)$ with exactly these two large anchors, the only remaining long line could not support all five exterior points of a secant root. The disjoint root is realised by making the exterior four points the quadruple and completing with pairs. This is the one new whole cell credited in the register. The proof and check receipt are pinned by
\sh{9d4f663eb8f9c29798618297399ed55d8abf205660926a2a66133797bd97175b}
\sh{d48d7febbb4dff1c2cf1f990989cd1250920be1299b1f19bf8b952ccfe9b39f9}

\subsection{The three roots with four quintets}\label{sec:four-quintet-roots}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.84cm,y=0.72cm,font=\small,
anchorline/.style={line width=1.2pt,color=anchorA},meet/.style={circle,fill=black,inner sep=1.45pt}]
 \draw[anchorline] (-2.45,0)--(2.45,0) node[right]{$A$};
 \draw[anchorline] (-2.05,-1.48)--(2.05,1.48) node[above right]{$B$};
 \draw[anchorline] (-2.05,1.48)--(2.05,-1.48) node[below right]{$C$};
 \draw[anchorB,line width=1.2pt] (1.2,-1.7)--(1.2,1.7) node[above]{$D$};
 \node[meet,label=below left:$x$] at (0,0){};
 \foreach \y in {0,0.866,-0.866}{\node[meet] at (1.2,\y){};}
\end{tikzpicture}
\caption{The four-quintet root with a triple concurrence at $x$. The fourth quintet meets each of the other three separately. Private group sizes are $3,3,3,2$; private points are omitted. The written proof below completes the union of the three roots.}\label{fig:four-quintet-concurrence}
\end{figure}

\begin{theorem}[Exactly four quintets at maximum five]\label{thm:four-quintet-roots}
Every 15-point finite linear space with exactly four quintets and no longer line has a proper line colouring with 15 colours.
\end{theorem}

\paragraph{Why there are only three cases.}
Four quintets have 20 incidences on at most 15 points. If $d(v)$ counts the anchors at $v$, at least five incidences are repeated, while $\sum_v\binom{d(v)}2\le6$. A fourfold point would exhaust the six available pairwise meetings and save only three incidences. Two triple points would save four while exhausting the same budget. One triple point saves two and uses three meetings, so the remaining three meetings must be distinct double points: the fourth quintet meets the first three separately and no point lies outside the anchors. With no triple point, five distinct meetings leave one disjoint anchor pair and no exterior point, and six leave one exterior point and no disjoint pair. The following constructions prove the two distinct-meeting cases and then the triple-concurrence case.

\paragraph{The two distinct-meeting cases.}
\begin{proof}
Use the list bounds of Borodin, Kostochka and Woodall \cite[Corollary~1.1 and Theorems~3--5]{bkw}: $\max(d(u),d(v))+\lfloor\min(d(u),d(v))/2\rfloor$ for simple graphs and $\max(d(u),d(v))$ for bipartite graphs, with degrees in the current uncoloured graph. Write BKW for this reference.
Use distinct anchor colours on the four quintets. A private point
belongs to exactly one anchor; an intersection point belongs to two. A
line other than the anchors uses at most one point from each anchor.
Thus a long non-anchor line without an exterior point is either entirely
private, or consists of one intersection and two privates from its
complementary groups. Two intersections on one non-anchor line must
correspond to disjoint pairs of anchor indices, and then can only form a
pair (except for the exterior point in root I). These observations
exhaust the lines used below.

\paragraph{A clique bound for the private
triples}

Any pairwise-intersecting family of private triples here has size at
most six. A star has size at most five by the distinct-companion budget.
Otherwise, relative to a fixed triple, every one of its three branches
contains at most two other triples: there is a family member not through
the branch's point, and at most two of its points outside the fixed
triple can meet the distinct other members there. Thus size seven would
require all three branches to have two members each. The four points
outside the fixed triple from the first branch are distinct; each of the
other two branches has four distinct external points, and all four must
be the same four, since every member of one branch must meet the two
members of each other branch. The seven triples then cover 21 distinct
pairs among these seven points. This is every pair, impossible because
two of the seven points are in the same one of the four private groups,
and their pair already belongs to an anchor.

When private triples below have lists at least their degrees within the
private-triple graph and at least six, the graph can be coloured. A
component with any list larger than its degree is not an obstruction, by
greedily leaving that vertex last. Any other uncolourable component
would be a Gallai tree (cf. Gallai~\cite{gallai}) by BKW Theorem 5. A leaf block, or the sole
block, gives a vertex of degree at most five: odd cycles have block
degree two and cliques have size at most six. This contradicts tightness
and minimum list size six.

\paragraph{I. Six distinct intersections, one exterior
point}

There are four groups of two private points and one exterior point y.
Colour the entire y-star first. There are at most 14 lines. Each list
excludes at most four anchor colours, hence has size at least 11. In any
subfamily of more than 11 lines no anchor colour is excluded in common,
since there are only five points on that anchor and different y-lines
are disjoint outside y. Hall's theorem applies.

Next colour private quadruples greedily in the 11 non-anchor colours. A
private point belongs to at most two such quadruples, by contacts to any
of the other groups; at most four earlier quadruples and four y-colours
can forbid colours at a quadruple. For private triples, 12 colours are
initially compatible. Subtract at most three y-colours. Each private
point has at most nine companions outside its anchor and y, so a private
triple has at most nine total neighbours among all non-y long lines. At
each of its vertices, one of the two points of some other group is on
the triple; at most one private quadruple through that vertex is
possible. Hence the lists have size at least six, and at least the
degree in the private-triple graph (nine minus the number of earlier
quadruple neighbours). Apply the clique argument.

Colour each remaining mixed triple greedily in the 11 non-anchor colours.
Each private point contributes at most three other non-y long lines by
the same companion bound. The intersection point contributes at most one
other mixed triple, since each complementary group has two points, and
it has no other possible non-y long lines. The y-star contributes at
most three more colours; the sum is at most ten.

Colour the genuine private-private pairs next. For a private point v, let
q(v) count its non-y long non-anchor lines. Then q(v)\ensuremath{\le}4, each such line
spends a private companion, and the pair degree d(v)\ensuremath{\le}6\ensuremath{-}q(v). The list of
uv has size at least 11\ensuremath{-}q(u)\ensuremath{-}q(v), accounting for one anchor and one
y-line per endpoint. For the larger degree endpoint use d+q\ensuremath{\le}6. At the
other endpoint q+floor(d/2)\ensuremath{\le}q+floor((6\ensuremath{-}q)/2)\ensuremath{\le}5. Their sum is at most 11,
exactly the simple-graph BKW inequality.

At a private point the colours already seen now number at most eight
(one anchor, one y-line and at most six distinct lines spending a
contact in a different private group). At an intersection x they number
at most 3+q(x), where q(x) counts non-y mixed triples through x and
q(x)\ensuremath{\le}2. The residual genuine private-intersection graph has private
degree \ensuremath{\le}3 and intersection degree \ensuremath{\le}4\ensuremath{-}2q(x). Its lists have size \ensuremath{\ge}4\ensuremath{-}q(x);
when q=2 such an intersection has no edges, so BKW applies. Finally the
genuine opposite-intersection pairs are a matching. Their endpoints each
see at most seven colours (two anchors, the y-line, at most four lines
using complementary private contacts), so each has a remaining colour.

\paragraph{II. Five distinct intersections, no exterior
point}

Call the disjoint anchors $L_1$,$L_2$, whose private groups each have size
three, and the other anchors $S_1$,$S_2$, whose groups each have size two. The
private point budgets p0 for contacts in other private groups are seven
in large groups and eight in small groups. The one intersection $x_{SS}$ of
$S_1$,$S_2$ has six possible private contacts in $L_1$,$L_2$; each $x_{SL}$ has five
possible contacts in one L and one S complementary group. The only
possible genuine intersection-intersection pairs are opposite $x_{SL}$
pairs, forming a matching.

As above private quadruples first have at most eight previous neighbours
(at most two prior at each point by distinct companions; in fact each
belongs to at most two quadruples by some small complementary group).
Private triples use only the 11 non-anchor colours, to preserve all
preparation colours. Each private point on a triple contributes at most
four other non-anchor long lines (there are ten companions outside its
own anchor), so a private triple sees at most 12 other long lines. If
the bound 12 is attained, all three vertices have five non-anchor long
lines and each of those five is a triple; at each vertex all ten
companions outside the anchor are used by these triples. Every private
vertex has a complementary intersection contact (in fact two or three),
so at least one of those other triples is mixed. Thus the number of
other entirely private long neighbours is at most 11, including any
prior quadruples. A previous quadruple must use a point in each
remaining group. If the triple contains both large groups and a small
one, a large-group vertex has at most one prior quadruple and the small
vertex at most two. Otherwise the triple uses both small groups, giving
at most one prior quadruple at each of its vertices. Thus each list has
at least seven colours and at least its degree among private triples;
apply the clique argument. Mixed triples use 11 non-anchor colours. Each
private endpoint sees at most four other long lines and the intersection
at most two (at $x_{SS}$) or one (at $x_{SL}$). Greedy works.

Write $q_x$ for the number of mixed triples at an intersection. Prepare
the following matchings, ignoring a requested repair at any private
vertex that lies on a long entirely private line.

\begin{itemize}
\tightlist
\item
  For $x_{SS}$ with $q_x$=0, use colour $S_1$ on a matching between $L_1$ and $L_2$
  covering every private vertex not on a long entirely private line in
  those groups. Such vertices have all three relevant contacts genuine:
  the only possible mixed triple spending one of those contacts would
  use $x_{SS}$. A matching covering prescribed universal vertices on both
  sides exists: take any bijection between the three labelled points on
  each side, and retain the edges with at least one prescribed endpoint.
\item
  A private vertex of $S_1$ can need the colour $S_2$ because of an
  $x_{S_2,L_i}$ with $q_x$=0. For every such vertex choose one required
  index i and use colour $S_2$ on a genuine pair toward $L_j$ for j\ensuremath{\ne}i. The
  same colour settles both needs if both exist. For each chosen group
  there are at most two requests, and all three pairs per requesting
  vertex are genuine (the only possible mixed triple spending the
  contact would use $x_{S_2,L_i}$, and there is no entirely private long
  line at the vertex).
\item
  For each i, a private vertex of $S_2$ can need colour $L_i$ because of an
  $x_{S_1,L_i}$ with $q_x$=0. Give that colour on a genuine pair toward $L_j$
  for j\ensuremath{\ne}i. For a fixed colour these are at most two requests in the same
  group of three, with all pairs genuine for the same reason. Requests
  at one vertex have different colours. The other preparations have
  different colours; all proposed pair families are disjoint, and each
  colour is compatible with the endpoints' anchors.
\end{itemize}

At a private vertex let u count all-private long lines and let r count
mixed triples plus preparation edges. The latter events are indexed by
complementary intersections: two possible indices at a small vertex,
three at a large vertex. Multiple mixed triples may have the same index,
so one must justify the bound used here by the contact count, rather
than only the number of indices. The two possible complementary
mixed-triple indices at a small vertex each use a contact from the
corresponding other large group, and may repeat; the three possible at a
large vertex use contacts from the corresponding other large group or
small group and may repeat. The sharper fact is that \textbf{a specific
private vertex can be on at most one mixed triple at a specific
intersection point}, by pair uniqueness. A preparation uses a
complementary intersection with $q_x$=0 and counts at most once for that
index at its endpoint (including the large endpoints, as the three
preparation colours there correspond to different complementary
intersections). Thus r\ensuremath{\le}2 small, r\ensuremath{\le}3 large. In the remaining private-pair
graph d\ensuremath{\le}p0\ensuremath{-}r\ensuremath{-}2u, because each entirely private long line spends at least
two contacts in another private group. The list at ab is at least
13\ensuremath{-}r(a)\ensuremath{-}u(a)\ensuremath{-}r(b)\ensuremath{-}u(b). Take a as the larger-degree endpoint. Its term
d(a)+r(a)+u(a)\ensuremath{\le}p0(a)\ensuremath{\le}8. At the other endpoint,
floor(d(b)/2)+r(b)+u(b)\ensuremath{\le}floor((p0(b)\ensuremath{-}r(b))/2)+r(b)\ensuremath{\le}5, since (p0,r) is at
most (8,2) for small or (7,3) for large. The two terms sum to at most
13, exactly the simple-graph BKW inequality. This completes the private
pairs.

At an intersection x, the number of colours seen is at most 2+$q_x$. At a
private vertex it is at most 1+p0\ensuremath{-}u, since every coloured non-anchor
line so far spends a private contact, and each of the u all-private long
lines spends at least two. This gives lists for private-intersection
pairs of size at least 5\ensuremath{-}$q_x$+u at large private points, and 4\ensuremath{-}$q_x$+u at
small ones. Whenever u=0 and $q_x$=0, the preparations give the extra
unit where needed: at $x_{SS}$ for large points, at $x_{SL}$ for small points,
because one forbidden colour is shared with x. No small private point is
eligible at $x_{SS}$. Residual intersection degree is at most 6\ensuremath{-}2$q_x$ for
$x_{SS}$ and 5\ensuremath{-}2$q_x$ at $x_{SL}$. Small private degree is at most two, large
degree at most three; the large-point list is at least three whenever an
edge remains ($q_x$\ensuremath{\le}2 there). A small list is at least two at $x_{SL}$. All
BKW bounds hold, completing this phase. An opposite-intersection pair
has $x_{SL}$ endpoints, each seeing at most seven colours (two anchors and
at most five different lines spending its complementary private
contacts). Its list is nonempty, and these final pairs form a matching.

\end{proof}

At $z=1$, at least six repeated incidences are needed, so all six pair meetings are distinct. The sole exterior point is unsupported. A quadruple must choose a private point in each of the four two-point private groups. After fixing one quadruple, any other must choose at least three complements, and two such quadruples would share at least two points. Hence $Q\le2$. The following fixtures show realizability at $T=14-Q$ for each $Q=0,1,2$, and deleting triples gives every smaller $T$ while preserving long support. Use the four quintets \texttt{01267}, \texttt{03489}, \texttt{135AB}, \texttt{245CD}, let \texttt{E} be unsupported, and complete the unused pairs.
\begin{itemize}
\item $Q=0$: \texttt{0AC 0BD 18D 19C 28B 29A 36D 37C 46A 47B 68C 69B 78A 79D}.
\item $Q=1$: \texttt{0AC 0BD 18C 19D 28B 29A 36D 37C 46A 47B 568 579 8AD 69BC}.
\item $Q=2$: \texttt{0AC 0BD 18C 19D 28B 29A 36D 37C 46A 47B 568 579 69BC 78AD}.
\end{itemize}
The independent arithmetic and fixture checks are separate from the theorem audit. These data do not count isomorphism classes. The exact proof, its audit, the fixtures, the independent scope receipt and the independent registry-snapshot delta receipt are pinned by
\sh{0eb18f6160734bb41f8200c7f7decaa116f68ff1e973f5052724e105a7b4f3bd}
\sh{a82bfd58d919b70a582def58bb4ca33cbf839f12b942cda2cfdb8b3bff61da01}
\sh{48f853e1a619bf816270a1d93c50f66395d8a24caa50cb24b875f9357e586046}
\sh{63fe59fbb72d272d8fa71537b3f000da05ef7e3fd762156bc919c6c1b82d627c}

\sh{b75b4b3625dec27b9e294b2fb57ec0d8bbf562b89310fb9c4438716960206514}

\begin{theorem}[Concurrent root for four quintets]\label{thm:four-quintet-concurrent}
Let a 15-point finite linear space have exactly four quintets and no larger line. Suppose the first three quintets are concurrent at $x_0$ and the fourth meets each of them at a different point $x_1,x_2,x_3$ distinct from $x_0$. Then the space has a proper line colouring with 15 colours.
\end{theorem}
\begin{proof}
The construction uses Hall's theorem~\cite{hall} and BKW~\cite[Corollary~1.1 and Theorem~4]{bkw}. For the reference orientation in the last step, the big endpoints see lower reference labels and the intersection endpoints see higher ones.

Write \(G_1,G_2,G_3\) for the three private groups of size three and \(D\) for the private group of size two on the fourth quintet. These groups and the four intersection points exhaust the 15 points. Colour the anchors with four distinct colours; call those on the first three the row colours 1,2,3, and denote the remaining 11 colours by \(N\). Each line outside the anchors uses at most one point from each anchor. A non-anchor line through \(x_0\) can only be a pair to one of the two \(D\) points. A non-anchor line through \(x_i\), \(i\ge1\), can only meet private points from the two complementary big groups, with at most one in each. No non-anchor line contains two intersection points. The other lines use private points in distinct groups.

\paragraph{Long lines and big-big pairs}

Colour all long non-anchor lines with colours in \(N\). Order the long lines as private quadruples, all-big private triples, private triples through \(D\), then mixed triples through \(x_i\).

\begin{itemize}
\tightlist
\item
  At a private quadruple each of the three big vertices has at most one prior quadruple (it has only two possible \(D\) contacts counting its current quadruple). Its \(D\) vertex has at most two prior quadruples (each uses three of the nine distinct big contacts). At most five previous neighbours.
\item
  At an all-big triple, each vertex has four other big contacts beyond the two used in the current triple, and each previous line in this order consumes at least two of those contacts. At most six previous neighbours.
\item
  At a triple with two big points and one \(D\) point, each big vertex has five other big contacts and one other \(D\) contact, and each previous line there consumes at least two such contacts. Its \(D\) vertex has seven other big contacts and each earlier line consumes at least two. At most nine previous neighbours.
\item
  A mixed triple sees at most four previous long lines at each big endpoint, by the ten contacts outside its own anchor and the fact that each long line spends at least two. At \(x_i\) it sees at most two previous long lines, since each such triple uses one private point in each of two groups of three. At most ten previous neighbours.
\end{itemize}

The big-big list argument below is applied after the preparations of the second step. For remaining genuine big-big pairs, let \(q(v)\) count all previously coloured non-anchor long lines at big \(v\). Here $q$ counts only the long lines (the preparatory big-big pairs use the fourth anchor colour, outside \(N\)). Each of the $q$ lines uses at least one of the six big contacts outside \(v\)'s group, and \(q(v)\le5\). In the remaining big-big pair graph \(d(v)\le6-q(v)\). Keep using only \(N\), giving list size at least \(11-q(u)-q(v)\). For the larger-degree endpoint \(d+q\le6\), and at the other \(\lfloor d/2\rfloor+q\le\lfloor (6-q)/2\rfloor+q\le5\). Apply BKW~\cite[Theorem~4]{bkw} for simple graphs.

\paragraph{Select fixed leaves and make the fourth-colour matching}

Let \(t_1\le t_2\) count the non-anchor long lines at the two private \(D\) centres, and let \(d_j\) count their genuine pairs toward the big groups before any preparations. Write \(m_j=9-d_j\) for the contacts spent by their long lines, so \(2t_j\le m_j\le3t_j\) and \(t_j\le4\). Write \(q_i\) for the number of mixed triples at \(x_i\). In each complementary big group, exactly \(3-q_i\) leaves are genuine contacts of \(x_i\).

Use cyclic indices. Pick \(v_i\) in \(G_{i+1}\) that has a genuine pair to \(x_i\) if \(q_i\le2\). If \(q_i=3\), choose \(v_i\) so it has a genuine pair to the first \(D\) centre if possible; otherwise choose it lacking a genuine pair to the second \(D\) centre if possible, and otherwise choose it arbitrarily. Pick \(w_i\) in \(G_{i-1}\), avoiding the already selected \(v\) in that group, requiring a genuine contact to \(x_i\) if \(q_i\le1\). This is possible since that gives at least two choices before avoiding the \(v\). The six chosen leaves are distinct; let \(u_i\) be the remaining point in \(G_{i+1}\). On each first-centre genuine pair toward \(v_i\) prescribe row colour $i$, and on each second-centre genuine pair toward \(w_i\) prescribe row colour $i$. This will be done only when the stars themselves are coloured. The prescriptions are proper and compatible with the anchors.

Let the private saving \(s(v)\) be the sum of \(|e|-2\) over wholly private long lines at big \(v\). At completion of all private lines, \(v\) sees at most \(9-s(v)\) colours: one row colour, plus one line for each of its eight big or \(D\) contacts, except that a wholly private long line consumes \(|e|-1\) of those at once. A mixed triple consumes one big private contact. Separately, say \(v\) has a big-contact saving if a coloured long line through it contains at least three big vertices. Such a point sees at most five \(N\)-colours after the big-big phase of the first step, because that long line spends two big contacts. The weaker condition \(s(v)>0\) does not itself imply a big-contact saving.

Before the big-big phase, give the fourth anchor colour to a matching of genuine big-big pairs. Prepare a pair from \(v_i\) toward \(G_{i-1}\) (avoiding the \(v\) selected in \(G_{i-1}\)) whenever at least one of the following conditions holds:

\begin{itemize}
\tightlist
\item
  \(v_i\) has a genuine pair to the second \(D\), has no big-contact saving, and is not in the exceptional \(q_i=3\) situation in which \textbf{every} leaf of \(G_{i+1}\) lacks a first-\(D\) pair and \textbf{every} leaf of \(G_{i+1}\) has a second-\(D\) pair;
\item
  \(q_i=0\), \(v_i\) lacks a pair to the first \(D\), and \(s(v_i)=1\).
\end{itemize}

In the first case with \(q_i\le2\), \(v_i\) has a genuine \(x_i\) contact so none of its contacts toward \(G_{i-1}\) is spent by a mixed triple (\(x_i\) is the only possible mixed intersection for this block). With no big-contact saving and a second-\(D\) pair genuine, at most one such contact is spent by a private long line (it must use the first \(D\) and two big points). For \(q_i=3\) in the first case, the selection rule gives a genuine pair to both \(D\) centres, so no private long line at \(v_i\); there is at most one mixed triple toward \(G_{i-1}\), since any such uses \(x_i\). In the second case \(q_i=0\) removes mixed triples of that block and the saving one allows only one wholly private triple, taking at most one contact in the target group. Thus in all preparation cases at least two of the three target pairs are genuine. After avoiding the chosen \(v\) at the destination, there is still a recipient. Source and destination groups each run through all three groups once, and recipients are not sources, so the prepared pairs form a matching.

If \(t_1=0\) and the matching is empty, add a single fourth-colour pair between two non-\(v\) leaves only if no non-\(v\) leaf has a big-contact saving. In that case any non-\(v\) has at most one \(D\) triple (the first \(D\) has no long lines, and the leaf has no big-contact saving) and at most two mixed triples (at distinct intersections). At least three of its six big contacts are genuine; at most two go to a \(v\), so the required pair exists. Complete the big-big phase of the first step with \(N\). Every big leaf now sees at most six \(N\)-colours, at most five if it has a big-contact saving or was on a fourth-colour preparation. When \(t_1=0\) this stronger property holds at some non-\(v\) leaf, by the optional preparation or by the presence of a non-\(v\) recipient on the matching.

Among \(v\) leaves with a genuine second-\(D\) pair, all see at most five \(N\)-colours, save possibly the exceptional \(q_i=3\) case above. If that exception occurs, \(t_1\ge3\) because all three leaves of the group lack first-\(D\) pairs, each first-\(D\) long line spending at most one of them. Hence \(t_2\ge3\). The second \(D\) spends none of the three contacts to that group on long lines, so \(t_2=3\) and its long lines spend exactly the six contacts in the other groups. Thus \(d_2=3\) and at least one row (the \(w\) in the exceptional group) will be fixed in its star, leaving at most two edges after fixed edges. In every case each \(v\) leaf contributes no further \(N\)-colour in the first star: either its first-\(D\) edge was fixed to a row colour or that pair is not genuine.

\paragraph{\texorpdfstring{Finish both \(D\) stars}{Finish both D stars}}

Fix all prescribed first-star pairs, numbering \(k_1\). The other \(M_1=d_1-k_1\) edges go only to the \(w\) and \(u\) leaves. Their \(N\)-lists have size at least \(5-t_1\), since the centre has seen only \(t_1\) \(N\)-colours and each leaf at most six. If \(t_1=0\), \(M_1=6\) and one of these leaves has at most five \(N\)-colours, making its list at least six; Hall now gives distinct \(N\)-colours on all six. If \(t_1>0\) use \(h=\max(0,M_1-(5-t_1))\) further row colours, distinct and unused at this centre, before colouring all other edges with \(N\). At a \(u\) leaf an extra first-star row must avoid its own row. At \(w_i\), also avoid its second-star prescribed row i if present, even though it has not yet been applied. We can in fact always exclude i at \(w_i\): its third row is safe, and these safe rows are distinct across the three \(w\) leaves. Extra rows do not affect the \(N\)-lists.

Each of the three \(v_i\) is either prescribed or missing from the first \(D\) star, so \(m_1+k_1\ge3\). Also \(m_1\ge2t_1\), since each long line through that centre consumes at least two contacts. For \(t_1>0\) these bounds give \(h=\max(0,4+t_1-m_1-k_1)\le2\); in particular \((t_1,m_1,k_1)=(1,2,0)\) is impossible. If \(h=2\) there are at least two \(w\) leaves whose safe rows are unused. For \(t_1=1\), \(h=2\) occurs only with \((m_1,k_1)=(2,1)\) or \((3,0)\). All three missing contacts in the second of those cases, and both missing contacts in the first, are \(v\) leaves, so all three \(w\) are eligible and at most one safe row was used. For \(t_1=2\), \(h=2\) requires \((m_1,k_1)=(4,0)\), so three missing contacts are \(v\) leaves and at most one \(w\) is missing, with all safe rows unused. If \(h=1\), take any eligible \(w\) with an unused safe row if possible; otherwise an eligible \(u\) has an available row. Indeed for \(t_1=1\) there are \(M_1=5\) remaining edges, at least two \(u\) leaves whose own rows are different; for \(t_1=2\) there are \(M_1=4\), giving at least one \(u\), and at least two available rows (\(k_1\le1\)); for \(t_1=3\) there are \(M_1=3\) and \(k_1=0\), so any remaining \(w\) or \(u\) has a safe row. For \(t_1\ge4\), \(M_1\le1\) and \(h=0\). In particular at most one extra row ever goes to a \(u\). The residual edge count is at most \(5-t_1\), so finish the first star from its \(N\)-lists. Each row colour $i$s now seen on at most four big leaves (three own vertices and at most one first-star recipient).

Fix the \(k_2\) prescribed second-star edges, all at \(w\) leaves; the first-star choices made these compatible. The remaining \(M_2=d_2-k_2\) edges go only to \(v\) and \(u\) leaves, with at most three \(u\). A generic \(N\)-list has size at least \(4-t_2\) (at most seven \(N\)-colours seen at its big leaf), and a \(v\) has \(N\)-list at least \(6-t_2\), since it sees at most five \(N\)-colours, except for the \(q_i=3\) exception of the second step. That exception is possible only with \(t_2=3\) and \(M_2\le2\); its \(v\) leaf has \(N\)-list at least \(5-t_2=2\). The full list also includes any compatible row colour not used in a second-star fixed edge. Each individual leaf forbids at most two rows. Any family of more than four leaves has no row forbidden in common because each row is seen at at most four big leaves. Such a family has at most seven \(N\)-colours forbidden in common at leaves, and at most five when it contains a non-exceptional \(v\). These are bounds before subtracting the centre's fixed palette, whose size is \(14-t_2-k_2\).

\begin{itemize}
\tightlist
\item
  If \(t_2=0\), both t are zero, all three \(w\) are fixed and \(M_2=6\). Each \(N\)-list has size at least four, and each \(v\) list has size at least six. Any set of five or six contains a \(v\); Hall.
\item
  If \(t_2=1\), sizes up to three follow by the individual \(N\)-lists, and size four contains a \(v\) of \(N\)-list size at least five. Any larger family contains a \(v\) and has no row forbidden in common; its union is at least \(14-1-k_2-5=8-k_2\ge M_2\).
\item
  If \(t_2=2\), sizes up to two follow individually. A three-edge set either contains a \(v\) (\(N\)-list size at least four), or consists of all three \(u\) leaves. In the latter case at least one row is still available at the centre, since \(k_2=3\) implies \(M_2\le2\). An available row is absent from at least one \(u\)'s used colours: it is its own row at only one \(u\) and can occur on at most one other \(u\) via a first-star edge. That \(u\) has its two \(N\)-colours plus this row. A size-four family contains a \(v\); any larger family has union at least \(14-2-k_2-7=5-k_2\ge M_2\).
\item
  If \(t_2=3\), \(M_2\le3\). For \(k_2\ge2\), \(M_2\le1\) and the generic \(N\)-list suffices. For \(k_2=1\) and \(M_2=2\), a family with a \(v\) has an \(N\)-list of size at least two (including the exceptional \(v\)); if it has two \(u\) leaves, one of them sees no extra first-star row (at most one \(u\) can), so one of the two unused rows supplements its \(N\)-list. If \(k_2=0\), every full list has at least two colours (one \(N\) and at least one row). For a family of three, a non-exceptional \(v\) supplies an \(N\)-list of size three, and there can be no exceptional \(v\) when \(M_2=3\). If the family is all three \(u\), each row is absent at some \(u\) by the same bound of two \(u\) per row, so the union includes all three rows.
\item
  If \(t_2=4\), \(M_2\le1\), and a nonempty remainder requires \(k_2=0\), so three rows are still available and the big leaf forbids at most two.
\end{itemize}

Hall proves completion of the second star.

\paragraph{Remaining intersections once both stars are finished}

The remaining \(x_i\)-to-big graph has big degree at most two, intersection degree \(6-2q_i\). Lists have size at least \(4-q_i+s(v)\) at a big endpoint \(v\). At a \(v_i\) or \(w_i\) with genuine \(x_i\) pair, the corresponding prescribed row, if used, raises the lower bound by one because it is also seen at \(x_i\); if the prescribed \(D\)-pair was absent instead, a wholly private long line gives \(s(v)\ge1\). For \(q_i=0\), \(v_i\) has at least two units of improvement: if its first-\(D\) pair was genuine, it sees row $i$ and either has private saving or the fourth-colour preparation; if that pair was absent, it has private saving at least two or has saving one plus the fourth-colour preparation. Here a \(q_i=0\) leaf with a first-\(D\) pair genuine, no private saving and a second-\(D\) pair absent cannot occur, since absence of that latter pair gives a private saving. The fourth colour, if prepared, is seen also at \(x_i\) and is distinct from row $i$.

Thus the lists at \(v_i,w_i,u_i\) have sizes at least 6,5,4 for \(q_i=0\); at \(v_i,w_i\) at least 4,4 for \(q_i=1\); at \(v_i\) at least 3 for \(q_i=2\). There is no remaining edge at \(q_i=3\). Set references for these special edges lower than all ordinary edges, in the given order within each intersection. The special big leaves are all distinct, so a special edge sees zero lower neighbours at its big endpoint. At \(x_i\) the respective counts of higher neighbours are 5,4,3; or 3,2; or 1. For an ordinary edge the higher-neighbour count at \(x_i\) is at most two, one, or zero when \(q_i=0,1,2\); plus at most one lower neighbour at its big endpoint. The result is strictly below its respective list size. All reference labels can be distinct except that ties between disjoint edges would be harmless. Apply BKW~\cite[Corollary~1.1]{bkw}.

The two remaining \(x_0\)-to-\(D\) pairs have lists of size at least two: \(x_0\) sees its three anchors and an endpoint in \(D\) sees at most ten colours (one anchor and at most nine lines spending big contacts). Thus complete them distinctly.
\end{proof}

\paragraph{Proof and audit pointers.}
The three cases above prove Theorem~\ref{thm:four-quintet-roots} without a finite census. The written concurrence source and its independent proof audit have the following SHA-256 digests, respectively:
\sh{d49889a2e6a6685486a5c42b45edb010d2b0453f46cfc62fe31a688237d41620}
\sh{b0a236a01156cba8579642dd7c97b6580215df19e022aabc8960e611ed64df6d}

The separate local-list check is supplementary and is not a census.

\subsection{Three quintets with exactly one intersection}\label{sec:three-one-intersection}
\begin{theorem}[Single-secant root]\label{thm:three-one-intersection}
Let a 15-point finite linear space have exactly three quintets and no longer line. If just one pair of quintets meets, the space has a proper line colouring with 15 colours. There is no further restriction on the number of triples or quadruples or on the support parameter.
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textbf{Step 1. Geometry and reference convention}\enspace 

Let \(A\) be the disjoint quintet, and \(B\), \(C\) the private sets of the two meeting quintets (four points each), and $x$ their intersection. Let \(y\) be the sole exterior point. Use anchor colours \(\alpha,\beta,\gamma\) on \(A\), \(B\cup\{x\}\), \(C\cup\{x\}\), respectively. A non-anchor line meets each anchor at most once. Away from \(y\) the only long non-anchor lines are private triples, which use one point from each of \(A\),\(B\), \(C\). All non-\(y\), non-anchor lines at \(x\) are genuine pairs \(xa\), with \(a\in A\). The line \(xy\) either is a pair (the \textbf{pure} case), or meets a unique \(a_0\in A\) (the \textbf{nonpure} case). In the pure case five \(xa\) edges remain, and in the nonpure case four remain. Denote the number of private triples through \(v\) by \(t(v)\) and the total by \(\tau\). For \(a\in A\) let \(r(a)\) be the number of its \(B\cup C\) contacts spent by its \(y\)-line. The graph \(G\) of genuine non-\(y\) \(B\text{--}C\) pairs is \(K_{4,4}\) with a contact removed for each private triple and each \(y\)-line using such a contact. The \(y\) deletions form a matching. In particular \(t(v)\le 4\) for all private \(v\). Call an \(A\) point zero if \(t=0\), and let \(k\) count those points.

We use Hall's theorem~\cite{hall}, K\"onig's theorem, and Borodin, Kostochka and Woodall (BKW)~\cite[Corollary~1.1 and Theorems~3 and~5]{bkw}. For a bipartite pair graph, the proof of Theorem 3 provides a proper reference edge-colouring in which an edge sees fewer edges than its larger local degree. One side sees larger reference colours, the other smaller. Corollary 1.1 allows a modified reference colouring if every edge still sees strictly fewer edges than its actual list size. The two bipartite sides in the final phase will be \(A\) (sees larger) and \(B\cup C\cup\{x\}\) (sees smaller).

\par\smallskip\noindent\textbf{Step 2. Plan the y-star and the x order}\enspace 

Except for the special \(\alpha\) reassignment in Step 5, assign \(\alpha\) to \(xy\) in the pure case. In the nonpure case do not use \(\alpha\) at \(y\). No other \(y\)-line ever uses \(\alpha\), except for that reassignment. We can prescribe \(\beta\) or \(\gamma\) on at most two distinct additional \(y\)-lines, at most one per colour, provided each is compatible with its anchors. These prescriptions below will only be on \(y\)-lines through \(A\). Colour all remaining \(y\)-lines distinctly: if \(q\) of \(\beta,\gamma\) are prescribed, the palette before anchor restrictions has \(14-q\) colours (exclude \(\alpha\) and the \(q\) used colours); there are at most \(14-q\) remaining lines and only the unprescribed colours among \(\{\beta,\gamma\}\) can be lost to anchor restrictions. Thus every list has size at least \((14-q)-(2-q)=12\). Any subfamily larger than 12 cannot have a \(\beta\) or \(\gamma\) restriction in common, since \(y\)-lines touch a fixed anchor in at most five distinct lines. Its union is thus the whole allowable palette, so Hall applies. Prescribing \(\alpha\) to \(xy\) or to a different compatible \(y\)-line only reduces the number of remaining lines.

After the \(y\)-star, give the private triples colours among the twelve non-anchor colours. In one case in Step 5, a designated triple is coloured first in a compatible non-anchor colour. Before this optional precolouring lists have size at least nine. In their conflict graph the degree is at most nine, and the clique number at most four: relative to a fixed triple, a clique either has just one branch (a star of size at most four), or any two branches must meet via the third group, so each branch contains at most one other triple by pair uniqueness. After removing the optional precoloured vertex, any affected remaining list loses at most one colour and its degree drops by one, so lists remain at least their degrees and at least eight. If some uncolourable component existed, Theorem 5 would force all lists to be tight and the component to be a Gallai tree (all blocks complete or odd cycles). A leaf block or the sole block gives a vertex of degree at most three, contradicting tightness with lists of at least eight.

We will build a reference colouring of \(H\), the remaining genuine \(A\text{--}(B\cup C)\) graph after any preparation, and then add the genuine \(xa\) edges with distinct reference colours below \textbf{all} \(H\) references. Old edges gain no seen neighbours. In chronological order of increasing \(xa\) references let \(j=0,1,\dots\) count earlier inserted edges at \(x\). The edge \(xa\) sees exactly \(j+d_H(a)\) edges. Before \(H\) and the \(xa\) edges are coloured, let \(L(xa)\) be the actual list, and \(R(a)=|L(xa)|-1-d_H(a)\). Thus \(xa\) is valid if \(j\le R(a)\). In the absence of additional preparations we have

\[R(a)\ge b+t(a)+r(a)+s_y(a).\]

where \(b=2\) in the pure case with \(\alpha\) on \(xy\), and \(b=1\) otherwise; \(s_y(a)=1\) when the \(y\)-line through \(a\) is given \(\beta\) or \(\gamma\) by prescription, and is zero otherwise. Indeed \(a\) sees at most \(2+t(a)\) colours, \(x\) sees at most three, and \(x\) sees both \(\beta\) and \(\gamma\) (and also \(\alpha\) when \(\alpha\) is on \(xy\)). Any prescribed \(\beta\) or \(\gamma\) at \(a\) gives the stated extra common forbidden colour. Also \(d_H(a)\le 8-2t(a)-r(a)\).

If \(G\) is nonempty, keep the default \(\alpha\) placement. For the \(x\) order, all rows have \(R\ge b\), so we need just a last row of \(R\ge b+2\) and a distinct penultimate row of \(R\ge b+1\). If some available row has \(t+r\ge 2\) choose it last. If every other row has \(t+r=0\), prescribe a compatible \(\beta\) or \(\gamma\) on one of their pure \(ya\) pairs for the penultimate position. If the maximum \(t+r\) is one, choose a row with \(t+r=1\) last and give its \(y\)-line a compatible \(\beta\) or \(\gamma\): \(r\le 1\) means at most one of those two colours is forbidden. If no other row has \(t+r\ge 1\), give the other colour to a different pure \(ya\) pair for the penultimate position. The only exceptional case is when every available \(xa\) row has \(t+r=0\). Choose distinct such rows \(a^*\),\(a'\), give \(\beta\) to \(ya^*\) and \(\gamma\) to \(ya'\), and in Step 4 prepare \(\gamma\) on a genuine \(a^*\)--\(B\) pair. That preparation both spends one pair at \(a^*\) and uses a colour shared with \(x\), so \(R(a^*)\) increases by one without any loss from its new forbidden colour at \(a^*\). Thus \(a^*\) goes last with \(R\ge b+2\) and \(a'\) goes next-to-last with \(R\ge b+1\). These prescriptions are always compatible: an available \(xa\) row with \(r=0\) has the genuine pair \(ya\), not an \(xy\)-line. For \(G\) empty, the separate prescriptions and justification of the \(x\) order are in Step 5.

\par\smallskip\noindent\textbf{Step 3. G nonempty: B--C phase and a matching for zero rows}\enspace 

Choose a maximum matching \(N\) of \(G\) covering all zero points in \(B\) and \(C\). Start with a perfect matching of \(K_{4,4}\) minus the \(y\)-deletion matching, retain its edges incident to zeros, which are genuine, and augment. Give \(\alpha\) to \(N\). The remaining \(B\text{--}C\) graph is list-edge-colourable by BKW: at a small endpoint (a point of \(B\) or \(C\)) the degree is at most \(4-t(v)-n(v)\), and its number of colours already used at most \(2+t(v)+n(v)\), where \(n(v)\) indicates coverage by \(N\). Each edge list is at least \(11-t(u)-n(u)-t(v)-n(v)\), more than enough for both degrees. Afterward, a small point sees at most six colours, one anchor, one \(y\)-line, and at most four lines spending opposite-small-group contacts. The \(N\)-covered points see \(\alpha\).

First suppose the exceptional preparation of Step 2 is not needed. We show a matching \(M\) from all zero \(A\) points to \(N\)-covered small points, along genuine non-\(y\) pairs. If \(k\le 2\), use the two endpoints of an arbitrary edge of \(N\). A zero cannot miss both endpoints, because its missing contacts would have to lie in the same \(y\)-line, contrary to their \(B\text{--}C\) pair being genuine. Distinct zero rows have disjoint missing leaf sets, because their \(y\)-lines are distinct. Hall gives \(M\). If \(k\ge 3\), it suffices to show \(2|N|\ge k\): each zero misses at most two leaves and any two zero rows have all leaves in their combined neighbourhood. There are at least \(16-4(5-k)-4=4k-8\) edges in \(G\). For \(k=4\) or five this gives \(|N|\ge 2\) or three, respectively, by König (a size-\(j\) cover accounts for at most \(4j\) edges). For \(k=3\) it gives at least four edges. If \(|N|=1\), equality at four is necessary and all edges belong to one star. Equality requires four \(y\) deletions, giving a \(y\) deletion at each small point and degree at most three, a contradiction. This proves the matching claim.

\par\smallskip\noindent\textbf{Step 4. G nonempty: final small-pair reference}\enspace 

In the exceptional case of Step 2, every available \(xa\) row has all eight genuine \(A\text{-to-small}\) pairs, so all but at most one \(A\) point are zero, and \(\tau\le 4\). The \(B\text{--}C\) graph deletes at most two matchings (private triples all through at most one \(A\) point, and \(y\) deletions); hence its minimum degree is at least two and it has a perfect matching. Thus the chosen \(N\) covers every small point. Prepare \(\gamma\) on a genuine pair \(a^*b_1\) with \(b_1\in B\). This is compatible: only \(ya'\) uses \(\gamma\) at \(y\); no \(B\text{--}C\) line can use the \(C\) anchor colour \(\gamma\); and the private triples use non-anchor colours. In this case choose \(M\) to cover all other zero \(A\) points, with distinct \(N\)-covered leaves excluding \(b_1\). Each zero has at least five remaining choices among the seven leaves (only \(y\) contacts can delete up to two); there are at most four zero rows to match. Do not match \(a^*\).

Here and below \(H\) denotes the residual \(A\text{--}(B\cup C)\) graph after these actual preparations, excluding \(xa\) edges. For an edge \(av\) in the ordinary case, its list is at least \(7-t(a)\) plus one when \(v\) is \(N\)-covered. A small endpoint has degree \(\le 5-t(v)\); the \(A\) degree is at most \(8-2t(a)-r(a)\). For \(t(a)=1\) or two the base bound already suffices at both endpoints. For \(t(a)=3\), the base bound is four, and if \(t(v)=0\) then \(N\) covers \(v\), yielding the extra unit. For \(t(a)=4\) there is no edge to a small point. Zero rows have lists at least seven and their degree in \(H-M\) is at most seven. At an edge touching a leaf of \(M\), a zero row has list \(\ge 8\); a nonzero row with \(t(a)=1,2,3\) respectively has list of at least \(7,6,5\), exceeding the degrees in \(H-M\) (the matched small degree is at most four). Each edge of \(M\) has list \(\ge 8\). Obtain the BKW reference colouring on \(H-M\) and insert \(M\) in a common reference colour below all others. An old edge gains at most one seen neighbour, only when its small endpoint is in \(M\), and all such lists have the required extra unit. New edges of \(M\) see only the other edges at their \(A\) endpoint, at most seven.

For the exceptional preparation the same inequalities hold for old and new references, with these checks. The only small point with one additional already used colour is \(b_1\); it is \(N\)-covered and not a leaf of \(M\). For \(a\ne a^*\), the one-unit loss on an edge to \(b_1\) leaves at least the ordinary base bound \(7-t(a)\), while \(b_1\)'s degree falls to at most four. At \(a^*\) the new \(\gamma\) is shared on edges to \(C\), and \(\beta\) from \(ya^*\) is shared on edges to \(B\). Thus its lists are at least seven and at least eight at leaves of \(M\) (the additional common \(\alpha\) is distinct from \(\beta\) and \(\gamma\)). Its degree is seven already. The BKW reference check follows just as in the ordinary case. Do not yet colour \(H\); add the \(xa\) edges by Step 2 first.

\par\smallskip\noindent\textbf{Step 5. G empty: a direct small-pair reference}\enspace 

Now \(\tau\ge 12\) (at most four of the sixteen \(B\text{--}C\) contacts are covered through \(y\)), so \(k\le 2\) and \(t(v)\ge 3\) for every small point. Call a zero row critical if its \(H\)-degree is eight, equivalently \(r=0\) before any preparation. For each critical row whose \(y\)-line is a genuine pair, prescribe one of \(\beta\) and \(\gamma\) on that pair, with distinct choices across rows. The only possible unprescribed critical row is \(a_0\), whose \(y\)-line includes \(x\) and forbids both colours. When \(a_0\) and another row are both critical, prescribe \(\beta\) on the other row. No extra \(A\text{--small}\) pairs are actually prepared in this section. The \(x\) order is already adequately supplied by high \(t\) counts, as checked below.

If some critical row exists and either \(k=2\) or a count-one row exists, assign \(\alpha\) to a \(y\)-line covering a \(B\text{--}C\) contact and containing no \(A\) point, instead of the default \(\alpha\) placement. Such a line exists. For \(k=2\) we have \(\tau=12\) and exactly four \(y\) deletions, the three active \(A\) points have \(t=4\), and at most one zero row is noncritical. Thus at most one of the four \(y\) deletions is on a line meeting \(A\). For \(k=1\) with a count-one row, \(\tau\) is 12 or 13. The three other active counts are \((3,4,4)\) or \((4,4,4)\) in some order. The critical zero has no small contact through \(y\), and every row with \(t(a)=4\) has used all eight contacts in \(B\cup C\), so \(r(a)=0\). For \(\tau=12\), at most two of four \(y\) deletions can meet \(A\); for \(\tau=13\), at most one of three can meet \(A\). In both cases at least two deletions avoid \(A\). The reassignment of \(\alpha\) is compatible also with \(x\): a \(y\)-line with a \(B\text{--}C\) contact cannot contain \(x\). If there is no such need, keep the default \(\alpha\) placement.

Construct \(M\) covering exactly the critical \(A\) rows. If \(\alpha\) was reassigned, its \(y\)-line supplies one \(B\) and one \(C\) leaf, both sharing \(\alpha\) with every \(A\) row. Assign those leaves to different critical rows, if there are two; use either leaf if there is just one. If \(\alpha\) was not reassigned and there is a critical row, it is the sole zero, and every other \(A\) count is at least two. For a \(\beta\) row choose any \(B\) leaf. For the unprescribed row \(a_0\), choose any private triple and precolour it with the non-anchor colour \(\delta\) of \(xya_0\); this is compatible since the only \(y\)-line of colour \(\delta\) contains no other private point and the triple does not meet the zero \(a_0\). Use its \(B\) leaf for \(M\), giving \(a_0\) and that leaf the shared \(\delta\). The earlier triple-colouring argument covers this optional precolouring. All these contacts are genuine. Every edge of \(M\) has list \(\ge 8\) from its shared \(\alpha\), \(\beta\) or \(\delta\) (or \(\gamma\) when applicable). In \(H\) the small degrees are at most two, and the list base is \(\ge 7-t(a)\), because a small point sees at most six colours and an \(A\) point at most \(2+t(a)\). Thus all base bounds in \(H-M\) hold: zeros have degree at most seven, active rows \(t=1,2,3\) have degrees at most 6,4,2, and a row \(t=4\) has no edge. If a small endpoint is in \(M\) and \(\alpha\) was reassigned, a shared \(\alpha\) yields \(\ge 8-t(a)\), strictly above both local degrees in \(H-M\). If a small endpoint is in \(M\) and \(\alpha\) was not reassigned, the sole zero has the edge in \(M\) itself there, and every remaining \(A\) endpoint has \(t\ge 2\). Thus its list \(\ge 7-t(a)\) strictly exceeds both local degrees there. Reinsert \(M\) below the BKW reference of \(H-M\) as before, gaining one seen neighbour only at a small endpoint of \(M\); the \(M\) edges see at most seven others. This gives the reference on \(H\).

For the \(x\) order, ignore any \(\beta\) or \(\gamma\) bonus and use \(R\ge b+t\). In the nonpure case at most one count (\(\le 4\)) is unavailable at \(x\), leaving total at least eight among four rows; the two largest available counts are respectively at least two and one. Thus they satisfy the last two positions at \(b=1\), and the first two need no extra. In the pure case with \(\alpha\) still on \(xy\), the two largest counts similarly suffice at \(b=2\). In the pure case with \(\alpha\) reassigned (\(b=1\)), \(\tau\ge 12\) among the five counts bounded by four forces the three largest counts to be respectively at least three, two and one. Put these last in increasing order, with the remaining two first. This ensures \(j\le R(a)\) in all cases.

\par\smallskip\noindent\textbf{Step 6. Finish}\enspace 

Add the \(xa\) edges to the reference on \(H\), using the prescribed order and references smaller than every \(H\) reference. At \(H\)-edges the seen counts do not change: at \(A\) the preference is larger and at small endpoints these \(xa\) edges do not occur. Each \(xa\) edge has seen count \(j+d_H(a)<|L(xa)|\) by the order check. The actual lists include exactly those colours compatible with previously coloured lines; BKW Corollary 1.1 now colours the entire final phase. The proof uses no smaller-order EFL theorem and no computational census.

\end{proof}

\subsection{Three disjoint quintets}\label{sec:three-disjoint-quintets}

\begin{theorem}[Three disjoint quintets]\label{thm:three-disjoint-quintets}
A 15-point linear space with three pairwise disjoint quintets is 15-colourable. The quintets partition the point set, so there is no larger line or additional quintet, $z=0$, and every remaining long line is a transversal triple.
\end{theorem}
\begin{proof}
Write BKW for Borodin, Kostochka and Woodall \cite{bkw}.
\paragraph{Setup and colouring the private
triples}

The three size-five lines partition the points into groups A, B, C.
Colour the anchors \ensuremath{\alpha}, \ensuremath{\beta}, \ensuremath{\gamma} respectively. All other lines have at most one
point in each group, hence are genuine cross-group pairs or transversal
triples. Denote by t(v) the number of triples through v, and by \ensuremath{\tau} their
total. Pair uniqueness implies t(v)\ensuremath{\le}5 and the triples spend exactly t(v)
contacts from v into each of the two other groups. Let G be the graph of
genuine B--C pairs, so \textbar E(G)\textbar=25\ensuremath{-}\ensuremath{\tau} and $d_G(v)$=5\ensuremath{-}t(v).
Use the twelve non-anchor colours for the triples. In their conflict
graph the degree is at most 12, and the clique number is at most five:
relative to one triple, a clique confined to one branch is a star of
size at most five. If at least two branches are present, two triples on
different branches can meet only in the third group, so each branch has
at most one other triple. (Pair uniqueness forbids the third-group point
repeating on one branch.) By Brooks's theorem~\cite{brooks} each component can be
coloured with 12 colours: complete components have size at most five and
odd cycles need only three colours.

For pair phases we use Borodin, Kostochka and Woodall, Corollary 1.1 and
Theorem 3. Precisely, on a bipartite graph choose which side sees lower
reference colours and which sees higher. The proof of Theorem 3 gives a
proper integer reference edge-colouring in which each edge sees fewer
edges than the larger of its endpoint degrees. More generally Corollary
1.1 says any proper reference colouring suffices if each edge sees
strictly fewer edges than its actual list size. One can see the latter
by processing actual colours one at a time: among edges whose lists
contain the current colour, choose a stable matching for the strict
orders lower-first on one side and higher-first on the other. Each
unchosen edge whose list loses this colour sees a chosen edge, by
stability. For each remaining edge its list-size loss is at most the
loss of seen edges, so the strict inequality is preserved.

\paragraph{The B--C phase and the
preparations}

Write k=\textbar\{a\ensuremath{\in}A:t(a)=0\}\textbar,
\ensuremath{\ell}=\textbar\{a\ensuremath{\in}A:t(a)=1\}\textbar, and L=k+\ensuremath{\ell}. Call those L points low.
Let N be a maximum matching of G covering all zero points of B and C,
with an additional choice below in one exceptional case. To get such a
matching, restrict any bijection between B and C to edges touching at
least one zero point; all these edges are genuine. Augment to a maximum
matching, preserving its covered vertices. Use \ensuremath{\alpha} on N, then finish G by
bipartite BKW: with n(v)\ensuremath{\in}\{0,1\} indicating coverage by N, the remaining
degree at v is 5\ensuremath{-}t(v)\ensuremath{-}n(v), and the list on $bc$ is at least
13\ensuremath{-}t(b)\ensuremath{-}n(b)\ensuremath{-}t(c)\ensuremath{-}n(c), which exceeds both degrees because t(v)+n(v)\ensuremath{\le}5.
Thus every small point (a point of B or C) now sees exactly six colours,
one anchor and five distinct lines spending its five
opposite-small-group contacts. It sees \ensuremath{\alpha} if and only if covered by N,
since a maximum matching is maximal and no genuine B--C edge joins two
uncovered points. No \ensuremath{\beta} is used at a C point or \ensuremath{\gamma} at a B point in this
phase.

Prepare \ensuremath{\beta} on a matching of genuine A--C pairs and \ensuremath{\gamma} on a matching of
genuine A--B pairs. The matchings use only low A points, with the goal
of covering all low points in each matching. Their compatibility follows
from the preceding phases. Also require their B,C endpoints to be
covered by N if A has a point of triple count two. The following choices
achieve these requirements, except for one fully specified deficiency.

\begin{itemize}
\tightlist
\item
  If k\textgreater0, choose from the N-covered points in each small
  group, whether or not count two occurs. Indeed m=\textbar N\textbar\ensuremath{\ge}L:
  \textbar E(G)\textbar=25\ensuremath{-}\ensuremath{\tau}\ensuremath{\ge}5k+4\ensuremath{\ell}, using \ensuremath{\tau}\ensuremath{\le}\ensuremath{\ell}+5(5\ensuremath{-}k\ensuremath{-}\ensuremath{\ell}), while a vertex
  cover of size m covers at most 5m edges. Here \ensuremath{\ell}\ensuremath{\le}4, so k+ceil(4\ensuremath{\ell}/5)=L.
  A low A point misses at most one genuine contact in each group; zero
  points miss none. In an m-element target set every proper subset of
  the L requests satisfies Hall from the individual degree m\ensuremath{-}1 (or is
  empty), and the full set has all m points in its neighbourhood because
  it contains a zero. This also covers L=m=1.
\item
  If k=0 and there is no count-two point, use all five target points in
  each group. If \ensuremath{\ell}\ensuremath{\le}4 then each request has at least four choices. If
  \ensuremath{\ell}=5, a matching fails only when all five requests miss the same point
  in that group. This cannot occur in both groups, because the same B--C
  pair would occur in five triples. In this exceptional case call the
  deficient group B (swap B and C and their labels if needed), with the
  common companion \ensuremath{b_{0}}. Choose one low point a* to omit from the \ensuremath{\gamma}
  preparation and match the other four to B\{\ensuremath{b_{0}}\}. Choose the \ensuremath{\beta}
  preparation covering all five A points; write \ensuremath{c_{0}} for the triple
  companion of a* and \ensuremath{c_{1}} for its \ensuremath{\beta}-preparation endpoint, which is
  distinct from \ensuremath{c_{0}}. Now G=$K_{4,5}$ with \ensuremath{b_{0}} isolated and there are no
  zero small points (all five C points are used by the five triples
  through \ensuremath{b_{0}}). Choose N to cover exactly C\{\ensuremath{c_{0}}\} on the C side, which is
  possible by any bijection. These choices can be planned before
  actually colouring G.
\item
  If k=0, a count-two point exists, and \ensuremath{\ell}\textgreater0, use the
  N-covered target points. Necessarily \ensuremath{\ell}\ensuremath{\le}4 and m\ensuremath{\ge}\ensuremath{\ell} by
  \textbar E(G)\textbar\ensuremath{\ge}4\ensuremath{\ell}+3 and K\"onig's matching theorem~\cite{konig-matching}. If m\ensuremath{\ge}\ensuremath{\ell}+1, Hall is
  immediate. For m=\ensuremath{\ell} the edge lower bound gives \ensuremath{\ell}\ensuremath{\ge}3. If \ensuremath{\ell}=3 then
  \textbar E(G)\textbar\ensuremath{\ge}15 and a size-three vertex cover must lie
  entirely on one side and consist of three full-degree vertices: a
  mixed cover of sizes one and two covers at most 13 edges. But the
  triple-count bound is tight at \ensuremath{\tau}=10, so the fifth A point has count
  five, forcing every small vertex to have degree at most four. Thus \ensuremath{\ell}=3
  cannot occur with m=\ensuremath{\ell}. If \ensuremath{\ell}=4 then \textbar E(G)\textbar=19 and a
  size-four vertex cover must lie on one side (a mixed cover covers at
  most 17 edges). The uncovered fifth point on that side is isolated, so
  all five of its contacts are spent on triples. It is a companion of
  every A point, hence in particular of all four low points. It is
  excluded from N, so on this side the low points retain every one of
  their m targets. On the opposite side the four low points cannot have
  a common missing contact, by pair uniqueness with the isolated point.
  Hence Hall also holds on that side. If \ensuremath{\ell}=0 no preparation is needed.
\end{itemize}

\paragraph{Final lists and the zero-row reference
correction}

Let H be the still-uncoloured genuine-pair graph, between A and B\ensuremath{\cup}C. For
a small vertex v let p(v)\ensuremath{\in}\{0,1\} indicate a preparation at v and
s(v)\ensuremath{\in}\{0,1\} indicate coverage by N. Its degree in H is 5\ensuremath{-}t(v)\ensuremath{-}p(v). For
an A point with both preparations, its degree in H is 8\ensuremath{-}2t(a), and the
list of av has size at least

\[15-(3+t(a))-(6+p(v))+(1+p(v)+s(v))=7-t(a)+s(v).\]

The shared colours counted are v's anchor, the preparation colour at v
if present (the other small-group anchor colour), and \ensuremath{\alpha} if present at v.
These are distinct. For an A point with no preparations, the degree is
10\ensuremath{-}2t(a) and the list is at least 8\ensuremath{-}t(a)\ensuremath{-}p(v)+s(v).

Every nonzero A point meets both endpoint-degree bounds in H. This
follows for a fully prepared count-one point by its list \ensuremath{\ge}6 and degree
six. For an unprepared count-two point, p(v)\ensuremath{\le}s(v), so its list is \ensuremath{\ge}6 and
its degree is six. At count three the list is \ensuremath{\ge}4, the A degree is four,
and it meets the small degree if t(v)\ensuremath{\ge}1 or s(v)=1 (all t(v)=0 points are
N-covered). At count four the list is \ensuremath{\ge}3, the A degree is two, and the
small degree bound follows from t(v)+s(v)\ensuremath{\ge}1. At count five no edges
remain. For the exceptional a* from the preparation step, the A degree
is seven. For residual edges to B, the list lower bound is
7\ensuremath{-}p(v)+s(v)\ensuremath{\ge}7, since \ensuremath{b_{0}} is not a genuine neighbour and all other B
points see \ensuremath{\alpha}. For residual edges to C the lower bound is 6+s(v) (the \ensuremath{\beta}
preparation colour is shared if present at v), and every residual C
neighbour sees \ensuremath{\alpha}, since the only C point missed by N is its triple
companion \ensuremath{c_{0}}. Thus all edges of a* meet the bound as well. If k=0, BKW
now suffices.

For k\textgreater0, call a small point safe if it is N-covered and
either p(v)=0 or it has no genuine residual edge in H to any count-two
point of A. We exhibit a matching M in H from all k zero points to safe
small points. If A has no count-two point, all 2m N-covered points are
safe, and each zero is adjacent to them all except for its two distinct
preparation endpoints. Also m\ensuremath{\ge}min(2k,5): the min degree in G is at least
k, and any vertex cover of size less than five leaves some vertex
uncovered on either side, forcing at least k cover vertices on each
side. Consequently 2m\ensuremath{-}2\ensuremath{\ge}k for 1\ensuremath{\le}k\ensuremath{\le}5. This gives Hall.

Suppose instead a count-two point exists. If 2(m\ensuremath{-}L)\ensuremath{\ge}k, the safe points
not used for any preparation suffice: every zero is adjacent to every
one of these. This inequality always holds for k=1: if m=L=1+\ensuremath{\ell}\ensuremath{\le}4, the
min degree \ensuremath{\ge}1 forces any minimum cover to be mixed, whence
\textbar E(G)\textbar\ensuremath{\le}5m\ensuremath{-}(m\ensuremath{-}1)=4m+1, yet \textbar E(G)\textbar\ensuremath{\ge}5+4\ensuremath{\ell}+3
because at least one non-low point has count two instead of five. (If
m=1 a mixed cover is impossible outright.) Thus m\ensuremath{\ge}L+1. For k=2, m\ensuremath{\ge}4 and
L\ensuremath{\le}3 gives the inequality. If L=4 there is one count-two point and two
count-one points, so \ensuremath{\tau}=4, and the 21 edges in G force m=5. For k\ensuremath{\ge}3 we
have m=5. The inequality holds for k=3 and L\ensuremath{\le}3. In the remaining cases
(k,L)=(3,4) or (4,4), there is exactly one count-two point. Its four
distinct triple companions in B\ensuremath{\cup}C are safe and all are N-covered. Every
zero is adjacent to at least two of these four. Any subset of at least
two zero points has all four in its neighbourhood, because a genuine
zero-to-small pair is absent from H only when prepared, and different
zero points have disjoint excluded leaves by the matching preparations.
Hall now produces M also here. These cases exhaust k\textgreater0 with a
count-two point.

On H\ensuremath{-}M obtain a BKW reference colouring with small vertices seeing lower
colours and A vertices higher. Reinsert M with a common reference colour
lower than every old one. An edge of M sees only the other edges at its
zero A endpoint, at most seven, and its list is \ensuremath{\ge}8 (its small endpoint
sees \ensuremath{\alpha}). For an old edge, the added seen count is at most one and is
nonzero only at a small endpoint of M. A zero A row has degree seven in
H\ensuremath{-}M, list \ensuremath{\ge}7 everywhere and \ensuremath{\ge}8 at a small endpoint of M. For nonzero A
points the bounds in H already proved suffice where no seen count is
added. At a small endpoint v of M the small degree in H\ensuremath{-}M is at most
4\ensuremath{-}p(v), and s(v)=1. At count one the list is \ensuremath{\ge}7 against degree six. At
count two safety gives p(v)=0, so the list is \ensuremath{\ge}7 against degree six. At
count three the list is \ensuremath{\ge}5 against degrees at most four. At count four
if p(v)=0 the list is \ensuremath{\ge}5, and if p(v)=1 it is \ensuremath{\ge}4 against degrees at most
three. Thus each old edge that gains a seen neighbour has a list
strictly exceeding the local BKW bound in H\ensuremath{-}M. Corollary 1.1 finishes H
and hence all lines of the disjoint root.

\end{proof}

\paragraph{Scope of the three-quintet result.}

Three distinct quintets can share at most one point per pair. Either
they are concurrent in one common point, or the pairwise meetings are
distinct and their graph on the three anchors has zero, one, two or
three edges. The numbers of exterior points are respectively two for
concurrence and 0, 1, 2, 3 for the four distinct-meeting cases. The
private group sizes in these four cases are (5,5,5), (4,4,5), (4,3,4),
(3,3,3), respectively; concurrence has (4,4,4). No smaller-order EFL
theorem, enumeration of spaces, or computational result is used in the
proof.

The independent audit checked 61 nonzero list and reference profiles and 717 relaxed row-count and matching profiles. The separate 1,111 producer fixtures are partial Latin rectangles, not a census. None of the other anchor roots receives whole-key credit here. The exact proof and independent receipt are pinned by
\sh{26638a1f94e67925b262dc2531a603f3651363aea9f85444fc19c36714276a97}
\sh{484eb75133df1b8188978091163356bb9ec4c918befc5cb5566c0830dd01dd0f}

\clearpage
\part{Hybrid proofs and reproducibility}\label{part:hybrid}
This part states the complete pure two-exterior result with its separate finite and analytic branches, the long-line thresholds whose proof records extend beyond the text, and the exact scope of the order-15 register. The appendices supply the geometric and finite bands used here. A reference to an audit is not a replacement for the proof or the exact replay input.

\section{The independently checked pure front}
\begin{theorem}[All pure full-support cores with two outside points]\label{thm:front}
Let $S$ be a finite linear space on 15 points with exactly two points on no long line, and suppose that every long line is a triple. Then $S$ has a proper 15-colouring.
\end{theorem}

Every one of the other 13 points lies on a triple, so $3\ell\ge13$. The triples own disjoint sets of three pairs in the 13-point core, so $3\ell\le\binom{13}{2}=78$. Thus $5\le\ell\le26$ and the slices treated below exhaust the stated family. The proof uses different transfers in different slices, including the fixed-colouring criterion in Proposition~\ref{prop:puregate} (which subsumes the earlier five-load-four result); it does not assume that a generic transfer works for any proper core colouring.

The tables and proof units below refer to the full 13-point support. The two outside points still contribute ordinary pair lines in the full-space witnesses. In particular, a successful literal check of one witness is not a proof that its input family has been enumerated exhaustively.

\paragraph{Prior work and overlap.}
Kirchweger, Peitl, and Szeider~\cite[Proposition~9 and Theorem~14]{kps}
already imply ordinary 15-colourability for every 15-point space with
$m\ge84$ lines: any counterexample would yield a reduced counterexample
with $m'\ge m$, and their verified high band includes every $m'\le105$
with $m'\ge84$. In the pure family, $m=105-2\ell$, so the
$\ell=5,\ldots,10$ slices ($m=95,93,91,89,87,85$) overlap this result.
The contribution in those slices is the explicit constructions and the
scope-specific census and checks, not a new ordinary-colourability bound.

Varadarajan's preprints~\cite{varadarajan-v1,varadarajan-v2} report exhaustive
computational proofs of unrestricted EFL(13) and EFL(14). We cite those
claims as preprint results; our project has not independently replayed those
computations end to end. In particular, the second preprint notes the absence
of an end-to-end LRAT certificate for order 14. Its Theorem~4.1 shows that
any 15-point space with a line of at least eight points is 15-colourable,
using EFL only through order seven. That result is disjoint from our
headline family, whose largest lines have size three. For the separate
mixed $z=2$ result, the length-at-least-eight part overlaps Varadarajan's
ordinary-colourability result; this does not subsume our size-seven cases
or our project audit claims. Varadarajan also uses the local bipartite
list-edge-colouring theorem of Borodin, Kostochka, and Woodall
(see~\cite[Theorems~3.6--3.8]{varadarajan-v2}); we make no first-use claim.

\subsection{Direct full-space constructions for $5\le\ell\le10$}
For five triples the total excess of triple incidences over support is $15-13=2$. The three types are one incidence-three point, two incidence-two points linking three triples in a path, or two incidence-two points linking disjoint pairs of triples. All three admit direct midpoint-colour templates. For six through ten triples the finite domain is the bipartition-preserving isomorphism catalogue of the incidence graph: 13 point vertices of degree at least one, $\ell$ triple vertices of degree three, and no two triple vertices with more than one common neighbour. The point degree is at most six, since the triples meeting a point use disjoint pairs among its 12 potential neighbours. Conversely, every such graph determines a full-support partial triple system, and every unowned pair becomes a pair line after adjoining the two outside points. Thus the incidence catalogue and exact orbit or canonical-set checks establish coverage, separately from literal checks.

A convenient direct witness has the point labels in $\mathbb Z/15\mathbb Z$. Colour each pair $ab$ with $(a+b)/2$ in that group. At vertex $a$ this uses every colour except $a$. When a triple has endpoint labels $a,b$ and pivot $(a+b)/2$, remove its three pair lines and assign that triple the pivot colour. At either endpoint its conflicting pair was removed; at the pivot that colour was absent. Distinct pivot colours prevent triple conflicts. Where no such witness was obtained, the direct full-space witnesses check each pair owner and each line conflict without imposing the midpoint rule.

\begin{center}\begin{tabular}{rrrrl}
$\ell$ & Labelled dual families & Orbits & Direct witnesses & Method \\ \hline
5 & -- & 3 & 3 & midpoint \\
6 & 8,568 & 37 & 37 & midpoint \\
7 & 1,133,265 & 380 & 380 & midpoint \\
8 & 137,920,720 & 4,249 & 4,249 & 4,242 midpoint, 7 unrestricted \\
9 & 14,648,121,000 & 43,700 & 43,700 & full-space check \\
10 & 1,300,956,067,350 & 368,595 & 368,595 & full-space check
\end{tabular}\end{center}

For $\ell=9$ the independent full-Levi sets contain the same 43,700 classes; exact comparisons and stabilizer reconstructions reconcile 116 profile rows, of which 37 are nonempty. A second direct route regenerated all 462 prefixes and matched its frozen manifest. Every full witness was checked against all 105 pair owners and checked for intersecting lines of the same colour. The seven capped midpoint searches at $\ell=8$ do not demonstrate midpoint impossibility.

\subsection{The 12-triple union}
Split by the long-triple disjointness graph, using a perfect matching of its 12 vertices where available. For the nonperfect cases use the Tutte--Berge barrier split. At barrier size zero, a singleton gives the isolated-long-triple branch; a component of size three forces the triples onto nine points in the relevant non-singleton branch, contradicting full support, and the remaining $5+7$ shape is excluded. The latter replay checks 2,484 layouts: 180 candidate internal triples in total, at most one in a layout requiring three. Positive barrier sizes one, two and three give seven, seven and one partition shapes; size four is excluded and size five reduces to the Fano branch. The Fano case alone is only a restricted slice. Its seven triples own every pair of their seven points, so any other triple uses at least two of the other six points.

Both audit routes checked the isolated branch (578 petal-graph orbits and 9,446 tagged reconstructions) and the nonperfect branch (64,194 tagged completed cores), along with the covering reductions. The isolated labelled orbit sum is 996,936,570. The tagged counts are reconstruction counts, not a combined census of unlabelled geometries. The witness profile has nine classes of load four and six of load three, at most two triples per class, and at most one load-four class containing a triple. All delivered core colourings meet the line and triple caps of Proposition~\ref{prop:puregate}. Their nine special classes are within its unconditional range, so the historical nine-special lift is no longer required as a separate dependency. The criterion does not replace the covering reductions or the construction of the core colourings.

\subsubsection{Perfect matching of the twelve triples}\label{sec:pure12perfect}
\begin{proof}
Fix a perfect matching in the disjointness graph and give its six doubles different colours. Let $S_i$ be the support of double $i$ and $U_i$ its seven-point complement. Let $G$ be the genuine graph with 42 edges. Two double supports meet in at most four points: each of the two triples of one double meets either triple of the other in at most one point. For a point $v$, write $t(v)$ for its triple degree and $p(v)=12-2t(v)\le10$ for its even genuine degree.

\emph{A matching saturating the doubles.} A pair is compatible with $i$ if it lies in $U_i$. For one complement $U$, let $x_j$ count triples meeting it in $j$ points. The number of owned pairs in $U$ is $x_2+3x_3\le10+2x_3$, since $x_0\ge2$. We have $x_3\le5$: if two triples inside $U$ are disjoint, each further internal triple must contain the seventh point and one point from each of those triples, so there can be at most three further triples by pair uniqueness at the seventh point. Six or more internal triples must therefore be pairwise intersecting. Each would need a different matching partner outside $U$, where two of the $12-x_3$ triples already partner each other. This is impossible. In particular $U$ has a genuine edge. If it has only one, equality gives $(x_0,x_1,x_2,x_3)=(2,0,5,5)$.

For Hall~\cite{hall}, a singleton colour is covered by this bound. If two colours have a union of just one compatible edge $e$, their complements $U,U'$ have $e$ as the only genuine edge. Each triple forming $S$ has at least two points in $U'$ by the equality profile for $U'$; only the two triples forming $S'$ avoid $U'$. Hence $|S\cap S'|\le2$ and $|U\cap U'|\le3$. Then $G-e$ has no edge inside $U$ or $U'$ and at most $78-42+3=39$ edges, although it has 41.

Now suppose $j\ge3$ colours have a compatible-pair union $X$ of size at most $j-1$. Every genuine neighbour of $v$ in $G-X$ must lie in every selected support omitting $v$. A degree-ten vertex lies on one triple, so at least two selected supports omit it, while it retains at least $11-j\ge5$ neighbours. This exceeds their overlap. Otherwise there are at least three degree-eight vertices: all points have triple degree at least two and their triple-degrees sum to 36, so at most two degree-two vertices would force a sum of at least 37. Each degree-eight vertex is omitted by at least $j-2$ selected supports. For $j=3$ its neighbours in $G-X$ lie in at least one six-point support, so each such vertex must lose at least two incidences, contrary to $2|X|\le4$. For $j\ge4$ it is omitted by at least two supports, so each loses at least four incidences, contrary to $2|X|\le10$. Hall therefore supplies a matching saturating all six colours.

\emph{Protecting high-degree points.} Call the degree-ten vertices roots and let $h$ be their number. A triple meeting a set in $i$ points owns at least $2i-3$ pairs inside it. If $h\ge6$, remove six roots. The seven remaining points have total triple-degree 30 and hence at least $2\cdot30-36=24$ owned pairs, impossible. Thus $h\le5$. We first prescribe distinct compatible pairs in distinct colours so that every root has one hit (an incident chosen edge), and at most two have exactly one hit.

For $h\le2$, request one hit at every root. For $h=3$, request two at one root and one at each other; for $h=4$, request two at each of two roots and one at the others. Each request permits the five colours omitting its root, with at least four eligible pairs in each. Hall gives distinct colours except possibly for six requests sharing exactly five colours, which requires four roots with the same forbidden colour. With distinct colours assigned, each pair occurs in at most four request lists (two endpoints, at most two requests each); each list has at least four elements. Counting incidences gives Hall for distinct pairs.

In the shared-forbidden exception choose two roots on different triples, which exist since four roots cannot lie in a triple. Their pair is genuine, since either endpoint is on only its own triple. Give that pair one compatible colour and make its two endpoints the roots requiring two hits. Now each root needs one more hit. Excluding the used colour leaves at least four choices for each of the four requests, so give them distinct colours. On excluding the already chosen edge their pair lists have sizes at least three for its endpoints and four for the others. Hall gives four distinct new edges.

For $h=5$, the genuine graph induced by the roots has at least $50-42=8$ edges. It has a spanning five-cycle. For missing edges $ab,ac$ one can use $a,d,b,c,e,a$; for missing $ab,cd$ use $a,c,b,d,e,a$. If fewer edges are missing, enlarge the missing set to two. Each cycle edge permits at least four colours. Hall could fail only if all five allowed lists coincided in four colours. Then each edge would have two forbidden colours, the same two for all edges; each root forbids one and adjacent roots would forbid different colours. This is impossible on a five-cycle. Give the five edges distinct colours, providing two hits per root.

The selected edges and their colours form a partial matching in the compatibility graph. Extend it by augmenting paths to saturate the six colour vertices. The already matched pair vertices stay matched, although a pair may change colour: an augmenting path starts and ends at unmatched vertices and exchanges mates at matched interior vertices. Thus the prescribed incidences survive and all six doubles receive one pair.

\emph{The residual graph.} Deleting these six edges leaves 36 edges and maximum degree at most nine, with at most two vertices of degree nine. If the maximum degree is at most eight, Vizing's theorem~\cite{vizing} yields a nine-edge-colouring. Otherwise, if no such colouring exists, choose an edge-chromatic critical subgraph with maximum degree nine. A degree-nine vertex with a lower-degree neighbour has at least two degree-nine neighbours by the adjacency lemma~\cite{vizing-adjacency}, and if all neighbours have degree nine the same conclusion holds. This contradicts the at-most-two degree-nine vertices in the whole residual graph. Use the nine colours free on triples and balance them with alternating path swaps. Whenever two class sizes differ by at least two, an alternating path with an extra edge of the larger class can be swapped to decrease the sum of squares of the sizes. Thus all nine free classes have four edges. The six double colours have load three. Proposition~\ref{prop:puregate} now gives an unchanged extension: the classes have at most four lines, at most two triples, and precisely nine load-four classes.
\end{proof}

This written proof of the perfect-matching branch was independently checked line by line. It replaces no covering or literal check in the deficient-matching branches above.

\subsection{The 13-triple case}
For a core point $v$, let $t(v)$ count its incident triples. Write $x=|\{v:t(v)=1\}|$ and $y=|\{v:t(v)=2\}|$. These counts are also the numbers of vertices of degrees ten and eight in $G$, since $\deg_G(v)=12-2t(v)$. The owned-pair bounds give 28 relaxed rows: for $x=0,1,2,3,4$ the respective upper bounds on $y$ are $8,6,5,3,1$, starting at zero. The rows are neither distinct geometries nor a claim of individual realizability. The two complete proof checks derive the list by owned-pair counting, verify the universal size-six triple matching, and repair bad doubles without changing its size. The pair assignment gives a genuine pair in each of six double classes and two disjoint pairs in the singleton-triple colour; augmentation retains the chosen pair vertices without fixing their first class labels. The degree-eight core of the remaining pair graph is a forest. Eight balanced colours on its 31 edges give seven pair-only classes of load four and one class of load three; all seven occupied triple classes have load three. The delivered core colouring satisfies the line and triple caps of Proposition~\ref{prop:puregate}, which extends its seven special classes without the earlier specialized reservation proof. This step does not replace the matching, repair or pair-assignment arguments.

\subsection{Audit tiers at the cutoff}
Two independent $\ell=10$ routes each enumerate and colour all 368,595 full-support Levi classes. Both reconcile 58 nonempty profiles and 1,300,956,067,350 triple-labelled dual families. Each full-space witness has 85 lines, owns all 105 pairs once, and has no intersecting lines of the same colour. The two routes use opposite partition orders and independent colouring code. Neither uses a two-outside lift or the reduced 11-point bases from the $\ell=14$ proof.

\subsection{The 11-triple slice}
An independent full-Levi generation gives 2,375,832 isomorphism classes of pure full-support cores. The long-block disjointness graph $D$ has matching number four in 62 classes and five in the other 2,375,770, with none at most three. All 62 matching-four classes have fresh full-space witnesses, independently checked for all 105 pair owners and same-colour line conflicts. This global class count is distinct from the 1,525 tagged producer cases. For matching five, the two core cases and its strict $r=9$ core-colouring construction have two independent acceptances. The protected-double augmentation retains selected pair vertices, and nine residual colours balance 36 remaining genuine edges into nine classes of load four. The delivered strict profile has eleven special colours: the nine free pair-only matchings, one double-triple class and one singleton-triple class. It meets the line and triple caps of Proposition~\ref{prop:puregate}. The 36-edge free-pair residual has at most two vertices of degree nine. Consequently any five-set misses at least three incidences across its nine free specials: at least three of its vertices have degree at most eight. The obstruction in Proposition~\ref{prop:puregate} allows only one missing incidence across all eleven specials, and hence cannot occur in this construction. The criterion extends these fixed colourings and does not replace their construction or the matching-four census. In the second independently rebuilt matching-four route, seven Tutte--Berge grid branches leave only $(s,m)=(1,7)$, with 18 normalized survivors; extending by all eligible last triples gives exact set equality with the 1,440 tagged cases in that branch. The separate Fano branch verifies 23 disjoint six-label orbits and all 168 linear maps for the seven Fano labels, giving another 85 tagged cases. Literal replay checked all 1,525 tagged cores and a separate matching check verified the matching-four property. An independent canonical cross-match identifies exactly two global classes in the 1,440 Tutte--Berge tags and all 62 in the 85 Fano tags. The union equals the 62 matching-four classes from the full-Levi enumeration. The two distinct routes cover the full 11-triple slice.

\section{Balanced recolourings on two finite pure-core lists}
\begin{proposition}\label{prop:recolour}
For the checked list of 30 pure $\ell=15$ cores and 628 pure $\ell=16$ cores with $\nu=4$, there are proper 15-colour core assignments with at most two triples per colour. For $\ell=15$ there are exactly three colours of load four and the remaining twelve have load three; for $\ell=16$ there is exactly one colour of load four and the remaining fourteen have load three. The load counts all core lines of a colour, including genuine pairs.
\end{proposition}
The independently produced colourings were checked against the 78 core pair owners and line conflicts. The witness checker verifies these exact loads; the core-line totals $78-2\ell=48$ and $46$ are only a consistency check. These are new colour assignments, not a claim to have originated the underlying classification of cores. This note credits no new orbit coverage from this finite result, does not itself treat $\nu=5$, and does not make its release depend on redistributing any outside core enumeration. The certificate reference identifies the checked assignment artifact; it does not imply access to third-party case data.

\begin{proposition}[Separate three-isolate recolourings]
For the two fixed checked pure-core lists with three isolated genuine-pair vertices, proper colour assignments were constructed and verified on 60 $\ell=15$ and 2,613 $\ell=16$ rows. They have exactly three and one colours of load four, respectively, with all other colours of load three, and at most two triples per colour.
\end{proposition}
This records the checked assignments, not priority to the enumeration of the underlying lists. The exact colour certificate is listed in Section~\ref{sec:evidence}.

\begin{proposition}[A one-deletion barrier]\label{prop:isolate}
In a pure 13-point core with full long support and $\ell\in\{15,16\}$ and genuine-pair matching number $\nu=5$, suppose the Tutte--Berge deficiency is witnessed by deleting a set of size one. Then the genuine-pair graph has at least three isolated vertices.
\end{proposition}
\begin{proof}
The deficiency is three, so the witnessing deletion of one vertex yields exactly four odd components on 12 vertices. An odd component with size five or seven would split those vertices into parts of sizes five and seven. The 35 cross-pairs would have to occur in triples, each of which covers at most two cross-pairs, impossible for $\ell\le16$. An odd component of size nine forces three singleton components on the other three vertices. These singletons are isolated in the original graph as well: their degrees are even and deleting one vertex could decrease their degree by at most one. If there is no size-nine component, all odd components have order one or three. With fewer than three singleton components, the possible sizes are $(3,3,3,3)$, $(1,2,3,3,3)$, $(1,1,3,3,4)$ and $(1,1,2,2,3,3)$, each with internal pair capacity at most 12. Reinsert the deleted vertex, which lies on a triple by full long support, so can have at most ten genuine-pair neighbours. This gives fewer than the required $q=78-3\ell\ge30$ pairs. Other Tutte barrier sizes are not covered.
\end{proof}

\subsection{Full closure for pure $\ell=15$ with $\nu\le5$}
\begin{theorem}\label{thm:pure15}
Let a 15-point finite linear space have exactly two points outside all long lines. If the resulting 13-point core has exactly 15 long lines, all triples, and its genuine-pair graph has matching number $\nu\le5$, the space is 15-colourable.
\end{theorem}
\paragraph{Barrier reduction.}
The genuine graph $G$ has 33 edges and even degrees at most ten. A Tutte--Berge witness $S$ of size $s$ leaves at least $s+3$ odd components on $13-s$ vertices when $\nu\le5$, so $0\le s\le5$. In the case $s=0$, every union of components has all cross-pairs long-owned; no split with a side of size 4 through 9 fits the maximum of 30 covered cross-pairs from 15 triples. A split $3+10$ uses all triples. On the three-point side the genuine graph is empty or a triangle. The empty case gives three isolates; in the triangle case each of the three points supplies a perfect matching of long-owned pairs on the ten-point side. That side has genuine degree six at every point and must be connected, leaving too few odd components. If there is neither split, some component has at least 11 points: otherwise all sizes are at most two and some union has size three or four. The odd-component bound then forces two singleton components. For $s=1$, Proposition~\ref{prop:isolate} settles $\nu=5$ and the smaller matching numbers are checked separately. The isolate generators are part of the finite proof: two isolates share a triple and their other triples give edge-disjoint perfect matchings on the ten remaining points, with union $C_{10}$ or $C_4+C_6$.

For $s\ge1$ and a component partition $P$ of $G-S$, let $n_1$ count singletons and $m$ denote a part size. Parity limits each singleton to at most $2\lfloor s/2\rfloor$ neighbours in $S$, and the sum of the degrees in $S$ is at most $10s$. Thus
\[
 33\le\sum_{m\in P}\binom m2+
 \min\left(10s,\binom s2+s\sum_{m\in P,\,m\ge2}m+2\lfloor s/2\rfloor n_1\right).
\]
Listing positive partitions of $13-s$ with enough odd parts and this bound gives:
\[
\begin{array}{@{}r@{\quad}l@{}}
 \textbf{Centres }s & \text{Candidate partitions} \\\hline
 1 & 8+1^{4},\quad 9+1^{3},\quad 7+3+1^{2}\\
 2 & 6+1^{5},\quad 7+1^{4},\quad 5+3+1^{3}\\
 3 & 4+1^{6},\quad 5+1^{5},\quad 3+3+1^{4}\\
 4 & 1^{9},\quad 2+1^{7},\quad 3+1^{6}\\
 5 & 1^8
\end{array}
\]
For $s=2$, the first and third candidates admit a $5+6$ split of the noncentres. All 30 cross-pairs require two contributions from each triple, leaving the two centres on no triple. In $7+1^4$ the 28 cross-pairs between the large component and the four singletons force either one zero-cross triple through both centres or two one-cross triples, one through each centre. The completions cover singleton-pairs first and then the remaining crosses.

For $s=3$, in the candidate with two 3-components let $a$ be the number of their six vertices with odd degree to $S$. Even total degrees imply at most two such vertices in each component, so $a\le4$. The two components have at most $6-a/2$ internal edges and $12+a$ edges to $S$. Adding up to eight from singletons and three inside $S$ gives at most $29+a/2\le31$ edges. Of the survivors, $4+1^6$ attains its edge bound only when the long owners are generated by a one-factorization on the six singletons. For $5+1^5$ cover the singleton-pairs and then the 25 cross-pairs without reusing an owner. If $z'$ triples own one cross-pair and $r'$ own none, then $z'+2r'=5$; both kinds are included in the exact coverage generators.

For $s=4,5$, the noncentres contain an independent $A_8$ unless the $s=4$ three-point component is a genuine triangle, in which case the nine noncentres form $A_9$ with just that genuine triangle. If $x$ triples lie wholly in $A_8$, the other owners of its 28 pairs number $28-3x$; their leave has odd degrees, so at least four such owners are needed. Together with the budget of 15 triples, this forces $x=7$ or 8. For $A_9$ the analogous count uses the 33 long-owned pairs and gives $x=9,10,11$. The residual leave after removing the genuine triangle is even: a six-cycle or two triangles at $x=9$, a triangle at $x=10$, and empty at $x=11$. Generators cover each allowed leave, label its remaining edges and fill the residual triples. This reduction is separate from verifying the finite colour assignments.

For $s=2,3,4,5$ we built new coverage lists and constructed a literal colouring for every tagged row. An independently written algebraic bitmask generator, using cross-column matchings and leave normalizations, reproduced all nine tagged sets exactly and independently checked every literal assignment. The counts are coverage counts, not globally nonisomorphic class counts.

\begin{center}
\begin{tabular}{@{}lr@{}}
\textbf{Coverage slice} & \textbf{Tagged rows} \\ \hline
$s=2$, $7+1^4$: one two-centre / two one-centre triples & $660$ / $1{,}824$ \\
$s=3$, $4+1^6$ / $5+1^5$ & $4{,}320$ / $7{,}560$ \\
$s=4,5$, independent $A_8$: $x=7$ / $x=8$ & $5{,}330$ / $169{,}888$ \\
$s=4$, genuine triangle on $A_9$: $x=9$ / $10$ / $11$ & $6{,}720$ / $1{,}098$ / $56{,}664$ \\ \hline
Total & $254{,}064$
\end{tabular}
\end{center}
Every checked row has full long support on 13 vertices, all 78 pairs owned once and a proper assignment with at most 15 colours, at most four core lines and at most two triples per colour, and at most five colours of load four. Proposition~\ref{prop:puregate} extends these assignments. This is a computer-assisted proof synopsis; the compressed and plaintext certificate digests are listed in Section~\ref{sec:evidence}. It does not close $\nu=6$ or the general $z=2$ case.

\subsection{Full pure matching front for $\ell=14,15,16$}
\begin{theorem}\label{thm:pure16}
Under the 15-point, $z=2$, full-support pure-core hypotheses of Theorem~\ref{thm:pure15}, replacing its $\ell=15$ condition by $\ell=16$, the same conclusion holds for $\nu(G)\le5$.
\end{theorem}
The new $s=2,3$ construction has 460,144 tagged certificates and the $s=4,5$ construction has 771,007, for 1,231,151 in all. An independent implementation exactly regenerated the tagged sets and checked every literal. For $s=2,3$ it enumerated the small connected-graph catalogue directly and used exact covers of the complement of each permitted genuine-pair graph. For $s=4,5$ it independently reconstructed the $A_8$ packing orbits and the $A_8$ and $A_9$ leave normalizations. The verified assignments have all 78 pairs owned once and meet the same $15/4/5/2$ colour caps used in Theorem~\ref{thm:pure15}. The counts are tagged coverage rows, not global isomorphism classes.

The earlier $\nu\le4$ branches and the isolate covers finish the proof. For $\nu=5$, the $s=0,1$ reductions send the cases to the checked isolate families. A separate computation has 588,968 two-isolate cases for $\ell=16$; it is not included in the 1,231,151 new tagged rows. The proof uses independently constructed colourings for that branch, checked in two implementations, as well as the new $s=2$--5 construction and the verified pure transfer. It does not depend on the separate earlier certificate files.

For $\ell=14$ the previously announced case split was also independently verified. The $A_8$ residual case with eight internal triples was checked using an exact $S_5$ quotient (4,731 representatives); two search timeouts were resolved by an independent binary MILP and literal checks. With the other verified branches and the pure extension criterion, this completes the $\nu\le5$ front for full-support pure cores with $\ell\in\{14,15,16\}$. The $\ell=14$ case split is not presented as an original classification here. No $\nu=6$ or general $z=2$ closure follows.

\subsection{The $\ell=15$ low-degree $\nu=6$ branch}
\begin{proposition}\label{prop:ell15-low}
A 15-point finite linear space with exactly two points outside the long lines is 15-colourable if the full-support core is pure, has $\ell=15$, and every core point lies on at least three triples. In particular, this closes the $\nu=6$ branch in which the genuine-pair graph has maximum degree at most six.
\end{proposition}
\begin{proof}
Use the independently verified long-block matching bound $\nu(D)\ge7$ for this exact pure $\ell=15$ case. The exact proof is identified in the evidence section. This is an input to both branches, separate from the unrestricted bound of Theorem~\ref{thm:free}. Pair seven disjoint pairs of triples into seven colours, with the last triple a singleton colour, leaving seven colours unused on triples. Let the support of a long colour be the union of its triples. Call a genuine pair compatible with a long colour when both endpoints lie outside its support. We seek a matching of seven pairs into distinct long colours, so only one of the eight long colours may remain unmatched.

By Hall~\cite{hall}, add one dummy pair compatible with every colour. If the required matching fails, there are $j\ge2$ obstructing supports with a compatible union $X$ of size at most $j-2$. Every edge of $G-X$ meets each of these $j$ supports. At least seven vertices lie on exactly three triples: the 13 pointwise long-line degrees have sum 45 and every point uses at least three, leaving only six incidences beyond that minimum. Each of these vertices has genuine degree six and is omitted by at least $j-3$ of the supports.

For $j=5$, if such a vertex lost no incidence to $X$, the two supports omitting it would both have to contain the same six genuine neighbours. Each would consist of two triples partitioning that six-set, owning six pairs, and the two partitions necessarily repeat a pair: at least one triple in one partition has two points in a common triple of the other. Thus every such vertex loses at least one incidence, but $2|X|\le6$. For $j\ge6$, at least three supports omit each vertex. Five retained neighbours would force each support to own at least four distinct pairs among those five, by splitting them into at most two triples. This would require twelve pairs among only ten. So at least two incidences are lost at each of at least seven vertices, contrary to $2|X|\le12$.

For $j\le4$, choose two obstructing supports $S,T$ and let $c=|S\cap T|$. Each edge of $G-X$ is incident with their intersection or joins their exclusive parts. Hence
\[
 33\le |X|+6c+(|S|-c)(|T|-c).
\]
Two double supports intersect in at most four points by linearity; if one support is the singleton triple their intersection has size at most two and the right-hand side is at most 20. For two double supports the bounds before adding $|X|$ at $c=0,1,2,3,4$ are 36, 31, 28, 27 and 28. Since $|X|\le2$, any two such supports intersect in at most one point. Three of them would have union at least 15, excluding $j=3,4$. At $j=2$ one has $X=\varnothing$ and $c=0$, so all 33 genuine edges join the two disjoint supports. The degree sum on one side is even and cannot equal 33.

Put the seven matched pairs into the corresponding long colours. The remaining 26 genuine edges have maximum degree at most six and admit a proper edge-colouring in the seven free colours by Vizing's theorem~\cite{vizing}. Balance their sizes by swapping colours along alternating paths whenever two colour sizes differ by at least two: one such path has one extra edge of the larger colour, and its swap strictly decreases the sum of squared sizes. The seven classes then have sizes $4,4,4,4,4,3,3$. Long colours contain at most three lines, and Proposition~\ref{prop:puregate} extends the result. This is the low-degree branch; the next argument handles genuine degree eight or ten.
\end{proof}

\subsection{High degree and the full pure $\ell=15$ closure}
\paragraph{Verified proof synopsis.} In the same exact $z=2$, full-support pure setting let $H$ be the graph induced by genuine-degree-eight or genuine-degree-ten vertices in $G$. There are at most six such vertices. Use seven disjoint triple-pair colours and one singleton triple colour, as in the low branch. For at most five high vertices, the census retains 10,403 tagged abstract patterns under necessary filters, not a count of realizable cores. In 10,401 cases a checked packing lowers the residual degrees; the other two encodings reduce to a single analytic case of three independent one-triple vertices sharing a triple. The checker separately regenerated the domain and checked the forest and bucket assignments against the certificate.

For six high vertices let $L$ be the other seven vertices. At least 33 of the 45 triple incidences are in $L$. For 33 such incidences the minimum number of owned pairs in $L$ is $12\binom{2}{2}+3\binom{3}{2}=21$, by distributing the incidences as evenly as possible among the 15 triples. With 34 incidences the minimum exceeds 21. Linearity allows only $\binom{7}{2}=21$ such pairs. Thus all triples have two or three vertices in $L$ and each high vertex has exactly two triple incidences. No triple owns a pair of high vertices, so $H=K_6$. Match a six-cycle into six distinct compatible long colours and augment to seven. All-profile Hall gives the seven-colour matching in this and the ordinary packing cases, extending the selected pairs. These leave 26 residual edges with five free classes of load four after balancing. In the three-root case nine pairs go into seven buckets (two disjoint pairs in each of two buckets); the residual has 24 edges, with three free classes of load four and two load-four long classes. The five-load-four extension applies in every case. The analytic exceptions and Hall step were independently derived, in addition to the independent literal replay. This is the first verified construction used here. A second proof of the high-degree branch has also passed both independent checks. Its separate triple-pairing, forest and capacity argument checks 135 support profiles and 34,049 legal layouts, with at most 24 simultaneous-cover pairs. That proof is not needed for the preceding closure.

Since the matching number on 13 vertices is at most six, the $\nu(G)\le5$ result and the low and high branches close the entire pure $\ell=15$ slice under these hypotheses. There is no claim for mixed cores or all $z=2$ cases.

\subsection{The pure $\ell=16$, $\nu=6$ result}
Separate arguments for low and high genuine degree at $\nu=6$ were independently checked twice. Together with Theorem~\ref{thm:pure16} they cover all full-support pure $\ell=16$ cores in the exact $z=2$ setting (a matching on thirteen vertices has size at most six). This paragraph records the audit outcome rather than reproducing the full proof.

In the low-degree branch ($\Delta\le6$), four genuine pairs are matched into distinct paired-triple colours, leaving 26 genuine edges for a balanced seven-colour residual. In the high-degree branch, at most five vertices lie on one or two triples. The audited construction assigns selected compatible pairs to occupied long colours, uses an integral capacity-two bucket assignment and realizes it with distinct edges. It leaves maximum degree at most seven with an acyclic degree-seven core, yielding seven-edge-colourability by the forest form of the critical-graph argument. Activating at least four long colours and balancing the residual then keeps the number of load-four classes at most five. A complete supplement would need the audited high-degree case splits, the literal realization details, and the final balance proof. The two matching-six constructions have separate evidence trails.

\subsection{The pure $\ell=18$ case}
For the same 15-point, two-outside setting, the full-support pure $\ell=18$ core has 24 genuine pairs. The verified construction covers all matching numbers. The pairing argument in Section~\ref{sec:paired-triples} gives nine paired-triple colours and six free colours. The proof assigns compatible genuine edges using a token Hall argument and checks six exceptional histogram repairs separately. If two selections use a shared bucket, deduplication preserves the promised distinct incidents, counting a common peer edge once. The residual is six-edge-colourable with at most 24 pairs, so the common load reduction below applies. Two independent audit routes checked the constructive argument and its finite component; these are not two separately authored producer proofs. This does not imply a mixed-core result.

\subsection{The full pure $\ell=14$ slice}
Choose a point $p$ of minimum triple incidence. If its incidence is at least three, the independently checked minimum-incidence branch covers 696,745 cores. Otherwise write $a\in\{1,2\}$ for its incidence. After deletion, if a point of residual incidence $b\in\{1,2\}$ exists, delete one such point next. The pairs $(a,b)=(2,2),(2,1),(1,2),(1,1)$ give base triple counts $10,11,11,12$ respectively. Two independent replays checked the three base catalogues (39,776 bases in all) and the marked extension and colouring certificates: 5,179,307 mark groups and 1,100,759 witnesses. These are tagged counts, not numbers of unlabelled geometries.

If there is no residual point of incidence one or two but an isolate remains, it and $p$ originally had incidence one on their common triple. The separate deletion branch checks 6,198 base rows and 31,466 tagged projections, including the case with three original incidence-one points on the shared triple. The generator's marked-point envelope is wider than the incidence predicate defining this target branch. If there is no isolate and all residual incidences are at least three, use the near-regular $a=1$ or regular $a=2$ branch with two distinct medium marks in the latter case. In that branch an unmarked base point of incidence zero cannot acquire more than one triple upon reinsertion of $p$.

The checked Hall lifts handle the single banned colour at the first reinsertion and at most two forced small colours. At the second reinsertion, the pair charge and dummies require every remaining small class; only medium classes with at most one triple can be promoted. The two-triple medium that can arise in the 12-triple branch is correctly ineligible. This union needs no restriction on the matching number. The lifts end within the caps of Proposition~\ref{prop:puregate}.

\subsection{The pure $\ell=17$ slice ($q=27$)}\label{sec:ell17}
All points of the 13-point core lie on a triple. Put $p(v)=12-2t(v)$, where $t(v)$ is the triple incidence at $v$. Thus $\sum p(v)=54$, and every genuine degree is even and at most ten. Section~\ref{sec:paired-triples} gives eight double classes, one singleton, and six free colours. Two double supports overlap in at most four points, by linearity.

For $\Delta(G)\le6$, let $h$ count vertices of degree six. If $h\le8$, a matching of size $\max(0,h-5)$ among those vertices, followed by one compatible pair for every unhit vertex, leaves maximum degree at most five. If $h=9$, remove the size-three class of an equitable seven-edge-colouring and assign those edges to distinct occupied classes. In both low-degree branches the overlap bound gives a matching of size at least four in the pair-to-double compatibility graph: in a deficient set of $j\ge5$ double supports, all but at most $j-5$ edges would meet each support. A degree-six vertex breaks this bound for $j=5,6$ by the pairwise overlap bound, and for $j=7,8$ because four double supports cannot all contain the same three points. Augmentation keeps every matched pair vertex and activates at least four occupied classes; the remaining graph is six-edge-colourable.

For higher degree, count the vertices of degrees ten, eight and six. The degree sum and the bound $\sum_{v\in W}2t(v)-51\le\binom{|W|}{2}$, valid for every $W$ by counting owned pairs, give a finite table of root profiles. The construction matches degree-reduction tokens to compatible occupied colours and realizes them by genuine pairs. The exceptional common-colour cases are covered separately, including two degree-ten vertices with one degree-six vertex: the shared slot may consume two disjoint pairs, in addition to seven exclusive pairs. The residual maximum degree is at most six and the degree-six core is a forest, so Vizing's adjacency lemma~\cite{vizing-adjacency} gives six-edge-colourability. The proof packet lists the root profiles, Hall checks and each exceptional placement; it is an analytic certificate, not a catalogue of designs.

In the low-degree branches, at least four pairs have been placed. In the high-degree branches, write $r\le9$ for the number already placed. The common load reduction below requires only $r\ge3$. If $r<3$, take a vertex $v$ of original genuine degree at least eight. Its genuine degree in the residual graph is at least $8-r\ge6$. At least $8-r$ paired-triple colours are still empty of pairs. The vertex $v$ lies on at most two triples, so at least two of these double supports omit $v$. The two supports meet in at most four points; not all residual neighbours of $v$ can lie in their intersection. Thus one residual pair incident with $v$ may be added to an empty double, where it conflicts with neither triple. Deleting a pair cannot harm the residual six-edge-colouring. Repeat, if necessary, until $r=3$ and apply the common load reduction.

\subsection{The pure $\ell=19$ slice ($q=21$)}\label{sec:ell19}
Fix a full-support pure core on 13 points and use the pairing in Section~\ref{sec:paired-triples}. There are nine double colours and one singleton colour, all occupied, and five free colours. Call the vertices of genuine degree at least six roots. An occupied colour is banned at a vertex if its support contains the vertex. At a vertex of degree $p$ at most $(12-p)/2$ occupied colours are banned. Different occupied supports overlap in at most four points. A \emph{hit} is a genuine edge assigned to an occupied colour, incident with a given root. Assign different such edges different colours except for the one explicit shared bucket below.

\paragraph{Lists at one root.} If a degree-$p$ root already has $a$ hits, the list of unused incident pairs in an unbanned colour has size at least $p-6-a$. The union of such lists at two different colours has size at least $p-4-a$, by the support overlap bound. If $p-a\ge5$, at most one unbanned list is empty. Thus a degree-six root with zero or one hit has at least six colours with nonempty lists before excluding used colours. If unhit, two nonempty lists in distinct colours suffice for two hits. A degree-eight root with $a\le1$ can reach four hits using any $4-a$ unused unbanned colours by Hall, and with $a=2$ it can use any two different unused nonempty lists to reach four. A degree-ten root with $a\le2$ can reach six hits from any $6-a$ unused unbanned colours. These bounds also permit smaller demands. A root--root edge has at least $10-3-3=4$ compatible occupied colours.

\paragraph{Profiles.} Let $x,y,z_6$ count the roots of degrees ten, eight and six, let $h=x+y+z_6$, and put $P=10x+8y+6z_6$. We have $P\le42$, $P\le21+\binom{h}{2}$, and $P\le\binom{13-h}{2}-57+12h$. The second bound counts at most one extra incidence per genuine edge inside the root set. For the third, the complement has triple degree sum $57-(12h-P)/2$ and each triple with $i$ points in it owns at least $2i-3$ internal pairs. The bound $P\le42$ forces $h\le7$. At $h=7$ all roots have degree six and induce $K_7$ by the second bound. They occupy 21 triple incidences but no triple can contain two roots, impossible with 19 triples. At $h=1,\ldots,6$ the bounds on $P$ are $21,22,24,27,31,36$, respectively. Substituting $P=10x+8y+6z_6$ gives the following covering table, without requiring each row to be realized:
\[
\begin{array}{c|rrrrrrr}
(x,y)&(0,0)&(0,1)&(0,2)&(0,3)&(1,0)&(1,1)&(2,0)\\\hline
\max z_6&6&3&1&0&2&1&0
\end{array}
\]
The desired hits reduce every root to degree at most five and all but at most two to degree at most four.

\paragraph{Only degree-six roots.} For one or two roots, give one hit to each unhit root in turn. For three, give a designated root two hits first, then give the other unhit roots one. For four roots, at least $24-21=3$ edges are induced. Any three of them form a path of length three, a star or a triangle. Give those edges different colours (all lists have size at least four). The path already suffices. For the star give a leaf its second hit, or for the triangle give the spare root one hit; the degree-six list bounds apply with three used colours. Five roots induce at least nine edges and hence a spanning five-cycle. Hall could fail on its five edges only if all their lists were the same four colours. Then each cycle edge would have complementary three-element endpoint forbidden sets with the same union of size six, forcing alternation of the two halves along an odd cycle. Thus each edge gets a distinct colour. Six roots induce $K_6$ because at least $36-21=15$ edges join them. Some edge has at least five compatible colours: if all six roots have three bans each, two banned sets must overlap among ten colours; otherwise use a root with fewer than three bans. Place that edge on a four-cycle. Colour the edge on the two spare roots first. The cycle edge lists after excluding that colour all have size at least three, and the special edge has at least four, so Hall applies. Four roots have two hits and two have one.

\paragraph{Degree eight but no degree ten.} For one degree-eight root and at most two medium roots (degree six), give the former four hits first, then give each unhit medium one. At most five used colours precede each medium request. For one degree-eight root and three mediums, the four roots induce at least $26-21=5$ edges and have a spanning four-cycle. Colour it distinctly. Give the top root two more hits using two unused nonempty lists: at least four of its unbanned colours remain, at most one has an empty list, and two lists have union at least two. All mediums already have two hits.

For two degree-eight roots, first give the sole medium, if any, one hit. Give one top root enough hits to reach four. Give the other enough to reach three: at most five colours are used, and at least eight are unbanned. If this second root already has two hits, at most one unbanned list is empty and there is still a choice for the last hit; otherwise apply the list bounds directly. Three degree-eight roots induce a triangle since $24-21=3$. Colour its edges distinctly. Give a designated root two further hits from at least five unused unbanned colours, at most one with empty list; two such lists have union at least two. Give each of the other two roots one further hit if needed, with at most six colours used, eight unbanned, and at most one empty unbanned list.

\paragraph{With degree ten.} With no other high root (degree at least eight), give one or zero mediums their required hit first, then bring the degree-ten root to five hits. If there are two mediums, then $P=22$ gives an induced edge. Colour it first. If it joins the two mediums, they are done; otherwise give the spare medium a hit if needed. Bring the degree-ten root to six hits: at most two colours are used and at least nine colours are unbanned.

For one degree-ten and one degree-eight root without a medium, give the top root five hits and then bring the second to three. The second has at least three unused unbanned colours and at most one hit from the top. With a medium as well, $P=24$ forces the root triangle. Colour the edge joining the degree-ten and degree-six roots first. Give the top root five further hits. If the degree-eight root bans two colours, ensure that one of those colours is used at the top: either the first edge already used one or some banned colour at the degree-eight root is unbanned at the top, which bans just one. The five-list Hall bound at the top with one hit holds for any five such colours. This leaves the degree-eight root at least three unused unbanned colours, including when it bans fewer than two. It has at most one prior hit, so give it enough to reach three.

When both roots have degree ten, reserve one colour omitting both. Its list at either root has at least three leaves after excluding the other root. Use it for two incident edges with distinct leaves, one edge at each root. Allocate four further colours omitting each root, not using the reserved colour and making the total eight allocations distinct. Hall holds since every allocation has at least eight eligible colours. Exclude the other root and the previously used leaf at each root. There are at least eight neighbours left. The assigned lists singly have size at least two, and the union of two has size at least four. Thus the four edges at each root can be chosen by Hall; none can repeat an edge of the other root. Each root gets five hits.

\paragraph{Finish.} If there were no roots, some vertex has degree four because the degree sum is 42. Give any edge through it a compatible occupied colour: the endpoints ban at most four and five colours, respectively. Thus at least one edge has been assigned in every case. The residual graph has at most 20 edges, maximum degree five and at most two vertices of degree five. If its maximum degree is at most four, Vizing's theorem gives five colours. Otherwise, a critical subgraph witnessing failure would, by the adjacency lemma, require every degree-five vertex in it to have at least two degree-five neighbours: apply the lemma to a lower-degree neighbour if there is one. These three distinct degree-five vertices cannot exist. Balance the five free classes to size at most four. Each occupied class contains at most two triples and one pair except the shared class, where there are at most two triples and two disjoint pairs. The common load reduction and Proposition~\ref{prop:puregate} now extend the core colouring. This written pure proof was checked independently and does not use the legacy list of reservations. It makes no claim for mixed cores.

\subsection{The pure $\ell=20$ slice ($q=18$)}\label{sec:ell20}
Fix a full-support pure 13-point core and apply the pairing in Section~\ref{sec:paired-triples}. The 20 triples occupy ten double colours; five colours remain free. Any two distinct double supports intersect in at most four points, by linearity. For a core point $v$ of triple degree $t(v)$, write $p(v)=12-2t(v)$ for its genuine degree. It is even and at most ten, and $v$ belongs to at most $t(v)$ double supports.

Call a point of genuine degree at least six a \emph{root}. If there are $h$ roots and their degrees sum to $P$, then $6h\le P\le36$ and $P\le 18+\binom h2$: a genuine edge contributes at most once to $P$, except that an edge between two roots contributes twice. Thus $h\le4$. For $h=4$ all roots have degree six; for $h=3$ their degrees are $(6,6,6)$ or $(8,6,6)$. Two roots cannot both have degree ten.

A \emph{hit} is a genuine edge incident with a root that is assigned to an occupied colour. We use at most one genuine edge per occupied colour and never reuse an edge. A colour is unbanned at $v$ if its support omits $v$. Its list at $v$ consists of genuine neighbours outside that support. If $v$ already has $a$ hits, discard the corresponding neighbours from every list. A list then has size at least $p(v)-6-a$ and the union of any two unbanned lists has size at least $p(v)-4-a$. The latter bound follows from the intersection bound on their supports.

An unhit root of degree six has at least six eligible colours among the occupied colours: at least seven are unbanned, and at most one unbanned support can contain all six neighbours. Whenever two eligible unused colours remain, their lists have a union of size at least two, so Hall gives two different edges. If the root already has exactly one hit and needs a second, at most one unbanned support can contain all five remaining neighbours. At least six colours are again eligible before excluding used colours.

\paragraph{At most two roots.} Work in decreasing degree order and give each root enough hits to reach $p(v)-5$. At a first root of degree ten, take any five of its at least nine unbanned colours. Every list has size at least four and any two have union at least six, so Hall gives five edges. At a first root of degree eight, take any three unbanned colours; the corresponding bounds of two and four suffice. A first root of degree six needs just one hit, using the degree-six rule. A second root of degree eight has at least eight unbanned colours, of which at most five are used. It has at most one hit already, because earlier edges all touch the first root and the one edge joining the roots is unique if it exists. For $a\in\{0,1\}$ prior hits, choose $3-a$ unused unbanned colours; the single-list bound $2-a\ge1$ and two-list bound $4-a\ge3-a$ give Hall. A second root of degree six only needs one hit, and if unhit has at least six eligible colours against at most five used.

\paragraph{Three or four roots.} For degrees $(8,6,6)$, give the degree-eight root four hits first. Any four unbanned colours suffice by the bounds of two and four. Then bring each degree-six root to one hit. If there are three degree-six roots, give one two hits first, then bring each other root to one hit. If there are four degree-six roots, bring two roots to two hits first and the other two to one. The second two-hit root has at most two colours already used when it starts; use the appropriate degree-six rule according as it has zero hits or one. In all these profiles any degree-six root needing its first and only hit faces at most five colours already used. The lists exclude its previous hits, which are the only previously assigned edges that could otherwise be repeated.

\paragraph{Finish.} The residual genuine graph has maximum degree at most five and at most two vertices of degree five. For $h\ge3$, all but at most two roots have residual degree at most four; every nonroot already had degree at most four. If the maximum is at most four, Vizing's theorem gives five colours. A failure to use five colours would otherwise give an edge-chromatic critical subgraph of maximum degree five. Every degree-five vertex of that subgraph has at least two degree-five neighbours: apply Vizing's adjacency lemma to a lower-degree neighbour if one exists; if not, all its neighbours have degree five. This contradicts the bound of two degree-five vertices in the residual graph. Balance the five free classes by the alternating-path swaps of Section~\ref{sec:pure-load}. With at most 18 genuine edges each has at most four lines. Each occupied double has at most three lines, so only the five free colours can be special (a class of four lines). Proposition~\ref{prop:puregate} now gives the two-exterior-point extension. This proof is for pure cores only and does not use the historical reservation table.

\paragraph{Completion of the proof of Theorem~\ref{thm:front}.} The direct, 11-triple, 12-triple and 13-triple arguments cover the cases up to 13 in the stated range; the verified constructions and pure transfer above cover 14 through 20. Section~\ref{sec:pure21plus} gives a direct pure proof for 21 through 26; the separate mixed structural band also applies from 22 through 26. The computational and restricted-lift proof packets are part of the verification record. Where this text gives a synopsis, the exact input, executable and receipt must accompany the public release.

\section{Coverage and verification by triple count}\label{sec:matrix}
Table~\ref{tab:coverage} distinguishes the construction or certificate from the two independent checks recorded for each slice. An independent proof audit is not an independent production run. A literal check proves that a supplied colouring is valid, not that the catalogue is exhaustive. Where the check uses a finite input, the last column states what to regenerate or compare. The table indexes evidence at the scope shown; some inputs and detailed receipts are not part of the inherited public archive. A hash in Section~\ref{sec:evidence} identifies an artifact but does not make it available.

\begingroup\small
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.10}
\begin{longtable}{@{}r >{\raggedright\arraybackslash}p{.225\linewidth} >{\raggedright\arraybackslash}p{.185\linewidth} >{\raggedright\arraybackslash}p{.185\linewidth} >{\raggedright\arraybackslash}p{.30\linewidth}@{}}
\caption{Verification map for the 22 pure full-support slices.}\label{tab:coverage}\\
\hline
$\ell$ & Construction / certificate & Check A & Check B & Review or replay route \\ \hline\endfirsthead
\multicolumn{5}{@{}l}{\small Table~\ref{tab:coverage} (continued)}\\
\hline
$\ell$ & Construction / certificate & Check A & Check B & Review or replay route \\ \hline\endhead
\hline\endfoot
5 & Three midpoint templates & Incidence-excess split & Separate literal template check & Rebuild all 105 pair owners \\
6 & 37 midpoint witnesses & Levi generation & Dual orbit expansion & Match orbit sizes; check witnesses \\
7 & 380 midpoint witnesses & Levi generation & Dual orbit expansion & Match orbit keys/sizes; literal check \\
8 & 4,249 witnesses & Levi generation & Dual orbit expansion & Check 4,242 midpoint and \mbox{7 direct} \\
9 & 43,700 full witnesses & Exact Levi set check & Prefix and manifest replay & Regenerate 462 prefixes; check lines \\
10 & 368,595 full witnesses & Point-first Levi & Triple-first Levi & Compare both catalogues and witnesses \\
11 & Tagged and direct witnesses; paired construction & Canonical full-Levi match & Tutte--Berge and Fano replay & Compare 62 canonical matching-four classes; check the fixed-colouring profile \\
12 & Written perfect branch; finite deficient branches & Exact proof check & Petal, Fano and barrier replay & Check Proposition~\ref{prop:puregate} and tagged witnesses \\
13 & Six double classes and singleton & Full proof audit & Full proof audit & Check 28 relaxed rows and the seven-load profile \\
14 & Min-incidence and deletion branches & Marked catalogue replay & Independent marked replay & Compare base, mark and witness pins \\
15 & Tutte profiles and matching-six proofs & Structural and literal checks & Independent coverage checks & Rebuild certificates for the stated branches \\
16 & Tutte profiles and two degree branches & Structural and literal checks & Independent coverage checks & Check $s=2$--5 packets and the degree cases \\
17 & Analytic note, Section~\ref{sec:ell17} & Original-proof audit & Constructive reconstruction & Check Hall profiles and corrected $r$ bound \\
18 & Producer proof and manifest & Producer manifest regenerated & Two historical audit memos not recovered & Check six repairs; distinguish replay from memo custody \\
19 & Direct written proof & Independent profile check & Written proof audit & Check root lists, shared bucket and degree-five residual \\
20 & Direct written proof & Independent root-list reconstruction & Separate pairing proof audit & Check root lists and degree-five residual \\
21 & Direct proof, Section~\ref{sec:pure21plus} & Written case proof & Pairing / lift check & Proof review \\
22 & Direct proof, Section~\ref{sec:pure21plus} & Written case proof & Pairing / lift check & Proof review \\
23 & Direct proof, Section~\ref{sec:pure21plus} & Written case proof & Pairing / lift check & Proof review \\
24 & Direct proof, Section~\ref{sec:pure21plus} & Written bound and lift & Pairing / lift check & Check at most six genuine pairs \\
25 & Direct proof, Section~\ref{sec:pure21plus} & Written bound and lift & Pairing / lift check & Check at most six genuine pairs \\
26 & Direct proof, Section~\ref{sec:pure21plus} & Written bound and lift & Pairing / lift check & Check at most six genuine pairs \\
\end{longtable}\endgroup

\section{A structural band for two outside points}
\begin{theorem}\label{thm:band}
Every 15-point finite linear space with exactly $z=2$ points on no long line and with $\ell\ge22$ is 15-colourable. No upper bound on the total number of lines is needed for this statement.
\end{theorem}
This section gives a proof synopsis. The full $q=9$ and $q=12$ arguments at $\ell=22$, and the separate $\ell=23,q=9$ reservation checks and cut tables, are identified in Section~\ref{sec:evidence}. The proof uses the long-block colouring, genuine-pair colouring, and a separate two-point extension. The pair budget in the 13-point core is
\[
q=78-3\ell-\sum_{L\in\mathcal L}\left(\binom{|L|}{2}-3\right).
\]
For $\ell=22$ the slack is 12. A quadruple costs three extra pairs, a quintuple seven and a six-point line twelve, so the possible total excesses are $0,3,6,7,9,10,12$. Subtracting from 12 gives the $q$ values $0,2,3,5,6,9,12$. The branches $q\le5$, $q=6$ and $q=9$ require different checks. Distinct list assignments handle $q\le5$; at $q=6$, the identical-list obstruction is repaired by using a long-free colour; at $q=9$, there is one quadruple and at most one exceptional genuine edge must be coloured first. At $q=12$, every long line is a triple. For $\ell=23$, the all-triples $q=9$ case instead uses even genuine-pair degrees and a separate reservation argument. The higher bands are covered by the smaller-pair argument.

\paragraph{The $\ell=22,q=12$ case.} Write $p(v)$ for the genuine-pair degree and $b(v)$ for the number of triples containing $v$. Then $p(v)=12-2b(v)$ is even and $p(v)\le8$: removing $v$ leaves at least $p(v)/2$ edges to account for the odd neighbours, so $12-p(v)\ge p(v)/2$. In every nonempty edge subgraph there is a residual edge of degree-sum at most nine. Every residual subgraph has total degree at most $2\cdot12=24$. If the desired edge is absent and $\delta$ is its smallest positive degree, $\delta=1$ forces a neighbour of degree at least nine, above the original degree bound of eight. At $\delta=2$ the two neighbours have degree at least eight and together meet at least 15 edges. At $\delta=3$ the vertex and its three neighbours have total degree at least $3+3\cdot7=24$, so all other vertices have degree zero. Inside those four vertices a neighbour cannot have degree seven. At $\delta=4,5$ the vertex and its neighbours have total degree at least $\delta(11-\delta)>24$; at $\delta\ge6$ at least seven vertices have degree at least six. Reverse the resulting edge peeling. At an edge of residual degree-sum $d\le9$, the long-block-free list has size at least $3+\lceil d/2\rceil>d-2$, so the previously coloured adjacent edges cannot exhaust it.

The checked outside-extension argument then reserves a single colour globally. If a colour contains at least three pairs, one reserves an appropriate heavy colour, taking a full-cover colour first if one exists. Otherwise, six doubled pair colours are the only obstruction to the desired reserve policy. If no pair can move to a pair-unused colour, the audit forces the genuine-pair graph on its active vertices to consist of three 4-cycles. Moving one long block to an initially long-free colour permits a single pair recolouring and reduces the number of doubles. With a double reserved, at the cut of size 11 at most four remaining colours can be deficient, leaving capacity at least 24. The remaining cuts and the smaller-pair branches are in the independently checked companion proofs. This section is a proof synopsis, not a standalone replacement for those cut tables; those exact notes are part of the deposit's evidence gate.

\section{Further fixed-colouring tests and mixed obstructions}\label{sec:hybrid-lifts}
\begin{proposition}[Five quadruples with four specials]\label{prop:fivequads}
On a full-support 13-point core with pairs, triples and at most five quadruples, a fixed proper colouring from a 15-colour palette extends unchanged if each class has at most four lines, at most two long lines, and at most four classes have four lines.
\end{proposition}
\begin{proof}[Proof synopsis with a finite cut certificate]
Reserve a largest-support special class, or any colour if there is none. Set $s=10,11,12$ according as its special support is at most ten, eleven, or twelve; use ten in the absence of specials. Nonreserved classes have at most three specials of support at most $s$, and at most $5-(s-10)$ quadruples, since the reserve uses at least $s-10$. Each point misses at least three unreserved colours. This proves the cuts through size three. If the size-four cut fails, writing $a,b,c$ for the 14 colour counts with zero, one, or at least two misses gives $b+2c\le7$ and $b+4c\ge12$, hence $a\ge10$. At most three full colours can be special, and each of the others owns one of the six distinct pairs, a contradiction.

For a set of size $k=5,\ldots,13$, enumerate the intersection sizes with the at most four disjoint lines in a colour. A tuple with total intersection $u\le k$ has deficit $\max(0,2-k+u)$ and pair charge $\sum_i\binom{u_i}{2}$. Convolve the 14 colour tables, keeping the minimum charge for each number of quadruples, specials and deficit. For total deficit at least $29-2k$, with the stated bounds on specials, support and quadruples, the minima in order are $16,23,32,38,45,47$ and no states for the last three sizes. Every finite minimum exceeds $\binom{k}{2}$, which bounds the pair charge by unique pair ownership. The all-cuts test of Proposition~\ref{prop:reserve-general} applies. A second external proof uses balanced pair-charge bounds and explicit quadruple accounting for large cuts instead of the full convolution.
\end{proof}
The proposition is conditional on the given core colouring; its two independent proofs do not add whole-profile audit credit. The structural proof and finite replay are in the archive pinned by:
\sh{fbbdc6165bb14b6068d8a8ceb774ef5a571559fedefe5994aab3bf2abf3d54ae}

\subsection{Two obstructions to overextending the construction}
Setting $M$ equal to the number of core genuine pairs, the high max-four $M=33$ rows have $(\ell,Q)=(13,2),(14,1)$ and the $M=36$ row has $(13,1)$, where $Q$ counts quadruples. The separate pairing argument gives at most eight occupied long colours for these three rows. It does not supply all the required compatible genuine pairs or verify all capped core colourings. The three-quadruple lift applies as soon as a compatible capped colouring with at most ten specials is established, or when its eleven-special obstruction is avoided. At the cutoff, internally reviewed producer dossiers cover both $M=33$ rows and the $M=36$ row. They do not have a separate external acceptance for those whole rows.

Seven colours on the long lines, with at most two long lines per colour, need not be possible. Take the twelve triples of the affine plane of order three on nine points and a quadruple on the four remaining core points. Among the triples, disjointness consists of four components $K_3$, the four parallel classes. The quadruple is adjacent to every triple. Deleting that vertex leaves matching number four, so the enlarged graph has matching number exactly five. Thus thirteen long lines require at least eight colours under the two-lines-per-colour cap. This is an obstruction to a seven-colour pairing strategy, not to colourability; a separate eight-colour construction handles this affine configuration.

A second obstruction concerns arbitrary deletion followed by unchanged restoration. In the Fano plane, remove points 1 and 2 from the triples $123,145,167,246,257,347,356$. Keep residual lines of size at least two. On the five retained points the disjoint residual pairs $45$ and $67$ can have the same colour and all four other residual lines can have distinct colours. Both pairs must then extend through point 1, so this valid five-colouring cannot be restored unchanged. This does not contradict Proposition~\ref{prop:reserve-general}, whose added points lie off every long line.

\section{Long-line thresholds and their proof dependencies}\label{sec:longline}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.53cm,y=0.85cm,font=\small]
\draw[anchorA,line width=1.5pt] (0,2)--(5,2);
\draw[anchorB,line width=1.5pt] (0,1)--(4,1);
\foreach \x in {0,...,5} {\fill[anchorA] (\x,2) circle (1.9pt);}
\foreach \x in {0,...,4} {\fill[anchorB] (\x,1) circle (1.9pt);}
\foreach \x in {0,...,3} {\fill[gray] (\x,0) circle (1.9pt);}
\node[anchorA,left] at (0,2) {$A$};\node[anchorB,left] at (0,1) {$B$};\node[left] at (0,0) {$W$};
\node at (2.2,-0.53) {disjoint anchors};
\begin{scope}[xshift=8cm]
\draw[anchorA,line width=1.5pt] (0,2)--(5,2);
\draw[anchorB,line width=1.5pt] (0,2)--(4,1);
\foreach \x in {1,...,5} {\fill[anchorA] (\x,2) circle (1.9pt);}
\foreach \x in {1,...,4} {\fill[anchorB] (\x,{2-\x/4}) circle (1.9pt);}
\foreach \x in {0,...,4} {\fill[gray] (\x,0) circle (1.9pt);}
\fill (0,2) circle (2.3pt) node[above left] {$x$};
\node[anchorA,right] at (5,2) {$A$};\node[anchorB,right] at (4,1) {$B$};\node[left] at (0,0) {$W$};
\node at (2.2,-0.53) {intersecting anchors};
\end{scope}
\end{tikzpicture}
\caption{A sextet $A$, a quintet $B$, and their exterior $W$. The two configurations leave four and five exterior points, respectively. Only the anchored lines are shown.}\label{fig:65-anchors}
\end{figure}
Write $L$ for a chosen line, $W$ for its complement, and $k=|W|$. The results in this section use a fresh precolouring; they do not assert that an arbitrary precolouring of the induced space on $W$ extends unchanged. The point is the explicit precolouring and repair, and its separate verification, rather than a claim to have introduced the local list theorem.

\begin{theorem}[Long-line sufficient conditions]\label{thm:arbitrary-long}
A finite linear space on $n$ points has a proper line-colouring with $n$ colours in each of the following cases:
\begin{enumerate}
\item $n\ge13$ and there is a line of size at least $n-5$;
\item $n\ge13$ and there is a line of size at least $n-6$;
\item $n\ge14$ and there is a line of size at least $n-7$;
\item $n\ge15$ and there is a line of size at least $n-8$.
\end{enumerate}
The first two statements give separately checked constructions for their respective exterior sizes. The five-exterior derivation is written here; the broader threshold uses additional cases and checked companions.
\end{theorem}

\paragraph{The residual list problem.} Colour $L$, and precolour all other lines containing at least two points of $W$. A line meeting $L$ away from itself meets it in at most one point, and any line meeting $W$ in just one point is a residual pair with one endpoint on $L$ and one in $W$. The residual pairs therefore form a bipartite graph on $(L,W)$. Give each residual edge the colours not used by a precoloured line at either endpoint. If the available list on every edge has size at least the larger of the two residual degrees, the local list-edge-colouring theorem of Borodin, Kostochka, and Woodall~\cite{bkw} completes the partial colouring. What must be checked for each exterior size is that the precolouring and any reuse of colours are proper and leave these endpoint bounds.

\subsection{The five-exterior construction}
Colour $L$ with $0$. For a residual pair $vw$ with $v\in L$ and $w\in W$, write $r_v$ for the number of precoloured lines at $v$ other than $L$, and $a_w,b_w$ for the numbers of precoloured lines at $w$ that meet $L$ or are contained in $W$, respectively. Then
\[
 d(w)=|L|-a_w,\qquad d(v)\le k-2r_v,\qquad a_w+b_w\le k-1.
\]
The precoloured lines at $v$ avoid $w$ and use disjoint groups of at least two exterior points, so $r_v\le\lfloor(k-1)/2\rfloor$. Let $\epsilon_w$ be the indicator that a pure $W$-line through $w$ has colour $0$, and let $\eta_{vw}$ count common nonzero precolours at $v,w$. The list size is at least $n-1-r_v-a_w-b_w+\epsilon_w+\eta_{vw}$. It covers $d(v)$ because it is at least $|L|-r_v\ge k-2r_v$. It covers $d(w)$ if
\[
 r_v+b_w-\epsilon_w-\eta_{vw}\le k-1.
\]
Use distinct nonzero colours on the precoloured lines except for the following repairs. There are at most $\binom{k}{2}\le10$ such lines, within the palette. A vertex with $b_w=k-1$ has no crossing precolour and all its exterior pairs are pure lines.

For $k\le4$, if no precoloured line meets $L$ there is no deficit. Otherwise $r_v\le1$, and any crossing precolour avoids all vertices with $b_w=k-1$, leaving at most $k-2\le2$ such vertices. If two, colour their pure pair with $0$; if one and a deficit exists, use an incident pure pair. This adds the required unit at every deficient endpoint.

For $k=5$, call $v$ with $r_v=2$ dedicated to $w$ if $vw$ is genuine. Its precoloured lines are two pairs of $W\setminus\{w\}$ anchored at $v$. There are three cases.
\begin{enumerate}
\item A vertex $w$ with $b_w=4$ has a dedicated $v$. Then there is no other vertex with $b=4$ and no host dedicated to another vertex: each such host would cover $w$. At most three hosts are dedicated to $w$, because each uses a different partition of the four other points into pairs. Use colour $0$ on one pure pair at $w$. Give each dedicated host a distinct one of the other three pure pairs $wt$; reuse its colour on the precoloured line at that host avoiding $t$. These lines are disjoint from the pure pairs with which they share a colour. Every affected edge with $r_v=2$ gains both an $\epsilon$ and an $\eta$ unit, and $r_v=1$ needs only the $\epsilon$ unit.
\item The first case does not hold and a vertex with $b=3$ has a dedicated host. There cannot be a vertex with $b=4$, since it would be covered by that host. At most two vertices with $b=3$ can have dedicated hosts, since every such vertex would lie on the crossing precolour of each of the other dedicated hosts and has $a\le1$. If two, their pair is pure: each has just the crossing precolour from the other's host, and its other three lines on $W$ must be pairs. Give their pair colour $0$. For one deficient vertex use an incident pure pair, which exists since it has three pure lines within a budget of four other points.
\item Otherwise only $b=4$ with $r_v=1$ can fail. If there is a crossing precolour, it avoids all $b=4$ vertices, so there are at most three. Cover them by a matching of their pure pairs: use their pair when there are two, and when there are three pair two and pair the third to another exterior vertex. For one vertex use any incident pair. Give the matching colour $0$.
\end{enumerate}
Thus the endpoint inequalities hold, and BKW completes the first case of Theorem~\ref{thm:arbitrary-long}. If $k=0$, use colour $0$ on the sole line.

\paragraph{Proof audits.} For $k\le5$, an independent check regenerated the clique decompositions on the labelled exterior set and the partitions of crossing blocks at unnamed hosts. At $n=13$ the checked totals for $k=1,2,3,4,5$ were respectively $1,2,10,191,23886$. The $k=5$ cases split into $305$, $2720$, and $20861$. Each check tested actual precolour conflicts and both endpoint list bounds. For $k=6$, an independent implementation checked all 32,511,424 labelled-exterior configurations, of which 22,904,808 fit at order 13. It checked the lists and palette at the least admissible order $\max(13,6+\#\text{used hosts})$. Padding adds a residual neighbour at each exterior vertex and an available colour, preserving the bound there. When two repairs in the two-special case use the same long line, that line and both disjoint pure pairs form one colour class, not two. For $k=7$, the singleton finite step was independently regenerated with a used-group mask calculation: the five cases have respectively $9048,436,2740,120,6$ configurations, totalling $12350$. The separate structural checks cover the multiple-special and empty cases. If several repairs use the same long line, all the disjoint pure pairs in question share its colour. These finite checks concern labelled exterior configurations or synthetic factor configurations, not global isomorphism-class censuses. The complete construction and finite-check specifications are separate proof records; the paragraph here gives the audit scope of the six- and seven-exterior cases, not a standalone derivation of their repair rules.

The independent five-exterior checker, six-exterior check/receipt and seven-exterior hinge check/receipt are pinned in this order:
\sh{773fc96ec5f60958a626d98d70aeed9b5d0d716ddda05f6d093d22dcd115aa61}
\sh{9e2cf45f62327255f9220e1075c6b3cd319c430d8df2b1acd01f3ce07668ff7c}
\sh{f2df7ee1db3a3a79a08488a21f9792cc15a01a082098a0c2b8949101632eaa47}
\sh{3f2e2d3cf36661eba23021276ac302119ab0308f9606eca3b3bcc0b1baa20258}
\sh{dded99a1112fb3255337de679d8f2e1eb0c6a2612c2cfcbbc54afbcf9d0c46d8}

\paragraph{Relation to the preprints.} Varadarajan's general bound~\cite[Theorem~3.1]{varadarajan-v2}, already in the first preprint~\cite[Theorem~8.5]{varadarajan-v1}, gives colourability when $|L|\ge 2k-2$ and EFL holds on $k$ points. It subsumes the numerical five-exterior threshold and the six-exterior threshold from order 16 onward. The latter numerical threshold at orders 13 and 14 is within the preprint's unrestricted computational claims, and at order 15 it follows from its Theorem~4.1. For seven exterior points, those same sources cover order 14 by a computational claim, order 15 by Theorem~4.1, and $n\ge19$ by the general bound. Thus the explicit comparison window is $n=16,17,18$ with exactly seven points off a longest line; its separate local-hypothesis theorems can already cover subfamilies there. We make no literature-priority claim for that window. Varadarajan's Theorems~3.6--3.8 already use the same local BKW theorem. The distinct feature here is the chosen precolouring and repair, not the use of that theorem.

\subsection{Eight points outside a long line}\label{sec:k8}
For $n\ge16$, the fourth case of Theorem~\ref{thm:arbitrary-long} combines the separately checked $k\le7$ route with the following $k=8$ case split. Here $A\subset W$ consists of the points on seven pure $W$-lines, and $U=W\setminus A$. Every pair in $W$ incident with $A$ is a genuine pure pair, and no precoloured line through a point of $L$ meets $A$. A host with index $r$ anchors $r$ precoloured crossing lines, each consuming a disjoint group of at least two points of $U$.

The $|A|=0,1$ branches come from the sparse-left palette proof, including the palette argument and finite reservation schedules. In the $|A|=1$ branch an independent replay of the source produced 757,430 positive abstract schedule controls across seven families of cases. The $|A|=3,4$ branches come from the finite-repair and factorization proof, using the finite and Hall repairs for $|A|=3$ and bipartite factorization for $|A|=4$. If $|A|\ge5$, there are at most three points of $U$, so no host anchors two such groups; the proof uses a pure zero matching when a crossing long line is present and the single-group palette bound.

\paragraph{The independent two-point bridge.} If $|A|=2$, then $|U|=6$ and any three-group host covers all of $U$. No genuine residual edge from such a host ends in $U$. The points of $U$ needing colour zero in the audited list repair are those with six pure $W$-lines and a genuine residual edge to a two-group host. Each has at least three genuine pure-pair neighbours in $U$. If the pure-pair graph on $U$ has two disjoint edges, their matching leaves only two vertices uncovered. Otherwise its edges pairwise intersect, lie in a star or a triangle, and at most one vertex has degree at least three. A matching of at most two edges can therefore be chosen leaving at most two required vertices uncovered. Choose two distinct uncovered vertices including the required ones and join them separately to the two points of $A$ in the zero matching.

With those two endpoints fixed, the finite repair assigns a shared nonzero class to one group of each active two-group host and to two groups of each three-group host. Each such class includes one pure pair from each point of $A$. The independent program enumerates 53 admissible label permutations and verifies solvability of all 416,034 abstract host families. These are schedule controls, not counts of spaces. The initial shared and larger exclusive classes consume enough distinct $W$-pairs to use at most 14 nonzero colours. Remaining pair projections have conflict degree at most 14, so 15 nonzero colours suffice. Since $|L|\ge8$, the audited zero and share inequalities then give the endpoint list bounds and BKW completes the residual colouring.

\paragraph{Scope and attribution.} This is an audit synopsis, not a standalone derivation of every reservation case. The independent bridge closes the mathematical union without relying on the producer's separate $|A|=2$, $n\ge16$ original, which this audit did not authenticate. The distinct $n=15$ boundary from the finite-repair and factorization proof is limited to its $|A|=2$, $s\ge3$ branch. If its pure matching on $U$ is perfect, one edge may be dropped and its two endpoints paired separately with the two points of $A$; the required zeros are kept and the distinct-endpoint schedule applies without an additional matching schedule. That earlier boundary alone does not give a general theorem at $n=15$.

For exactly eight exterior points, Varadarajan's general bound $|L|\ge2k-2$ gives $|L|\ge14$, hence $n\ge22$. For the construction at $n\ge16$, the comparison window against that particular bound is $16\le n\le21$ with eight points off a longest line. Other local hypotheses in the preprint can cover subfamilies. The earlier cases $k\le7$ here use the separate checked route above, with the specific prior-art cutoffs already stated. There is no priority claim. The audit, independent bridge program and reproducible receipt are pinned by
\sh{c00b3581d263949a90e855a39830263ad5edc1fc09a8408dc8d86b4396348fd8}
\sh{1d0a1524699f66cadc6588fd473647d5bbe3428359aae35d532daa732ccfa37b}
\sh{f4e6cc3f0f5aa7973d31d2ab49adb5535954cd93132fc76ff99cb65ce0e56ccc}

\paragraph{Order 15 and a line of size seven.} The $n\ge16$ argument above does not by itself lower the palette to 15. For $n=15$ with exactly eight exterior points, the separate corrected $A=\varnothing$ proof (the empty-side case) and $A\ne\varnothing$ proof (the nonempty-side case) exhaust the cases. The former audits the palette repairs, shared-factor merges, and strict-surplus and tight-component cases, using the high-reference matching and tight-residual tools of Borodin, Kostochka and Woodall~\cite[Corollary~1.1, proof of Theorem~3, and Theorem~5]{bkw}. The latter includes the zero-matching extension that preserves required shared pairs and the strengthened one-point schedules. The external audit checked the inner artifact hashes and freshly replayed 757,430 strengthened one-point controls. Its separate compact checker also reproduced 942 normalized triples of perfect matchings on eight points, all 60 labelled disjoint pairs of $K_6$ factors and the associated merge checks, and the numerical high-reference inequalities. These are proof controls, not enumerated spaces. Together with the separately checked $k\le7$ cases, this gives every order-15 space with a line of size at least seven.

Varadarajan v2, Theorem~4.1~\cite{varadarajan-v2}, already proves ordinary order-15 colourability when the maximum line size is at least eight. The separate order-15 construction here handles line size seven; we make no priority claim. This theorem neither settles order 15 without the line-size hypothesis nor independently audits the separate set of 190 high-sparse candidates. The corrected $A=\varnothing$ and $A\ne\varnothing$ artifacts, the independent checker, and its receipt are pinned in that order by
\sh{c483c8e18fbdd6ac8eee1b38338ece932f8efa101e545bc680b45398615a6acf}
\sh{3a4af8054c9a0433a70f55bcb5c4f1549475c3e65a378692f2e50a81ef7bd2fa}
\sh{a853ca761779d538afd43248b924ac6ebf23bbbf47f6777712879e93a62447c6}
\sh{ae00a65b1c1dd90ed59719435e01d909d71961b542651f3a7a50f36f9027e1fa}

\section{Audited mixed slices and the order-15 register}\label{sec:order15register}
Let $a_k$ count long lines of size $k$ for $3\le k\le15$, and let $m$ count all lines. The register keys a candidate cell by $(m,z,(a_k))$, where $m=105-\sum_k(\binom{k}{2}-1)a_k$. For $z=2$, write $M_{\rm core}$ for the number of genuine pairs within the 13-point core. The full space has $M_{\rm core}+27$ genuine pairs and $m=M_{\rm core}+\ell+27$ total lines, where $\ell=\sum_k a_k$. It applies necessary support, incidence and pair-ownership bounds. For instance, after choosing a long line of size $k$, each other long line of size $t$ uses at least $t-1$ exterior points; those exterior pairs are disjoint, so the sum of their $\binom{t-1}{2}$ is at most $\binom{15-z-k}{2}$. A retained cell need not be realizable. One independent acceptance is recorded separately from two, and both are separate from prior mathematical coverage. In particular, the high-$m$ reduction of~\cite{kps} transfers its reduced theorem to all $m\ge84$; its low-$m$ result does not transfer in the same direction.

\paragraph{Mixed $z=2$ strata.} Two scoped checks cover the mixed strata with at most seven long lines or a line of length at least seven, the eight-long-line stratum, and the remaining maximum-six strata. The evidence index also contains the full independent structural reviews for the two $M=33$ keys (eleven triples and two quadruples, or thirteen triples and one quadruple) and the one $M=36$ key (twelve triples and one quadruple). Here $M$ is the number of genuine pairs of the 13-point core. In all three keys the construction uses eight occupied long colours, with a separate affine case when the triple pairing needs it. Compatible genuine edges are assigned to occupied colours (at least five in $M=33$ and at least eight in $M=36$). The residual genuine-pair graph then has at most 28 edges, maximum degree at most seven, and an acyclic induced subgraph on degree-seven vertices. A hypothetical $7$-critical subgraph would force a cycle on those vertices by the adjacency lemma. The residual therefore balances across seven free colours with at most four lines per colour. The two-long cap and the bound of ten four-line classes permit the audited fixed-colouring lift. The finite shape and bank checks in this route are not counts of unmarked cores. These three structural keys each have one project-external acceptance, separate from the middle campaign. The per-key audit index is pinned by
\sh{6ec4ac1e4130ac02a93b1af488b5110343cf1e22080fa8121a816761b1ee19b1}

\begin{theorem}[Middle maximum-four family]\label{thm:max-four-mid}
Every 15-point finite linear space having exactly two points on no long line, maximum line size exactly four, and between nine and twelve long lines admits a proper 15-colouring.
\end{theorem}
The indicated spaces have full long support on 13 points. For $\ell\in\{9,10,11,12\}$ the $Q$ quadruples range from $1$ to $\ell$ and the other long lines are triples, giving exactly 42 disjoint profile keys. The corrected evidence index covers each key once: 38 independently regenerated censuses with literal colour checks and 162,749,853 unmarked core classes in total, plus four proof-only keys at $\ell=12$, $Q=1,2,3,4$. The four are justified by separate structural proofs and have no assigned census count. The difference of 81 from the producer total of 162,749,772 is exactly the census contribution from eight keys that previously had only analytic evidence in the producer ledger.

The final key has seven triples and five quadruples, $M_{\rm core}=27$ and $m=66$. The independent audit regenerated all 16 official residues, matched the raw catalogue seals, and verified all 13,601,462 literal full-space colourings. The exact byte-key union has the same number of distinct rows; a separate unpartitioned job is not asserted. The index consolidates one external acceptance per exact key, not two; repackaging an earlier receipt is not another audit. The corrected index and final-key receipt are pinned by
\sh{86cbb02ed3da87058205c6b1d34dc45f6f4d4c6d140c319b7fdf4c56ce71d7e8}
\sh{531c9fd63bdbb20bc05b07219b6e85a34d8e4e14138257cd7028682f60042459}

The maximum-five middle campaign contains 62 externally accepted keys, with all 42,493,475 rooted literal witnesses checked. The latest key, $(a_3,a_4,a_5)=(8,2,1)$, adds 12,459,720 rooted witnesses from 26 disjoint shards. The first 13 keys also have 766 independently checked \emph{unrooted} classes; the other 49 have no checked unrooted count in this audit. A separate direct-flow audit verifies another 30 exact keys, with no overlap: 13 have constructive implications for every realization of the profile, and 17 are impossible. The latter include three earlier theorem-only rows, strengthened by exact rational contradictions. The constructive profile statements do not assert realizability or give counts. The last seven keys have a separate constructive proof audit. This completes the 99-key middle envelope: 62 literal, 20 constructive, and 17 impossible.

\begin{theorem}[Middle maximum-five family]\label{thm:max-five-mid}
Every 15-point finite linear space having exactly two points on no long line, maximum line size exactly five, and between nine and twelve long lines admits a proper 15-colouring.
\end{theorem}
Every such space has full long support on its 13-point core and passes the necessary profile filters above. The exact envelope therefore bounds its possible profile by one of the 99 ledger keys. For 62 keys the rooted coverage is supplied by the campaign enumeration and the external checker verifies the literal witnesses; the 17 impossible keys are excluded by exact rational certificates. Thirteen of the remaining keys use the direct-flow construction. The last seven use long-line matchings, a residual genuine-pair colouring, and a fixed-colouring lift. In that audit the finite root-shape and planner records are necessary-condition relaxations, not geometries or colourings counted up to isomorphism. In particular, for the quint-only mixture the exact genuine degree is $12-2t(v)-4\mathbf1_{\{v\text{ on the quint}\}}$. In a covering-triple rotation the bound uses the number of \emph{all} incident long lines, including any incident quadruple or quint. These are the corrected inequalities in the checked proof. The theorem does not assert realizability for the constructive keys, and makes no claim for a different support or line-size range.

The final 99-key ledger and seven-key receipt are pinned by
\sh{e137fbf1d93cd5178c419476f766e8e0766adc0f8cc8353d84e350277a3ab8a5}
\sh{a425575580c16a4bf2cfc3715f00996dda5cde846d6b4bb42d8cf9ffd9035294}

The historical register records the following SHA-256 for the final analytic replay:
\sh{ff3cc2237ec5a4513f493c87b3aa616e67d7dd72560783be42c06d5a88e4cac0}

 The earlier unified snapshot, 26-shard replay manifest, and current portable literal replay are pinned by
\sh{c042f54e05bbd9f0d1220bd1f51d9876727c63178cc31e58112e34df085f7177}
\sh{b036ee9b190910d94ec389972b2f35bbf606ac87d12443711b4ec67c787fab01}
\sh{df39b157ded818b06f4dcc1d3850eeb03ed975cd3da9a073fba4a882bacce56b}

The direct-flow receipt and its portable replay are pinned by
\sh{29474b06a116e002da0481e66faf1dc08879feb310c951bb306f18093ae0061d}
\sh{97d513c17b40c9cc5fbfc86a0c86e71acd4aedf45ea967bfa9627b0379237020}

In the separate high maximum-five campaign, the single external analytic review accepts 114 exact keys with $\ell\ge13$. Neither campaign certifies every maximum-five candidate. The earlier 61-key literal receipt and its superseded replay are pinned by
\sh{732b3c50e6b5b27103d245ff8f918813617cda5333ed952e9aa85e7c22b3f21f}
\sh{dfba7ed16a8a0a2b49c0e77948e12d861de630d460e5d8d9f235466e5f158191}

The high per-key receipt and portable replay are pinned by
\sh{a5a6a97186624506dbfc10a7ae24371ea1f6a44b6e3a3ec202a6d1248fd4f1f4}
\sh{784d4c1e253abc930162bbff8cd304e1bcd46a46a69683acfb3f40de605e0b5d}

\paragraph{Independent full replays.} The following counts refer to canonical full spaces in the named scopes. They are not to be added where scopes overlap.
\begin{center}\begin{tabular}{@{}llr@{}}
\hline Scope & Acceptance & Canonical positives \\
\hline
$m=81$, $z\le1$, nonpure & two external reviews & 5,775,348 \\
$m=82$, $z\le1$ & two external reviews & 18,428,432 \\
$m=83$, all $z$ & two external reviews & 23,526,598 \\
$z=3$, $m\le82$ & two external reviews & 27,984,028 \\
$z=4$, $m\le82$ & two external reviews & 161,120 \\
\hline
\end{tabular}\end{center}
For $m=82,z\le1$, the second check regenerated 33 heavy intervals and the five smaller nonempty profiles and matched the alternative-owner sets for those five. It checked all 1,934,985,360 pair owners. The support breakdown is 11,115,788 with $z=0$ and 7,312,644 with $z=1$; there were no open or SAT-fallback cases. The sealed $m=82$ archive and independent receipt are pinned by
\sh{6646aae944127cc09ff45a5c738f1b2216841667f69c2431d7fa82dab873ea31}
\sh{df8211cec32dc8f9192e0181e8cf8c4eeb2483b9eff47b96ab2419ca571f3184}

For $m=83$ the second acceptance verified all seven arithmetic profiles across all supports, reconciled all 39 interval streams of the eleven-triple case, and found no duplicate canonical row. The $z\le1$ projection has 20,635,347 classes. For $z=3,m\le82$, the independent full replay matched all 47 streams and found no duplicate canonical row. It verified 2,938,322,940 final pair owners. Eleven spaces were coloured directly and the remainder used the split lift, with no SAT cases. The two final receipts are pinned respectively by
\sh{e299846529497c27c805b368a5e3aad5501b693503dd03de6b4bdfb6d03e5d51}
\sh{eb85e29c21e3fe606dad526f8c024e01ca67c1ce294a165115c9fde016dbd290}

For $z=4,m\le82$, the order-11 input census had 232,929 canonical classes before filtering. Of these 161,120 had full long support and $m_{\rm core}\le32$. The second check verified all nine supplied literal shards and all four successive split lifts. The outside pairs add exactly 50 lines. The archive is pinned by
\sh{33cd8919470af8369dbfccc7908635a87acb7464980cbd959a70d333fa1574b6}

\paragraph{Exact high-sparse profiles.} An independent review accepts all 190 listed arithmetic keys with $z\le1$: 121 at $z=0$ (88 maximum five, 27 maximum six, six maximum seven) and 69 at $z=1$ (52, 16 and one, respectively). The arithmetic argument settles 184 keys directly. Separate geometric arguments settle one Tutte--Berge case at $z=0$ and five Hall cases at $z=1$. Every realization of each listed key is 15-colourable; neither realization of a key nor a geometry count is asserted. The seven maximum-seven keys have the line-size theorem as their primary proof; the review contributes 183 new double-verified cells. The exact key list and independent receipt are pinned by
\sh{0ef25658d7d5cd62c84a81bdd99c120f59352eedf533f9d86e6f015f03d815fa}
\sh{6307f83584d3570354b499655285291fc005777d4e3dcb969dc8376f6ce19256}

The private register snapshot labels 3,436 of 6,273 candidate cells double-verified, 257 with a complete claim but without two independent acceptances, and 2,580 open by project-audit status. The line-size theorem covers all 1,343 order-15 candidate keys with a line of size at least seven, of which 1,158 gain a double-verified status here. The 185 overlapping keys retain their original primary proof records. No census counts are supplied by the line-size theorem. The three-sextet theorem and profile exclusions add 102 disjoint rows: 17 realizable profiles covered by the proof and 85 certified empty. The separate two-sextet theorem adds 388 further double-verified candidate rows, all with exactly two sextets. Forty further rows in that scope already had double verification and retain their original primary records. The two saturated-anchor theorems add 297 further double-verified candidate rows, including 132 newly certified empty. The complete analytic $(6,5,5)$ family theorem accounts for 195 candidate keys, of which 158 are new double verifications relative to the snapshot before the family theorem. The 73-key exclusion corollary is contained in that gain, not additive. The disjoint $(6,5)$ theorem adds one complete profile; this is not a whole-key credit for the secant result. The separate maximum-six register cut for four quintets at $z=1$ has 64 keys: 39 new realised colourability profiles, 22 new certified-empty profiles, and three previously double-verified profiles. Of the 321 certified-empty keys, 305 carry the double-verified project grade and 16 the producer-only grade. Mathematical disposition and project-audit grade are different fields. No fresh whole-key credit is assigned for the four-quintet $z=0$ roots or the disjoint three-quintet theorem. These are proof-record counts, not geometry counts. Snapshot pin:
\sh{2141c6abeff36a80ae40040041ceddc48ea484d8ac7d812a89f3b9066f220d4d}

The pins identify evidence; they do not assert that every file is publicly accessible. None of these audit scopes extends to an unlisted neighbouring band by extrapolation.

\section{Proof and data references}\label{sec:evidence}
The \href{https://zenodo.org/records/25511480}{earlier combined-report supplement (version 0.3)} contains the previous public supplement. Download \href{https://zenodo.org/records/25511480/files/part00?download=1}{part00}, \href{https://zenodo.org/records/25511480/files/part01?download=1}{part01}, and \href{https://zenodo.org/records/25511480/files/part02?download=1}{part02} and concatenate them in order. The \href{https://zenodo.org/records/25511480/files/MANIFEST.md?download=1}{downloadable manifest} gives exact member names, scope and SHA-256. The concatenation is 53,902,856 bytes:
\sh{5a0767a38327a6a0ed98c0570e177a5c1482ae81b27cfbe271ebd75b4d787808}.

The strengthened fixed-colouring criterion is recorded in an analytic review note, with two independent cut-check receipts. Their SHA-256 digests are, respectively:
\sh{bdb058250fff509844f2ab18898f1117f4385465d221d3f739b87150ef51c324}
\sh{b3695f666f218da254f2f86ebd834db592993cbaa7fe8082901b8ddcd4a473fe}
\sh{5c6eecd4f2433297509d98b3576e1ad609f400e532a0b1b15b8b9be11d0cccef}.

Historical certificate identifiers restored from the combined edition. The first, third and fourth items have corresponding members in the inherited archive; the assignment file in the second item and the original construction containers in the last two items are historical references, not download links.
Three-isolate assignments (60 and 2,613 rows):
\sh{3577f8cded170d495b01706e8bff670bf8d51f797b5d209abc7c0a06a2b4957a}
Balanced assignments for 658 cores:
\sh{ad3a46ded87731f66a6a975c60b7b1f8701752005296ae028b72d8536d88e7b8}
Pure $\ell=15$, $s=2$--5, compressed certificate:
\sh{12dea4c23e2a4f96b75943a1473b59acd148712986ca01cdc3d31209699b6ad4}
Same certificate, without gzip compression:
\sh{6b9993a554618b1b3908ce2f58f74d6cc6f55bd9a92cb259bd4412ac98fa6901}
Pure $\ell=16$, $s=2,3$, original construction packet:
\sh{0ab98fa2602d186e007f7500b31f042d2eb91adbdef52b913d4a14288b5afc67}
Pure $\ell=16$, $s=4,5$, original construction packet:
\sh{2cc55d8ecff14c5c4669c0ebe38d7452012f501ed48753cea7f4464e61799690}

The matching input $\nu(D)\ge7$ for pure $\ell=15$ is proved in the member \url{19/pure-l15-nu6-z2/CB16-ell15-low-Hall-audit.md} of the inherited archive, in its short proof of the long-block matching bound:
\sh{b669bf46313e2e9a62b1590cfa5a6889df91b57ffd34537761f8b0f4926b5b00}.
The full pure $\ell=14$ second replay receipt has SHA-256:
\sh{cec15f3c8cbedf220abfb327364a9f6808ea6a177f246b7c843bbc369697f241}.
The legacy writeup or manifest pins for pure $\ell=17,19,20$ are, in order. The new written proofs for $\ell=19$ and $\ell=20$ above no longer depend on those legacy notes:
\sh{3db9f436b36fd6bfc42e53708f5f14b48e06442bad24dc7b4cf0d83cd48ffe17}
\sh{04cfa85778ca2ff5185eb3147dd5206eb3c0b7a0ee81e2c01bfab297270a17fb}
\sh{591f278d6d841db5874197d8eda555f8b31d998bb21b8be6628c9e4748720edc}.

The recovered producer packet for the pure $\ell=18$ proof contains its proof text, finite checker, and exact original manifest. Running \texttt{python3 audit.py} reproduced the manifest byte for byte (seven star SDR rows, 24 mixed-high arithmetic rows and six exception profiles). Here ``mixed high'' describes genuine-degree types within the pure core, not mixed long-line sizes. The two historical independent audit memos are separate, and have not yet been recovered.
\sh{72c61ab8815661e5b679e2a27a9bdd3a45888440f3cc5d543cfc5e2fb3b8734a}
\sh{a6c51f941718053cd8e0824303806cf28c0a02e64f1874600a8353178609bf41}
\sh{8bc7d509d3635c4706790037db1503fed49f200ca67c4b9d3f4b1319bb49909f}
\sh{5d23e6f092d3ae4ce58004c683b4845700d119249318b91bc8b94c59167e3849}
The two independently generated full-Levi catalogues for $\ell=9$ and the fresh full-space witness file from the first catalogue have these digests:
\sh{9bcea451a1db780e3edd625e3ec95f0b74858189080248b1b474f672e2750c86}
\sh{a8b57bb511b7919bd590c014bdf68043cd82dc1d269618aad94bffd417798879}
\sh{3b36eca59f6b0a1f8b68f5169f0ba8446d1039b69879ed8295ab4570003c2cfc}
For $\ell=10$, the point-first catalogue and witness digests are followed here by the triple-first catalogue, witness and literal-replay receipt:
\sh{45bdddad1cb56e8afaf14935c74112cd93788a4a8aa395264ac8d7fbc147d9a1}
\sh{910b93bc316d6872480ffe762ea5a8f473531be257237e370926d537cae20143}
\sh{18180f0383d01fcad0baaa3fe62c867b095254ded5d58d7f0679d49a5bfee949}
\sh{6fb6b883bdfcba1650138da2345eb23a134618e9676ed30b0d0f5549f9bda280}
\sh{94110d70b50933e65f6d7e69abe5ec9bb3604d7c881c22e77c3de5437df416db}.
The independent full-Levi generation commands use nauty 2.9.3~\cite{mckay-piperno}: point-first \texttt{genbg -Z1 -d1:3 -D6:3 13 10 30:30}, and triple-first \texttt{genbg -Z1 -d3:1 -D3:6 10 13 30:30}. Each certificate check reconstructs every full-space line from the 10 triples and their complement pairs.

For $\ell=11$, the independent matching-four catalogue and fresh witnesses are followed below by the producer matching-five construction and lift, then the structural-band proof and the separate pure 21-through-26 proof.
\sh{4e0d05f24992b2cee68dce72715fcf59f8a6e378afdf4e86fdb6501abb6f5b47}
\sh{1af051066b5057bff7347015b8ecc371fcaf652d58a4f56bf24a9232730d337e}
\sh{6bdaa23a7139d9ad1670ae7ee3ed4524d54d659db369b9188dd69d8a553917c7}
\sh{54976f15c62ddea4d08658456e18d6ca1c5de3d02924d25e2be8fb903fb22588}
\sh{f7ec08d46e00755e83574ee6c1fa246bae593f82eebcb450f8b0c7b4c7fc9a23}

The independently rebuilt $\ell=11$ Tutte--Berge and Fano verification source and receipt have digests, respectively:
\sh{de03547b4d0bb34404460ffeebc7b703aa869a1d27aab6af61f1c5053aedca88}
\sh{cf1f594265001836cdad7b91c46f7d6815eec3717146aa324e61c9bc8aca49d1}.

The independent $\ell=11$ canonical cross-match script and receipt, then the second $\ell=21$ proof-audit notes, profile/Hall script and receipt, have digests in that order:
\sh{1a155bb08c7790e15aa348186cb4f5405b5423e3e1c44c1f6f9a9d72095a150d}
\sh{df9a66c572285e5e30f9f5b04d6ee2d1fbc91aea52abe73d4db342f76abbf724}
\sh{0e47621a22120d00167689b0be959a0f83c952c2ed36d9e2e0337bfa7f5866da}
\sh{b803c69c9c97ff9b3a06ed5d16912bcad6c6194af5ca3be9d84b492a6834a43b}
\sh{33ee7a3657013ac741bde6a393e4f1d461f55018a993dbd0c058e827f4e58887}.

The historical public archive is not a synchronized supplement for this manuscript. Hash listings for files not linked there identify proof artifacts, not a claim of public availability. Exact omitted-data reconstructions, branch proof texts and all manifests must be supplied before describing the release as reproducible.

\appendix
\section{Companion computation: the $z\le1$ bands}
This appendix concerns a separate finite-linear-space domain, not the pure $z=2$ theorem. Let $m$ be the total number of lines, including pairs. A long line of size $k$ reduces the number of lines relative to all pairs by $\binom{k}{2}-1$; the sum of these reductions is $105-m$. This gives a finite profile list before enumerating geometries. Properness is checked on the full 15-point space, independent of the generation route.

\subsection{The audited exact $m=81$, $z\le1$ band}
Here $m$ is the total number of lines of a 15-point finite linear space. The final pure profile has twelve triples as its long lines. The computational campaign completed all 938 intervals over 23,042,224 accepted eleven-triple parents. An exact global byte sort gave 237,505,342 distinct canonical rows: 63,269,287 with long support 14 and 174,236,055 with long support 15. Literal verification checked a proper 15-colouring for every row, with 24,938,060,910 pair owners counted and zero unresolved rows. The methods were cyclic assignment (54,377,416), DSATUR (183,127,925), and unrestricted SAT (one).

\paragraph{Audit scope and completeness.}
The audit independently regenerated all 39 parent shards and reconciled all 938 child intervals, 2,814 embedded receipt hashes and 5,628 ordered stream pins. It then freshly replayed 143 child intervals (23,907,471 distinct rows, including the sole unrestricted SAT fallback, boundary selections and interior controls). A second audit independently reconciled the ledger and replayed four disjoint child intervals (1,187,942 rows). Neither independently reran all 938 child streams, all literals or the campaign's full global sort. The reported total has the campaign's complete run, the byte-exact global sort and the two scoped independent checks as separate evidence.

Duplicate freedom and generation coverage are different. In the generation proof, exact typed-incidence canonicalization selects an invariant orbit of deletable triples; deleting a triple from that orbit gives a unique owning parent isomorphism class. The parent stream is one-copy, and reverse augmentation tests every pair-disjoint new triple up to the proved symmetry of identical parent-incidence points. A per-parent exact set removes duplicate augmentations. Support is filtered on the child, and all omitted lines are uniquely forced as pairs. This establishes the coverage mechanism; the global byte sort checks distinctness of its output rather than proving there are no omissions by itself.

The historical audit capsule, the 143-interval replay receipt and the pure campaign manifest have the following SHA-256 digests, respectively:
\sh{6b1a957a08851c18e4f4470bf36ceb8e5399030120b412e1b1ac1240ff9225f9}
\sh{d19e04c82f7fcee47a210c8fc2fdabae215f803cbba1c13571663c38a6da645e}
\sh{9f50d7268eb2ecbf49df630a8807786940e812eb07d94fcd56dbae8e1072d597}
The inherited archive also contains the second audit's ledger checker and sampled totals under \url{19/m81/audit-B}.

The audited ledger closes this exact band: adding the separately double-audited 5,775,348 non-pure classes gives 243,280,690 classes and 25,544,472,450 pair owners, with zero unresolved rows. This paragraph is only the $m=81$, $z\le1$ result.

\subsection{Exact $m=80$ and scoped $m=79$ results}
For $m=80,z\le1$ the accepted ledger contains 247,549,048 canonical classes, 25,992,650,040 pair owners and zero unresolved rows. The heavy profile (one quadruple and ten triples) contributes 245,704,936 classes from 747 child intervals over 18,312,200 parents. It has a complete producer run and global duplicate sort, plus independently reconciled receipts and sampled child replays; it does not have a second complete 245-million-row regeneration. The seven smaller profiles contribute 1,844,112 distinct classes and were freshly replayed over the whole small-profile domain with independent colour and full-byte-set checks. A ninth arithmetic profile cannot support at least 14 points.

For $m=79,z\le1$ the seven smaller profiles give 647,127 verified canonical classes. The complete two-quadruple/eight-triple profile gives 89,558,998 canonical classes in the support-preserving census and one separately verified support-15 exception. It has two quadruples meeting in one point and eight distinct triple leaves on the edges of $K_{3,3}$ minus one edge across their exclusive points. The two accepted reviews reconciled the complete ledger and replayed disjoint child-interval samples. Adding the exception once gives 90,206,126 across eight profiles. The remaining pure 13-triple profile is open at $z=0,1$; at $z=2$ it is covered by the pure-core theorem. No full $m=79$ statement follows here.

The $m=80$ heavy and small archive digests and the $m=79$ scoped archive digest are, respectively:
\sh{6347458afda6f9e573a83f5e79c56fb4df6ed1d8e2c9b3e8e1668d44f152a741}
\sh{ea2bd142124567fcb7fc8783b506934f96585ce373e917b53ff4097e94ac852d}
\sh{f1d67b405c94a8c0c037347755129535eb68511a871f88cb815da356f5643415}
\clearpage
\section{Further finite and structural results for order 15}\label{sec:v06-new}
Throughout this section a colouring is a proper line colouring. Each assertion applies only to the stated incidence profile. The assertions overlap some previous results, and neither their profile counts nor their search counters may be added to the coverage register. We record the finite reductions and verification boundaries here; the corresponding proof texts, programs and checksum manifests are separate artifacts.

\subsection{An intersecting sextet and quintet}
\begin{theorem}\label{thm:65-secant}
Every finite linear space on 15 points containing intersecting lines of sizes six and five has a proper line colouring with 15 colours.
\end{theorem}
No constraint on the remaining lines, on the number of mixed triples, or on the pure-private parameter $\kappa$ is imposed. Separate the colours into palettes of ten and five. Remove the common point and distinguish the private sets of sizes five and four and the five exterior points. The long non-anchor lines with exactly one exterior point have the mixed form $ABX$ once the anchor and short-line constraints are taken into account. Exact maximum-matching normalization of these triples gives 914,969 distinct orbit keys, with orbit mass 313,185,347,701 for labelled cores. The remaining long-line interactions are handled by 32 labelled exterior partitions. The plan search uses 776 profile/plan combinations and 786 demands. A conflict has a distinct witness at an exterior point of degree at most one in the exterior restrictions. The finite plans guarantee an admissible set of zero to three complete lines to move into the other palette; partial lines are not moved in isolation.

When the reduction omits a request, each request has at least two destinations. Three requests of the same group see all five exterior points: each exterior point has an absent colour that can block at most two of the centres of that group. In the mixed-triple case, the two requests from the same group cannot be confined to the same two destinations in the obstruction, since this would repeat ownership of the same pair. The omitted genuine pairs can be inserted as a matching in the reserved palette. On the remaining torso, the verification reconstructs each case and checks disjointness of lines of each assigned colour.
\[
\begin{array}{c|rrrr|r}
\text{Transfers}&0&1&2&3&\text{Total}\\\hline
\text{Verified torso colourings}&960365&5542762&2038678&1658905&10200710
\end{array}
\]
The independent replay regenerated and checked all 918 manifest entries, including 915 transfer fragments, and verified literal colours with exact witness consumption. The checked objects are torsos, not isomorphism classes of complete spaces. The theorem does not concern disjoint anchors. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/tree/ef9be86d07b523d34cdf14c55d7f2dcd96370cf4/appendices/n15-w5-secant}{pinned public appendix} provides \texttt{reproduction.zip} and its nested \texttt{producer-replay.zip} for regeneration and verification from source; the verify-only payload is not bundled. The original separate certificate ZIP was not compared byte for byte.

\subsection{Exactly three concurrent quintets}
\begin{theorem}\label{thm:three-quintet-concurrence}
Every finite linear space of order 15 with exactly three quintets concurrent at one point has a proper 15-colouring with a colour reserved exclusively for the line through the two points outside the quintets.
\end{theorem}
Removing the two exterior points leaves the common point and three sets of four private points. The triple traces form a partial Latin square of order four, including traces of longer lines shortened by deletion. A mark selects pairwise disjoint traces to prolong to an exterior point. A pair of marks is compatible if they do not prolong the same trace. Pointwise legality of the 14-colour templates and their injections, plus a template common with opposite marks for each compatible pair, colour every line except the exterior pair. The check identified 2,148 core orbit keys, 6,107,776 marks and 201,088 templates; it tested 9,230,589,055 compatible pairs on representative cores. In the base case the exterior pair receives the unused fifteenth colour. If the common line is longer, replace it by all of its genuine pairs, apply the base construction, then remove those pairs and put that line in the reserved colour. This is not a count of distinct spaces and does not cover the three distinct pairwise secancies.

\subsection{One sextet and at most seven smaller long lines}
\begin{theorem}
A finite linear space of order 15 with a unique line of size at least five, that line a sextet, admits a proper 15-colouring if the number of triples plus quadruples is at most seven.
\end{theorem}
With a distinguished sextet, the other long lines meet it in at most one point and meet each other in at most one point; genuine pairs are the uncovered pairs. Generate orbits of incidence graphs with colours fixing the sextet/exterior partition and the triple/quadruple distinction. When adding a line, deletion of a triple, if there is one, or otherwise a quadruple, gives a predecessor. Transport any compatible added line to a representative of that predecessor to obtain completeness by induction. A separate incidence-graph enumerator using nauty 2.9.3~\cite{mckay-piperno} matched every certificate key. Up to five smaller long lines there are 17,036 orbits with modular witnesses. Exactly six has 188,912 orbits with literal colour witnesses. The independent readers verify point-colour disjointness and unique ownership of all pairs, for a combined 14,921,471 line assignments and 21,624,540 pair owners. These two ranges are disjoint. Exactly seven smaller long lines splits by the number $Q$ of quadruples: 440,138 orbit keys for $Q\ge4$, 1,466,192 for $Q\in\{2,3\}$, and 453,615 for $Q\in\{0,1\}$. Across all five disjoint ranges, the independent checks cover 2,565,893 orbit keys, 178,960,660 proper line-colour assignments and 269,418,765 pair owners. No restriction on the number of uncovered pair lines is needed. This result does not cover eight or more smaller long lines.

\paragraph{Reproduction.} The companion repository archives the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/3d4998836971f08370414b5eff1eba0445f27d0d}{four base packages}, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/f5600b68ae371f4fa2f4599f6356141ff788cd86}{seven-line supplement}, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/c85a436b5b2d3d23babb76fc0fe6ce9f0123746f}{three-quintet triangle ordinary-witness refinement}, and the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/11fdec8ccc12ee54171654eeda7d5da9ad1fc2a8}{two branch-specific closure packages}. Each distinct bundle records its input hashes, evidence, and commands. For the base branch labelled W5 in the archive the producer replay can regenerate the logical certificate files directly; for concurrence the literal checks use the supplied templates, not a repetition of the template search. For the separate branch labelled W9 in the archive, verify the disjoint ranges separately; the two final packages regenerate their pinned witness streams. No whole registry key is promoted in this section.

\clearpage
\section{The complete three-quintet path}\label{sec:v08-path}

\begin{theorem}\label{thm:three-quintet-path}
Let $L$ be a finite linear space on $15$ points with exactly three quintets and no line of size greater than five. Suppose the quintets have a path intersection graph, with the two intersections distinct on the middle quintet. Then $L$ has a proper line colouring with at most $15$ colours.
\end{theorem}

Call a point private if it is on just one of the three quintets. A private transversal triple uses one private point in each quintet; in particular it contains neither an intersection point nor one of the two exterior points. The sorted three-entry path signature counts these triples by their private point in the middle quintet, and $\tau$ is their sum. The constituent written proofs partition the domain by this signature as follows.

\paragraph{At least two private transversal triples.} For $\tau\ge3$ use the base written path proof in the companion \texttt{n15-f3-path} directory. For $\tau=2$, the only signatures are $(0,1,1)$ and $(0,0,2)$. The first has its complete construction in the same directory. In the second, the successive cuts distinguish the numbers of genuine private pairs from the active middle point into each wing. If both wings have two such pairs, the two exterior contacts of that point lie on either two genuine pairs or a shared exterior triple. The written late-wing and factor-witness constructions in \texttt{n15-f3-path} and the two final cuts in \texttt{n15-f3-path-002-complete} cover these alternatives. Their sample controls do not establish the domain split.

\paragraph{Exactly one private transversal triple.}\label{sec:v07-path-one} Now the signature is $(0,0,1)$. Write $f$ for the middle point of the triple, $a,b$ for the other two private middle points, and $y,z$ for the two exterior points. The genuine-pair counts from $f$ into the two end wings are considered up to exchanging the wings.

\paragraph{Genuine wing counts.} The counts with at most one in either wing, including the refinements $(1,2)$ and $(1,3)$, have their own constructions. The $(2,2)$ cuts divide into a genuine or a long line through $y,z$. The $(2,3)$ case is exhausted by the late-leaf, shared-anchor, three-delta, four-long-line boundary and remaining exterior-triple constructions. For $(3,3)$, both exterior pairs at $f$ are genuine, or there is the shared exterior triple $\{y,z,f\}$. The proofs treat these two parts separately.

\paragraph{Two genuine exterior pairs at $f$.} The first two cuts cover a missing genuine pair to a zero in both wings or in just one wing. When all six active wing leaves are genuine to both zeros, the remaining cuts use matching completions, then handle both saturated private leaves, and finally minimum $d=3$ with one full intersection and a nonsaturated private leaf. Here $d$ counts genuine dummy pairs in the completion, a full intersection has four genuine star leaves and both genuine exterior pairs, and a private leaf is saturated when it has two exterior opposite-wing contacts.

\paragraph{The shared exterior triple.} The earlier cuts handle missing genuine zero pairs. With all six active leaves complete, one construction covers a completion with $d\leq1$, or with $d=3$ and both intersections full. Another handles minimum $d=2$ when at least one private leaf is nonsaturated. When both private leaves are saturated, put their only two genuine edges of the cubic matching complement in a single perfect matching. At least one factor other than the chosen largest restricted factor is then absent at both leaves, and can be used on the private triple. The final construction treats minimum $d=3$, at most one full intersection and a nonsaturated private leaf. It incorporates the corrected exterior Hall bounds before colouring the two zero stars and intersection stars.

\paragraph{One-triple proof sources.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/395737df95456a5d0606ff65f1a24103b68cbfdf/appendices/n15-f3-path-001-cuts/README.md}{one-triple coverage map} links every leaf of this split to its written proof. It is supplied in the companion under \texttt{n15-f3-path-001-cuts}. The last control reproduced 952 examples: 319 with no full intersection and 633 with one. The saturation transfer to the shared exterior triple is an analytic deduction, not part of the 800 controls for the associated two-genuine-exterior-pair cut.

\paragraph{No private transversal triple.} This is signature $(0,0,0)$. The written proof cuts and the finite classifier of local exterior patterns are in \texttt{n15-f3-path-000-cuts}; the split distinguishes whether a central quadruple is present.

\paragraph{At least one central quadruple.} A central quadruple here meets a private point of the middle quintet and contains exactly one exterior point. The separate constructions for exactly one, two, three, or four such lines, and for at least five, cover this case. These proofs do not assume failure of a four-colour precolouring.

\paragraph{No central quadruple.} The exterior lines through the private central points have a local incidence pattern. The independent classifier found 2,003 labelled patterns without a private central point on the line through both exterior points, and 361 with such a point. The existing precolouring constructions cover 1,949 and 329 patterns respectively. Of the remaining local patterns, 54 without a shared line through a private central point have a same-wing crossed block. The 32 with such a shared line split into six crossed blocks, six mixed-wing five-line cliques, and 20 one-diagonal diamonds. These figures count labelled local patterns, not full spaces. The crossed-block and mixed-wing constructions cover their classes. The final shared-diamond construction treats the three normalized possibilities for the unshared line on the other centre: a genuine pair, a same-wing triple, or an opposite-wing triple. Its independent replay reproduced 5,410 examples. The examples check the construction and are not a census.

\paragraph{Evidence and scope.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/2f9362bd1fde8b8d548b52a39f5bfa86de461082}{frozen public commit} and \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/2f9362bd1fde8b8d548b52a39f5bfa86de461082/appendices/n15-f3-path/README.md}{coverage map} give the constituent proofs, controls, receipts and checksums. The appendix companion ZIP supplies the exact pinned source for each cut and a signature-to-proof inventory. The present text gives the covering reduction and the role of each group of proofs; it does not compress all the constituent colouring constructions into one argument. The theorem does not include the three-quintet triangle with three distinct intersections and does not settle Erd\H{o}s Problem \#19 or order 15 in general.

\subsection{Replay notes for the one-intersection case}
The complete proof is Theorem~\ref{thm:three-one-intersection}. A separate control replay checked 961 fixtures and 26,826 edge inequalities; these are not a census. The exact audited written source is identified by
\sh{44b5da4ecbf59ab09204ad2426d444af456536c3d4a42e502a1d8b8a037dcd1d}

\clearpage
\section{Two disjoint quintets: 17 to 21 exterior transversals}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.8cm,y=0.72cm,font=\small]
 \draw[anchorA,line width=1.2pt] (-3,-1)--(-3,1.35) node[above]{$A$};
 \draw[anchorA,line width=1.2pt] (3,-1)--(3,1.35) node[above]{$B$};
 \fill[black] (-3,0) circle(1.8pt) node[left]{$a$};
 \fill[black] (3,0) circle(1.8pt) node[right]{$b$};
 \fill[black] (0,0) circle(1.8pt) node[below]{$w$};
 \node[above] at (0,1.12) {$W$};
 \draw[anchorB,line width=.95pt] (-3,0)--(3,0);
 \foreach \p in {(-3,0),(3,0),(0,0)} {\fill[black] \p circle(1.65pt);}
\end{tikzpicture}
\caption{A transversal triple uses one point on each anchor quintet and one exterior point. A lifted line is a separate non-anchor long line meeting the anchors but not of this transversal type. The theorem below assumes no such lift.}\label{fig:transversal-triple}
\end{figure}
Suppose the maximum line size is five and exactly two quintets $A$ and $B$ are present, disjoint. Write $W$ for the five remaining points. If precisely 17, 18, 19, 20, or 21 triples of type $A$--$B$--$W$ are the only extra long lines not contained in $W$, there is a proper 15-colouring for arbitrary torso on $W$, including repeated transversal centres. See the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/912e5b1ee79ce863f909bcaf5ea68de57f6d2b3e}{proof with amended reservation for 18}, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/d029a50377b76885dd007beb0fae5a84798fa377}{proof with Hall amendment for 19}, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/56e1cb375941f733ed1c3e283c271d534200ee9c}{proof for 20}, and the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/d62247a983cfe80c6b1652e80ae50e453352f72f}{proof for 21}. No proof assumes the partial Latin square of transversals can be completed. In the deficit-five case on $W$ for 20 transversals, eight leaves split as $4+4$ or $5+3$ (up to interchange); the first split allows at most three colours forbidden on both sides, and the second allows none. For 19 transversals, the amended Hall step concerns the six-edge star at the unique centre $w$ of defect three when a private point $a$ has defect four. The distinguished edge $aw$ has at least six colours; the other five each have at least four. The only subset not settled by these minima is the five edges omitting $aw$. The prior assignment at the singleton centre touches none of them. These five edges meet both sides, so no available anchor colour is forbidden to all, and at most four transversal colours are forbidden to all. The free palette at $w$ has at least nine colours, so the union of those lists has size at least five. The long torso lines use distinct colours from the two anchor colours, and the unique defect-two centre, unlike the defect-three centre, need not touch $a$. For 18 transversals, with private defect four and torso defects $(2,2,2,1)$, the amended proof reserves $\beta$ at a centre of defect two, not the singleton. For 17 transversals, each private point belongs to at most five transversals. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/4f17ff4b74d36382a0a180a96070f7def900c5f9}{proof with private defect at most three} and the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/c4fdbc37a55f17de4d3df92ee51b95679e7ab333}{proof when some private point has defect four or five} are therefore exhaustive under this section's hypotheses. The controls in our repository are not an exhaustive census. A \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/c64f49c5c931dc2072cb5d9f5fec0edccb7fe644}{separate proof for 16 transversals} holds when every private point belongs to at least two transversals, or equivalently has defect at most three. The case of 16 with a private point of defect four or five is covered by the separate version 0.11 argument in Section~\ref{sec:v10-f2}. These results do not extend to the full two-quintet case.

\paragraph{External verification of the 21-transversal case.} The \href{https://erdosproblemaday.com/submission/x4pka7}{Erd\H{o}s Problem a Day review update of 22 December 2026} reports that the reviewer verified the written argument at commit \texttt{d62247a983} for $\tau=21$ under the hypotheses above. Separately, the reviewer reports an independent computation from the statement: $8{,}676$ transversal arrays up to permutations of rows, columns and symbols, each paired with all $31$ possible systems of lines inside $W$, giving $268{,}956$ configurations. The reviewer found a $15$-colouring for every configuration and checked each colouring line by line with a separate routine. The public update does not link the reviewer's code or receipts. This verification is for the stated $\tau=21$ case only; it does not extend to other F2 cases or to the manuscript as a whole. The submission's overall verdict remains \texttt{PARTIAL}.

\section{The complete distinct-intersection three-quintet triangle}\label{sec:v09-triangle}
The triangle is one of the three-quintet incidence types in Figure~\ref{fig:three-quintet-incidences}. The single-secant root is distinct from this triangle.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.53cm,y=0.53cm,font=\small,anchorline/.style={line width=1.15pt,color=anchorA},meet/.style={circle,fill=black,inner sep=1.4pt}]
\begin{scope}[shift={(0,0)}]
\draw[anchorline] (-2.1,-0.5)--(1.9,-0.5);
\draw[anchorline] (-1.7,-1.1)--(1.4,1.35);
\draw[anchorline] (-1.0,1.35)--(1.85,-1.1);
\node[meet] at (-0.941,-0.5){};\node[meet] at (1.152,-0.5){};\node[meet] at (0.150,0.362){};
\node at (0,-1.65) {triangle};
\end{scope}
\begin{scope}[shift={(5.0,0)}]
\draw[anchorline] (-2,-0.5)--(2,-0.5);
\draw[anchorline] (-1.0,-1.05)--(-1.0,1.35);
\draw[anchorline] (1.0,-1.05)--(1.0,1.35);
\node[meet] at (-1,-0.5){};\node[meet] at (1,-0.5){};
\node at (0,-1.65) {path};
\end{scope}
\begin{scope}[shift={(10.0,0)}]
\draw[anchorline] (-2,-0.5)--(2,-0.5);
\draw[anchorline] (-1.0,-1.05)--(-1.0,1.35);
\draw[anchorline] (0.0,1)--(2.0,1);
\node[meet] at (-1,-0.5){};
\node at (0,-1.65) {one secancy};
\end{scope}
\begin{scope}[shift={(14.8,0)}]
\draw[anchorline] (-1.85,0)--(1.85,0);
\draw[anchorline] (-1.45,-1.14)--(1.45,1.14);
\draw[anchorline] (-1.45,1.14)--(1.45,-1.14);
\node[meet] at (0,0){};
\node at (0,-1.65) {concurrence};
\end{scope}
\end{tikzpicture}
\caption{Four possible incidences of three quintets, omitting private points. The fifth type, three disjoint quintets, has no shared point.}\label{fig:three-quintet-incidences}
\end{figure}

\subsection{New low-private-triple bands and the zero-exterior-long band}
\label{sec:triangle-interior39}
Write the three anchor quintets as $A_i=B_i\cup\{j_h:h\ne i\}$, $i=0,1,2$, where $|B_i|=3$, the $B_i$ are pairwise disjoint, and $E$ is the three-point exterior set. Put $T=$ the number of private transversal triples and $e=$ the number of triples and quadruples meeting $E$, including those contained in $E$. Since the anchors already own their internal pairs, a non-anchor long line avoiding $E$ is a triple with one point in each $B_i$. The only possible non-anchor pairs avoiding $E$ are between distinct private groups or from $j_i$ to $B_i$. Distinguish three anchor colours and a set $N$ of twelve other colours.

\begin{theorem}[Three-quintet triangle, two bands]\label{thm:triangle-interior39}
A 15-point finite linear space with exactly three quintets, no longer line, and three distinct pairwise intersections among the quintets has a proper 15-line-colouring if $T\le3$ or $e=0$. There is no further restriction on the other count in either band.
\end{theorem}
\begin{proof}
\emph{Exterior preparation.} Temporarily ignore the lines confined to $E$. First greedily colour the long lines meeting both $E$ and the interior using $N$. Lines with at least two exterior points come first, at most three, since each spends a different exterior pair. Then colour one-exterior quadruples, then one-exterior triples. At a quadruple's exterior point there are at most five earlier neighbours: each spends at least two of the eleven contacts outside the current line. Its other three points contribute at most two earlier neighbours each, since each earlier line there must use a different exterior point other than the current one. At a triple the corresponding bounds are six at the exterior point and two per interior point. These totals are at most eleven, so greedy colouring succeeds.

Next complete the genuine exterior--interior pairs, a row at a time. At the current exterior point, let $g$ be the number of already coloured long lines meeting the interior and let $K$ be the number of interior points they cover. Its row has $D=12-K$ uncoloured pairs and $12-g$ available colours at the centre. Each pending leaf forbids at most two more colours, on lines through the other two exterior points. If $K-g\ge2$, every list has size at least $D$. If $K-g\le1$, at most two of the $g$ long lines can cover just one interior point, since each such line spends another exterior point. Thus $K\ge2g-2$ and $g\le3$. Lists of size at least $10-g$ suffice for subsets of at most six leaves. In a subset of seven or more, no available colour is forbidden everywhere: it occurs on at most two already coloured lines meeting the other exterior points, with at most three interior points each. The union is the full centre palette, of size $12-g\ge D$. Hall's theorem gives the row.

If $T\le3$, every private triple now has at least three colours in $N$, as each of its three points forbids at most three exterior colours. Colour those triples greedily. Give the lines confined to $E$ distinct anchor colours.

\emph{Alternative preparation when $e=0$.} First give the private triples distinct colours in $N$. There are at most nine triples, since each owns a different pair between $B_0$ and $B_1$. The allowed bipartite incidences between the twelve interior points and $N$ have minimum degree at least nine on both sides: each point lies on at most three private triples, and each such colour forbids only its triple's three points. Remove three successive perfect matchings, one per exterior; even after two removals the minimum degree is at least seven. For a balanced bipartite graph on two twelve-point parts, minimum degree at least six gives Hall's condition: sets of size at most six have enough neighbours, and larger sets meet every opposite vertex's neighbourhood. The three edge-disjoint matchings give proper colours to all exterior--interior pairs. The exterior--exterior pairs take distinct anchor colours.

\emph{The conditional interior step.} In either preparation, nothing through the exterior that touches the interior uses an anchor colour, and all private triples are coloured in $N$. For each two private groups, take a matching in their complete bipartite graph and colour its genuine pairs with the third anchor colour. Pairs owned by long lines are omitted. The three matchings use distinct colours and avoid their corresponding anchors. Writing $t_v$ for the number of private triples through $v$, an interior point sees at most $3+t_v$ colours of $N$; for $j_i$ this is at most three. Lists within $N$ thus have size at least $6-t_u-t_v$ on the remaining cross-group pairs and $6-t_v$ on $j_iv$ with $v\in B_i$. Deletion of any pairs owned by exterior lines only takes a subgraph, and the anchor matchings do not shrink these lists.

For the universal residual graph, keep the nine potential $j_i$--$B_i$ pairs. The pinned companion programs enumerate all 11,776 labelled pair-simple private transversal systems and the 39 orbits under permutations of the groups and of points within them. The orbit counts for $T=0,\ldots,9$ are $1,1,2,5,8,9,7,4,1,1$. In each of the 38 nonempty orbits they verify a choice of anchor matchings followed by deleting an edge whenever its list size exceeds the number of edges still meeting it. Reversing the order gives the desired colouring. For the empty orbit the product of the incident-edge Vandermonde factors has coefficient $+3$ on the specified monomial. Its total degree is the polynomial degree, and all exponents are smaller than the respective list sizes. Alon's Combinatorial Nullstellensatz~\cite{aloncn} over $\mathbb Q$ gives a nonzero evaluation from the lists, labelling the colours by distinct rationals, hence a proper colouring.
\end{proof}
The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/bf36ac3fbd6d74f60186cbf4e0cf9e84c513f6ea}{first companion commit} contains both independently written programs, checksums and the replay receipt. The finite calculation covers interior cores, not exterior configurations or unmarked linear spaces. It does not extend an arbitrary precolouring of the last exterior star; the companion contains a counterexample to that stronger assertion even at $T=e=0$.

\subsection{All exterior counts for four through six private triples}
\label{sec:triangle-t4t6}
The separate proof reviewer confirmed the corrected treatment of multi-exterior lines, replayed the four checks, and separately checked the second precolouring argument below. The two arguments share the conditional interior method.

\begin{proposition}[Four through six private triples]
For the geometry of Theorem~\ref{thm:triangle-interior39}, the space admits a proper line colouring with 15 colours for $4\le T\le6$, with no condition on $e$.
\end{proposition}
\begin{proof}
Colour all lines meeting both $E$ and the interior in $N$ by the exterior preparation above. Leave lines confined to $E$ aside. Every private triple has a list of at least three colours. The companion polynomial check expands the exact graph-colouring polynomial of the private-triple conflict graph. An exponent cap of two gives a nonzero monomial in seven of eight orbits for $T=4$, seven of nine for $T=5$, and six of seven for $T=6$. In each exception there is a unique Pasch of four pairwise intersecting triples, and a nonzero monomial exists when the cap is raised to three at any one of those four triples. The total degree agrees with the number of conflict edges. Thus it suffices to give one Pasch triple a list of at least four while preserving lists of at least three everywhere else.

Choose a target Pasch triple. If its list has size three, all nine exterior blockers at its three points are distinct; each target point has three distinct lines through the three exterior points. In a Pasch no three triples can concur: a fourth would have to meet three triples that concur using only the other two private groups. Thus all six intersections are distinct, with two in each private group, and the four triples own every cross-group pair among the six points. Fix one of the target points $v\in B_i$. At most one exterior line through it is a triple through $j_i$, by pair uniqueness. At most one is a quadruple: the two Pasch triples through $v$ have already spent four cross-group contacts, and a quadruple spends both remaining contacts. Therefore one exterior line is either a genuine pair or a triple with another private point. That other point is not in the Pasch and is in another group. Recolour the selected line with an anchor colour it avoids, using a foreign anchor for a pair and the third anchor for a triple. This is compatible with all lines already coloured. The old colour appeared in just one blocker at the target, so the target list gains one and no private list shrinks. Apply the verified polynomial bound to colour the private triples.

The lines confined to $E$ can now take distinct anchor colours. If an anchor was used in the previous step, avoid it at that exterior point. When there are at most two confined lines use the other two anchors; when there are three, they are the exterior pairs, and the avoided anchor goes on the opposite pair. None meets an interior line.

For the residual interior use the same non-anchor list bounds. If one exterior line was recoloured in an anchor, the matching of that anchor must omit edges at $v$ and at the second private point, if present. The companion checks these truncated cases: twelve restrictions at a single point and twelve at two for the Pasch; all seven compatible labelled additions of one private triple times these 24 restrictions for $T=5$; and all twelve compatible labelled two-triple additions times the same restrictions for $T=6$. In every case they find anchor matchings with a greedy elimination of the universal residual graph. With no anchor recolouring, Theorem~\ref{thm:triangle-interior39}'s conditional interior step applies directly.
\end{proof}
The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/40cc4556dffb614424bf3be5d169d00de42425f2}{reviewed extension companion} pins the four replays, exact sources and the separate late-star capsule. The latter is not a hypothesis above.

\paragraph{A second exterior preparation for $T\le6$.}
This route does not use an anchor colour on any line meeting both $E$ and the interior. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/40cc4556dffb614424bf3be5d169d00de42425f2}{pinned combined verifier} finds 33 private orbits with $T\le6$: 29 have a nonzero term in the private-triple conflict polynomial with every exponent at most two; in the other four, allowing exponent three on the first lexicographic triple suffices. The four canonical masks in this verifier are 5137, 5393, 344336 and 272482. It suffices to make any prescribed private triple $Q$ have a list of size at least four.

Before the exterior preparation, reserve one of $N$ and, if needed, assign it to two disjoint lines, each through a different exterior point and through no other exterior point. If a point of $Q$ has at most two exterior lines, its three points together block at most eight colours already. Otherwise each of its points lies on three exterior lines, one through each exterior point. Pick two points $v,w$ of $Q$. One exterior line $L$ through $v$ has size at most three: a one-exterior quadruple would spend a private contact of $v$ in each other group, where $v$ has already spent one contact per group on $Q$, so three such quadruples cannot occur. Of the exterior lines through $w$ whose centres differ from the centre of $L$, at most one can meet $L$. Neither can contain $v$ and $L$ cannot contain $w$, since $Q$ owns their pair. The only possible third point of $L$ can belong to at most one of the two other lines, since they already meet at $w$. Assign the reserved colour to $L$ and to a disjoint choice through $w$.

Colour all other exterior--interior long lines using the other eleven colours. Process first the lines with at least two exterior points, then one-exterior quadruples, then one-exterior triples. The first class has at most three lines. For a quadruple, if $m\le2$ earlier multi-exterior lines meet its centre, at most $m+\lfloor(11-2m)/3\rfloor\le4$ earlier lines meet the centre. There are at most two conflicts per interior point. For a triple the respective bounds are six at the centre and two per interior point, so in both cases at most ten of the eleven colours are blocked.

Install any reserved pairs, at most one per row, and run the exterior Hall argument with $g$ counting all precoloured exterior--interior lines at the centre, including that pair if present. If $K-g\ge2$ the original list-size bound still suffices. Otherwise there are at most two long lines with one interior point, at most one long line with two or more interior points, and at most one reserved pair. Thus $g\le4$, and the individual bound $12-g-2\ge6$ handles subsets of size at most six. The previous six-leaf bound for any one forbidden colour handles larger subsets. Hence the three rows can be completed before any private triple is coloured. Every private triple has at least three available colours, and the chosen $Q$ has at least four because two of its blocking incidences have the same reserved colour. Apply the private-triple polynomial certificate and then the original conditional interior step, without truncations for anchor-coloured exterior lines. This is a different precolouring argument for the same low-$T$ result, with the same conditional 39-orbit interior method.

\subsection{The full triangle theorem}
\begin{theorem}[Three distinct pairwise intersections]\label{thm:triangle-full}
Let a finite linear space on 15 points have exactly three quintets, no longer line, and three distinct pairwise quintet intersections. Then it has a proper 15-line-colouring.
\end{theorem}
\begin{proof}
Each private transversal spends a distinct pair between $B_0$ and $B_1$, so $0\le T\le9$. For $T\le6$, use the reserved-colour preparation of Appendix~\ref{sec:triangle-t4t6}; it properly colours the exterior lines and the private triples, without an anchor colour on any exterior--interior line. For $T\ge7$, Appendix~\ref{sec:triangle-no-exterior-census} gives the same conclusion in all six remaining private orbits, using the elementary list-colouring lemmas proved in Appendix~\ref{sec:triangle-elementary-lists}. The conditional interior certificate in Appendix~\ref{sec:triangle-interior39} completes the colouring in either case. Its checked domain is the 39 private-core orbits, not the set of exterior profiles. The other precolouring in Appendix~\ref{sec:triangle-t4t6} and the historical triangle computations are not premises of this proof.
\end{proof}

\paragraph{Scope.} The theorem does not extend an arbitrary precolouring of the last exterior star, does not use the historical mask 528 colour runs or receipts, and does not settle the general 15-point problem.

\subsection{Exterior preparation for the six high-$T$ private orbits}
\label{sec:triangle-no-exterior-census}
The second exterior preparation of Appendix~\ref{sec:triangle-t4t6} covers $T\le6$. We now record how to cover the six remaining private orbits with $T\ge7$, using the same conditional interior certificate and no census of exterior profiles. In the notation of Appendix~\ref{sec:triangle-interior39}, call a triple consisting of one exterior point, $j_i$ and one point of $B_i$ a $J$-triple. A private point with $t_v=3$ has spent all six cross-group private contacts. A line through that point and exactly one exterior point is therefore a genuine pair or a $J$-triple; at most one $J$-triple and at most one line with multiple exterior points can occur through it. In particular it lies on at most two exterior long lines.

\paragraph{Exterior preparation with up to three reservations.}
Colour the lines contained in $E$ with distinct anchor colours. Each reserved non-anchor colour is assigned to disjoint lines, each with exactly one exterior point. After assigning $k$ reserved colours, colour the other exterior long lines from the $12-k$ non-reserved colours, as prescribed below. In a row let $g$ count the precoloured lines at its centre meeting the interior, and $K$ count the interior points they cover. The $D=12-K$ remaining leaves have lists of size at least $12-g-2$ from a palette of size $12-g$. If $K-g\ge2$ this suffices. Otherwise at most two long lines cover one interior point and at most one covers more than one; with at most $k$ reserved pairs, $g\le3+k$. For $k\le3$ each list has at least four colours and the palette has at least six. An available colour is forbidden at leaves by at most two lines, through the other two exterior points. If there is no one-exterior quadruple these lines cover at most four leaves. If there is at most one such quadruple, they cover at most five, and only the colour of that quadruple can be absent from all lists of a five-leaf set. Thus a four-leaf set sees at least four colours, a five-leaf set sees at least five, and larger sets see the entire palette. Hall completes the rows. With at most one reserved colour, use the unrestricted Hall argument of Appendix~\ref{sec:triangle-t4t6} instead.

\paragraph{Four private orbits with $T=7$.}
The verifier uses one bit per potential private triple in lexicographic order. Two of the four orbits, masks 305418 and 2656417, lie in a full order-three Latin square. Every full core is equivalent to $c=a+b\pmod3$; two different triples in this model are disjoint exactly when they have the same $a-b\pmod3$. The full conflict graph is $K_{3,3,3}$; a seven-triple induced subgraph meets all three parts and has chromatic number three. Its part sizes are $3,2,2$ or $3,3,1$. Appendix~\ref{sec:triangle-elementary-lists} shows directly that both graphs are 3-choosable. The ordinary exterior preparation suffices. For mask 2664705 the conflict polynomial has a nonzero monomial with exponent at most three on the first lexicographic triple and at most two elsewhere. The single reservation from Appendix~\ref{sec:triangle-t4t6} suffices.

In the fourth orbit, mask 2656529, the first triple $Q$ consists of the three private points with $t_v=3$; the other private points have $t_v=2$. The conflict graph with vertex $Q$ removed is a triangular prism, and $Q$ meets all six of its vertices. The unused cross-group private pairs contain no triangle, so there is no one-exterior quadruple. Two reservations leave ten colours for the remaining exterior long lines. Keep all multi-exterior long lines while deleting one-exterior triples. If a row has at most six remaining long lines, a one-exterior triple in it has at most five conflicts at the centre and four at its other points. If it has seven remaining long lines, each is a triple and together they cover all 14 contacts at that exterior point. In particular no reserved line meets that centre, so the triple chosen below is among the lines still to be coloured. At most two of the three points of $Q$ can be covered by multi-exterior lines in that row, since there are at most two such lines and each meets just one interior point. Delete the one-exterior triple through one of the other points of $Q$; it has at most $6+1+2=9$ conflicts, since a point of $Q$ is in at most two exterior long lines. The row count then drops. Colour the at most three multi-exterior long lines first and reverse the deletion order. The row Hall argument then applies.

For $v\in Q$, let $r(v)$ count its exterior lines. If $r(v)=3$ then all three rows have a single-exterior line through $v$; if $r(v)=2$ it has exactly one such row, and the other line uses the pair of complementary exterior points. Two points with $r=2$ cannot have the same single-exterior row, since their other lines would reuse that complementary pair. For $r(v)=1$ there is no single-exterior line. Selected lines through different points of $Q$ in different rows are disjoint: they are pairs or $J$-triples, and possible intersection points $j_i$ have different indices. Write $\delta=9-\sum_{v\in Q}r(v)$. To leave a seven-colour list on $Q$, it suffices to save $4-\delta$ distinct blockers, counting each colour assigned to $s$ of its points as a saving of $s-1$. The following prescriptions never reuse a line.
\begin{itemize}
\item For $(3,3,3)$, take two disjoint bijections between the three rows and the three points, for a saving of four.
\item For $(2,3,3)$, assign one colour to all three using the forced row of the first point. Assign the other to the last two, in distinct unused cells, for a saving of three.
\item For $(1,3,3)$, use two colours on the last two points, swapping the two chosen rows. For $(2,2,3)$, share one colour between each of the first two points and the last, using distinct rows for the last point and avoiding the forced row for each colour. Either case saves two.
\item For $(1,2,3)$ or $(2,2,2)$ one saving suffices. Choose any two eligible points with different single-exterior rows. All other patterns need no saving.
\end{itemize}
Now colour the six prism vertices from three-colour lists: keep an induced square formed by two corresponding triangle edges and the two matching edges between them. Colour the other two vertices first. Each square vertex has one neighbour outside the square, leaving lists of size at least two. An even cycle is 2-choosable: use two alternating colours if all lists are the same two-set; otherwise trim to two-sets, start at an edge with unequal lists using a colour absent at its other end, then greedily traverse the other direction. Finally colour $Q$ from its seven-colour list against six neighbours.

\paragraph{The unique orbit each at $T=8$ and $T=9$.}
Use the full modular core for $T=9$ and remove $(0,0,0)$ for $T=8$. In the latter case only the three points of the omitted triple have $t_v=2$; the three edges of this triple are the only free private cross-group pairs. Thus there is at most one one-exterior quadruple for $T=8$ and none for $T=9$. Three reservations leave nine colours for the other exterior long lines. In a row there are at most three $J$-triples, at most one one-exterior long line using a free cross-group pair (any two of the three such pairs share a point), and at most two multi-exterior long lines. When $T=8$, first delete the one-exterior quadruple if present: it has at most five conflicts at its centre, and at most one per private point. Indeed each private point has now spent its other cross-group contacts and cannot lie both on a $J$-triple and on a multi-exterior line in addition to the quadruple, since that would require at least four exterior contacts. In a row of current long-line count at most five, any remaining one-exterior triple has at most $4+4$ conflicts. At count six the row contains three $J$-triples, one private-pair triple and two multi-exterior long lines. The private-pair triple uses two of the three private points of degree two, so at least one of the three $J$-triples uses a degree-three private point. Delete it with at most $5+2+1=8$ conflicts. At $T=9$ all rows start at count at most five. Colour the multi-exterior long lines and reverse the deletion order, then complete by Hall.

The three fictitious transversals $(0,0,1),(1,1,0),(2,2,2)$ partition the nine private points. Their nine cross-group pairs belong to nine different modular triples. Assign one reserved colour per fictitious transversal to single-exterior lines through its private points with $r(v)=3$, each selected line containing exactly one private point. A point with $r<3$ is omitted; any real triple containing such a point already blocks at most eight colours. For a point with $t_v=3$ and $r(v)=3$, all rows are eligible. For $t_v=2$ and $r(v)=3$, at least one row is eligible, since there are only two unused cross-group private contacts. A fictitious transversal contains at most two $t_v=2$ points. If both had the very same single eligible row, they would both spend their two remaining cross-group contacts in the same other two rows. Their mutual pair is spent in one of those rows. In the other row both would have to meet the third degree-two point, so the two lines in that row would be one and the same, spending their mutual pair again. This is impossible. Choose distinct eligible rows for the degree-two points first, then place the other points. The lines of one reserved colour are disjoint, as their only possible intersection points besides their distinct centres and private points are $j_i$ of distinct groups. Different colours never select the same line, since each selected line has only one private point.

Every real private triple now has a list of at least four. Either it has an omitted point with $r<3$, or a pair belongs to one of the fictitious transversals and shares a reserved colour. The conflict graph is an induced subgraph of $K_{3,3,3}$, which is 4-choosable by Appendix~\ref{sec:triangle-elementary-lists}. Colour the private triples from these lists.

\paragraph{Certificate scope.}
All six high-$T$ cases end in the same anchor-matching and residual-list argument of Appendix~\ref{sec:triangle-interior39}. The combined private-orbit verifier checks the 39 private orbits, the six high-$T$ identifications, the reserve combinatorics and the residual interior certificates. A separate implementation verifies the high private orbits, the boosted monomial for mask 2664705, the prism and modular reductions, and both allocation arguments. The combined verifier and the independent high-$T$ control are available in the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/6a65fa552d6cc8a4afe0455f39b2f42c477849fa}{pinned public companion}, as \texttt{f3\_all\_T\_verify.py} and \texttt{audit-f3-high-private-independent.py}, respectively. Their SHA-256 digests are:
\sh{843542f6d52ed8f989f1981c872d352e48a1a6bcf0518655cc0a1e3e21cedf0c}
\sh{4d8c4ca2cd89344fc425da301050ae2f7fe9bb82b390d6c5b0a909ad81e15145}
\par
The exterior argument is uniform within each private orbit; it does not enumerate exterior profiles. The list-colouring lemmas needed here are proved below. This is the $T\ge7$ step of the main proof of Theorem~\ref{thm:triangle-full}.

\subsection{Elementary list-colouring lemmas for the triangle}
\label{sec:triangle-elementary-lists}
For the previous proof it suffices to show that $K_{3,2,2}$ and $K_{3,3,1}$ are 3-choosable and $K_{3,3,3}$ is 4-choosable. We give direct proofs. Lists may be truncated to the stated size. First, if a graph on $n$ vertices is not $k$-choosable, there is an uncolourable assignment of $k$-lists whose union has fewer than $n$ colours. Indeed, fix an uncolourable assignment and use Hall to choose an inclusion-maximal nonempty set $S$ with $|L(S)|<|S|$, where $L(S)$ is its list union. Every set $U$ outside $S$ satisfies $|L(U)\setminus L(S)|\ge |U|$, by maximality. Hence all outside vertices can have distinct colours outside $L(S)$, so $S$ itself is uncolourable. Replace the outside lists by any fixed $k$-subset of $L(S)$; the resulting assignment is still uncolourable and has the required palette size.

Within a part, a pair of vertices can be merged into one, with list equal to the intersection of their lists. Distinct representatives of the new lists give a proper colouring of the original graph. When a triple part has no common list colour, the three pairwise intersections are disjoint, and the list of any merged pair is disjoint from that of its remaining vertex.

\paragraph{$K_{3,3,3}$ with four-colour lists.}
A common colour in one part can colour that whole part. For the remaining $K_{3,3}$ with three-colour lists, choose an induced square, colour the two other vertices first, then colour the even cycle: each square vertex loses at most one colour. Otherwise the preceding palette reduction allows a counterexample on at most eight colours, without a colour common to any part. In each part, twelve incidences on at most eight colours yield at least four colours appearing twice, none three times. In each of two parts choose a pair with intersection of size at least two and merge it, choosing distinct representatives for those two new lists. The third part has at least four repeated colours, so a pair can be merged with a representative avoiding the first two. The six resulting lists satisfy Hall: any subset only of merged vertices has the chosen representatives; any subset of size at most four containing an original vertex sees its four colours. A subset of size five or six contains both lists of one of the first two parts, which are disjoint and together have at least six colours.

\paragraph{$K_{3,2,2}$ with three-colour lists.}
A common colour in one part leaves two-colour lists on $K_{2,2}$ or $K_{3,2}$. The former is an even cycle. In the latter, if the lists of the two-vertex part intersect, give both that shared colour. If they are disjoint there are four ordered choices of one colour from each; each of the three remaining vertices forbids at most one choice, so one works. Otherwise a counterexample may be taken on at most six colours and with no part having a common colour. Merge a pair sharing a colour in the triple part, which exists by counting its nine incidences. Any Hall subset of size at most three sees enough colours (including the merged vertex alone). Both lists from an unmerged two-vertex part have disjoint union of size six. A subset of size four or more containing neither such pair has size four and contains both disjoint lists of the merged part, with union size at least four. Hall applies.

\paragraph{$K_{3,3,1}$ with three-colour lists.}
A common colour in a triple part leaves two-colour lists on a star, which can be coloured centre first. Otherwise a counterexample may be taken on at most six colours without a common colour in either triple part. In each triple part at least three colours occur twice. Merge a pair in each triple part with distinct representatives. If some pairwise intersection has size at least two, choose it for one merge, and the two lists in that part alone then see at least five colours. The other part has at least three repeated colours to choose a different representative. In the remaining case all pairwise intersections in both parts are singletons, with three different colours in each part. In each triple part its vertices have two shared colours each and one exclusive colour each. Its three possible merges hence give three distinct four-colour unions, as well as distinct representatives. Fix the first merge; in the second triple part avoid the one possible equal representative and the one possible equal four-colour union. Thus the lists of the two parts together see at least five colours. Hall on the resulting five lists follows: a subset of at most three is immediate; four lists include both disjoint lists in one merged part and see at least four colours; all five see at least five.

\subsection*{Historical alternative: union with earlier finite checks}
The earlier union proves the same triangle statement by using the low-$T$ result for $T\le6$ and the following earlier exterior bands for $T\ge7$. Their pinned sources are in the \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/2bd3b2daecd94c48e8cfc5a68ade39a990bd42b3/appendices/n15-f3-triangle/README.md}{historical triangle appendix}. This is a separate route for the exterior step, sharing the low-$T$ input, not a second independent proof of every ingredient.
\begin{center}\small
\begin{tabular}{@{}rll@{}}
$T$ & Exterior count $e$ & Archived coverage \\\hline
7 & $0\le e\le4$ & General low-exterior cuts, any private core \\
7 & $e=5,6$ or $e\ge12$ & All four seven-triple cores in those bands \\
7 & $7\le e\le11$ & Four-core reconciliation, twenty core-and-band cells \\
8, 9 & all admissible $e$ & Two dense-core checks \\
\end{tabular}
\end{center}
This partitions the remaining admissible count pairs. The two large seven-triple cuts account for 9,418,506 and 88,707,560 checked marked profiles, respectively; the dense-core checks account for 1,834,288 and 21,578. The counts in the 20 middle cells and the separate seven-triple bands agree with the independent Burnside receipt; the computations also check actual colourings. These are existing certified computations, not new replays for this version and not counts of unmarked spaces. No triangle profile is left out of the union.

The table and the archived cuts below, the triangle table in Appendix~\ref{sec:triangle-historical-table}, and the mask-specific work in Appendix~\ref{sec:triangle-historical-masks} are historical evidence. They are not prerequisites for Theorem~\ref{thm:triangle-full} or Theorem~C. In particular the missing standalone receipts for the even tranches of mask 528 have no role in either theorem.

\subsection{Previously archived cuts}
\begin{theorem}\label{thm:triangle-four-marks}
Let $L$ be a finite linear space on $15$ points with exactly three quintets, no larger line, and three distinct pairwise intersections among the quintets. If $L$ has at most four further lines of size three or four, it has a proper line colouring with at most $15$ colours.
\end{theorem}

\begin{proof}
Label the points bijectively by $\mathbb{Z}/15\mathbb{Z}$. Give every long line a colour $c$ such that $x\mapsto 2c-x$ preserves it, and give intersecting long lines distinct colours. Give each genuine pair $\{u,v\}$ the colour $(u+v)/2$. Two distinct genuine pairs at $u$ cannot then have the same colour. If a genuine pair at $u$ had the same colour $c$ as an incident long line, its other endpoint $v=2c-u$ would also lie on that line, contradicting the uniqueness of the line through $u,v$. Thus the reflection certificates yield proper full-space colourings.

To enumerate the domain, fix three labelled anchor quintets. The point blocks are the three private triples $B_0,B_1,B_2$, the exterior triple, and the three distinct intersection points $j_i$, with $j_i$ the intersection opposite anchor $i$. A legal mark is a triple or quadruple meeting each anchor in at most one point. Collections of marks are legal if every two meet in at most one point. A legal collection completes uniquely by filling uncovered pairs with genuine pair lines.

For a fixed ordering of marks use the point mask that records the marks containing each point. The profile records the multiset of masks in each $B_i$ coupled to the mask at $j_i$, along with the exterior multiset. Sort the coupled blocks and minimize over orderings of marks. Equal profiles give an isomorphism: match the coupled blocks, then match points with equal masks inside each block. Conversely, an anchor-preserving isomorphism preserves the profile. Enumeration extends one representative per profile by every possible compatible mark and then applies the same quotient. It is exhaustive by induction: transport the first marks to their representative and transport the final mark along with them.

The exact companion check for $0,1,2,3$ marks examines respectively $1$, $11$, $118$ and $1{,}749$ profiles using nine fixed reflection layouts. The companion check for four marks uses 37 fixed layouts and verifies a complete colouring on all 105 pairs for every one of its $29{,}156$ profiles. None is uncovered. An independent count using Burnside's lemma averages the compatible fixed mark sets over the $7{,}776$-element anchor stabilizer on the domain of $373$ legal marks. It agrees on every count. For four marks the counts by number of quadruples, from zero to four, are $5{,}760$, $12{,}322$, $8{,}520$, $2{,}336$, and $218$. The orbit count checks the domain, not the individual colourings. These are exact finite proof checks over the marked profiles, not sample runs.
\end{proof}

The frozen GitHub commits contain the full notes, executable verifiers, receipts and checksums for \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/a66757ef9f43c71601a74530b422cb17814068e1}{zero through three marks}, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/1ba35c2bea681029d5d191e26aaf2a3a36385a83}{first independent orbit count}, and \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/f04d10583e70f89e468b3abeae5249b5f074df9c}{exactly four marks with the extended orbit count}. This first bound does not cover five or more extra long lines. It does not change the results on sextets or settle Problem~\#19. The separate path theorem in Section~\ref{sec:v08-path} still applies regardless of the additional long lines in that path geometry.

\subsection{At most two exterior long lines}
\begin{theorem}
Under the same order, anchor, and intersection assumptions, let $E$ be the three points outside the quintets. If at most two additional long lines meet $E$, then the space has a proper line colouring with at most $15$ colours, for every private core allowed by linearity.
\end{theorem}

A long line disjoint from $E$ that is not an anchor must be a private transversal triple: a line through an intersection point $j_i$ can use only one further interior point, from $B_i$, and a line avoiding all $j_i$ can use at most one point per private block. The private triples form a partial Latin square of order three. Generate all $11{,}776$ labelled partial squares and quotient by the $1{,}296$ anchor-preserving permutations on the interior points to obtain $39$ representatives. For each representative quotient its compatible exterior marks by its stabilizer, including all permutations of the exterior points. For a pair of exterior marks the quotient treats both orders whenever they give the same first representative. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/0d13a95bb5290c37eb026551531b4b6bc2e8247e}{exact proof bundle} gives the transporters and includes one explicit colouring for every required representative. The verifier exhausts the table and validates all 105 pairs and all incident colours in each row. There are $39$, $1{,}090$, and $29{,}190$ marked orbits for zero, one, and two exterior marks, respectively, for $30{,}319$ literal checks.

An \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/676fad9318e693e947315d18b238b842da0fd89b}{independent joint Burnside calculation} reproduces all 30 cells by the number of private triples and the number of exterior long lines. It counts fixed compatible families over the full anchor stabilizer, without using the witness table or the other verifier's canonical representatives. As above, it checks the domain rather than the individual colourings.

Write $T$ for the number of private triples and $e$ for the number of exterior long lines. The covered regions overlap; counts from different verifiers are not added.

\subsection{Exactly three exterior long lines}
\begin{theorem}
With the same hypotheses on the quintets, every configuration with exactly three additional long lines meeting $E$ is $15$-colourable, for every private core allowed by linearity.
\end{theorem}
For a fixed private representative, normalize an exterior mark with the least one-mark orbit first. Minimize the unordered remaining pair under its stabilizer, also checking the alternatives when another mark has the same first orbit. This gives one representative of every legal three-mark orbit. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/815531570db2e6d121b10f9611e79baffe407df2}{exact verifier and receipts} test $684{,}481$ representatives. A deterministic greedy construction with a fixed restart sequence produced a colouring for every one; only 26 needed a second attempt. A separate literal check verifies every incident colour and all 105 pairs for every colouring. An independent Burnside computation agrees on the orbit counts for each number of private triples. The tested construction is not claimed to succeed beyond this domain.

These first slices are kept separate below from the larger four-exterior and unrestricted-exterior cuts.

\subsection{Four exterior lines, dense private cores, and J triples}

\paragraph{Four exterior lines.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/03e11065604a80e85e857319013493389b225300}{four-exterior proof} uses the same private-core quotient and least-first-mark transporter argument, now minimizing a sorted triple of remaining marks and checking every tied choice of the first mark. The audited interval replay validates all $11{,}328{,}629$ representatives, with 124 second attempts and none without a checked colouring. The exact replay checks the colouring of every 105-pair space. A separate \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/4d602e083e4e09af74b521debeba14604bb17598}{Burnside calculation} verifies the ten cells indexed by $T$ without canonical representatives or transporters.

\paragraph{Eight or nine private triples.} If $T=8$ or $T=9$, there is one private core representative in each case. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/d069ec3b67413140d1c34f30421e06d7ee0e3b58}{dense-core proof} exhausts compatible exterior families without imposing a bound on $e$, and checks literal colourings on $1{,}834{,}288$ and $21{,}578$ profiles, respectively. A single profile needed a second construction attempt. The same independent annex reproduces every exterior-count band, beyond the overlaps with the preceding slices.

\paragraph{At most one exterior line outside the J triples.} A J triple has form $\{j_i,b,y\}$ for $b\in B_i$ and $y\in E$. Once the private core and the possible exceptional line are fixed, J triples containing $j_i$ correspond to a partial matching between $B_i$ and $E$, restricted by compatibility with the exception. Matchings at different $i$ are independent because their triples can share only the exterior point. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/3f86e2c1bc5ab55b6427af140052f3e7561ce2d2}{proof and exact verifier} quotient the matching unions by the stabilizer of the private core and exception. It verifies $64{,}201$ colourings with no exception and $4{,}123{,}994$ with one. Independent Burnside counts reproduce every cell by $T$ and number of exceptions, without relying on the literal checker.

\paragraph{Seven private triples in selected exterior bands.} For $T=7$ there are four private core representatives. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/8d1f418545b441012e9553e28e43905d132ab384}{proof, verifiers and receipts} split the exterior marks into those using at least two points outside the anchors, those using one such point and no quintet intersection, and the remaining J triples. They normalize each layer under the stabilizer of the preceding layers. For $e=5$, $e=6$, or $e\ge12$, the literal C++17 check verifies all 105 pairs and incident colours in $9{,}418{,}506$ profiles; there were 16 discarded construction attempts. Independent Burnside counts agree in every verified band. The count also covers other bands and is not a colouring certificate for them.

\paragraph{One seven-private core, all exterior families.} Independently replaying six disjoint intervals of the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/f4e4ef4340e27bdd6f065b9383cab3ac59ecd069}{checker for private mask 2656529} verifies all $14{,}805{,}534$ colourings on that core; every exterior-count band agrees with the Burnside table. The independent replay covers all interval results, not the monolithic footer. The $13{,}338{,}787$ profiles at $7\le e\le11$ are a subtotal before accounting for overlap with the J-triple cut.

\paragraph{The seven-private core 305418.} A separate \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/ef9be86d07b523d34cdf14c55d7f2dcd96370cf4}{sixteen-interval replay} verifies $33{,}613{,}591$ literal colourings for $7\le e\le11$ on this core. The five totals agree with Burnside; $31{,}890$ profiles overlap the earlier cut with at most one exterior long line outside the J triples.

\paragraph{All four seven-private cores in exterior bands seven through eleven.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/742554265cd58dbdc191dac94c4f99529e2535be}{combined audit} covers all 20 disjoint mask-and-band cells at $7\le e\le11$. It agrees with independent Burnside counting in every cell. Of $88{,}707{,}560$ verified colourings, $73{,}037$ profiles were already covered by the J-triple cut, leaving $88{,}634{,}523$ outside that cut. These counts refer to marked orbits, not unmarked spaces, and include the two cores already discussed. This range, together with the separately verified exterior bands, completes $T=7$.

\paragraph{Exactly six private triples and five exterior lines.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/39132aaeec6aeef7397a0cc453405ab9195fb43f}{fourteen-interval audit} checks $7{,}661{,}542$ literal colourings on seven private cores. Independent Burnside counts agree on each core. Of these profiles, $127{,}296$ already belong to the cut with at most one exterior long line outside the J triples, leaving $7{,}534{,}246$ outside that earlier cut.

\paragraph{Exactly six private triples and six exterior lines.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/3d8d97f00a886ee1b1f9a552ef8bb5bfe9089986}{twenty-interval audit} verifies $39{,}658{,}788$ literal colourings on the seven private cores. The results agree with Burnside on each core. Of these profiles, $200{,}824$ belong to the earlier J-triple cut, leaving $39{,}457{,}964$ outside that cut. This slice is disjoint from the one with five exterior lines.

\paragraph{The high exterior bands on six-private core 2656416.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/7b9a2fe0f013b4218ef043567126ab2adde6ed97}{eighteen-interval audit} checks $45{,}586{,}649$ colourings for $7\le e\le19$ on this one core. There are at most $19$ exterior long lines: the anchors and private triples leave $57$ unspent pairs, and each exterior long line uses at least three pairs. A separate domain count and independent Burnside counting agree band by band. There are $4{,}695$ profiles in the earlier J cut and $45{,}581{,}954$ outside it. The earlier exterior bands complete this one core, not all of $T=6$.

\paragraph{The high exterior bands on six-private core 43169.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/eec6c477004efbbeb561d7fe0ee740cd08d877ec}{twenty-four-interval audit} verifies $61{,}615{,}357$ colourings, with eight discarded attempts. The separate domain count and independent Burnside count agree in every band; $e=17,18,19$ have empty domains. This is the second complete six-private core when its separately verified lower bands are included. The overlap with the earlier J cut is $13{,}582$, leaving $61{,}601{,}775$ outside it.

\paragraph{The high exterior bands on six-private core 2656528.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/a2f019b486a479c0d4a44a601e63c4ae94b3ceac}{39-interval audit} covers all families on this core with $e\ge7$. It matches all 301 first-layer rows and checks $121{,}556{,}579$ literal colourings, with 19 discarded attempts. The Burnside and domain counts agree, with no admissible profiles at $e=18,19$. The earlier cut with at most one exterior non-J line contains $12{,}818$ of these marked profiles, so $121{,}543{,}761$ lie outside it. Together with $e\le6$, this completes core 2656528, not the whole six-private family.

\paragraph{Exactly five private triples and five exterior lines.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/7282bcc16c3bfd3cba9f9770256ce428cc7886fb}{148-interval audit} verifies $25{,}548{,}310$ literal colourings on nine private cores. Separate counting and independent Burnside agree. The earlier J cut contains $240{,}613$ of these profiles; $25{,}307{,}697$ lie outside it. This verifies only $T=5$, $e=5$.

\paragraph{Exactly five private triples and six exterior lines.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/6a027e378d77546e14e118f03c5d6a595bf7e9e2}{381-interval audit} checks $155{,}844{,}504$ literal colourings across all nine private cores. Independent Burnside counts agree. The earlier J cut contains $382{,}631$ of these marked profiles; $155{,}461{,}873$ lie outside it. Together with the earlier bands, this covers $e\le6$ for $T=5$, not the remaining exterior bands.

\paragraph{At most four private triples and five exterior lines.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/6b9a16a1356caa6bf8ef89f1a1772f2053c64482}{independent audit} checks $89{,}016{,}614$ literal colourings on 17 private cores, all with at least two exterior lines outside the J triples. The 66 colour intervals and 66 count intervals agree with the producer, and Burnside agrees in all 68 target cells. The zero and one non-J cases were already covered by the earlier J cut. Together with the earlier exterior bands, this covers $e\le5$ for $T\le4$, not $e\ge6$.

\paragraph{Exterior band seven on six-private core 272650.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/0a92a6ea1092f72a8e8971894671b27a13255217}{five-window audit} covers the $e=7$ band and matches Burnside on all 1,319 first-layer rows. Of the $37{,}550{,}129$ literal colourings, $48{,}882$ profiles are already covered by the earlier J cut, leaving $37{,}501{,}247$ outside it. This particular audit is confined to $e=7$ on core 272650.

\paragraph{Additional checked exterior bands.} In the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/6c74a13700dbd094de7a4ab868b96eb5453d669f}{six three-quintet triangle audits}, outside the earlier cut with at most one exterior non-J line, all marked profiles in the following bands receive literal colour checks. The total and overlap columns count marked profiles, not distinct unmarked spaces. Each overlap is counted once and is not new coverage.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
Band & Total & Overlap & Outside earlier cut\\ \hline
$T=6$, 267348, $e\ge7$ & 128,909,279 & 27,641 & 128,881,638\\
$T=6$, 272482, $e=7$ & 33,623,437 & 47,885 & 33,575,552\\
$T=6$, 305312, $e=7$ & 36,252,073 & 46,464 & 36,205,609\\
$T=6$, 272650, $e=8$ & 83,045,554 & 23,378 & 83,022,176\\
$T=5$, $e=7$ & 624,985,377 & 344,919 & 624,640,458\\
$T\le4$, $e=6$ & 690,406,868 & 596,861 & 689,810,007\\
\end{tabular}
\end{center}
The 267348 bands cover all 18 intervals and complete the fourth of the seven $T=6$ cores when combined with the lower bands. The 272482, 305312 and 272650 new bands contain six, five and eleven intervals, respectively. The $T=5$ audit covers all nine cores in 103 intervals; the $T\le4$ audit covers all 17 cores in 292 intervals. These are independent replays with separate domain reconciliation.

\paragraph{Version 0.11: exterior band eight on six-private core 272482.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/e6598811149e087f411c6b0a31dc816c570102e3}{complete audit} spans all 1,348 first-layer rows in twelve disjoint intervals. Of 74,966,266 marked profiles, 22,890 belong to the earlier cut with at most one non-J exterior line, leaving 74,943,376 literal colourings newly checked in this band. A separate Burnside calculation reproduces all three classes: 171 with no non-J exterior line, 22,719 with one, and 74,943,376 with at least two. The interval audit index identifies each of the twelve independent favourable verdicts. This extends only core 272482 through $e=8$.

\paragraph{Version 0.11: exterior band eight on six-private core 305312.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/f05f75c63e70917d8f6735ad7da2a4a811fdc85d}{complete audit} covers 1,381 first-layer rows in twelve disjoint intervals. Of 84,358,894 marked profiles, 22,182 belong to the prior band with at most one non-J exterior line; the remaining 84,336,712 receive literal colour checks. The twelve interval verdicts are separate; the last interval has a fresh independent replay and per-row Burnside count, and the assembly reconciliation matches all rows. This only extends core 305312 through $e=8$.

\paragraph{Version 0.12: nine exterior lines on six-private core 272650.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/7fc39b83acea1a4923b4bd949a55966cc07f6194}{independent audit and reproduction package} cover all 1,319 first-layer representatives in 17 disjoint windows. The 70 colour replay intervals account for 1,455,229 compatible $(M,P)$ states and 121,916,987 marked profiles checked. Seven construction attempts were discarded before success, and no profile lacked a witness. Independent Burnside counts agree in every first-layer row. The prior cut with at most one exterior non-J line overlaps 5,507 profiles (21 with none and 5,486 with one), leaving 121,911,480 outside it. This extends core 272650 through $e=9$ only.

\paragraph{Version 0.12: eight exterior lines on all five-private cores.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/57c596bc8aeb6df11b78cf4b74d3fdf7bd0326ac}{nine independent core audits and reconciliation} cover 10,427 first-layer representatives and 51,963,150 compatible $(M,P)$ states in 182 disjoint intervals. Count-only and independent Burnside enumeration agree on the three overlap classes per core. Of 1,676,614,374 marked profiles, 165,960 are in the prior cut (1,023 with no exterior non-J line and 164,937 with one). All 1,676,448,414 profiles outside that cut passed literal checks of the 105 pairs and proper incidence colours. There were 317 discarded attempts and no missing witnesses. The joint reconciliation brings together the separate core audits; it is not a second colour replay. Together with the earlier bands, this covers $e\le8$ for $T=5$.

\paragraph{Combined coverage.} The previous triangle bounds and the additional exact rows in Section~\ref{sec:v013} must be read together. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/b46aa331e170f5c51e6b4f5789bbb72d71d62874}{public 344336/$e=9$ audit} and the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/373eba31d52ae456a7cd4813dfb3f7638f3f4faa}{public exact $T=4,e=7$ audit} are prior evidence; the latter makes no claim for $T<4$. The arithmetic register, geometric predicates, and covered marked profiles are different units. No result here settles order 15 globally.

\section{Two disjoint quintets: finite, dense and lifted branches}\label{sec:v10-f2}
Let $A,B$ be the only quintets in a 15-point finite linear space, with $A\cap B=\emptyset$ and $W$ the five remaining points. Suppose that every additional long line meeting $A\cup B$ is a triple with one point in each of $A,B,W$. For each exact number $\tau=0,\ldots,15$ of such transversals, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/9ee809bba7a6e9a91b5b10196a2040f9afd803b8}{independent audit} verifies a proper line colouring with 15 colours. The four torso forms in $W$ give 31 labelled torsos. Both private-defect bands are checked, including repeated $W$ centres where compatible. There are 844,398,770 audited profiles, not isomorphism classes of full spaces, and the argument does not require Latin completability. Other exterior long lines, secants and additional quintets are outside this theorem. Here $\tau$ counts transversals; $m$ elsewhere denotes all lines.

\paragraph{The high-defect complement at $\tau=16$.} In the same no-lift domain with exactly 16 exterior transversals, suppose some private point occurs in at most one transversal. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/ab50c05db7aaf04dadbb119a04d4cb844edce154}{analytic proof} covers this case; its 122,346 literal controls are sampled checks and not a census. The earlier low-defect proof covers the complement in which each private point occurs in at least two transversals. With the separately checked 17 to 21 bands, the full no-lift range $0\le\tau\le21$ is covered. The final no-lift band $\tau=22,\ldots,25$ is proved separately below.

\paragraph{Exactly one lifted line.} The same \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/ab50c05db7aaf04dadbb119a04d4cb844edce154}{analytic release} also treats the separate domain $18\le\tau\le23$ in which, besides the anchors, the arbitrary compatible torso and the $\tau$ transversal triples, there is exactly one other long line of type $a+2W$, $a+3W$ or $a+b+2W$ up to exchange of the anchors. The notation specifies one or two private points and the indicated number of exterior points. The sampled controls total 156,492 at $\tau=18$, 70,612 at $\tau=19$, and 29,184 at $20\le\tau\le23$. These numbers are not counts of all admissible profiles. Neither a second lifted line nor another exterior type is included.

\subsection{No lifted line: 22 to 25 transversals}\label{sec:f2-dense-nolift}
\begin{theorem}
Let a 15-point finite linear space have exactly two disjoint quintets $A,B$ and no longer line. Let $W$ be the other five points. Suppose every other long line is contained in $W$ or is a transversal triple, meeting $A,B,W$ in one point each. If there are $22\le\tau\le25$ transversals, the space is 15-colourable.
\end{theorem}
\begin{proof}
Give the anchors different colours $\alpha,\beta$. Greedily colour the transversals from the other thirteen colours: at most five transversals meet any point, so each transversal meets at most twelve others. Write $t(v)$ for the transversal count and $d(v)=5-t(v)$. The sum of the defects in each part is $k=25-\tau\le3$. Between any two parts the genuine pair graph has degree $d(v)$ at $v$.

\emph{Colouring the torso on $W$.} If no pair is prescribed, lists on torso pairs start with at least five colours. The long lines of the torso are absent, one triple, one quadruple, or two triples meeting at one point. Indeed three linear triples would occupy at least six points, and with a quadruple every other long line could use at most one point of it and the sole point outside it.

Use the following elementary list lemma. The complete multipartite graph with $h$ parts of size two is $h$-choosable. If two vertices in one part share a list colour, give it to both, delete it from all other lists and induct. Otherwise the two lists in each part are disjoint. A family of at most $h$ lists sees at least $h$ colours; a larger family contains both lists in one part, so sees at least $2h$. Hall colours all vertices distinctly. It follows that the pair-only torso $K_5$ can be edge-list-coloured: the modular reference colouring $ij\mapsto i+j$ in $\mathbb Z/5\mathbb Z$ partitions its edges into five disjoint-edge pairs. If there is a quadruple, give it $\alpha$ and colour the four remaining star edges with lists of size at least four. If there are two triples, give them $\alpha,\beta$; the remaining $K_{2,2}$ edges have lists of at least three and colour greedily. If there is one triple, give it $\alpha$ and colour the pair off it. The remaining $K_{3,2}$ has list sizes at least three. Its conflict graph is a triangular prism, of degree three and connected after deletion of a vertex. Trim lists to size three. If equal, use a proper three-edge-colouring of $K_{3,2}$. Otherwise precolour one vertex of an adjacent pair from a colour not in the list at the other vertex $u$. In the prism with that first vertex deleted, colour in order of decreasing distance to $u$. Each vertex other than $u$ still has a closer uncoloured neighbour; at $u$ the first colour does not count against its list. Thus at most two colours are lost at each step.

\emph{A prescription for an exterior point of defect three.} Suppose $d(w)=3$ for $w\in W$, so $w$ is the only deficient point in $W$. Every $q\in W\setminus\{w\}$ has $t(q)=5$, since the defects of $W$ sum to at most three. Pair uniqueness means that its transversals meet all points of both $A$ and $B$. The three genuine neighbours of $w$ in each part therefore have defect one and exhaust that part's defect budget. The genuine $A$--$B$ pairs on the six leaves form a perfect matching, so just six of their nine cross-pairs are owned by transversals. Let $C$ be the set of ordinary colours used at all six leaves. Each leaf has four transversals, so $|C|\le4$.

A prescription is necessary only if $w$ is on no torso long line, $|C|=4$ and no colour of $C$ is already on a transversal through $w$. There is then a colour $c\in C$ missing at a point $q\in W\setminus\{w\}$. Otherwise each of the four colours appears on exactly four transversals, one through each exterior point other than $w$. Each such set of four transversals covers the three leaves in $A$ and the three in $B$, so at least two of them must meet a leaf in both parts. Four colours then own at least eight distinct cross-pairs among those six leaves, a contradiction. Give the genuine pair $wq$ colour $c$.

Finish the torso with this prescription by first colouring the four-point restriction off $w$. There is at most one long line there. If none, the pair lists have size at least four after the prescription, and the three perfect matchings of $K_4$ give the multipartite lemma. For a triple, give it $\alpha$ and colour its remaining three star edges from lists of size at least three. For a quadruple use $\alpha$. Each of the three remaining pairs $wv$, $v\ne q$, had at least $15-2-5=8$ colours before torso restrictions. It loses at most three at $v$ from the four-point restriction and at most three at $w$ from previously assigned pairs there. Thus the prescribed torso can always be coloured.

\emph{Exterior stars and final pairs.} After the torso, a private--exterior pair $vw$ has at least $d(v)+d(w)$ colours: subtract its one anchor, $t(v)+t(w)$ transversal colours and at most four torso colours at $w$. If an exterior centre of defect at least two exists, process it first; there can be at most one.
\begin{itemize}
\item If $d(w)=2$, the four edges have lists of at least three. If $w$ used an anchor colour on a torso line, edges to that anchor share a forbidden colour and have at least four choices. Otherwise a list to $A$ contains $\beta$ but not $\alpha$, and a list to $B$ does the opposite. Thus the four lists do not all coincide with a three-element set, and Hall applies.
\item If $d(w)=3$, the six lists each have at least four choices. A subset of at least five uses both sides, so neither anchor colour is forbidden by all its leaves. At most four ordinary colours can be forbidden by all leaves of a five-subset; at most six are forbidden at $w$. The union thus has size at least five. For all six lists, the common forbidden ordinary set at the leaves is $C$. If $|C|\le3$ or $w$ lies on a long torso line (and sees at most three torso colours), the same subtraction gives six choices in the union. In the other case at least one colour in $C$ is already forbidden at $w$, by the transversal colouring or by the prescribed pair, so the union has at least $15-6-4+1=6$. Hall applies again.
\end{itemize}
Every remaining exterior centre that has any edges has defect one, so it has two edges to private leaves. At a leaf $v$ at most $d(v)-1$ earlier exterior stars contributed colours, leaving at least $d(v)+1-(d(v)-1)=2$ choices on its edge. Finish each two-edge star with distinct colours. For the genuine $A$--$B$ pairs, each endpoint now forbids at most $1+t(v)+d(v)=6$ colours. The lists have size at least three, and the bipartite degree is at most $k\le3$. Apply Galvin~\cite{galvin}.
\end{proof}
The independent line-by-line review accepted this proof, including the six-leaf prescription. The numerical classification of the torso gives 31 labelled torsos, not a census of complete spaces. Together with the previous $0\le\tau\le21$ cases, the theorem covers the entire no-lift domain, since pair uniqueness between $A$ and $B$ gives $\tau\le25$. No statement follows for intersecting quintets or for extra long lines meeting an anchor and two or more exterior points.

\section{Frozen arithmetic register cut}\label{sec:v10-reg}
\paragraph{Bridge from the 6,273-key snapshot.} Match the stable key $(m,z,a_3,\ldots,a_{15})$ in Section~\ref{sec:order15register} to the frozen input of this appendix. The snapshot's project-audit grade and its mathematical disposition are different columns. Of 2,580 keys graded open, 296 already have a published or direct closure; 2,284 are marked as needing completion or external evidence. The 2,167 keys used here are exactly those 2,284 minus 117 keys of maximum line size five with exactly four quintets (112 at $z=0$ and five at $z=1$). No other keys enter this subset.
\begin{center}
\begin{tabular}{@{}lr@{}}
\textbf{Stage} & \textbf{Keys} \\\hline
Full Section~\ref{sec:order15register} snapshot & $6{,}273$\\
Double-verified / producer-only / project-audit open & $3{,}436/257/2{,}580$\\
Open after setting aside published/direct closure & $2{,}284$\\
Appendix base after setting aside the four-quintet block & $2{,}167$\\
After independently audited keyed promotions & $2{,}091$\\
After the two disjoint arithmetic exclusions & $2{,}015$
\end{tabular}
\end{center}
The five omitted $z=1$ keys are covered by the six-distinct-meetings root in Theorem~\ref{thm:four-quintet-roots}. Omission is not a colouring verdict for the 112 $z=0$ keys. The separately proved concurrence root completes the geometric union. That later theorem does not change how the historical omissions were computed or imply any count of realizable profiles. The comparison uses the snapshot key table and appendix inputs, not an inference from the aggregate counts.

The \href{https://github.com/nicogarrr/erdos-19-efl-n15/commit/66f245677fa4fb7697cb25afdedc4f969bef2d58}{canonical files and verifier} fix a base of 2,167 keys in the register disposition requiring completion or external evidence. The 76 audited whole-key promotions (30 from the three-quintet triangle and 46 from the separate archive branch labelled W9) are distinct; they leave 2,091 keys before arithmetic exclusions. Another 51 violate the union bound for a sextet and four quintets: five lines with at most one point in each pairwise intersection require at least $6+4\cdot5-\binom52=16$ points. The remaining 25 exclusions are disjoint from those 51 and from the promotions. Write $h=15-z$ for the long-line support size, $M$ for its uncovered pairs and $E$ for incidences on even long lines. If $h$ is even, at least $h-E$ points have odd degree in the pair leave, giving $2M\ge h-E$. The 25 keys violate this bound. The resulting 2,015 keys are residual arithmetic candidates, not realized spaces or a percentage of the conjecture. The exclusions are impossibility results, not colourings.

\clearpage
\section{Additional geometric families and finite checks}\label{sec:v013}
The results in this section leave the general 15-point case open. Each statement has its own geometric hypotheses. The companion directory \texttt{appendices/n15-v013} in the project repository contains the proof notes, exact domains, source, receipts, and replay instructions for this version. Its manifest separates retained production outputs, independent checks, and read-only reconciliations.

\subsection{An alternative proof for two intersecting sextets}\label{sec:secant-sextets-written}
This proof covers every 15-point finite linear space containing two intersecting sextets. It gives no additional family beyond Theorem~\ref{thm:two-sextets}. The disjoint case is not part of this argument.
\begin{proof}
Write the two sextets as $A\cup\{x\}$ and $B\cup\{x\}$, so $I=A\cup B$ has ten points and the exterior set $Z$ has four. Give the sextets distinct reserved colours and let $P$ be the palette of thirteen other colours.

\emph{Precolouring and order.} Precolour the union of the lines containing $x$ and a point of $Z$ and the lines containing at least two points of $Z$. There are at most $4+\binom42=10$ such lines, counting an overlap only once. Each meets $I$ in at most two points; those through $x$ avoid $I$. Call a line pure if it is contained in $Z$. Only pure lines may reuse the reserved colours.
\begin{itemize}
\item If there is no pure triple or quadruple, split the six pairs of $Z$ into three perfect matchings. Give the genuine pure pairs in two of the matchings one reserved colour per matching. If a pure pair exists, select one in advance, include its factor among those two and process one endpoint last. Otherwise the order is free.
\item If there is a pure quadruple, give it one reserved colour; the order is free.
\item If there is a pure triple, give it one reserved colour. If the fourth point $w$ has a pure pair to the triple, colour one such pair with the other reserved colour. Process $w$ first. Two different pure triples on four points would share a pair, so there cannot be another.
\end{itemize}
Give all uncoloured lines in the union distinct ordinary colours. The reserved repeats are on disjoint lines, so this is a proper precolouring.

\emph{Lists at an exterior point.} Process the four exterior points in the chosen order. An uncoloured line at the current point $z$ has no $x$ and no other exterior point. Its support in $I$ has one or two points, disjoint from those of the other lines in the star. Call the two-point support case transversal. If $t_0$ is the number of precoloured lines at $z$, $t$ the number there with an ordinary colour and $s$ the number of points of $I$ they cover, then $t\le t_0\le4$ and the star size satisfies $k\le10-s$. This follows by partitioning the four points $\{x\}\cup(Z\setminus\{z\})$ among the precoloured lines at $z$. Let $P_z$ be the ordinary palette with the $t$ colours at $z$ removed. Then $|P_z|\ge k$: if $s\ge1$, both bounds follow from $t\le4$; if $s=0$, the only potential obstruction is $t=4$. That would give three pure pairs at $z$, with at least one of them reserved by the selected matchings or, at the fourth point of the pure-triple case, by the specific reservation. A pure quadruple gives $t_0\le2$.

A point of $I$ on an uncoloured line in the star forbids at most three additional ordinary colours, one for each other point of $Z$ that could appear with it on an already coloured line. Lists therefore have size at least three, and those with just one point of $I$ have size at least six. Each colour in $P_z$ is excluded from at most six lists: the already coloured relevant lines of that colour are disjoint, use one or more of the other three exterior points each, and each meets at most two of the disjoint star supports.

\emph{Hall.} A nonempty subset of up to three lists is covered by the individual list bound. A subset of at least seven sees all of $P_z$. A subset of four to six containing a line with one point in $I$ sees at least six colours. Otherwise all the lines are transversal and their disjoint supports leave only subsets of four or five to check.

For five transversals we have $s=0$. If $t\le2$, every list has at least five colours. When there is no pure triple or quadruple, $t_0=4$ gives three pure pairs at $z$ and two reservations. When $t_0=3$, the partition of four points into three blocks has one block of size two; it must contain $x$, since otherwise its line would be a pure triple. The other two blocks give pure pairs, at least one reserved, so again $t\le2$. A pure quadruple already gives $t_0\le2$. If there is a pure triple, its three points have $t_0\le3$ with the triple reserved. At its fourth point $w$, processed first, all precoloured lines avoiding $w$ either pass through $x$ or are the pure triple, and hence miss $I$. The star lists at $w$ are then the whole of $P_w$.

For four transversals, $t\le3$ gives lists of size at least four. Suppose $t=4$ and a later centre $y$ remains. The precoloured line $yx$ avoids $I$ and the precoloured line $yz$ cannot meet any of the eight points on the selected transversals, since it is another line at $z$. Each other precoloured line at $y$ must contain one of the two exterior points distinct from $y,z$. At most two such lines cover at most four of the eight points. At some point of a selected transversal no already coloured line goes through $y$, so that transversal loses at most five colours rather than six and its list reaches four. If $z$ is last and a pure pair exists in the no-pure-long case, the order gave it a reservation. If there is no pure pair or pure long line, $t=4$ would give three distinct lines to the other points of $Z$, none through $x$, each spending at least one point of $I$; this makes $s\ge3$, inconsistent with four transversal supports. With a pure triple, the fourth point is processed first and all others have $t_0\le3$; a pure quadruple gives $t_0\le2$. This exhausts the four-transversal case. Hall now colours each of the four stars in turn.

\emph{The last pairs.} Only genuine $A$--$B$ pairs remain. At a point of $I$, each already coloured ordinary line uses a distinct contact in $Z$, so at most four ordinary colours are absent from its list. Each remaining edge therefore has at least $13-8=5$ ordinary colours, and its bipartite graph has maximum degree at most five. Galvin's bipartite list-edge-colouring theorem~\cite[Theorem~4.1]{galvin} completes the proof.
\end{proof}

\subsection{Two disjoint quintets with multiple elevated lines}
Let the maximum line size be five, let $A,B$ be the only two quintets, disjoint, and put $W=V\setminus(A\cup B)$. Apart from the anchors and the long lines wholly in $W$, suppose every long line is either an $A$--$B$--$W$ transversal or an elevated line meeting a private point and at least two points of $W$. Require at least two elevated lines, and let $\tau$ count the exterior transversals. Then the spaces at exactly 21 or 22 transversals admit a proper 15-line-colouring and 23 or more transversals are impossible. At 21 the proofs for exactly two and for three or four elevated lines are separate. At 22 the incidence budget forces two opposite-sided elevations with projections meeting at one point. Each private side has only $25-\tau$ unused transversal contacts. For $\tau\ge23$, two elevations cannot use the same side, yet opposite projections together require at least three units of defect on $W$, also exceeding $25-\tau$. The compatible torso on $W$ is arbitrary. These claims do not imply the corresponding secant, zero-elevation, or one-elevation cases. Written checks and finite examples are not a census.

\subsection{Complete finite checks in specified domains}
\paragraph{One quintet and total line count 77.} The only long lines in this result are one quintet, three quadruples and two triples. For $z=0$ and $z=1$ separately, classify the shared-point incidence signatures on the six long lines; each shared point consumes one slot on its incident lines and every pair of long lines occurs in at most one signature. The total of 23 incidences and support of size $15-z$ fix the loss at $8+z$. The private points fill the remaining slots, and every residual pair becomes a line. Permutations of equal-sized long lines give the group $S_3\times S_2$; two reconstructed spaces are isomorphic exactly when their signatures are in the same orbit. Independent enumeration and exact orbit matching cover 3,242 orbits for $z=0$ and 2,350 for $z=1$. All 5,592 literal colourings passed the pair-ownership and incidence checks. This closes the two exact arithmetic keys only; no new register total is inferred.

\paragraph{Historical three-quintet triangle checks.}\label{sec:triangle-historical-table} These checks are not used in the principal proof of Theorem~\ref{thm:triangle-full}. The rows below have three quintets with distinct pairwise intersections, no larger line, private-triple count $T$, the indicated core mask and exact exterior line count $e$. The target requires at least two exterior non-J lines. Counts are marked orbit profiles, not numbers of unmarked spaces. Each row reconciles its own disjoint intervals and witnesses. Count-only checks determine domain size; they do not certify colours.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
$T$ & Core mask & $e$ & Excluded overlap & Net profiles \\ \hline
3 & 522 & 7 & 28,615 & 222,757,743 \\
5 & 5393 & 9 & 3,372 & 208,036,136 \\
5 & 344336 & 10 & 52 & 46,686,037 \\
6 & 272482 & 9 & 5,443 & 111,679,417 \\
6 & 272482 & 10 & 511 & 110,673,057 \\
6 & 272650 & 10 & 507 & 118,377,629 \\
6 & 272650 & 11 & 0 & 75,091,644 \\
\end{tabular}
\end{center}
For 272650/$e=11$, the independently reproduced $M=0$ interval contributes 441,368 profiles once; historical material for that interval receives no credit. For 5393/$e=9$, the two exceptional rows are credited only through their disjoint split runs, never through the earlier over-ceiling full run. The pre-existing public 344336/$e=9$ and exact $T=4,e=7$ results are not new rows in this table.

\paragraph{Boundary of this cut.} The scoped $T\le4,e=7$ reconciliation counts 13 out of 17 core groups after the 522 result; the other four entries in that cut are census-only here. This is not a fraction of all order-15 spaces or a result at $e>7$. Other unlisted bands and geometries are not settled by this version. The fixed arithmetic register remains distinct from these geometric predicates and marked-profile counts.

\section{Historical checks for two exact seven-exterior triangle bands}\label{sec:triangle-historical-masks}
These archived mask-specific checks are not used in the principal proof of Theorem~\ref{thm:triangle-full} or in Theorem~C.
Consider the three-quintet triangle with distinct pairwise intersections, no larger line, private-triple count $T=2$, core mask $10$, and exactly seven exterior long lines ($e=7$). The target is the part with at least two exterior non-J lines, as in Appendix~\ref{sec:v013}. In this exact band, the count of marked profiles is $415{,}363{,}015$ before excluding the overlap with at most one exterior non-J line. The overlap contains $162$ profiles with none and $25{,}049$ with one, leaving $415{,}337{,}804$ net marked profiles, all with checked proper $15$-colourings.

The independent replays cover all $70$ original leaves. Their separate documentary assembly reconciles $96$ row receipts and $33$ agreements between frozen and Burnside root counts, including the recorded zero rows. The $68$ production leaves contribute $414{,}080{,}051$; the two separately replayed pilot leaves contribute $1{,}257{,}753$ and are counted only once. The assembly was not a further colour run or a new enumeration of the domain.

\paragraph{Separate evidence for mask 528.} In the triangle geometry this core has $T=2$ and the present band has $e=7$. Its marked-profile domain has $267{,}644{,}479$ gross profiles. Excluding $111$ with no non-J exterior line and $15{,}958$ with one non-J exterior line leaves $267{,}628{,}410$ profiles. The read-only closeout reconciles all 42 leaves, including pilot leaves 17 and 19 once each; reconciliation is not a colour verification. All 42 leaves were independently replayed at the time. Separate files survive for the pilot and odd tranches and for the contract review. For the even tranches the review outcomes and exact scope survive, but their original standalone independent receipt files have not been recovered. The producer receipts, exact sealed inputs, source and verifier allow all 42 leaves to be replayed from scratch. The bounded release test rebuilt both variants, verified all 42 input admissions, and freshly checked pilot leaf 17 and even-tranche leaf 22, jointly $6{,}731$ profiles. An intentionally wrong sealed total was refused and the restored run reproduced the exact positive output. This last test is not a fresh full replay.

The mask 10 result closes only the stated core-and-band predicate. In the fixed $T\le4,e=7$ block, $14$ of $17$ core groups have complete colour checks with the independent receipts intact: the $13$ in the version 0.13 cut and core $10$ above. Mask $528$ is a fifteenth historically checked group, but original standalone independent receipts for its even tranches remain missing; it is reported separately and not counted among the $14$ with intact receipt chains. Cores $672$ and $532$ do not yet have complete colour checks in that block. The tally is not a fraction of the arithmetic register, a census of all order-15 spaces, or a result for another exterior band.

\clearpage
\section{Earlier checks for the sextet and two-quintet family}\label{sec:655-history}
The full result is Theorem~\ref{thm:655-family}. The statements below record checks for parts of the family and retain their original hypothesis boundaries. They are not needed in the full proof. In the historical exclusion corollary, ``unresolved'' means not covered by these earlier checks, before the full theorem was proved.

\subsection{A rooted pilot for one sextet and two quintets}\label{sec:w0-rooted-pilot}
In a separate pilot the three marked anchors have sizes $(6,5,5)$ and cover the whole space, so no point lies outside their union ($W=0$). Their 16 incidences have exactly one repetition: an intersection between the quintets (root $QQ$), or between the sextet and a quintet (root $6Q$). No residual triple can meet the intersection: outside the two anchors through it a line could use at most one point of the third anchor. All remaining long lines are therefore private transversal triples. Let $t$ be their number; pair completion gives $m=73-2t$.

For $1\le t\le8$, the two rooted enumerations have 25,021 orbits with verified literal colourings, 5,905 of root $QQ$ and 19,116 of root $6Q$. An independently written auditor checked the labelled support and stabilizer-pattern partitions, with no missing or duplicate orbit under the declared groups, and rebuilt the 105 pair owners of each certificate to check the colouring. The counts are rooted, not a census of unmarked spaces. The pilot does not cover either one or two points outside the anchor union, or $t\ge9$, and gives no full-profile credit in the register. The archive, independent auditor and receipt are pinned by
\sh{60e6fd46da0830c6f75bceb2ae5f3b94919fae4fe8efbef67612cdb46948c8f0}
\sh{4b2eafa71b76bebb2bb7f907dd24c7528c73b15c6908ec430035c2cc3adef14b}
\sh{8aa105bf5393c188e2f6f30aed5af01e7d1aca9740e421db634139c13daca30e}

\subsection{Dense private triples in the remaining one-outside-point roots}\label{sec:655-dense}
\begin{historicaltheorem}
Suppose one sextet and two quintet anchors in a 15-point finite linear space leave just one outside point $y$. Let $\tau$ be the number of transversal triples using only private points of the three anchor groups. The space is 15-colourable if the anchors are concurrent and $\tau\ge13$, or if the sextet meets the two disjoint quintets at distinct points and $\tau\ge12$.
\end{historicaltheorem}
\begin{proof}
In the concurrent root let $A,B$ be the two four-point quintet parts and $C$ the five-point sextet part. The common point $x$ is on only one non-anchor line, $xy$. In the sextet-centred root let $A$ be the private sextet part and $B,C$ the private quintet parts, all of size four. The intersections $x_{AB},x_{AC}$ can have further genuine pairs only to the complementary group, apart from their line through $y$. The non-anchor long lines missing $y$ are private transversal triples in both roots.

Give the anchors distinct colours $\alpha,\beta,\gamma$. The lines through $y$ can be coloured distinctly from the 13 colours excluding $\beta,\gamma$, except that if there are 14 lines through $y$ they are all pairs, and one pair $yC$ is first given $\beta$. In choosing that pair prefer the C repair point described below if applicable. Each unfixed list has size at least 12 because only $\alpha$ can also be forbidden, and every 13 of the unfixed lines contains one missing the $A$ anchor. Hall's condition follows. The private triples have lists of at least nine colours after excluding the three anchor colours and the at most three colours at their points inherited from the $y$-lines. Their conflict graph has maximum degree at most nine, since each point is in at most four private triples. A clique in that graph has size at most seven: relative to one triple, the others fall into three groups by their intersection with it. If only one group is used it has size at most three. Otherwise any other group bounds each nonempty group by two, using the two points not on the reference triple. The only possible obstruction under the BKW degree-list theorem~\cite[Theorem~5]{bkw} would be a 9-regular Gallai tree, since every list has at least nine colours. A non-cut vertex of a leaf block has degree at most six (the block is a clique of size at most seven or an odd cycle), a contradiction.

First take $\tau\ge13$. A four-point group has no vertex of private triple-degree zero and at most one of degree one; the five-point concurrent group $C$ has at most one zero. Plan to finish with the $B$--$C$ and intersection--private pairs. The prospective residual degree of a private vertex is at most five minus its triple count for a four-point $B$ or $C$, and four minus its count for concurrent $C$. Thus degrees are at most four and each of $B,C$ has at most one vertex asking for four whose $y$-line does not already use an $A$ contact. For such a vertex, use the other group's reserved colour on a genuine pair to $A$ (there are at least three such pairs), unless it already sees that colour from the chosen $yC$ pair. Repairs in $B$ and $C$ use different colours; they are proper even if they share an $A$ vertex.

Now process the residual $A$ stars into $B\cup C$. A centre with $s$ private triples, $p$ repair pairs and $k$ contacts consumed by its $y$-line has $D=b+c-2s-p-k$ edges. The list bound is $8-s-p$ because the centre sees at most $2+s+p$ colours and the leaf at most five (anchor, $y$-line, and at most three other $A$ contacts). This bounds $D$ since $b+c\le9$ and $s\ge1$. A residual $B$--$C$ pair has a list of at least three colours (at most six forbidden colours per endpoint), or at least four when an endpoint asks for four: the $y$-line repeats an $A$ contact in the bound, or a repair shares a reserved colour across the edge. For intersection--private edges, the list bound is at least six and endpoint degrees are at most four. Bipartite BKW completes the colouring.

Finally take the sextet-centred root with $\tau=12$. If neither $B$ nor $C$ has a zero, each still has at most one private triple-degree-one vertex, so the repair rule remains valid. The star bound holds even at a zero in $A$ since $b+c=8$. If there is a zero $B_0$ in $B$, its other three vertices have triple-degree four, and each point of $A,C$ has degree three. The unused triple contacts in $A\times C$ are a perfect matching. Give its genuine pairs colour $\beta$, except at $C$ vertices already using $\beta$ on the selected $yC$ pair or whose $y$-line already supplies an $A$ contact. Thus every $B$--$C$ edge gains one colour over the baseline three, by shared $\beta$ or by the overlap of the $y$-line and an $A$ contact. Only $B_0$ can still ask for five. If $B_0$ asks for five its $y$-line consumes no $C$ or $x_{AC}$ contact. If it uses an $A$ contact it supplies a second saving. Otherwise it is a genuine $yB_0$ pair: use colour $\gamma$ on a genuine $A$--$B_0$ pair. This shared colour with $C$ is additional to the shared $\beta$ or to the saved $C$ incidence. The repairs may share an $A$ endpoint and use distinct colours, already counted in $p$. The intersection--private list bound is still six, sufficient even at degree five. With a zero in $C$ the argument interchanges $B,C$ and $\beta,\gamma$ (including the choice of precoloured $y$-pair). There cannot be a zero in both, as that would allow at most nine $B$--$C$ contacts in the private triples. Bipartite BKW finishes this case too.
\end{proof}

Here $\tau$ counts only private triples, whereas a global profile's $a_3$ counts all triples, including triples through $y$. The result gives no full-profile credit, does not cover two outside points, and uses no smaller-order colouring result. The audit of both $\tau\ge13$ bands is pinned by
\sh{c928559178ad5cee5f0033d55bef2d9495c1f452d5c516d3bdb2e702d74dfa2a}

The sextet-centred boundary $\tau=12$ was accepted in the separate review pinned by
\sh{4d523b75ba54f5e399b0fc9c67d0469e7d0d6a9783a229784ea15579924de4ac}

\subsection{Twelve complete $(6,5,5)$ profiles from two rooted waves}\label{sec:655-wave12}
\begin{historicaltheorem}
Every 15-point finite linear space with exactly one sextet, two quintets, no longer lines, at most two additional triples or quadruples, and at most one point on no long line, is 15-colourable.
\end{historicaltheorem}
\begin{proof}
Mark the sextet and the two quintets and count $w$ points outside their union. The 16 incidences force at least one repeat, and the three possible pairwise intersections allow at most three repeats, so $0\le w\le2$. For $w=0$ there is one simple intersection (either of two types). For $w=1$ there is one triple intersection, or two distinct intersections with either a sextet or a quintet as centre. For $w=2$ all three pairwise intersections occur and are distinct. This gives six rooted types. The two $w=0$ types and the quintet-centred $w=1$ type are covered analytically in Section~\ref{sec:655-three-roots} without a condition on extra lines.

In the remaining three types, enumerate sets of additional triples and quadruples by deleting candidate lines that repeat an anchor pair or a pair already used by another line. Unused pairs complete the space. Retain the stated support and take orbits under the permutations preserving the root and its groups. The independent auditor enumerated the labelled packings directly, checked the exact orbit sets by incidence fibres, rebuilt the pair owners, and verified every literal 15-colouring without running producer code. With $T$ extra triples and $Q$ extra quadruples, $m=73-2T-5Q$. For $T+Q\le1$ the three remaining roots give 24 certified orbits from 616 labelled packings; for $T+Q=2$ they give 163 from 52,134. The twelve exact profile keys are all covered by the analytic and enumerative pieces together. In particular, the zero count at $(m,z)=(73,0)$ is only in the three enumerated roots: the two $w=0$ roots realize the profile, which is not empty.
\end{proof}

The figures are rooted only. They are neither a census of all realizations nor unrooted isomorphism counts. No conclusion for $z\le1$ and $T+Q\ge3$ follows from these two waves. The two archives, independent auditor and receipt are pinned by
\sh{d6fa2810586765f8aff6d375c0ebe837660debf0eb227f1447defb5da417fde5}
\sh{bff6f1c50f96b8a566c30db14742901979f73e81401f595fa6ab143e20eabd98}
\sh{7d0a51ccb5549f2705cf2927f560114c3b09cdd10d60a677dc92ef2869c3e848}
\sh{d969953e0b9f9efcdfd7f0bc8d9d90ef87b2b2c9376f95e2ba3c59640a4a6858}

\subsection{Analytic finish for two exterior points on pairs only}
\begin{historicalprop}
When the $(6,5,5)$ anchors meet pairwise at three distinct points and both points outside their union are incident only to pairs, the space is 15-colourable for any number of private transversal triples.
\end{historicalprop}
\begin{proof}
Write $A,B,C$ for private groups of sizes $4,3,3$, and $x_{AB},x_{AC},x_{BC}$ for the intersections. Use distinct anchor colours $\alpha,\beta,\gamma$. For exterior points $y_1,y_2$, give $y_1y_2$ a non-anchor colour $\delta$, give $y_1x_{BC}$ colour $\alpha$, and give $y_1a_0$ colour $\beta$ for some $a_0\in A$. Finish the stars at $y_1$ then $y_2$, excluding $\alpha$ from the uncoloured edges. The first has 11 edges with palette 12, the second 13 edges with palette 13, and both have lists of size at least ten. For subsets larger than ten there is no common forbidden palette colour: an anchor forbids its colour at at most six leaves, and in the second star the first star can forbid that colour at at most one further leaf. Hall applies.

The private triples use the 12 non-anchor colours with lists of size at least six, after accounting for the exterior pairs. Their conflict graph has maximum degree six. A clique has size at most four: relative to a reference triple, neighbours meeting it at one point use distinct coordinates in the other two groups. If two branches of neighbours are nonempty, a triple in one can meet at most one in the other, through the third group. If only one branch is nonempty it has at most two triples. A list obstruction would be a 6-regular Gallai tree by BKW~\cite[Theorem~5]{bkw}, impossible at a non-cut vertex of a leaf block with clique size at most four.

Let $t(v)$ count private triples at $v$. In $B$ and $C$, cover all zero points by a matching of genuine $B$--$C$ pairs coloured $\alpha$: match zeros across first, then match those remaining on one side to unused points on the other. These pairs exist by the zero condition and $\alpha$ has not been used at small private points. Remaining $B$--$C$ edges have lists of size at least $7-t(u)-t(v)\ge3$; their degrees are at most three. Use bipartite BKW~\cite[Theorem~3]{bkw}.

Now leave just the $x_{BC}$--$A$ star for last. The other residual graph is bipartite between $A\cup\{x_{AB},x_{AC}\}$ and $B\cup C$. Small points see at most six colours (anchor, two exterior pairs, and one line for each of three opposite small contacts); intersections see at most four. Their mutual residual lists are at least five. On an $A$--small pair the list bound is $6-t(A)$ and the incident degrees are at most $6-2t(A)$ and $5-t(\mathrm{small})$. The only possible deficit occurs for $t(A)=2$, $t(\mathrm{small})=0$; $\alpha$ is then shared, raising the bound to five. When $t(A)=3$ there is no such edge. Use bipartite BKW again.

For the final four-edge star at $x_{BC}$, its centre has seen at most four colours and a leaf $a\in A$ at most $9-t(a)$. The endpoints share $\alpha$, so lists have size at least $3+t(a)$. The distinguished leaf $a_0$ also shares $\beta$, giving at least four colours on that edge. Hall applies to the star.
\end{proof}

This is exactly the two-outside-point root with register $z=2$, already verified separately. It uses no smaller-order colouring result, gives no additional credit to the $z\le1$ waves, and does not cover an exterior point on a long line. The accepted proof is pinned by
\sh{e1f39569ecc73dd822fa8bd6f4cf33ba0a24129b6097598cee179fbac5384158}

\begin{historicalcor}[Excluding the unresolved one-outside-point roots]\label{cor:655-exclude-w1}
Take the exact $(6,5,5)$ long-anchor predicate with $z\le1$. If $z=1$, its unresolved one-outside-point roots require $Q=0$ and $T\le12$. If $z=0$, they require $Q\le4$ and $T\le18,17,15,14,12$ for $Q=0,1,2,3,4$, respectively. Every realization of a profile outside these necessary bounds is 15-colourable by the preceding rooted results.
\end{historicalcor}
\begin{proof}
All roots except the sparse one-outside-point concurrent and sextet-centred bands already have proofs. In either remaining root, if $z=1$ the outside point $y$ is on no long line, so $Q=0$ and $T=\tau$. The respective unresolved bounds are $\tau\le12$ and $\tau\le11$. If $z=0$, each quadruple uses $y$ and three private points, each triple through $y$ uses two contacts, and these contacts cannot repeat. There are 13 available contacts for these lines in the concurrent root (the pair to the common intersection is genuine), and at most 14 in the sextet-centred root. In particular $Q\le4$, and
\[
 T\le\max\!\left(12+\left\lfloor\frac{13-3Q}{2}\right\rfloor,
 11+\left\lfloor\frac{14-3Q}{2}\right\rfloor\right).
\]
This is the sequence in the statement. The bounds constrain only the unresolved roots, not the possible profiles of the entire family. Violating a bound forces an already covered root or band.
\end{proof}

The exact historical candidate-profile crosswalk has 173 candidate keys in the family, with 158 open and 15 already double-verified in the preceding register. The exclusion selects 79 candidates before removing six already double-verified (three via high sparse and three via the rooted waves). The 73 new keys are not counts of realized or empty profiles. The key crosswalk, auditor and receipt are pinned by
\sh{4e6162a6b0ed296251c2943a38d79236cb4b5ab8cb44d5f15b6edc788a990e1d}
\sh{0ecc97b5a5576bd28ea7317809dcdb696ce43c31849b69dd520533b985224c2f}
\sh{5eab4bba1002fba8f9cde572817b4ab9ef735af38c704611456ae2780898dd72}

\clearpage
\section{Audited extensions and remaining cases}\label{sec:v019-new}
The results below use the conventions of Section~1. A \emph{whole key} concerns every realization of a frozen arithmetic profile; a geometric predicate may cover only part of such a key. A colourability result does not imply realization, and an exclusion does not supply a colouring. Alternate proofs of the same predicate are credited once. The present additions do not alter the arithmetic register cited in Appendix~\ref{sec:v10-reg}.

\subsection{Parity of even long lines on their support}\label{sec:v019-parity}
\begin{proposition}[A support parity obstruction]\label{prop:v019-support-parity}
Let $N$ be the number of points in the union of all long lines and $R$ the number of genuine pairs internal to that union. Let $E$ be the number of long lines of even size and $S$ their total point incidence. If $O$ is the number of points incident with an odd number of these even lines, then
\[
  S-E(E-1)\le O\le\min(N,S),\qquad
  \begin{cases}O\le 2R,&N\text{ odd},\\N-O\le 2R,&N\text{ even}.\end{cases}
\]
Consequently an arithmetic profile that cannot satisfy these inequalities is unrealizable.
\end{proposition}
\begin{proof}
For a support point $v$, let $e_v$ count the even long lines through $v$. By pair uniqueness every long line through $v$ removes $|L|-1$ neighbours from its genuine-pair degree, so the degree is $N-1-e_v$ modulo two. The number of odd degrees is at most $2R$. On the other hand $\mathbf{1}_{e_v\text{ odd}}\ge e_v-2\binom{e_v}{2}$. Sum over the support and use $\sum_v\binom{e_v}{2}\le\binom E2$, since two different lines have at most one common point. The remaining upper bounds count support points and incidences.
\end{proof}

\paragraph{A single genuine pair with two quintets.} At maximum line size five and full long-line support, suppose there are exactly two quintets, one genuine pair, and $Q\in\{1,2,3,4\}$ quadruples. The even lines have $E=Q$ and $S=4Q$. Thus $O\ge Q(5-Q)\ge4$, whereas $R=1$ gives $O\le2$. This excludes the four profiles, with either anchor orientation.

\paragraph{Frozen register cut.} On the 2,015 rows that survive the earlier union and parity filters in Appendix~\ref{sec:v10-reg}, the stronger screen excludes 29 rows: eight with maximum four, two with exactly one quintet, four with two quintets, four with three quintets, seven with a unique sextet and no quintet, and four with a sextet and one quintet. The four single-pair rows are already among the 29, so the difference is 25 relative to that particular cut, not necessarily relative to all other results. The independently reproduced TSV has SHA-256 [K-01].
This is an arithmetic exclusion, with neither a colouring nor a census of geometries.

\subsection{Exactly two quintets: dense and supported cuts}\label{sec:v019-f2}
Let the largest line size be five, with exactly two quintets. Write $Q$ for the number of quadruples and $T$ for the total number of triples; these are counts of original lines. Unless noted otherwise the following predicates cover both the disjoint and intersecting orientations.

\begin{bandtheorem}[Dense quadruple bands with two quintets]\label{thm:v020-f2-dense}
With the hypotheses above, the space is 15-colourable if $Q=9,T\le8$, if $Q=10,T\le6$, or if $Q\in\{11,12\}$. No such space exists if $Q\ge13$ or if $Q\ge9$ and $z\ge1$.
\end{bandtheorem}
\begin{proof}
For the colourability conclusions, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9a51e15896f3847d1fcfaffbcb85f59850602b58/appendices/n15-f2-dense-q9-plus/README.md}{archived proofs and manifest} give the written arguments by band and orientation. The SHA-256 of the index is [K-02].

To see the support exclusion directly, each quadruple owns an exterior pair. If the quintets are disjoint and $z\ge1$, there are at most four supported exterior points; the same holds for intersecting anchors with $z\ge2$. In the remaining case the five supported exterior points have only ten pairs. At $Q\ge9$ no quadruple can spend three of these pairs, so each quadruple has two exterior points and a private point in each anchor. There are four private points per side, each using two supported exterior contacts per incident quadruple; at most two quadruples can use any one of them. This gives $Q\le8$. For $Q\ge13$ and intersecting anchors, the quadruple incidence budget is $8\lfloor10/3\rfloor+\lfloor6/3\rfloor+6\lfloor14/3\rfloor=50<52$. Disjoint anchors instead give $2Q\le5\lfloor14/3\rfloor=20$.
\end{proof}

The accompanying arithmetic crosswalk has 30 profiles, 24 colourable if realized and six impossible. The sampled controls supply no coverage premise. Three $Q=12$ profiles in the crosswalk have explicit realizations. The digest of the crosswalk is [K-03].

\paragraph{Additional exact bands.} For $Q=8,z\ge1$, the quintets must meet and $z=1$. The written proof uses one or two exterior stars followed by the local BKW bound~\cite{bkw}; it adds six frozen keys, $T=0,\ldots,5$. The written result also covers $T=6$, with no frozen-key credit for that extra value. These six keys are not part of the 30 above. The independently checked written proof is [K-04].

For $Q=7,z=1,T\le7$ there are two written routes: split by six or seven ordinary $ABWW$ quadruples and colour the residual pairs, or use a common long-line matching followed by the exceptional stars and the directed BKW bound. In both routes disjoint anchors are impossible. The two proofs cover the same eight profiles. The full directed-bound proof is [K-05].

For $Q=8,T=10,z=0$, a long-line matching and the small genuine-pair residual give one whole key. The long-line proof uses matching barriers from Tutte--Berge and a cross-pair saturation count; it does not extend automatically to other values of $T$. The written proof is [K-06].

For $Q=6,z=1,T=0,\ldots,8$, exact checks in both orientations form a ten-key band when joined to the separate $T=9$ proof. The former checks use 1,018,802 verified secant signatures and 13,644 disjoint witnesses. These count objects in the corresponding reductions, not unrooted spaces. The receipt for $T=0,\ldots,8$ is [K-07].
At $T=9$ disjoint anchors are excluded by the exterior contact budget. In the intersecting case, a written proof and a 1,356-signature exact replay cover complementary branches in one route; a separate analytic route is also recorded. The note and the checked data for the mixed route are [K-08, K-09].
The other dense $z=1$ profiles $(Q,T)=(5,11),(4,13)$ have the same distinction between a written argument and their separate certificate checks. None of the alternate arguments gives duplicate key credit.

For $Q=5,z=1$, the disjoint analysis covers $T=0,\ldots,10$ with 194,928 checks, and excludes $T\ge11$ by the contact bound. For secants, two audited exact computations cover $T=0,1,2$ and $T=3,\ldots,9$; the independent $T=10$ replay checks 132,713 signatures. The separate written dense proof covers $T=11$. This closes the twelve frozen keys of the $Q=5,z=1$ band, with no separate credit for orientation-specific results. The two lower secant archive digests are [K-10, K-11].

For $Q=4,z=1$, the exact induction covers both orientations at $T=0,\ldots,12$. Each insertion replaces three genuine pairs and checks the new triple colour on all its vertices, with literal reconstruction and verification on fallback. The signed replay covers 470,011,333 secant and 9,604,354 disjoint reduced states, not unrooted spaces. Together with the separate $T=13$ argument this closes the fourteen frozen keys of this band. The main archive digest is [K-12].

For $Q=3,z=1$, independent replay in both orientations covers $T=0,\ldots,15$, closing all sixteen frozen keys in that band. The secant and disjoint checks account for 8,609,014,687 and 252,074,772 reduced inputs, respectively. A separate literal derivation checks the base domains; neither count is a census of full spaces. No result for $T\ge16$ follows. The replay archive is [K-13].

For $Q=2,z=1$, both orientations are covered for $T=0,\ldots,6$ and $T=16,17$. These are nine frozen keys, with 15-colourability conditional on realization. This package does not address $T=7,\ldots,15$. Its archive is [K-14].

Outside those frozen-key counts, $Q=10,T=7$ is 15-colourable with explicit realizations in the one- and two-$xWWW$ branches, and $Q=10,T=8$ is impossible. For $Q=11$ the subfamily $u=10$ admits the written Hall continuation through $T=5$, with a separate replay showing $T=5$ is itself unrealizable there; parity excludes $T=6$ there. These additions contribute no new profiles to the crosswalk. The verified archive is [K-15].

For $Q=0$ the three additional whole keys are $(z,T)=(0,26),(0,25),(1,21)$. Both orientations are covered; the written proofs use long-line matchings and direct or list-based absorption of the small genuine-pair graph. These claims do not extend to adjacent values of $T$. The independently reviewed proof is [K-16].

\paragraph{Exact secant configuration (independently checked finite proof).}
Suppose a fifteen-point linear space has maximum line size five, exactly two quintets meeting in a point, and every one of the sixteen pairs across the two four-point private shores lies on an exact three-point line through an outside point. Then the space has a proper fifteen-colouring. The computation covers 262 transversal-grid representatives with 32,267,403 represented extensions. An independent literal verifier and an independent reconstruction of completion keys checked the full stream (3,388,077,315 pair-ownership checks, zero unresolved). The counts are for this representation, not global isomorphism classes. This says nothing about the full two-quintet secant band or four-point transversal lines. The exact replay package is identified by [K-152]; the digest identifies the package, not a new global classification.

\subsection{A unique sextet: colouring by projection and flow}\label{sec:v019-w9}
Assume a unique sextet $A$ and no other line larger than four. Let $W$ be the nine points outside $A$. A lifted line contains a point of $A$ and at least two points in $W$; its projection to $W$ is a pair or a triple. An anchor point is \emph{heavy} if it carries at least two lifted lines. Projections with at least two points make a linear space on $W$. Here $t,q$ count its triples and quadruples, $L=t+q$, and $P=36-3t-6q$ counts its pairs. Let $s(w)$ be the number of projected triples through $w$ plus twice the number of projected quadruples through $w$. Then $U=\sum_{w\in W}s(w)=3t+8q$. These counts are for the projected space, not the original one.

\begin{proposition}[Extension over empty anchors]\label{prop:v019-w9-flow}
Delete $e\ge1$ anchor points that carry no lifted line, and fix a proper colouring of the remaining core with a palette of 15 colours. Fix the colour $\alpha$ for $A$, equal to the colour of the retained anchor line when at least two anchor points remain, a colour unused at the sole remaining anchor point when $e=5$, or any colour of the palette when $e=6$. At $w\in W$ let $L(w)$ consist of the colours other than $\alpha$ not used at $w$. This colouring extends without recolouring the core exactly when, for every $D\subseteq W$,
\[
  \sum_{c\ne\alpha}\min\{e,|\{w\in D:c\in L(w)\}|\}\ge e|D|.
\]
\end{proposition}
\begin{proof}
The missing lines are the $e$ pairs at each $w$ to the deleted points. Distinct colours at $w$ and at a deleted point give necessity. For sufficiency use a network with capacities $e$ from the source to each $w$, one on edges from $w$ to available colours, and $e$ from each colour to the sink. For fixed $D$ of exterior vertices on the source side, choosing the cheaper side of each colour yields the displayed cut condition. An integral flow of value $9e$ gives a bipartite graph of degree $e$ at each exterior and at most $e$ at each colour. K\"onig's line-colouring theorem~\cite{konig-matching} assigns $e$ row indices to its edges; each row is a deleted point, and at each exterior the $e$ assigned colours are distinct. Restore the sextet with colour $\alpha$.
\end{proof}

\paragraph{Isolated sextet and one or two lifted lines.} The isolated sextet needs no exterior census. The exact flow handles the dense torso after splitting colour classes; the sparse proof balances the classes of pairs by alternating paths, with separate treatment for a torso of seven triples. For one lifted line with projected colour $\beta$, temporarily request six cross-pair colours at each exterior. Reduce the capacity of $\beta$ to five, use a missing-$\beta$ row for the lifted line, and delete that row's fictitious pairs to its projected points. The cut estimates for the sparse and dense branches give saturation. For two lifted lines in distinct rows, the capacities decrease by the number of occurrences of each lifted colour, and a dummy exterior vertex with two edges forces different row indices even if those two colours agree. For two lifted lines in the same row the proof instead separates their projected colours, uses Hall in that row, and uses a five-row flow for the five empty rows. The union covers exactly two lifted lines in total, not a row of two together with additional lifted lines. The same-row arithmetic-control run checks 49 projected profiles, not geometries; it is not a census premise.

\paragraph{At most one lift per anchor.} The sparse ($t+4q\le6$), middle ($L\le7$, $t+4q>6$), and dense ($L\ge8$) flow arguments exhaust the predicate. The dummy vertex forces distinct row numbers for the marked projections; the colours of some marks from different anchors may agree where the capacity counts multiplicity. This is a geometric theorem, not a claim about every realization of any mixed key.

\paragraph{Heavy anchors and dense projections.} The written heavy-row arguments colour the genuine pairs of the heavy rows by Hall, and complete light rows by a capacitated flow. For exactly one heavy point they cover $L\ge8$; the small-torso supplement covers $L\le7$ if $q\ge3$, or $q=2,t\ge2$, or $q=1,t\ge4$. The multiple-heavy proofs cover exactly two heavy points when $L\ge8$ or when $L=7,q\ge1$, and exactly three heavy points when $L\ge9,U\ge30$ or when $L=8,q\ge1$. Separately, $P\le6$ (equivalently $t+2q\ge10$) suffices without a limit on heavy points. In that argument the difficult residual pair patterns at $P=6$ are covered by the written repair; the independent finite check is a control. These assertions do not cover every geometry with four or more heavy points or the remaining sparse heavy-row geometries.

A separate supplement treats a unique heavy point carrying exactly two lifted lines. If $r$ is the number of light points carrying a lift, it suffices that $r\le2$ or that $t+2q\ge7$ (with $r\le5$). This uses heavy-row Hall and the capacitated flow for the light rows, with a separate cut estimate when a marked colour is repeated. Three lifts in the heavy row are not covered by this supplement. Some heavy-row arguments use the established nine-point colouring result; absence of a geometry census is not independence from that theorem.

The union of the two-lift heavy-row supplements covers a unique heavy row carrying exactly two lifts, with arbitrary light rows. It still does not cover a heavy row carrying three lifts by that predicate alone. The final sparse supplement is pinned by [K-17].

\paragraph{Nine projected pairs.} There is no restriction on the number of heavy rows when $P=9$. Minimum $s=0$ is impossible; minimum $s=1$ and minimum $s\ge3$ give 15-colourability. At minimum $s=2$, a restricted proof handles one low column or no empty anchor row. The two supplements handle, in the presence of an empty row, up to two non-saturated low columns and the remaining case with three of them. The last replay checks projected-pair patterns, masks and local completions, not assignments of lifts or colourings of full spaces. Its archive digest is [K-18].
No automatic arithmetic-key credit is inferred from $P=9$ alone. The \href{https://raw.githubusercontent.com/nicogarrr/erdos-19-efl-n15/9316b00cd1363df13f711134a2bc17b694ec440c/appendices/n15-w9-nine-projected-pairs/README.md}{public proof and replay guide} gives the sources for all these branches.

\paragraph{A sextet and eight triples meeting it.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-w9-eight-aww-2026-12-24}{public eight-triple supplement} treats a sextet $A$ and exactly eight other long lines, all triples meeting $A$. Each such triple projects to a pair on $W$. In the notation of this subsection the projected space therefore has $P=36$, with eight of its pairs coming from lifts. The result does not cover the entire family with nine original long lines: it excludes exterior triples disjoint from $A$ and any other line of size at least four.

\paragraph{Twelve projected pairs: signed subcases.} If $P=12$ and $\min_{w\in W}s(w)=0$, fifteen colours suffice without a bound on the number of heavy rows. The projected pair graph admits a separate finite reduction, and the audited completion uses Hall and a list-edge bound after precolouring the zero-surplus column. Independent replay reconstructed 20,475 labelled projected leaves, not full spaces. This branch gives no whole-key credit. Its archive digest is [K-19].

At $P=12$ with minimum surplus at least three, a separate analytic argument gives fifteen colours, again without a bound on heavy rows. Parity forces at least two projected quadruples. Reserve pure blocks to supply the required missing colours, match compatible long lines by the augmenting-path argument, and apply the BKW bound with no column losses from precoloured genuine pairs. The replay checks only arithmetic and extreme matching cases, not a geometry census. The archive is [K-20].
At minimum surplus one, the projected $q=2$ slice is also 15-colourable, and $q\ge3$ is impossible. The $q=2$ archive is [K-21].
At projected $q=1$, fifteen colours also suffice if one exterior point has surplus one and every other exterior point has surplus at least three. This archive is [K-22].
At minimum surplus two, the $q=3$ slice has a written proof. Its archive is [K-23].
Four projected quadruples would cover at least $4\cdot4-\binom{4}{2}=10$ points because two blocks meet in at most one point; hence $q\le3$ in the nine-point projection. At projected $q=0$, the branch with exactly two exterior points of surplus one and no point of surplus zero is also 15-colourable; the latter surplus-zero cases are already covered above. The archive is [K-24].
At minimum surplus two and $q=2$, the case with a unique point of surplus two also has a written proof, with archive [K-25].
At the same $(P,\min s,q)=(12,2,2)$, exactly two surplus-two points both outside the two projected quadruples also suffice. This certificate is separate from the unique-low proof: [K-26].
At $P=12$, the remaining minimum-surplus-one cases at $q=0,1$, and minimum-surplus-two cases outside the three stated predicates, are not concluded here.

\subsection{One quintet: audited exact and geometric bands}\label{sec:v019-f1}
Here there is exactly one quintet, and all other lines have size at most four. In this subsection $t,q$ count original triples and quadruples. A lift is a non-anchor line with one quintet point and at least two exterior points. A row is the collection of lifts through one quintet point; it is heavy if it has at least two lifts and is a singleton if it has one. The following bands are distinct predicates and may overlap arithmetically.
\begin{itemize}
\item At most seven long lines, counting the quintet. The six-minor-line checks cover the five new mixed compositions together with the earlier $(t,q)=(5,1)$ case; the $(6,0)$ endpoint at $m=84$ uses the established large-line-count result. Independent replay of the five new computations gives $335{,}873$ representatives.
\item Exactly one triple, all quadruple counts and all $z$. The finite bands $q=3,\ldots,10$ combine with the high-quadruple proof and the line-count range $q\le2$. For $q=6,\ldots,10$ the independent runs verified $1{,}275{,}144$ witnesses in the five separate profiles; this is not a count of all spaces in the one-triple theorem.
\item $q\ge11$. The $q=11$ exact augmentation runs from the zero-triple seed through the last nonempty layer $t=8$; the next layer is empty, and deleting triples excludes every higher layer. For $q=12$ the first empty layer is $t=7$; for $q=13$ it is $t=4$; $q\ge14$ is excluded. Exact counts refer to the search domains and not to a general census of finite linear spaces.
\item Exactly two anchor points with two lifted lines each, and at most two other anchor points with one lift each, with arbitrary pure long lines. This geometric certificate combines augmentation maps on 4,919 underlying cores with row factorization, local Hall checks and exact fallback. The three separately replayed ranges cover 64,639,649 marked pairs of groups. That certificate covered at most two singleton lift rows. A separate signed extension also permits a third singleton, still with exactly two double rows and arbitrary pure long lines. It does not give a theorem for other heavy-row sizes or for every realization of a mixed arithmetic key. The extension note digest is [K-27].
\item Exactly two heavy rows with three and two lifts respectively, plus at most three singleton lift rows, again with arbitrary pure long lines. This covers the full profile $(3,2,1,1,1)$ and the same heavy profile with fewer singleton rows. Two independent auditors replayed the supplement for three singleton rows and obtained the same receipt, [K-28].
 The independently checked finite domains are auxiliary inputs, not a census of order-15 spaces. This certificate does not apply to other heavy-row profiles. Its archive is [K-29].
The separately checked note through two singleton rows is pinned by [K-30].
\item Exactly two heavy rows of sizes $(4,2)$ or $(5,2)$, with at most three additional singleton rows and arbitrary pure long lines. This is an auxiliary-domain certificate, not a census, and does not cover two heavy rows whose smaller size exceeds two. The enlarged certificate bank is pinned by [K-31].
\item Exactly two triple rows, with at most three singleton rows and arbitrary pure long lines. This includes $(3,3,1,1,1)$, and uses a separately checked bank of auxiliary certificates, not a census. The final bank digest is [K-32].
\item Exactly two heavy rows with sizes $(5,3)$, $(5,4)$ or $(5,5)$, up to three singleton rows and arbitrary pure long lines. The profiles with sizes $(4,3)$ and $(4,4)$ have their own certificate below. The independently checked proof is pinned by [K-33].
\item Exactly three double rows, and no other occupied lift rows, with arbitrary pure long lines. This covers only the profile $(2,2,2,0,0)$, not configurations with additional singleton rows or other heavy sizes. Its independently checked proof digest is [K-34].
\end{itemize}
\begin{bandtheorem}[One quintet and at least ten quadruples]\label{thm:v020-f1-highq}
Every 15-point finite linear space with exactly one quintet, no larger line and at least ten quadruples admits a proper 15-line-colouring.
\end{bandtheorem}
\begin{proof}
The $q\ge11$ cases are covered by the augmentations or exclusions above. For $q=10$ there is no restriction on $z$ or on the possible values of $t$. The $t=0,1$ seeds and the $t=2,3$ augmentations combine with the independently replayed layers $t=4,\ldots,10$. At $t=11$ the domain is empty, and deletion of triples excludes every higher $t$. As examples of the audit counts, the $t=3,4,5,6,7$ layers contain respectively 2,208,399, 4,137,860, 4,111,034, 2,120,029 and 548,812 orbits in the stated augmentations. The frozen-key crosswalk is distinct: some verified geometries have no corresponding frozen key, and no extra key is credited for those geometries. For $t=5$, a second run of the same replay kit in a separate computing environment matched all 43 manifest entries and the compared coverage bitmaps, coverage logs and literal-check receipts byte for byte. This adds replication across environments, not another algorithm or a larger outcome count. The comparison receipt is [K-35].
The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/cee5bc302cf9d7e53eda9a5474890803883ef677/appendices/n15-f1-q10-t5/CERTIFICATE.md}{pinned $t=5$ certificate} and the \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/ff8c972e5fcc01463bfcd087c8acfc994f293cd3/appendices/n15-f1-q10-dense/CERTIFICATE.md}{dense-layer certificate} give replay details. The $q=10$ case does not close $t=3$ at lower values of $q$.
\end{proof}

\paragraph{No heavy row.} The separated-row certificate covers zero to five lifts, at most one per anchor point, with arbitrary compatible pure long lines. In particular it includes the profiles $(1,1,1,0,0)$, $(1,1,1,1,0)$ and $(1,1,1,1,1)$ as well as the isolated quintet and the one- and two-mark cases. The verifier checks 4,919 exterior cores and 78,628 capacity-four witnesses, and tests that every eligible set of at most five marks can be separated. A dummy column and K\"onig's theorem assign distinct rows to the selected colours. The proof, checker, data and replay receipt are [K-36, K-37, K-38, K-39].

\paragraph{Exactly one heavy row.} The separate certificate covers $(r,\le1,\le1,\le1,\le1)$ for $r=2,3,4,5$, with zero to four singleton rows and arbitrary compatible pure long lines. It checks the colour-removal quotas and uses Hall's theorem for the heavy row and edge colouring for the remaining rows. The finite check separates the marked heavy group and checks the possible obstructions to inserting the singleton marks, with a separate exact fallback. The independent replay checked 3,364,249 heavy groups and 367,365 fallback calls, with no failures. The proof, two checking programs and replay receipt are [K-40, K-41, K-42, K-43].

\begin{bandtheorem}[At most two heavy rows at a quintet]\label{thm:v020-f1-twoheavy}
Every 15-point finite linear space with exactly one quintet, no larger line and at most two heavy rows at the quintet admits a proper 15-line-colouring. There is no additional restriction on the pure long lines.
\end{bandtheorem}
\begin{proof}
The two preceding certificates cover zero and one heavy row. A heavy row has size at most five, as its exterior traces are disjoint and each has size at least two. For exactly two heavy rows the unordered pairs $(2,2),(2,3),(2,4),(2,5),(3,3),(3,5),(4,5),(5,5)$ are covered above, with zero to three singleton rows. The two remaining pairs $(3,4)$ and $(4,4)$, with the same range of singleton rows, are covered by the independently checked archive [K-44].
These ten pairs exhaust the choices from sizes two through five. The extracted public replay manifests for all ten pairs are [K-146--K-151], with the original historical archive digests retained separately.
\end{proof}

\paragraph{Further exact profiles.}

Above two heavy rows, the exact profiles $(3,2,2,0,0)$, $(4,2,2,0,0)$, $(5,2,2,0,0)$ and $(2,2,2,1,0)$ are covered, with arbitrary pure long lines. The last is not a certificate for $(2,2,2,1,1)$. Further colourable profiles are exactly three heavy rows of sizes $(5,5,Q)$ for $Q\in\{2,3,4,5\}$ with zero to two singleton rows; exactly four heavy rows of sizes $(5,5,5,Q)$ in the same range with the fifth row empty or singleton; and the five-heavy profiles $(5,5,5,5,Q)$ or $(5,5,5,4,4)$. The hypotheses of each proof remain separate. These results do not assert colourability for every one-quintet geometry with three or more heavy rows, or for all realizations of any mixed arithmetic key.

The four-heavy profile $(5,5,4,4)$ with the fifth row empty or singleton is also covered, with arbitrary pure long lines. The exact replay has zero failures on 4,919 underlying cores, 961,314 marked pairs and 86,559 representatives in the reduced domain. These are not counts of full spaces. This is a different predicate from the five-heavy profile $(5,5,5,4,4)$. The checked certificate bank is [K-45].

\paragraph{Additional exact four-row profiles.} The configurations with four heavy rows of sizes $(5,5,4,2)$, $(5,5,4,3)$, $(5,5,3,3)$ or $(5,5,3,2)$ are 15-colourable, again allowing the fifth row to be empty or a singleton and allowing arbitrary compatible pure long lines. For each profile the independent check used 4,919 exterior cores, 961,314 initial pairs of marked groups and 86,559 representatives; no failure remained with the final witness bank. The checks without the dedicated witness supplements for $(5,5,3,3)$ and $(5,5,3,2)$ reproduced 2,337 and 55 failures of the reduced verification test, respectively. These are negative controls of the bank, not non-colourable spaces. The archives for the first two profiles together, then $(5,5,3,3)$ and $(5,5,3,2)$ separately, are [K-46, K-47, K-48].
A later independent replay with the same coverage counts establishes the remaining profile $(5,5,2,2)$ with fifth row empty or a singleton. Removing the final supplement exposes a single gap in the earlier witness bank; no gap remains with the certified bank. Its separate archive is [K-49].
Together with the preceding $(5,5,4,4)$ result, these cases exhaust four heavy rows with at least two rows of size five. Compatible pure long lines are arbitrary.

\paragraph{Additional exact three-row profiles.} Exactly three heavy rows with sizes $(5,4,4)$, $(5,4,3)$, $(5,4,2)$ or $(5,3,3)$ suffice, with zero to two singleton rows and arbitrary compatible pure long lines. For each of the four profiles the checks cover 4,919 exterior cores, 54,428 initial groups of marks and 28,389 representatives, with no failures. The tests use truncated flow bounds for the singleton rows and exact checks of compatible matchings when those bounds are insufficient. The independent controls without the respective supplements found 1, 4,965 and 13 failures for the first three profiles, and one in the targeted test for $(5,3,3)$. The four archives, in the same order, are [K-50, K-51, K-52, K-53].
The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/404e0481a7a3daa8231c4310c2ad53a609211c1c/appendices/n15-f1-heavy-544-534-524/README.md}{combined replay index for the first three profiles} identifies the shared dependencies. The separate root archive and dependency-only supplement are [K-54, K-55].
These are checks of the named geometric predicates, not counts of spaces or a closure of the remaining mixed profiles.

\paragraph{Three quadruple rows.} With exactly three heavy rows of size four, at most two further singleton rows, and arbitrary compatible pure long lines, the space is 15-colourable. The independent fixed-bank replay checks 4,919 cores, 103,842,555 initial pairs of groups and 31,408,699 orbits of those pairs; it covers every eligible maximal request in that reduction, with no failures. The verifier's independent enumeration reproduced the pair and orbit counts. These are counts of the reduced inputs, not of full spaces. See the \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/2af3f2a301fdb37525ae44de910e9f188c96237f/appendices/n15-f1-heavy-444/SCOPE.md}{pinned scope and replay description}. The archive and independent receipt are [K-56, K-57].

\paragraph{One row of size five and three of size four.} Exactly four heavy rows of sizes $(5,4,4,4)$ suffice when the fifth row is empty or a singleton, with arbitrary compatible pure long lines. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/6db95dd7e4604fa1e6dadcea594ddf8ff81f3a7a/appendices/n15-f1-heavy-54440/SCOPE.md}{base certificate} covers the empty row. A separate check for the extension uses the same bank without new witnesses and verifies the stricter Hall conditions for the singleton. Both replays cover 4,919 cores and 28,384 representatives with no failures; the empty-row check makes 41 exact calls, and the extension makes 4,640. The empty-row receipt, extension archive and extension receipt are [K-58, K-59, K-60].

\paragraph{More exact three- and four-heavy-row profiles.} In the same unique-quintet setting with arbitrary compatible pure long lines, the three-heavy profiles $(4,4,3)$ and $(4,4,2)$ permit zero, one or two singleton rows. The independent fixed-bank checks for each use 4,919 cores and 31,408,699 pair orbits, with no failures. The four-heavy profiles $(5,4,3,3)$, $(5,3,3,3)$ and $(5,3,3,2)$ permit a fifth row that is empty or a singleton. Their separate replays make 130, 208 and 489 exact calls, respectively, with no failures. The last replay also checks the final supplement of 104 variants; deleting it in the affected cores yields 39 misses in the previous bank, not counterexamples to colourability. The following are the archives or replay receipts in the order listed: [K-61, K-62, K-63, K-64, K-65].

\paragraph{Five heavy rows with exactly two full rows.} The historical campaign reports 15-colourability under the unique-quintet hypotheses, with all remaining lines of size at most four and arbitrary compatible pure long lines, for the following ten five-heavy-row profiles with exactly two full rows:
\[
\begin{gathered}
(5,5,4,4,4),\ (5,5,4,4,3),\ (5,5,4,4,2),\ (5,5,4,3,3),\ (5,5,4,3,2),\\
(5,5,4,2,2),\ (5,5,3,3,3),\ (5,5,3,3,2),\ (5,5,3,2,2),\ (5,5,2,2,2).
\end{gathered}
\]
The final three row sizes form all size-three multisets in $\{2,3,4\}$. The checks range over the 4,919 exterior cores and their reduced marked-group data. They use the stabilizer of the two full rows while preserving the distinct roles of the other row sizes; the final bank and the exact matching checks close the resulting reduced requests. These counts do not enumerate full spaces. For example, the independently replayed $(5,5,4,3,2)$ run has 86,559 orbits of pairs of full rows and 160 exact calls; $(5,5,2,2,2)$ has seven exact calls. Neither has a failed request with its final bank. These two historical receipt identities are [K-66, K-67]. The original receipts themselves, and the other eight replay packages, were not recovered in this revision from the pinned public tree or the available private archive. Consequently the ten-profile claim remains a historical computational report, not a fully reproducible ten-profile certification in this version. The neighbouring four-heavy and three-heavy certificate manifests have different hypotheses and cannot substitute for these missing artifacts.

\paragraph{One quintet with profile $(5,4,4,4,4)$.} A 15-point space with exactly one quintet, all other lines of size at most four, and lift counts $(5,4,4,4,4)$ at its five points has a proper 15-line-colouring. The row of five covers all ten exterior points and leaves no genuine pair; each of the four other rows leaves at most two genuine pairs. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/80a2cc6623d44118a4a7c76433e1e1cd3dd1fdea/appendices/n15-f1-heavy-54444/prueba.md}{pinned proof and replay} [K-145] verify the exterior colour bank and its available colours, and check a compatible assignment for those four rows after reducing the domain by checked exterior automorphisms. The exterior colours range over fourteen colours; one extra colour is reserved for the quintet. The independent final-bank replay checked 4,919 exterior cores and 28,201 representatives, with zero misses. These are reduced-domain counts. This result does not assert that other one-full-row profiles are covered.

\paragraph{Previously established small long-line support.} We use Hindman's 1981 theorem (Section 3, p.~569; restated as Theorem 5 in~\cite{kps})~\cite{hindman}: a linear hypergraph on $n$ points whose lines of size at least three together use at most ten points admits an $n$-edge-colouring. For a fifteen-point space, $z\ge5$ puts the entire long-line support in this domain, independent of the number or sizes of the long lines. Thus these cases require no new census; they must not be credited as new results of this paper. In the pure triple case, the support has size $N=15-z\le10$ and each point has triple-degree at most $\lfloor(N-1)/2\rfloor$, so $3\ell\le N\lfloor(N-1)/2\rfloor\le40$; in particular $\ell=14,15$ are impossible in this support range. The cited published result covers all realizable $\ell$, including twelve and thirteen. In particular, $\ell=12$ with $z=5$ or $6$ is already covered for ordinary colourability. At $z=6$, the twelve triples own all $\binom{9}{2}=36$ pairs on their nine-point support, giving a Steiner triple system there; this observation does not add a colourability result.

\subsection{Thirteen triples with $m=79$: matching and absorption}\label{sec:v019-m79}
Throughout this subsection there are exactly thirteen long lines, all triples. The next statements explicitly distinguish the $z=0,1$ matching and absorption results from the cut bounds below. Their disjointness graph has a matching of size six when $z=0$ or $z=1$. The written proof applies Tutte--Berge to the disjointness graph and excludes the possible small deletions by point and pair uniqueness. Its independent replay checks the finite partition and branch sizes. This gives seven colours on the triples; it does not by itself colour the genuine pairs. The proof and partition control are pinned by [K-68].

As a separate step, there are 15-colourings in the following rooted subfamilies, where degrees here count incident triples. For $z=0$, a point of triple degree seven is enough: the cases where another vertex has degree at least five are covered by pencils, and the complement with all other degrees at most four by separately replayed rooted augmentation and a literal absorption check. For $z=1$, the subfamily with at least two vertices of triple degree six is covered, including both intersecting and disjoint pencils. If there is exactly one degree-six vertex, the support point not covered by its pencil is allowed to have degree one, four, or five in the verified absorptions. The degree-one branch is large; the two enumeration routines used there are from the same nauty/Traces package and do not constitute two unrelated libraries. The two remaining degree values, two and three, are covered by a later rooted replay, so any degree-six point suffices at $z=1$. At $z=0$, maximum degree six is now covered if it is attained twice, or if it is unique and at least four triples meet the union of the two points outside that pencil. The exact union-four case uses marked orbits and Vizing's theorem to complete seven plus eight colours. Its archive is [K-69].
 These statements still leave subfamilies at maximum degree at most five and at $z=0$ with a unique degree-six point and fewer than four such triples, except when a separate predicate applies. Neither of the two $m=79$ profiles with $z=0,1$ is settled in full.

The subfamily with a Fano subsystem is also 15-colourable for $z=0,1$, including repeated lifted lines through a single Fano point. Outside the subsystem, project any lifted triples to marked pairs on eight points. The independently checked finite lemma provides an eight-colouring in which the marked pairs have distinct colours; the verifier checks coverage and 1,221 literal rainbow certificates. Assign seven colour names to the Fano lines, avoiding the restrictions from the marks by Hall's theorem. The union of the eligible sets from two distinct Fano points has at least six lines, and three noncollinear points may give seven. The second Hall step absorbs a matching of genuine pairs into the old colours, leaving a bipartite graph of maximum degree at most seven. This proof gives no credit for a whole $m=79$ key or for any configuration without a Fano subsystem.

\paragraph{Sufficient cut predicates.} A one-sided cut partitions the points into $A$ of size seven and $W$ of size eight, with every crossing triple of type $AWW$. Let $h$ be the number of crossings, $h_a$ the number through $a\in A$, $t_A(a)$ the number of pure $A$ triples through $a$, and $k=\sum_{a\in A}\max(0,h_a-1)$ the row excess. A row profile lists the positive $h_a$ in decreasing order. For the thirteen-triple spaces of this subsection, the exact certificates give the following sufficient conditions for 15-colourability, not an existence theorem for cuts. A triple row in the $k=2$ cases below must touch a pure $A$ triple. The bounded-row certificates use the cap $h_a\le 2+t_A(a)$ for every $a$.
\begin{itemize}
\item $k\le1$: the base theorem covers every admissible $h$ (necessarily $h\le7+k\le8$).
\item $k=2$: $h=3$ has profile $(3)$, $h=4$ has $(3,1)$ or $(2,2)$, and $h=5$ has $(3,1,1)$ or $(2,2,1)$. The companion certificates cover $h=6,7,8$, and then $h=9$, still with two double rows or one triple row with the stated pure-$A$ incidence.
\item $k=3$: $h=4$ has profile $(4)$, $h=5$ has $(4,1)$ or $(3,2)$, and $h=6$ has $(4,1,1)$, $(3,2,1)$ or $(2,2,2)$. The $h=7$ four-occupied-row result and the $h=8,9,10$ bounded-row certificates are separate signed results.
\item $k=4$, $h=6$: profiles $(4,2)$ or $(3,3)$, with at least one pure $W$ triple for the eight-colour virtual stage. For the real $h=6$ space without pure $W$ triples, the seven pure $A$ triples are a Fano subsystem and the earlier Fano theorem gives the conclusion, without an eight-colour virtual stage.
\item $k=4$, $h=7$: profiles $(4,2,1)$, $(3,3,1)$ or $(3,2,2)$.
\item $k=4$, $h=9$: profiles $(2,2,2,2,1)$, $(3,2,2,1,1)$, $(3,3,1,1,1)$ and $(4,2,1,1,1)$. The verified archive is [K-70].
\item $k=4$, $h=8,10,11$: respectively $(3,2,2,1)$ with its triple row meeting a pure $A$ triple; $(2,2,2,2,1,1)$ or $(3,2,2,1,1,1)$; and $(2,2,2,2,1,1,1)$ or $(3,2,2,1,1,1,1)$.
\end{itemize}
The $h=6,7$, $k=4$ exact archive is [K-71].
The virtual stage joins certified colourings on the two sides. The independent replay checked 64 templates, 76,324 $A$ records and $24{,}191$ and $37{,}851$ $W$ bases. These are auxiliary domains, not order-15 space counts. There is no claim for the unlisted profiles at $h=8,10,11$. For $h>0$, the number $h-k$ of occupied rows lies between $\lceil h/4\rceil$ and $\min(h,7)$, since a row uses disjoint pairs of $W$. In particular $k=2,h\le2$, $k=3,h\le3$, and $k=4$ with $h\le5$ or $h\ge12$ are impossible. These arithmetic exclusions do not imply that a cut exists.

For a cut with exactly one exceptional triple of type $AAW$ (two points in $A$ and one in $W$), write $h$ for the number of $AWW$ triples alone. Let $p_A,q_W$ be the numbers of pure triples on $A,W$, so $p_A+q_W=12-h$. The low-load proof covers $0\le h\le5$ under the same pointwise cap, with neither a $z$ condition nor a requirement that the $AAW$ endpoints touch $AWW$ triples. The general one-exception bridge instead requires at least two $AWW$ triples and both of its $A$ endpoints to lie in $AWW$ rows. Its separately certified direct corollary covers $6\le h\le8$ with $k\le1$. It applies when its eight-colour virtual stage is available, including the stated $h=6,7$ four-excess slice only in the virtual-stage domain just specified. The signed $h=9$, $k=4$ eight-colour stage also gives the one-exception bridge with the same four profiles and pointwise cap, when both endpoints are touched. In that virtual space the pure triple counts sum to three, inside the checked domain. These one-exception statements give no implication for cuts with multiple exceptions and do not establish that a usable cut exists.

A different single-exception certificate covers $h=8$, $k=3$, profile $(2,2,2,1,1)$, three pure triples on $A$ and one on $W$, when exactly one $A$ endpoint of the $AAW$ triple lies in a nonempty $AWW$ row. It uses no restriction on $z$. The exceptional local modes cover all required repartitions; their use does not assert that two fusions are mathematically necessary. The signed archive is [K-72].

At $h=9$, $k=3$, another single-exception certificate covers only $(2,2,2,1,1,1)$ with two pure $A$ triples, one pure $W$ triple and both $A$ endpoints of the $AAW$ triple touched by $AWW$ triples. It has no $z$ condition and does not imply a whole-key result. Its archive is [K-73].

At $h=10$, $k=3$, two single-exception certificates cover profile $(2,2,2,1,1,1,1)$ for all pure-triple counts: the first covers $(p_A,q_W)=(2,0),(1,1)$ and the supplement covers $(0,2)$. Both $A$ endpoints lie in occupied rows automatically. The supplement does not assert a $z=0$ realization of the $(0,2)$ case. These two archives cover only this profile: [K-74, K-75].

The remaining profiles at $h=10,k=3$ under the pointwise cap are $(3,2,1,1,1,1,1)$ with $(p_A,q_W)=(2,0),(1,1)$, and $(4,1,1,1,1,1,1)$ with $(p_A,q_W)=(2,0)$. The next certificate covers these. Its union with the preceding two packages exhausts the admissible pure-triple counts and row profiles for the single-exception $h=10,k=3$ cut under this cap. It still makes no claim that such a cut exists in every geometry. The added archive is [K-76].

Three additional $h=10,k=3$ single-exception certificates at profile $(3,2,1,1,1,1,1)$ apply when the triple row meets no pure $A$ triple. They cover $(p_A,q_W)=(1,1),(2,0),(0,2)$ respectively. Together with the capped proof they cover the whole row profile at all admissible pure-triple counts, with no pointwise cap or $z$ restriction. They do not extend to the uncapped quadruple-row profile $(4,1,1,1,1,1,1)$, and give no whole-key conclusion. Their archives are [K-77, K-78, K-79].

\paragraph{Existence of cuts versus colour extension.} Write $d$ for maximum triple degree and $z$ for the number of points off triple support. For the stronger cut statement, at $d=3$ and every $z$ there is a cut $A\mid W$ of sizes $7\mid8$ with at most one $AAW$ triple. At $z=0,1,2$ the audited enumerations give 17,512,121, 729,322 and 2,036 incidence classes, respectively. At $z=0$ the reversed incidence enumeration is a sampled cross-check, not a second complete census; the complete generation uses \texttt{genbg}. At $z=1,2$ the reversed generation in the same library also gives set equality after fixing the two roles. The signed census archives for $z=0$ and $z=1,2$, respectively, are [K-80, K-81].
An analytic double-counting argument covers $z\ge3$, without a census. The Lean theorem for that analytic branch proves the at-most-one cut bound and its at-most-two corollary.

A weaker cut statement gives at most two $AAW$ triples for $z=0,1$ and $3\le d\le6$. Its signed reduction and the separate replay of 292 unsatisfiability certificates concern the cut bound, not the existence of colour-extension data. The main archive digest is [K-82].
The Lean theorem for the pencil bands proves the at-most-two bound for $z=0$ with $d=4,5,6$ and $z=1$ with $d=3,4,5,6$, independently of SAT replay. It checks finite binomial counts, the degree profiles and the strict averaging inequalities.

\paragraph{Two unsupported points.} An independent written argument gives the stronger bound of at most one $AAW$ when $z=2$. There are 13 supported points with degree sum 39, so $3\le d\le6$; the pencil cases for these four degrees exhaust the possibilities. At $d=4$, a separate exact check compares 128 reverse-incidence shards with 64 forward-incidence shards, both using \texttt{genbg}. After fixing the two incidence roles, the combined sets are byte-identical and contain 22,058,130 distinct classes: the 2,036 previously checked $d=3$ classes and 22,056,094 new exact-$d=4$ classes. Of the latter, 22,056,073 have minimum zero and 21 have minimum one. This is a second complete generation with the incidence roles reversed, not a different library or a colourability test. The written proof, the exact-$d=4$ census kit and the signed comparison package are [K-83, K-84, K-85].

\begin{bandtheorem}[The strong cut bound at degree seven]\label{thm:v020-seven-pencil}
A linear family of thirteen triples on fifteen points with maximum triple degree seven admits a $7\mid8$ cut with at most one triple of type $AAW$.
\end{bandtheorem}
\begin{proof}
Let $x$ have degree seven. Its seven petals are disjoint pairs and use all fourteen points other than $x$. Each of the six remaining triples avoids $x$ and meets three distinct petals, since two points of the same petal already determine a line. There are eighteen incidences between the remaining triples and the petals. Some petal $P$ therefore meets at most two of the remaining triples; call their number $t$.

Take $A$ to consist of $x$ and three whole petals, one of them $P$. There are $\binom{6}{2}=15$ such choices. A remaining triple meeting $P$ counts as $AAW$ in eight choices: choose one of the other two petals it meets and one of the four it does not meet. A remaining triple avoiding $P$ counts as $AAW$ in three choices: choose two of the three petals it meets. The pencil itself contributes no $AAW$. Thus the total of the $AAW$ counts over the fifteen cuts is $8t+3(6-t)=18+5t\le28<30$, and at least one cut has at most one $AAW$.
\end{proof}
This proof does not use SAT or a census. A previously verified SAT certificate for the band remains an alternate check.

\paragraph{Kernel-checked statements.} The cumulative Lean release checks the strong bound for all $z=2$ via \texttt{Pack.cut\_le\_one\_of\_z\_two}, in addition to the earlier analytic $z\ge3$ and seven pencil bands. The degree-seven overlay checks Theorem~\ref{thm:v020-seven-pencil} as \texttt{Pack.cut\_le\_one\_of\_d\_seven}, with no support condition needed as an input. The reported axioms are only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; the new proofs use neither \texttt{sorry} nor \texttt{native\_decide}. The phase-four archive, degree-seven overlay and degree-seven source are [K-86, K-87, K-88].
The remaining case for the earlier assembly, $z=0,d=3$, now has a separate analytic proof of the at-most-two bound: it treats three ranges of the minimum degree of the triple-intersection graph. The cumulative kernel-checked theorem \texttt{Pack.exists\_cut\_aawCount\_le\_two} consequently applies to every pack without a further hypothesis. It uses the same three axioms and does not import the census, SAT certificates or residual search data. The \href{https://raw.githubusercontent.com/nicogarrr/erdos-19-efl-n15/f7db63d0dbe6f37ffc6122a801ee66ab1b877812/appendices/n15-m79-fano-and-one-sided/further-slices/universal-weak-cut/lean/EFLF3/WeakCut/Z0D3Analytic.lean}{public pinned source} and the cumulative archive were built independently on fresh project trees. Both builds used the pinned external dependencies. The theorem type and the three axioms were checked for both copies. The analytic argument in this case proves only the at-most-two bound, not the stronger result proved by the signed census. The written proof package and cumulative Lean archive are [K-89, K-90].
The independent build receipts for the public pin and the archive, respectively, are [K-91, K-92].

\paragraph{Five further strong-bound bands.} For $(z,d)=(0,4),(0,5),(0,6),(1,4),(1,5)$, a combination of pencil averages and independently replayed exact checks gives the at-most-one bound. The averaging inequalities dispose of some degree profiles. In each remaining profile the generators use a marked centre of maximum degree, with canonical augmentation to cover every configuration in that profile. Marking such a centre is possible for every unmarked space in the band; no count of unmarked spaces is needed. The archives for these five bands in the order listed are [K-93, K-94, K-95, K-96, K-97].
The separate replay receipts, in the same order, are [K-98, K-99, K-100, K-101, K-102].
The $z=0,d=6$ replay checked all 64 windows: 25,157,050 valid marked terminal classes across the five residual profiles, with first witnesses of zero $AAW$ in 3,101,922 and one in 22,055,128. These are first witnesses, not exact minima. For the four other bands all 96 windows per band were replayed. The checks can stop before the final depth: a zero-$AAW$ cut at twelve triples remains a cut with at most one $AAW$ after the thirteenth is added. Where a certificate stops at ten triples it verifies that for each compatible pair of additions there is a common cut that remains at zero after both additions; checking the additions separately would not suffice. Uncovered prefixes are handled by the deeper cases in the corresponding reduction. Counts of prefixes or labelled choices are not terminal class counts.

For $(z,d)=(1,6)$ the \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/2592673c4e9feb38401a349cadd10708168d8c9b/appendices/n15-m79-fano-and-one-sided/further-slices/z1-all-d6-certifying-cut/README.md}{certificate index} lists the types of cuts that were checked. Each of the 6,077,829 marked representatives has a literal one-sided cut or a cut with exactly one $AAW$ triple, including configurations with multiple maximum-degree centres. Since every geometry can be marked at a maximum-degree centre, this proves the at-most-one bound throughout the band. The exact archive is [K-103].

\begin{bandtheorem}[Universal strong cut bound for thirteen triples]\label{thm:v020-universal-strong-cut}
Let $\mathcal T$ be a family of thirteen triples on fifteen points, with any two triples meeting in at most one point. There is a partition $A\mid W$ of sizes $7\mid8$ for which at most one member of $\mathcal T$ has exactly two points in $A$ and one in $W$.
\end{bandtheorem}
\begin{proof}
The triple incidences sum to 39, so $d\le2$ is impossible. The $d$ triples through a maximum-degree point have $2d$ distinct other points, all on the support. Thus $2d\le14-z$, so $d\le7$ and $d=7$ forces $z=0$. The following table records which of the preceding arguments gives the at-most-one bound in every remaining case.
\begin{center}
\begin{tabular}{@{}llp{.66\linewidth}@{}}
$z$ & $d$ & Source of the at-most-one bound \\\hline
$0$ & $3$ & Signed incidence census \\
$0$ & $4,5,6$ & Pencil averages and the five-band exact replay above \\
$0$ & $7$ & Theorem~\ref{thm:v020-seven-pencil}, also kernel-checked \\
$1$ & $3$ & Signed incidence census \\
$1$ & $4,5$ & Pencil averages and the five-band exact replay above \\
$1$ & $6$ & Literal cut verification of the marked representatives \\
$2$ & $3,4,5,6$ & Analytic pencil argument, also kernel-checked \\
$\ge3$ & all possible & Analytic double-counting, also kernel-checked \\
\end{tabular}
\end{center}
This exhausts the possible pairs $(z,d)$. In particular the degree-seven proof does not require a support hypothesis as input, but the band itself can occur only at $z=0$.
\end{proof}
Theorem~\ref{thm:v020-universal-strong-cut} combines analytic arguments with independently checked computations. The complete theorem checked in Lean gives the weaker universal bound of two; only some of the strong bands are kernel-checked. The strong bound does not guarantee that its cut satisfies one of the colour-extension predicates in this appendix. It does not prove 15-colourability for every thirteen-triple space.

\paragraph{Two exceptional triples.} The local extension proof for exactly two $AAW$ triples covers the certified $h=9,k=2$ and $h=10,k=3$ domains, including the disjoint case and the cases where the two exceptional triples meet on either side. Here $h$ and $k$ count only the $AWW$ triples and their row excess; the two $AAW$ triples are separate. The proof joins the audited literal local tables with the matching and recolouring steps and uses both sides of the case split in those tables. The intersecting and disjoint packages thus complete those local bridge domains, not a bridge for arbitrary $h,k$ or for an arbitrary number of exceptional triples. The two packages just described do not cover $h=11$; the next two results use a separate reduction. The disjoint and intersecting archives, followed by the intersecting supplement, are [K-104, K-105, K-106].
Neither the local bridge nor the cut-existence statement alone proves that a usable cut exists in every geometry. The full order-15 colouring conclusion remains open in this manuscript.

\paragraph{Eleven ordinary crossings with two exceptional triples.} Suppose a given $7\mid8$ cut has exactly two $AAW$ triples and eleven $AWW$ triples. There are consequently no pure triples on either side. Local extension to a 15-line-colouring is verified at row excess $k=4$ and $k=5$, for disjoint exceptional triples, those with a common point in $A$, and those with a common point in $W$. Both proofs use the previously verified left-side catalogue from the lower-crossing cases.

At $k=4$ all seven rows are occupied. One or two ordinary marks are deferred to reduce the left-side problem to the earlier catalogued patterns, then matching absorption handles the exceptional and deferred lines. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/d4085deb9905cc9c3002bf15737dc7004bb35120/appendices/n15-m79-fano-and-one-sided/further-slices/local-two-aaw-h11k4/SCOPE.md}{pinned scope and replay index} records 735 labelled plans and 12 complete colourings as controls. The verified archive is [K-107].

At $k=5$ exactly one row is empty. The $W$ factorization leaves one colour unused at every point; one genuine pair from the empty row is reserved in that colour. This also prevents the all-equal singleton pattern excluded by the $(2,2,2,1,1,1,1)$ catalogue guard. The verification covers the row profiles $(2,2,2,2,2,1,0)$, $(3,2,2,2,1,1,0)$, $(3,3,2,1,1,1,0)$, $(4,2,2,1,1,1,0)$ and $(4,3,1,1,1,1,0)$, using the appropriate choices of deferred marks and Hall's theorem for the two residual matching steps. The separate replay reproduced 840 labelled plans (795 with two deferrals and 45 with three) and checked 15 proper colourings of 79 lines. These are checks of the local proof, not a census of spaces. The original kit and the replay archive are [K-108, K-109].
Neither result guarantees that a cut with these parameters exists in an arbitrary thirteen-triple space.

\begin{bandtheorem}[Four more local extensions with two exceptional triples]\label{thm:v021-r2-new}
Let a 15-point linear space have exactly thirteen long lines, all triples, and a given $7\mid8$ cut with exactly two $AAW$ triples. Write $h$ for the number of $AWW$ triples and $k$ for their row excess. If $(h,k)=(8,2),(9,3),(10,4)$ or $(11,6)$, the space is 15-colourable. Each case permits both disjoint exceptional triples and either type of intersection, and all compatible allocations of the pure triples.
\end{bandtheorem}
\begin{proof}
Let $p,q$ count pure triples on $A,W$, respectively. Then $p+q=11-h$. A row consists of pairwise disjoint pairs in the eight-point side and therefore contains at most four ordinary crossings. There are $h-k$ nonempty rows. These conditions give the row profiles in the following cases, where zeros record empty rows.

\emph{Eight crossings, excess two.} The profiles are $(2,2,1,1,1,1,0)$ and $(3,1,1,1,1,1,0)$, and $(p,q)$ ranges over all four allocations of three pure triples. For $p=3$ the left-side catalogue treats all three pure-triple topologies and both admissible projected-pair patterns. For $q=3$ four exterior topologies suffice; the checked portfolios cover the guards for a triple row or two double rows. When $q>0$ a point on a pure $W$ triple outside the exceptional contacts supplies a reserve colour, taking account of marked as well as genuine pairs. The first matching leaves at most five exterior demands for the second. In the only tight five-demand case, a Hall failure would require five distinct marks in one row, although the row cap is three. Matching fusion and the residual bipartite graph of maximum degree five complete the extension. The independent replay reproduced 420 plans and 29 exterior portfolios, and verified 2,197,947 literal left-side palettes over 688 orbits. It replayed all 72 baseline and six targeted colouring controls. The kit is [K-110].

\emph{Nine crossings, excess three.} The profiles are $(2,2,2,1,1,1,0)$, $(3,2,1,1,1,1,0)$ and $(4,1,1,1,1,1,0)$. There are two pure triples, allocated as $(p,q)=(2,0),(1,1),(0,2)$. If $q>0$, choose a point $w$ of a pure $W$ triple distinct from the exceptional contacts. The degree at $w$ in the $W$ system, including the marked pairs, is at most six, leaving a colour for a genuine reserve pair from the empty row. This choice works even when the two pure $W$ triples are disjoint and the two other points are exceptional contacts. For $q=0$ the factorization has an unused colour everywhere on $W$. The certified left-side tables and the two residual Hall arguments then give the extension. The full technical replay reproduced all 525 plans, the $W$ table of 16,128 eligible labelled factorizations, and 81 baseline plus nine targeted literal checks. The literal colourings are controls, not the coverage argument. The original kit is [K-111].

\emph{Ten ordinary crossings, excess four.} The profiles are $(2,2,2,2,1,1,0)$, $(3,2,2,1,1,1,0)$, $(3,3,1,1,1,1,0)$ and $(4,2,1,1,1,1,0)$. There is one pure triple on either side. The empty row supplies a reserve pair using an exterior point avoiding both exceptional contacts and the possible pure $W$ triple. At the tight four-demand Hall boundary on $W$, a shared missing row would require all four marks with a low-degree exterior endpoint to belong to a single quadruple row. The compatible deferrals remove that obstruction before the second matching. The separate technical replay reproduced all 735 plans, checked 72 standard colourings and 16 further controls, and verified both shores' Hall conditions on the controls. The local proof, rather than an enumeration of completed spaces, establishes coverage. The kit is [K-112].

\emph{Eleven ordinary crossings, excess six.} There are no pure triples, and the six profiles are
\[
 \begin{gathered}
 (4,4,1,1,1,0,0),\quad (4,3,2,1,1,0,0),\quad (4,2,2,2,1,0,0),\\
 (3,3,3,1,1,0,0),\quad (3,3,2,2,1,0,0),\quad (3,2,2,2,2,0,0).
 \end{gathered}
\]
The composition proof treats all six profiles and all three exceptional intersection types. It combines compatible deferrals and reserves with the checked left-side catalogue, a choice of guarded factorization on $W$, and the Hall matching steps. A fixed factorization need not satisfy the guard. In the remaining three-triple-row analysis, the absence of compatible marks from distinct rows forces the three matchings of a four-point set and an exceptional star. The analytic Hall argument covers the non-star cases. The residual common-contact star is handled by a separate exact, normalized family of 630 inputs, for each of which a full 79-line, 15-colouring was checked. This is a count of normalized representatives of that family, not a count of isomorphism classes of full spaces.

The independent technical replay checked the complete package, including 1,260 plans across the six profiles and the 630 star certificates. In a separate catalogue audit the left-side exact-cover search found 144 negative patterns, all excluded by the actual guard, and no negative pattern outside it. The independent $W$ check covered 601,114 normalized marked configurations in its auxiliary domain. An additional suite of 4,080 adversarial controls all has checked colourings; those controls are not used to infer coverage. A second argument for the final two profiles combines an independent finite catalogue check with an analytic Hall proof after choosing one compatible deferred mark for each exceptional colour. This is corroboration for those two profiles, not a condition of the six-profile theorem. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/a6412d2ea2fe400eefb1156634d41c7c532b04e0/appendices/n15-m79-fano-and-one-sided/further-slices/local-two-aaw-h11k6/SCOPE.md}{public pinned proof and replay} reproduce the same star input domain and verify newly generated colourings of all 630 inputs. The public archive, its manifest and its composition note are [K-113, K-114, K-115].
\end{proof}
These extensions assume the cut in their hypotheses. In particular they do not assert that one of the prescribed two-exception cuts exists in every space. The universal at-most-one result is a separate numerical cut theorem and does not force a cut in a verified colour-extension class.

\paragraph{Registered two-exception bands.} The subsequent external verification covers every numerical row band with $h\ge8$ under $r=2$, as well as $h=7$ with $k=0,1$. Every statement assumes the cut is given and allows all admissible pure splits and exceptional intersection types. The registered excesses are
\[
\begin{array}{c|ccccc}
 h&7&8&9&10&11\\ \hline
 k&0,1&1,2,3,4,5,6&2,3,4,5,6&3,4,5,6,7&4,5,6,7,8 .
\end{array}
\]
In particular $h=10,k=5$ treats the five profiles obtained by partitioning ten into five positive parts of size at most four, with one pure triple on either shore. The replay reproduced 840 plans and checked 96 complete controls, six of them targeting three deferred marks. For $h=11,k=7$ the four profiles are $(4,4,2,1,0,0,0)$, $(4,3,3,1,0,0,0)$, $(4,3,2,2,0,0,0)$ and $(3,3,3,2,0,0,0)$. The separate residual families of 14 and 144 normalized inputs have literal colourings; they are distinct from the control inputs. The $h=10,k=5$ kit and $h=11,k=7$ public archive are [K-116, K-117].

\paragraph{Conditional Lean assembly.} In the independently rebuilt \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/ca4aec93590fc10356d2ad7b4434787b606a5917/appendices/n15-m79-fano-and-one-sided/further-slices/pure-m79-colour-assembly/README.md}{pinned assembly}, the kernel proves the bound of four ordinary crossings per row, the three exceptional intersection types, and a classification of every given $r=2$ cut into one of the 23 registered bands or 108 explicit residual indices. It proves that $h\ge8$ cannot enter the residual table. The accompanying inventory counts 321 arithmetic cells by row profile and intersection type: 207 registered high cells, six registered cells at $h=7$, and 108 residual indices at that snapshot. Of the latter, 55 have a checked geometry and cut; the other 53 had no checked example in the table. A checked example establishes realizability of its cell, not colourability of the entire cell. Absence of a checked example does not establish impossibility.

The proof of the classification is in Lean, but the assembly accepts local colourability as explicit input. One theorem takes \texttt{LocalClosures}; the other takes \texttt{RegisteredCutCoverage} together with \texttt{RegisteredClosures}. In the earlier API, the latter required an independent proof that every pack admits a registered cut. That hypothesis is false for its frozen registered set, as shown below. The independent clean build and theorem audit confirmed the standard three axioms for the classifiers and both assemblies; the count of residual indices uses none. The independent rebuild receipt is [K-118].

\paragraph{A later two-exception band.} With $(r,h,k)=(2,7,2)$, the two profiles $(2,2,1,1,1,0,0)$ and $(3,1,1,1,1,0,0)$ are covered for all five pure splits and all three exceptional intersection types. The fresh replay reproduces the left catalogues and right-side portfolios and checks 1,410 complete integration witnesses. This result resolves the six corresponding cells in the frozen residual table, without changing that table or mechanizing this local proof. The lower bands are treated separately in Section~\ref{sec:v024-wave}. The kit is [K-119].

\paragraph{Seven ordinary crossings with one exception.} With $r=1$ and $h=7$, the given-cut colour extension holds for $k=0,1$ and all six pure splits. For $k=0$ every row is occupied. For $k=1$ the row profile is $(2,1,1,1,1,1,0)$, and the \href{https://raw.githubusercontent.com/nicogarrr/erdos-19-efl-n15/eed82e896c2c0af818f87dad734a4380bf47cb6c/appendices/n15-m79-one-aaw/two-touched-endpoints/README.md}{two-touched-endpoint bridge} applies if the exceptional triple avoids the empty row. Otherwise reserve a genuine pair from the empty row in a colour absent at its exterior endpoint in the temporary system, including the marked pairs. A matching in the exceptional colour then absorbs the at most three exterior vertices of residual degree seven; the reserve takes care of the empty row. The remaining bipartite graph has maximum degree six. The independent replay reproduced 181 left-side orbits and 26,788 extensions, and checked 48 literal controls. The kit for this last case is [K-120].

\paragraph{Cuts with no exceptional crossings.} For $r=0$ the verified map has 636 coarse cells distinguished by numerical data. Eight are excluded on the $W$ side, six by pair counts and two by the exact four-orbit check for $h=6,q=7$ with profiles $33$ and $42$. The remaining coarse cells split into 1,350 labelled-row deficit subcells in the map; these are predicates, not a census of spaces. The pinned earlier proof covers 332 of those subcells. The new checked additions are
\[
\begin{array}{l|r}
\text{given-cut band}&\text{additional subcells in the map}\\ \hline
k=2&31\\
k=3&92\\
k=4,\quad 6\le h\le10&136\\
k=4,\quad h=11&18\\
k=5,\quad h=12&18.
\end{array}
\]
Together these give 15-colourability for a given $r=0$ cut with $k\le4$, and separately with $(h,k)=(12,5)$. The $k=2,3$ proofs handle failures of the earlier row guard by deferring ordinary crossing triples; the $k=4$ proof uses two deferrals, with separate matching steps and an explicit treatment of the last $h=11$ profiles. For $h=12,k=5$, two genuine auxiliary pairs on $A$ enable the use of the ten-slot catalogue, with the stated colour-distinction guard and $q\le1$. This last check covers five profiles and both pure splits. The map has 723 subcells outside these routes. This count does not incorporate every other colouring method. The map and bridge, the $k=3$ proof, the two $k=4$ proofs, and the $h=12,k=5$ proof are [K-121, K-122, K-123, K-124, K-125].

\paragraph{A given cut with eight ordinary crossings and one exception.} For $r=1,h=8$, the local 15-colour extension now holds for each of $k=2,3,4,5$, with all $p+q=4$ and every compatible exceptional contact. The same four checks also verify their $r=0$ versions, with $p+q=5$. The checks match the left-side finite tables to the exterior palettes after the indicated deferrals, then absorb the forced degrees before using the residual bipartite colouring. The $h=8,k=6$ extension is treated in Theorem~\ref{thm:v024-at-most-one-mid}. The four verified kits, in increasing order of $k$, are [K-126, K-127, K-128, K-129].

\paragraph{Two exceptions at the smaller crossing counts.} For $(r,h,k)=(2,7,3)$ the single profile $(2,2,2,1,0,0,0)$ has a verified given-cut extension. The ordinary stage combines a left-side singleton-reserve guard with an exterior palette that separates all three double comparisons; the matching argument then completes the colouring. This is one profile, not the whole excess-three band. The separate producer sweep checked 12,600 literal colourings for $4\le h\le6$ and a reserve-first routine checked 11,200 for $h\le3$. These runs check the supplied geometries, not all realizations of the corresponding signatures, and do not constitute a signed closure for those bands. The separately checked left-side catalogue is [K-130].

\subsubsection{Existence of a usable cut and direct exceptions}
\begin{bandtheorem}[Colourability with at least three points outside the triple support]\label{thm:v023-high-z}
A 15-point linear space whose long lines are exactly thirteen triples is 15-colourable if at least three points lie outside their support. The proof combines analytic existence arguments for four and five such points, a finite reduction with checked UNSAT certificates for three, and direct colourings for the two exceptional Steiner forms.
\end{bandtheorem}

The universal weak cut theorem is a numerical result. A \emph{registered cut} in the following discussion refers to the frozen predicate in the earlier assembly, not to every cut that can be used with some colouring construction. There are two explicit counterexamples to universal existence of a cut in that register. Start with a Steiner triple system on nine points and add a thirteenth triple meeting it in one point or in no points. The resulting packs have respectively four and three isolated points. For each template, a literal check of all $\binom{15}{7}=6{,}435$ cuts found 405 weak cuts and no registered one. An independent enumeration using the registered predicate from its pinned source reproduced the failure for both. This does not contradict the numerical cut theorem, and neither pack is a counterexample to 15-colourability.

\paragraph{A colouring of both Steiner forms.} Each internal triple of the nine-point system has exactly two disjoint triples. In fact each point outside it has three triples meeting it, one through each of its three points, and its fourth triple is disjoint. The two disjoint triples therefore partition the six outside points. The twelve triples split into four parallel classes. Use five colours for a one-factorization of the complete graph on the other six points, omitting any pairs already owned by the added triple. Reuse four of those colours for the four internal parallel classes, which meet none of the exterior factors. The added triple receives one separate colour. The remaining genuine pairs across the $9\mid6$ cut form a bipartite graph of maximum degree at most nine and take nine new colours. This uses $5+1+9=15$ colours. The kernel checks the literal 79-line colourings for both templates and proves that relabelling transports them.

\paragraph{Five or four isolated points.} Let $z$ count points outside the support of the triples. The support contains at least ten points because the triples own 39 different pairs. When $z=5$, nine of the ten active points have triple degree four and the remaining point has degree three. In the complement of the graph of owned pairs on the support, some edge joins two degree-four points, since the degree-three point has only three complement neighbours. A third degree-four point sees both in the graph of owned pairs. These three points and four isolated points give $p=0,r=2,h=8$. When $z=4$, an analytic shadow-graph argument gives a cut with $r=2,h\ge8$ unless the support contains the nine-point system with a pendant triple. A sufficient active set has two owned pairs and total triple degree at least twelve; adding isolated points fills out the cut. If the maximum degree is at most four, an induced two-edge path among the degree-four vertices gives the sufficient set directly. Otherwise those high vertices form a clique and the proof deals with the three possible clique sizes, using a pure triple and two further owned pairs when needed. The degree-five case uses the all-adjacent shadow vertex and the possible complement degree classes. Its independent finite cross-check reproduces 20,019 restricted complement graphs and isolates the pendant shadow; all 840 decompositions of that shadow were checked against the frozen register. This enumeration is a cross-check of that part of the argument, not a count of spaces up to isomorphism.

\paragraph{Three isolated points: checked SAT certificates.} For $z=3$ the finite reduction treats the 79 possible positive degree sequences on twelve active points. The CNFs encode a pair-linear pack of the prescribed degrees while excluding three sufficient cut patterns for $r=2,h\ge8$. Two patterns have four or five active points, exactly two owned pairs and total triple degree at least twelve. The third has four active points containing a pure triple, exactly two contacts from the fourth point to that triple, and total degree at least fifteen. In the sequence $4^9,1^3$, an extra clause requires a mixed triple; without a mixed triple the low-degree points form the added disjoint triple and the nine higher-degree points form the Steiner system. A fixed order on equal-degree vertices is only a relabelling restriction. The \href{https://raw.githubusercontent.com/marijnheule/drat-trim/2e3b2dc0ecf938addbd779d42877b6ed69d9a985/drat-trim.c}{pinned DRAT checker} verifies all 79 UNSAT certificates, and rejects a truncated control. An independent source audit also checked that the clauses express the degree and pair-ownership constraints, the three forbidden cut patterns, the exceptional clause and the relabelling. The audit did not rerun the DRAT proofs; the separate certificate run did that. The combination proves that every pack at $z=3$ has a high cut of the specified type or the disjoint Steiner form, which is coloured directly above. This classification is not Lean-checked. The source bundle regenerates the DRAT proofs; its manifest and the check receipt identify the exact instances. In all three support regimes the non-Steiner route uses the signed given-cut theorem at $r=2,h\ge8$. [K-131, K-132].

\paragraph{Two isolated points in the regular band.} For $z=2$ and maximum triple degree three, all thirteen active points have degree three. A five-point active subset together with both isolated points gives $h=15-3p-2r$. The pencil averages first yield either $r=2,p=1$ or $r\le1$ with $p=1$ or $2$. In the latter cases, exchanging one active point yields $r=2,p\le1$. For the triangle-plus-edge shadow the swap proof uses the finite check on the at most 32 adjacency patterns at an entering point, not an enumeration of packs. This gives a high registered cut for the whole regular band. The corresponding existence problem remains for $z=2$ with maximum triple degree at least four and for the parts of $z=0$ not covered by the preceding results. For the new $z=1$ coverage see Theorem~\ref{thm:v024-z-one-high}.

\paragraph{Corrected Lean interface.} The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/2fac80d76ddebce68ef48f76528bb56b126874b3/appendices/n15-m79-fano-and-one-sided/further-slices/pure-m79-colour-assembly/README.md}{revised assembly} removes the universal premise \texttt{RegisteredCutCoverage} and its wrapper. With \texttt{RegisteredClosures} and a \texttt{ColourRoute} for a particular pack, it accepts either a registered cut of that pack or a relabelling from one of the two Steiner templates. The kernel verifies the template colourings and their transport. No theorem asserts that every pack has one of those routes; the separate assembly with all residual hypotheses is still conditional. The independent clean build uses only the three standard axioms. The exhaustive non-registration replay and the 79 DRAT checks described above are separate from the kernel-checked colouring and transport. [K-133].

\subsection{Maximum four: checked $m=38$ profiles}\label{sec:v019-max4}
At maximum line size four, the independently checked profiles with $m=38$, $z=0$, and $(T,Q)$ equal to $(6,11)$, $(11,9)$, or $(16,7)$ are 15-colourable. The first proof uses a reduced genuine-pair graph, an adjacency-aware list bound and a greedy or induced-cycle finish. Its replay has 29,471 multisets of degree sequences and 30,586 graph representatives in the difficult subcases. The other two linear-space profiles use paired long-line precolouring and finite envelope and peeling checks, with a coefficient witness in one branch of $(38,0,16,7)$. Their six replays account for 188,103 and 105,289 degree multisets respectively; these are not counts of spaces. This does not advance any other $m=38$ profile by implication.

\paragraph{Remaining scope.} These additions do not prove either a theorem for every pair of quintets or one for every unique sextet. In particular the two-quintet lower bands outside the listed predicates, the unique-sextet cases with four or more heavy rows outside the listed projected-pair predicates, and the unresolved one-quintet and pure $m=79$ subfamilies remain separate.

\subsection{Further verified bands in version 0.24}\label{sec:v024-wave}
Here a \emph{given-cut} assertion concerns a specified partition $A\mid W$ of sizes $7\mid8$ in a 15-point linear space whose long lines are exactly thirteen triples. There are 66 genuine pair lines. Write $r$ for the number of $AAW$ triples, $h$ for the number of $AWW$ triples, and $p,q$ for the numbers of pure triples on $A,W$. Thus $p+q=13-r-h$. The $AWW$ triples through a fixed point of $A$ use disjoint pairs on $W$ and form a row of size at most four. Write $k$ for the sum of the row sizes minus the number of nonempty rows. Neither row profiles nor the finer labels used in a replay count isomorphism classes of 15-point spaces.

\begin{bandtheorem}[The $h=8,9,10$ bands with at most one exception]\label{thm:v024-at-most-one-mid}
For a given cut with $r=0$ or $1$, every compatible space is 15-colourable when $h=9$ or $10$, or when $h=8$ and $2\le k\le6$. The statement includes all compatible pure-triple splits and placements of the exceptional triple, if present.
\end{bandtheorem}
\begin{proof}
For $h=8,k=2,3,4,5$, use the four earlier local checks above. The remaining $k=6$ profile is $(4,4,0,0,0,0,0)$. The eight projected pairs are two edge-disjoint perfect matchings on $W$, and their union is an alternating eight-cycle or two alternating four-cycles. If $r=0$ and $p\le1$, exchange an unoccupied $A$ point on no pure triple with a $W$ point incident to at least two pure triples. Exactly two ordinary crossings become exceptions; the cut is then in one of two previously checked two-exception bands. For the other splits, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/158376446aba4652285cd79e5521d8f1c74210ea/appendices/n15-m79-fano-and-one-sided/further-slices/local-at-most-one-aaw-h8k6/README.md}{pinned $h=8,k=6$ proof and replay} [K-134] check the palettes, deferring two disjoint marks into each of two hues while also avoiding the exceptional contact in its hue, and check the matching extension.

For $h=9$ the arithmetic range is $2\le k\le6$ and the replay treats all 16 row profiles. For $h=10$ it is $3\le k\le7$ and the replay treats all 19 profiles. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/942d58b95a9c8e7429ad17daf10d3c1fdc073ed1/appendices/n15-m79-fano-and-one-sided/further-slices/local-at-most-one-aaw-h9-h10/README.md}{four pinned packages and their offline replay} [K-135] use exact left-side tables and checked right-side palette and reserve lemmas. The proof joins these with the matching steps; the arithmetic profile check separately verifies that the four lists exhaust the stated bands.
\end{proof}

\paragraph{Eleven ordinary crossings with at most one exception.} For $r=0$ or $1$ and $h=11$, between three and seven rows are occupied: there are at most seven rows and each contains at most four projected pairs. Consequently $4\le k\le8$. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/3dc7be7b81c11298e8415349779788479c214688/appendices/n15-m79-fano-and-one-sided/further-slices/local-at-most-one-aaw-h11/README.md}{pinned local proofs and replay index} [K-136] cover the twenty row profiles in this range and all compatible pure splits and contact patterns, so there is a proper 15-colouring for every such given cut. This does not assert the existence of a cut with those parameters.

\paragraph{No exceptional crossings and excess at most five.} If a given cut has $r=0$ and $k\le5$, it extends to a proper 15-colouring. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/f34b6c2870c05e7b949f64eab38564b785ec4ac5/appendices/n15-m79-fano-and-one-sided/further-slices/local-zero-aaw-k-at-most-five/README.md}{pinned proof and replay} [K-137] give the exact labelled-row deficit map and the routes for its 840 subcells: 332 have earlier pinned proofs and 508 are added there. The per-excess totals for $k=0,1,2,3,4,5$ are respectively $47,46,113,186,217,231$. These are map predicates, not a census.

\paragraph{No exceptional crossings and excess six.} The separate \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/4d2f98b1518f2c7aabf0a23d74fa5793b7fcb388/appendices/n15-m79-fano-and-one-sided/further-slices/local-zero-aaw-k-six/SCOPE-K-AT-MOST-SIX.md}{pinned proof and replay} [K-138] establish a proper 15-colouring for a given cut with $r=0$ and $k=6$. The reviewed aggregate covers all 278 subcells of the labelled-row deficit map at this excess. These are extension predicates for the specified cut and do not imply a general existence theorem.

\paragraph{Two exceptional crossings at lower $h$.} For a given cut with $r=2$, all compatible cases with $h\le6$ or with $h=7$ and $3\le k\le5$ are 15-colourable, including disjoint exceptions and either intersection type. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/f6ad6f7acf121fec4c82ffdbec578eedd42c1291/appendices/n15-m79-fano-and-one-sided/further-slices/r2-low-cut/README.md}{pinned low-cut proof} [K-139] chooses marks to defer into the two exceptional hues, using checked compatibility at both shores and reserves for unoccupied rows. The remaining genuine crossing graph has maximum degree at most five and takes five new colours. The replay implements the finite left and right checks separately from full-colouring controls. Earlier cases and these added cases are statements about given cuts, not guarantees that a cut of the indicated size and type exists.

\paragraph{Two exceptions and eight ordinary crossings at excess one.} For a given cut with $r=2$, $h=8$ and $k=1$, the row profile is $(2,1,1,1,1,1,1)$ and there are three pure triples. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/d290582e54e1b478e04b7f2703dcd84308bcb3cf/appendices/n15-m79-fano-and-one-sided/further-slices/local-two-aaw-additional-six-bands/SCOPE.md}{pinned scope and replay} [K-140] give a proper 15-colouring for every allocation of the pure triples and each of the three intersection types of the exceptional triples (disjoint, common point in $A$, common point in $W$). This is a local statement for the given cut. It does not assert that such a cut exists, and it does not cover the other bands with $h=8$.

\begin{bandtheorem}[High cuts with one point off the triple support]\label{thm:v024-z-one-high}
For every pair-linear family of thirteen triples on fifteen points with exactly one point off its support, there is a $7\mid8$ cut with $r=2$ and $h\ge8$.
\end{bandtheorem}
\begin{proof}
Let $d$ denote maximum triple degree. The degree sum $39$ on fourteen supported points gives $d\ge3$; the disjoint petals at a point of degree $d$ use $2d$ other supported points, so $d\le6$. The exact incidence replay at \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/448f18819c0aae6afa9385f625d1f6e7e3b382b2/appendices/n15-m79-fano-and-one-sided/further-slices/z1d3-high-r2/README.md}{$d=3$} [K-141] checks a witness cut for each of 729,322 incidence classes. The remaining degrees use separately checked marked-centre reductions: \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/c7c6c81d061f1aea746a97dcd99eaacf7f1daf11/appendices/n15-m79-fano-and-one-sided/further-slices/z1d4-high-r2/SCOPE-Z1.md}{$d=4$} [K-142], \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/1d603b2106c093c40000760a97a860c8e617055b/appendices/n15-m79-fano-and-one-sided/further-slices/z1d5-high-r2/README.md}{$d=5$} [K-143], and \href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/1d603b2106c093c40000760a97a860c8e617055b/appendices/n15-m79-fano-and-one-sided/further-slices/z1d6-high-r2/README.md}{$d=6$} [K-144]. Each geometry has at least one choice of maximum-degree centre; the replays check the projected or rooted cases in their declared domains, using uniform cut tests or checking concrete seven-point masks as appropriate. The result is an existence statement for this support band. Registration of an $r=2,h\ge8$ cut follows from the pinned classifier, separately from checking the finite existence certificates.
\end{proof}

\subsection{Artifact digests}\label{sec:v020-artifacts}
The references in this appendix identify the exact files cited for each result. A digest identifies a file; it does not add a proof or enlarge the scope of a certificate.
\begin{longtable}{@{}ll l@{}}
\textbf{Reference} & \textbf{Location} & \textbf{SHA-256} \\\hline\endfirsthead
\textbf{Reference} & \textbf{Location} & \textbf{SHA-256} \\\hline\endhead
K-01 & K.1 & {\footnotesize\ttfamily 9e71b4b0035c0d09db71764316b115f8fec9b51634628c69e8a4cb66de1600cc} \\
K-02 & K.2 & {\footnotesize\ttfamily b6b472e48c1914da685fc51126cc4555b1352e10bcf92bf15115d2152f220160} \\
K-03 & K.2 & {\footnotesize\ttfamily 570ff8057cb6a87c790445b4f15773b71ba4df5bb6b281b0df4670b62a1e61e4} \\
K-04 & K.2 & {\footnotesize\ttfamily 8d1e09681f5b8809d493d6570521dc80bd3c719247058ed0775ee6c4c255f171} \\
K-05 & K.2 & {\footnotesize\ttfamily bc92c1aca0c5d7987553067dc3840ce7d3f0c403cacf6e1fd85bd53c1f13dd9a} \\
K-06 & K.2 & {\footnotesize\ttfamily c3a8363486427031ddfd4ab0af60a5ce64bca15acbb26e5159d802ae8fddb4b2} \\
K-07 & K.2 & {\footnotesize\ttfamily a62e915d3e92457387c112a5178655fcdd22b2a91a514037a70dcf580ee07644} \\
K-08 & K.2 & {\footnotesize\ttfamily f5805ef1584f5e07c8408949d734cf78683fa293edb82bf4e27ba4fb58157f8c} \\
K-09 & K.2 & {\footnotesize\ttfamily 171611f679e70f02b7b53b36948babef547bbcdc2898ba80d8eb82dd1461cca1} \\
K-10 & K.2 & {\footnotesize\ttfamily 953aa0d96fc3934e6a7380a5b6602121dec222534dbfb24e44824c9eaf30df84} \\
K-11 & K.2 & {\footnotesize\ttfamily 51944624bd87433a040c73e6627e6663ca69b25578bede22bd2674477bd48fac} \\
K-12 & K.2 & {\footnotesize\ttfamily 6e9d561c4b580ff3b00483ffb05dae9f1dd8a450e200be158267f49c6c4e6d5c} \\
K-13 & K.2 & {\footnotesize\ttfamily ccf0a2104866c96dc8906afa333a5f1382ebf7fd612e7034949be01887ef3d13} \\
K-14 & K.2 & {\footnotesize\ttfamily 4bc1c1f783807b0685ff97c00826e2a53f06a6aa65dc1871b7ff09313c728b17} \\
K-15 & K.2 & {\footnotesize\ttfamily 9c8c545cc636a3b16a03e6547cb860b51fdb493dfcb0f696167882e65f34d050} \\
K-16 & K.2 & {\footnotesize\ttfamily 6f8c8a902651bb03aa751918e1f410e0fc5681f617445326adb92af518a72303} \\
K-17 & K.3 & {\footnotesize\ttfamily 199f1972ffa1c312f9727784d5cfde7beaa4f55ec1ffaf12ea1941c34c3155a5} \\
K-18 & K.3 & {\footnotesize\ttfamily d3b205eaad01a5d362dbaeb357ab1f219a0935f76250934fe8eee9dced3c496b} \\
K-19 & K.3 & {\footnotesize\ttfamily 84bce09f72a63b11950bc25167f35e68182b4d6a856f04f18fc2329af8a4e74d} \\
K-20 & K.3 & {\footnotesize\ttfamily ec2e4d872d251b06bfb3f9e354037d0995fcb837ae363bf70f99206c5b5a1842} \\
K-21 & K.3 & {\footnotesize\ttfamily 52ab6204b662dd94e514a2cd941ea9eaf5e9b1e45983ccb7c48f4b303be483c7} \\
K-22 & K.3 & {\footnotesize\ttfamily b60b39b6c1dc1994a5f816bbb35113e062e34245e93180af047a61e1bb9d8481} \\
K-23 & K.3 & {\footnotesize\ttfamily 6b97a65c89bd712de56edeb8669a296045115f3a3ddfc3f4fefaaf3a36d42379} \\
K-24 & K.3 & {\footnotesize\ttfamily a2333f328a0dcda5397f3920d4f700ad66a3e8a09c9728817f87536c1ff9c826} \\
K-25 & K.3 & {\footnotesize\ttfamily fc625d0fc48fa8f79df3f8a9489d676bd88e7a0df3804dfb95fe0f8eb5cf9c31} \\
K-26 & K.3 & {\footnotesize\ttfamily c88122d725b89bf8bb0e7cb9e20bd15066c352c7dc6314dc557aa52097102767} \\
K-27 & K.4 & {\footnotesize\ttfamily ba192d018ee48cb6d9a8c1aed49da00d9274bcdbe40e4bc5c7d4b7cc0fad4bb8} \\
K-28 & K.4 & {\footnotesize\ttfamily a579d873ca1e80d3ec464dc0c14b483092417a17309a3fd3b7438cb374c33086} \\
K-29 & K.4 & {\footnotesize\ttfamily 08222ad9e9bbcdbf82ce3da909a1b035459150d859b5d619dd9677dbccbc5955} \\
K-30 & K.4 & {\footnotesize\ttfamily 4cb37bec5407d9fdc884dceeace94c7a0fc2a48d575bc10aeb08f12a3d528549} \\
K-31 & K.4 & {\footnotesize\ttfamily eb8f8871c6034b0ddfaf49940cfebf7a179f09dcab4e02d8be9ddf9f4eabf053} \\
K-32 & K.4 & {\footnotesize\ttfamily 9d1b30ef4e4305e0d9b443b0a9e7fc25a7e24b7d2802b7b2059b7e3b8d952202} \\
K-33 & K.4 & {\footnotesize\ttfamily 8c52dad4f214b6581fe4c526130e1a2f1bc7a36dec6b0699218e64ed86546684} \\
K-34 & K.4 & {\footnotesize\ttfamily 47c51e8d4631840ef684929016022da75960633f1e9ce252c3249fa3874c8bcc} \\
K-35 & K.4 & {\footnotesize\ttfamily 6a92b287d7351a573d8762d9d80c1ef8c77354694e24f017128763851c06f9fb} \\
K-36 & K.4 & {\footnotesize\ttfamily 365a3a3e0e5035568973fbe2cff3596a3b5128161608d5b151591f1495f5de4d} \\
K-37 & K.4 & {\footnotesize\ttfamily ab889e39572e0974fb5e56fcc47d9f90f4d6c4c7eddbd0b70e1dcbcac4aee9ba} \\
K-38 & K.4 & {\footnotesize\ttfamily dd8863100e9f64189cfd69b0251da7d49f1717c3239c84fdc672ccbe7ca28b32} \\
K-39 & K.4 & {\footnotesize\ttfamily ea511da8acb154af6b39d515ab459bf6a6d1d4a28a4c73dd904880f2b51add23} \\
K-40 & K.4 & {\footnotesize\ttfamily 178a18818bee81842674ddfdb2d337b8925f904ea82925f875a63128eb5a99e5} \\
K-41 & K.4 & {\footnotesize\ttfamily a0306bb10b847a127403ac244c7c02146a4993693a8377258947553f4e617ce8} \\
K-42 & K.4 & {\footnotesize\ttfamily 13f92c2d1e9e04e563b798469d8ac8cd3c806a4560ae470c699f65fb4d8e4b87} \\
K-43 & K.4 & {\footnotesize\ttfamily a6525454dabd44c972912533692a6a566909d1a751565ee1aa3631b86125f973} \\
K-44 & K.4 & {\footnotesize\ttfamily 7f322bc0f9a8019b21d036ae3c5ba27691fb93bf89e1c3b022c826b8b2c1abcc} \\
K-45 & K.4 & {\footnotesize\ttfamily 1805f78632f5f7fe34b43892ffbd883d2edbdb36114bd2ea542b40603b39d5f2} \\
K-46 & K.4 & {\footnotesize\ttfamily 7a691e046699c26c8739f33d0aa4bfd15daaf1e84aeae47208120ad11578a660} \\
K-47 & K.4 & {\footnotesize\ttfamily 8b49e9bd5d547bed64214f5b11a2be9e13ffd31aebf8203063c715a7e45ab4c3} \\
K-48 & K.4 & {\footnotesize\ttfamily 46e8188ddebfc5eb2c90e4092ff47a9b01a51829d4befca6c1fa206a48f80ea3} \\
K-49 & K.4 & {\footnotesize\ttfamily 1a12dab98e8dded4e38b39e6b93c4ca4ee91aae693deec42ddca5b9c579c2c59} \\
K-50 & K.4 & {\footnotesize\ttfamily d6c250ec790d699fe652d4b95a4b6f1f6a925466daca9f791d574c21d16aab28} \\
K-51 & K.4 & {\footnotesize\ttfamily 6df1e76ac37349e43b6ad66861f5493b8c85c507ee9a7085f5444a20077c22c2} \\
K-52 & K.4 & {\footnotesize\ttfamily f091bcafa95dd7d28eab52f7e6e8c1e9049a73715c13d6227bd4867bd7142dad} \\
K-53 & K.4 & {\footnotesize\ttfamily 5f7cf1ceee3301c939cfedc1756c734b02e72184f2d71ee0b1ecbaed1baf23d0} \\
K-54 & K.4 & {\footnotesize\ttfamily b3c057526a3a92af6ef80b64088bcd05d7786de25def83b0c8d603d4b5b1e01d} \\
K-55 & K.4 & {\footnotesize\ttfamily e9135be11b54f1992e0de775f90061c21957addd76ee7565f49c84630ef70203} \\
K-56 & K.4 & {\footnotesize\ttfamily b25205e548cfdf9fff7ab8c7a5ee9ddeaeb25501b4ee7513478579cccc31c4f7} \\
K-57 & K.4 & {\footnotesize\ttfamily 6fd0b6f57e57ccd115e9a971b772c283a31c777ac8f890d11e9ca04c89537081} \\
K-58 & K.4 & {\footnotesize\ttfamily 49394ee1ec191a10c631d819531e87545d2c0939fd14b14ae1654d2252380e7e} \\
K-59 & K.4 & {\footnotesize\ttfamily 83b474ea021a657b5d44f50661c8bbe559c8e92ae449ab8fb02fdb0f622ca6c6} \\
K-60 & K.4 & {\footnotesize\ttfamily 96ba57330d0c4d3fb8213b1d9f74b2d41bedffae455442cfddbef163071550fa} \\
K-61 & K.4 & {\footnotesize\ttfamily 54fa50733cf9962c95820c71a0fa7a6eafd7c26acff13ccd959cc6e62c07ff4a} \\
K-62 & K.4 & {\footnotesize\ttfamily 3a60f5c15b049101fa0d3efd30776cab852565f3fbeb48eceadad1ea61d0b77b} \\
K-63 & K.4 & {\footnotesize\ttfamily d1ce20851bdd40a6846d2f8930ab7436dcf3c80d6073fc4714a48e5f8f6e1b35} \\
K-64 & K.4 & {\footnotesize\ttfamily 1baa954f20fad3a1265ca7e29d22b19d7e58d5a25abeef0955f5d393f7fce98f} \\
K-65 & K.4 & {\footnotesize\ttfamily fc09af40512816dc395a72a8c8baf83becc85e12fa2c1851f5e41675de49803e} \\
K-66 & K.4 & {\footnotesize\ttfamily fbc975aef4ae5a1d4b5badd672e995d7f19823aa670e15a0da47547e4148ca67} \\
K-67 & K.4 & {\footnotesize\ttfamily 055ceada12a890b2eeec07fcd63a06c3fd08cd0eb7ff5730d0bf3bb6894dd4e0} \\
K-68 & K.5 & {\footnotesize\ttfamily 252e55bd3854fc63d9744d573ab5e2b1a5c9af2aa24cd37d5bcb745197a31608} \\
K-69 & K.5 & {\footnotesize\ttfamily 57aa899e9d5a4e73274843413cc5df38a4aa155fcde727ff74c6c7cecdbd1274} \\
K-70 & K.5 & {\footnotesize\ttfamily 6608dcdc0b940454ffe554ada72a9e6db5be87bfad2e304bf481f31c1e092841} \\
K-71 & K.5 & {\footnotesize\ttfamily 2ecdc7e1d18f5fce46ea66444cce4954a4a745ba589eb8cd4b8b5b26a8d64dc5} \\
K-72 & K.5 & {\footnotesize\ttfamily 4a5983d51f4d38e63c142625dbfc3fb25e4f9bcc448d74ed0b2c846fe28b1694} \\
K-73 & K.5 & {\footnotesize\ttfamily 6f5574bdd4e4f6c6b963adfa05cbafc1fecc7c562f092e8df83e74091fadba11} \\
K-74 & K.5 & {\footnotesize\ttfamily 21a81e726ea7c84f6d3412725f947f2ea7b6c8026f8ba0fc95f05935344ba6bf} \\
K-75 & K.5 & {\footnotesize\ttfamily acc001372626cb7bb41750dd593c13c9a4c4226beb46e17e1c81cb81f596e0dd} \\
K-76 & K.5 & {\footnotesize\ttfamily c15ef552f746211d7b8a60e92fecce72c526c4a0b2d03ff431afc1e4a22115b7} \\
K-77 & K.5 & {\footnotesize\ttfamily 4f43e2d8be9fcd27dbe20ae24400f60e05e79a5e6e754743b0dbcb0e9566d7d0} \\
K-78 & K.5 & {\footnotesize\ttfamily b5e8c6871ce47cf436a53e2cf610eb551c097877819d6854fe11c0ebe33dc1de} \\
K-79 & K.5 & {\footnotesize\ttfamily 00b9fbc697b5dd7d1673bcf12bc34073fc72aa9161ea0503da0ca88c4363c3b6} \\
K-80 & K.5 & {\footnotesize\ttfamily 1933f3f8875d11db3f10c90eeb55fe5e27f4028af387e3f13d6859d7f5b1cf61} \\
K-81 & K.5 & {\footnotesize\ttfamily 48d1f13e023cb7876e93be1aea7510f4692fe5d5e8950c027efcee1e606ed4e5} \\
K-82 & K.5 & {\footnotesize\ttfamily 4c01a2f97f553578eead8728ff7a6ba1700580802dbd3b3df60bc752f3c04190} \\
K-83 & K.5 & {\footnotesize\ttfamily fd1f7197d03f5ab17de3b5401e4b779bc0b767921ac94c6181d734690069da99} \\
K-84 & K.5 & {\footnotesize\ttfamily 2cf9370f17dbacff98deef06c618f0b24393dacaa111caa04880072d8bff47a9} \\
K-85 & K.5 & {\footnotesize\ttfamily c307236a3c853721605615d5b1b8e7ba2cc8fa5109f8cf8c807b76de125cf576} \\
K-86 & K.5 & {\footnotesize\ttfamily 6b81a81365e0cb53fd4e2134053ae9c1c5b1dd3e04862b35b54fd8bb2da13b34} \\
K-87 & K.5 & {\footnotesize\ttfamily ac403ae2149d5d38aa273c9adf9e98ca360a5d7f4390180bea59983bb383763a} \\
K-88 & K.5 & {\footnotesize\ttfamily a000de666f1cf24fd0bfeb53ab56b9756d25f5918e7899db892d813d7515180b} \\
K-89 & K.5 & {\footnotesize\ttfamily a46352487d7cddd8c58502a0aace758836d2ceb1dc6651635de4521c1c74f5cf} \\
K-90 & K.5 & {\footnotesize\ttfamily a085578c82aa1d50fecd7a04f1b992de7505029f685abff9b5f156c063f7b906} \\
K-91 & K.5 & {\footnotesize\ttfamily d1ec4fb58598d397c890823e66ed215cdaf9cac841e60370bf8754c4f053f85d} \\
K-92 & K.5 & {\footnotesize\ttfamily 5a2a5b2c61bc7eb357bcf69ff3bd9532db48e7148a6e22d1f7dab41c77108f69} \\
K-93 & K.5 & {\footnotesize\ttfamily 6db322e8959d18f37da9deec39089aabaadde731cdae52ac4153c6ffa3065408} \\
K-94 & K.5 & {\footnotesize\ttfamily 8293134d4930ad2403ee2f8c221330cb2f649d4a6c67e34d35486116b42b1803} \\
K-95 & K.5 & {\footnotesize\ttfamily 08915bef8cf51d41f9794e321942d18f7093218e0edb225818f66b16597ee8d0} \\
K-96 & K.5 & {\footnotesize\ttfamily caa5fa04b8be191ceb49ccc8620764faf5eeed49c44d83466fa97edc078103c3} \\
K-97 & K.5 & {\footnotesize\ttfamily 5af7978492cf23a1cd608d70665cbca881dd6fe8720245c1b3688d77f92987f5} \\
K-98 & K.5 & {\footnotesize\ttfamily 27ed15624cef46bb743d472856578b15b61b73e56f133f5c4ea9724fdeb6232d} \\
K-99 & K.5 & {\footnotesize\ttfamily 76480d7a8a97690f596c8c7f38a85cab4b68ae2763ef4d42268ab9a7b096fd24} \\
K-100 & K.5 & {\footnotesize\ttfamily a50a0834339025857610d96817db835dc96210b064b188e19fc5c586027d599b} \\
K-101 & K.5 & {\footnotesize\ttfamily ba1a4da5143a32082945f74231f4444e7db135e5c8b62237bad597fb19e07edf} \\
K-102 & K.5 & {\footnotesize\ttfamily 48641880c7dd998d4cf0e4eb27b89005543e98d55c81692a0802f2023d944c41} \\
K-103 & K.5 & {\footnotesize\ttfamily c3b9ac4cc756d3ee27baa1cacf9febf57a361c37a4760bf2c8de3787e308487e} \\
K-104 & K.5 & {\footnotesize\ttfamily b892fed7ed9380afe0a66b7c0729e5d235745e34da3e8da88adb3b805b31f4a8} \\
K-105 & K.5 & {\footnotesize\ttfamily b19c303d8f3eb77aff66a90f7c504fa796a269b2b44a10619f977fa91af71999} \\
K-106 & K.5 & {\footnotesize\ttfamily dbc4a62c5cda8149fbaf9d3fadac7813e512cd5aa826e0857a67d515761023e9} \\
K-107 & K.5 & {\footnotesize\ttfamily 5d0abfc3385a950e23801c1a280e1989bc12940248e1effadc176005f16b6431} \\
K-108 & K.5 & {\footnotesize\ttfamily 6d61f9e04bb22898baecde9c058cc887becc47f0df433e41d8a1948317f9118d} \\
K-109 & K.5 & {\footnotesize\ttfamily a3b4df3768033620be3c6ee2aff20014d2ead0f30a4b051291026fee2879272c} \\
K-110 & K.5 & {\footnotesize\ttfamily 8988d7f88d1b2fe9148010bc46b37912607280641f9454df83711bd88f95bc6c} \\
K-111 & K.5 & {\footnotesize\ttfamily 643c925248084e8c3f39843c3e88a953cc5d4414c0e84870ab5fdff2eda23b51} \\
K-112 & K.5 & {\footnotesize\ttfamily 2c8cde0f9988961aa18e0dcf2c27b43b97f8a819745693c8a0c9e61ed52f41a7} \\
K-113 & K.5 & {\footnotesize\ttfamily 14666b1049fb24bb3052726b31308c7921c08d7c15d646a58c0b641f8ac3c651} \\
K-114 & K.5 & {\footnotesize\ttfamily c061b01ce0d52c5d28b85b959af78d2b9df7a4bd1409feb0ce7bfa8349f2729a} \\
K-115 & K.5 & {\footnotesize\ttfamily 257674dda225dc95a7ccf911627ffbdbfb549172ca02fc0de31e6976ecb77f67} \\
K-116 & K.5 & {\footnotesize\ttfamily 0c6175aee94ad9fd4b4a76d8cf96e95cbc9ad8cfa2bafd16b15a2605e25fb07c} \\
K-117 & K.5 & {\footnotesize\ttfamily 8ada8da418c712dc8993f860afd463dd662aafbefbeafc342b6b3410d96f0e35} \\
K-118 & K.5 & {\footnotesize\ttfamily 1dfe1ffdacc0546e85376a1356a95d6abb1790821c61c93af6d5e2862a8fba7f} \\
K-119 & K.5 & {\footnotesize\ttfamily c6802fbd5e4259d24054b5e0b1e607ca465274c402918504b611db07db239302} \\
K-120 & K.5 & {\footnotesize\ttfamily 7ac8c6d1c8528f3b23ba54060f4937f82a05ff75ec90bf46cb8280b4b494504a} \\
K-121 & K.5 & {\footnotesize\ttfamily 4f4b3ccd8bf548b806c0a7e2e7d5b7d4c941335dd9ad7d1123d0e390c3e4520f} \\
K-122 & K.5 & {\footnotesize\ttfamily 91af2c6c984230331258a42921d33eedc0f3710a5fc09b40beec706f3b16c391} \\
K-123 & K.5 & {\footnotesize\ttfamily bfdbaec70c32e00a1107d19363eb4fbedd82207177baa82bdedc4f6cb4d52fea} \\
K-124 & K.5 & {\footnotesize\ttfamily 0c436533314d2f9eeb7902f5523cd2e7d7a1ab75f6d1ea8f5d59ff869313bde8} \\
K-125 & K.5 & {\footnotesize\ttfamily 1586ab8bb8c122a8fd0b60268ef0386d283bc3d07e6d764a09410b63eb7a8dfa} \\
K-126 & K.5 & {\footnotesize\ttfamily 429d01289cf2b90ef7b40bc018c2034d343fde83af4b34a749000a954c575656} \\
K-127 & K.5 & {\footnotesize\ttfamily 50ebbb7e39144da907881a631f3ca7fd3f24d87362b552d161d4a0d0fc07fa4a} \\
K-128 & K.5 & {\footnotesize\ttfamily 9273a869a6f682ced20ffed1c8f4a3bba1f663b63fd92081e7b2931969f533c2} \\
K-129 & K.5 & {\footnotesize\ttfamily 7fc83719d5a07151a35a2910fe2da26cdd58cab284b2e0fdd50611562de43eb9} \\
K-130 & K.5 & {\footnotesize\ttfamily 0f3c0b0faf5e10226c9da2ffaae4227f1e2b448fb76d75cd4a4031654cf81afc} \\
K-131 & K.5 & {\footnotesize\ttfamily 72a3190672c2971f357428fae6320f3d3c7428292a0031d1d03dbbfda8819bff} \\
K-132 & K.5 & {\footnotesize\ttfamily 60adb9d06634c91f6349eb102ecdf2600cc7572436b228f7261246c0f4c6a196} \\
K-133 & K.5 & {\footnotesize\ttfamily 0d635de34b1093b5483589ea1954e73b2620812c3f4529f9c302454513c5c59b} \\
\end{longtable}

\paragraph{Additional pinned replay manifests.} The links below identify SHA256SUMS files at immutable commits. The reported digest is of the manifest file itself, independently fetched, not an assertion that every archive byte has been recovered or replayed. The earlier historical digest table records its original artifact identities. The public extracted files and their manifests give reproducible paths without conflating them with the historical distribution ZIPs.
\begin{longtable}{@{}p{.28\linewidth}p{.69\linewidth}@{}}
Pinned manifest & SHA-256 of manifest bytes\\\hline
\endhead
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/158376446aba4652285cd79e5521d8f1c74210ea/appendices/n15-m79-fano-and-one-sided/further-slices/local-at-most-one-aaw-h8k6/SHA256SUMS}{K-134 h8k6} & {\tiny\ttfamily 0354dc9dbc53c7b88aaff9194dd6fe57870a8bb3ca2699a71008e341080a0a9d} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/942d58b95a9c8e7429ad17daf10d3c1fdc073ed1/appendices/n15-m79-fano-and-one-sided/further-slices/local-at-most-one-aaw-h9-h10/SHA256SUMS}{K-135 h9--10} & {\tiny\ttfamily f89b757056810954a4f68d96ee25d81e79853ed5ddc4822464a465f6b4d190eb} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/3dc7be7b81c11298e8415349779788479c214688/appendices/n15-m79-fano-and-one-sided/further-slices/local-at-most-one-aaw-h11/SHA256SUMS}{K-136 h11} & {\tiny\ttfamily 888dc63333262e0284fbaf979a01a2d513335e5c6e6148bb5f4459d897e31e52} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/f34b6c2870c05e7b949f64eab38564b785ec4ac5/appendices/n15-m79-fano-and-one-sided/further-slices/local-zero-aaw-k-at-most-five/SHA256SUMS}{K-137 r0 k$\le$5} & {\tiny\ttfamily 603a6a721b0ad665a5420983120102aa46602b5cc469107f87c947a63ee6f831} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/4d2f98b1518f2c7aabf0a23d74fa5793b7fcb388/appendices/n15-m79-fano-and-one-sided/further-slices/local-zero-aaw-k-six/SHA256SUMS}{K-138 r0 k6} & {\tiny\ttfamily c74c165ce0cb995abecd9ffd7e139b4cf02616a649eb384dc7ad699b6266c1df} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/f6ad6f7acf121fec4c82ffdbec578eedd42c1291/appendices/n15-m79-fano-and-one-sided/further-slices/r2-low-cut/SHA256SUMS}{K-139 r2 low} & {\tiny\ttfamily 4bb7af677ce423616a8aa15d60ad5c6e26871aad3fbe19d8250b28fd720d5ca2} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/d290582e54e1b478e04b7f2703dcd84308bcb3cf/appendices/n15-m79-fano-and-one-sided/further-slices/local-two-aaw-additional-six-bands/SHA256SUMS}{K-140 r2 additional six} & {\tiny\ttfamily fccdcadc872f3351a96179ca1e95c18a919e2daaa30a6c98cf8e55195b180f27} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/448f18819c0aae6afa9385f625d1f6e7e3b382b2/appendices/n15-m79-fano-and-one-sided/further-slices/z1d3-high-r2/SHA256SUMS}{K-141 z1 d3} & {\tiny\ttfamily e4ef33b5172a4a1b42a0695098b2e521420df6b6886a47fb529dcbe7c13faea9} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/c7c6c81d061f1aea746a97dcd99eaacf7f1daf11/appendices/n15-m79-fano-and-one-sided/further-slices/z1d4-high-r2/SHA256SUMS}{K-142 z1 d4} & {\tiny\ttfamily d9fcc97bdcb662b609882f710107a2b8524791fd950f9190e328907407ee4959} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/1d603b2106c093c40000760a97a860c8e617055b/appendices/n15-m79-fano-and-one-sided/further-slices/z1d5-high-r2/SHA256SUMS}{K-143 z1 d5} & {\tiny\ttfamily 19be80b737323c47775f76bdacf686459a36f4f645bc21b4721263a0b4c9359c} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/1d603b2106c093c40000760a97a860c8e617055b/appendices/n15-m79-fano-and-one-sided/further-slices/z1d6-high-r2/SHA256SUMS}{K-144 z1 d6} & {\tiny\ttfamily 92a7d897137ba0cd84ee0b0b22f6f4b44ea7aec8d90438eedfb1673d8729a02a} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/80a2cc6623d44118a4a7c76433e1e1cd3dd1fdea/appendices/n15-f1-heavy-54444/SHA256SUMS}{K-145 F1 54444} & {\tiny\ttfamily f9d3b00b1b85c0c7c27ff6de26710d42c9ed1c3db5a178b73c51e9a00a8eb6b1} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9e3c57a025841495ab5341338c910ec212b8e6cb/appendices/n15-f1-heavy-22/SHA256SUMS}{K-146 F1 22} & {\tiny\ttfamily f6bcf17f17bf53808c6ee06e3ee350af4ed4d08a8aea8190c2676410ee62b4a6} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9e3c57a025841495ab5341338c910ec212b8e6cb/appendices/n15-f1-heavy-32/SHA256SUMS}{K-147 F1 32} & {\tiny\ttfamily a75940113ca46a6a883482ec6f6c538603a0d74aa2d57de5b2d64f93946051bd} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9e3c57a025841495ab5341338c910ec212b8e6cb/appendices/n15-f1-heavy-42-52/SHA256SUMS}{K-148 F1 42-52} & {\tiny\ttfamily 559c42e928aebb16689c043610a4b0d2185c7e7768c0b7523bc3c76d0d8a50ab} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9e3c57a025841495ab5341338c910ec212b8e6cb/appendices/n15-f1-heavy-33/SHA256SUMS}{K-149 F1 33} & {\tiny\ttfamily f2a3c1d3159a36feb3b454d458eca42924a5fbf1a63aa15d7f372317143ef150} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9e3c57a025841495ab5341338c910ec212b8e6cb/appendices/n15-f1-heavy-35-45-55/SHA256SUMS}{K-150 F1 35-45-55} & {\tiny\ttfamily 87181d54c4c64547b45d8d38522f007cfd65d03e13df381d52ccc9758d7759ef} \\
\href{https://github.com/nicogarrr/erdos-19-efl-n15/blob/9e3c57a025841495ab5341338c910ec212b8e6cb/appendices/n15-f1-heavy-34-44/SHA256SUMS}{K-151 F1 34-44} & {\tiny\ttfamily 9cf7503b6acc7bf3290f5992f8ea507c0bedd79fc3c996c907517fdfbff33b59} \\
\end{longtable}
\noindent\textbf{K-152: exact sixteen-$ABW$ replay package.} The following is the digest of the complete package as cited in K.2, not a manifest. The replay ZIP is not included in the manuscript source archive.
\sh{254ead1eab6273612fc73230485d52b2a465624c2194e4f6d6dcc04fdbdf43f2}

\section{Revision 0.29: cut transitions and remaining proof obligations}\label{sec:v025-new}
\paragraph{Status of this revision.} This is a working preprint revision, building on the immutable version 0.24 source at commit \texttt{9e3c57a025841495ab5341338c910ec212b8e6cb}. It records internal replays and independent AI-assisted checks, separating the finite-search reports from the verified mathematical deductions. It does not assert a proof of the complete fifteen-point case, an independently refereed proof of the pure thirteen-triple case, or a resolution of the Erd\H{o}s--Faber--Lov\'asz problem.

\subsection{Conditional assembly for the pure \texorpdfstring{$m=79$}{m=79} profile}\label{sec:v025-bridge}
Let $\mathcal P$ be a family of thirteen triples on a set $V$ of fifteen points, with any two distinct triples intersecting in at most one point. Complete $\mathcal P$ to a linear space by adjoining each pair not contained in a triple. Since the triples own exactly $13\binom32=39$ distinct pairs, the completion has $13+(\binom{15}{2}-39)=79$ lines. This subsection concerns the pure profile $3^{13}$ only.

For a cut $V=A\sqcup W$ with $|A|=7$ and $|W|=8$, write
\[(p,r,h,q)=(\#AAA,\#AAW,\#AWW,\#WWW),\qquad p+r+h+q=13.\] Our proposed proof architecture separates four logically independent obligations:
\begin{description}
\item[$\mathsf U$:] Every such packing admits a cut with $r\le2$.
\item[$\mathsf B_0$:] From every cut with $r=0$, a cut with $r\in\{1,2\}$ can be obtained by exchanging at most four points from each side.
\item[$\mathsf B_1$:] From every cut with $r=1$, a cut with $r=2$ can be obtained by exchanging at most four points from each side.
\item[$\mathsf R_2$:] Every packing admitting a cut with $r=2$ has a proper fifteen-colouring of its completed linear space.
\end{description}
\begin{proposition}[Conditional exact-two assembly]\label{prop:v025-assembly}
If $\mathsf U$, $\mathsf B_0$, $\mathsf B_1$ and $\mathsf R_2$ hold, every linear space of profile $3^{13}$ on fifteen points admits a proper fifteen-colouring.
\end{proposition}
\begin{proof}
Choose the cut supplied by $\mathsf U$. If its value of $r$ is zero, apply $\mathsf B_0$. If the resulting value is one, apply $\mathsf B_1$. The cut now has $r=2$, and $\mathsf R_2$ applies. Each bridge uses at most four exchanges. Consequently the composite uses at most eight exchanges, although each individual bridge has radius four. The assembly only needs existence of the transitions, not the radius.
\end{proof}
This reduction is acyclic: the value of $r$ strictly increases at every bridge application. It neither assumes a colouring of the starting cut nor transports a partially constructed colouring between cuts. In particular, proving the bridges does not by itself discharge $\mathsf R_2$. The weak-cut assertion $\mathsf U$ is already independently formalised at the pinned source; the remaining named obligations must be discharged separately.

\paragraph{Zero-to-positive transition (mathematical, sharp).}
For every pair-linear family of thirteen distinct triples on fifteen points and every $7\mid8$ cut with $r=0$, a cut with $r'\in\{1,2\}$ is obtained by exchanging at most four points per side. There is a packing and starting cut for which no exchange of at most three points per side works. This proves $\mathsf B_0$ in the stated pure profile. The accompanying mathematical proof is \url{Erdos-19-v0.29-B0-analytic-proof.md}, whose exact SHA-256 is given in Section~\ref{sec:v025-artifacts}. It handles small $h$ and small $p$ first, then the six remaining $(p,h,q)$ allocations directly, including $(5,8,0)$ and the remaining $p=6,7$ cases without a computational premise. The route received independent AI-assisted mathematical checks; it has not been independently refereed. None of this transition asserts a colouring or discharges $\mathsf B_1$ or $\mathsf R_2$.

\paragraph{Separate Lean milestones for $\mathsf B_0$.}
Lean verifies a scoped zero-to-positive result for $p\le6$ and $h\le3$. An independent build also checked the separate $(p,h,q)=(6,7,0)$ existence field (2,040 Lake jobs; standard axioms). That field does not include a radius bound. Neither result is a formal proof of the universal bridge or of its sharp radius.

\paragraph{Hybrid one-to-two bands.}
For $r=1,h=5$, the cases $0\le p\le5$ are analytic and $p=6$ is covered by independent finite verification. Three exchanges suffice uniformly and this is sharp. For $r=1,h=6$, the cases $0\le p\le4$ are analytic, and $p=5,6$ are covered by independent finite verification. Four exchanges suffice uniformly and this is sharp. These are hybrid results, not universal Lean theorems. The higher $h$ bands are not asserted here as complete.

\paragraph{One exact-two colouring band (Lean).}
For any such packing and a specified cut with $(p,r,h,q)=(4,2,0,7)$, if the two $AAW$ triples have the same $W$ vertex, the completed space admits a proper fifteen-colouring. The theorem \texttt{colour\_h0\_p4\_q7\_wCommon} was independently replayed in Lean 4.37.1. The result takes the cut and its hypotheses as inputs; it does not establish cut existence or the general exact-two closure.

\paragraph{Exact local swap identities.}
For $x\in A$ and $y\in W$, let $a_x$ denote the number of $AAA$ triples containing $x$, let $b_y$ be the number of $AWW$ triples containing $y$, and let $c_{xy}$ indicate whether the pair $xy$ belongs to an $AWW$ triple. Linearity gives $c_{xy}\in\{0,1\}$. If $r=0$, interchanging $x$ and $y$ gives
\[
 r'+c_{xy}=a_x+b_y.
\]
If $r=1$, let $T$ be the unique $AAW$ triple and let $\epsilon_{xy}$ be one when exactly one of $x,y$ belongs to $T$, and zero otherwise. Then
\[
 r'+c_{xy}+\epsilon_{xy}=1+a_x+b_y.
\]
Both identities follow by examining the four possible triple types. Their additive forms avoid truncated subtraction in formalisation over natural numbers.

Let $S\subset A$ be the five retained points and let $\{u,v\}\subset W$ be the two entering points. For each $w\in W$, let $M_w\subseteq A$ contain precisely those $A$-points occurring with $w$ in an $AWW$ triple. Define the base count
\[
\begin{split}
 B(S,u,v)={}&\#\{T\in\mathcal P_{AAA}: |T\cap S|=2\}\\
 &+\#\{T\in\mathcal P_{AAW}: |T\cap(S\cup\{u,v\})|=2\}\\
 &+|S\cap M_u|+|S\cap M_v|.
\end{split}
\]
If $uv$ has an $AWW$ owner with its $A$-point in $S$, the exact count is $B-2$; if that point lies outside $S$, it is $B+1$. Otherwise the exact count is $B+d_{uv}$, where $d_{uv}\in\{0,1\}$ records whether a $WWW$ triple owns $uv$. These alternatives are mutually exclusive by linearity.

\paragraph{Finite transition reports.}
The producer computations normalise the cut, the $AAA$ incidence profile, and, for $r=1$, the unique $AAW$ triple. They enumerate column masks $M_w$ after excluding all successful single exchanges. Every $AWW$ triple contributes two incidences in its $A$-row, so the row sums must be even. Row pairings must also use each $W$-pair at most once. Once a pair is declared not to have an $AWW$ owner, exclusion of the target for $r=1$ requires $B+d_{uv}\ne2$: base one forbids a WWW owner and base two requires one. Simultaneous values one and two for different $S$ therefore force an AWW owner. When $q=0$, base two alone forces such an owner. For $r=0$, the target exclusion is $B+d_{uv}\notin\{1,2\}$: base zero forbids a WWW owner, base two requires one, and base one forces an AWW owner. The marked-owner alternatives are filtered by the exact identities. All columns in a prefix are complete masks, so these necessary constraints persist under further column choices.

The remaining states are tested by actual exchanges, using completed pair-linear WWW banks where appropriate. The producer and coordinating replays reported zero states avoiding the target cuts for all $h=0,\ldots,13$ in $\mathsf B_0$ and all $h=0,\ldots,12$ in $\mathsf B_1$. Separate internal audits reproduced the active residual domains, literal checks and pruning arguments. The higher-band checkpoints below are historical snapshots and are not used in the new statements. Table~\ref{tab:v025-bridge} gives selected checkpoints; counts in different rows refer to different units and must not be added as a census.
\begin{center}
\small
\begin{tabular}{@{}ccl@{}}
Bridge & Band & Selected checkpoints\\\hline
$\mathsf B_1$ & $h=3$ & 1,035 literal tests of normalised cases\\
$\mathsf B_1$ & $h=4$ & 7,656 Fano-minus-line partial records\\
$\mathsf B_1$ & $h=5$ & 30,920 fixed-$AAA$ partial records\\
$\mathsf B_1$ & $h=6$ & 85,296 records in $(p,q)=(6,0)$\\
$\mathsf B_1$ & $h=7$ & 4,562 $q=1$ partials; 33,053 $q=0$ records\\
$\mathsf B_1$ & $h=8$ & 1,371 partials, all three-exchange exits\\
$\mathsf B_1$ & $h=9$ & zero surviving mark assignments\\
$\mathsf B_1$ & $h=10$ & 3,318 partials; 195,552 literal completions\\
$\mathsf B_0$ & $h=5,6$ & 302,398 literal completions in independent replay\\
$\mathsf B_0$ & $h=7,8$ & 85,408 $q=0$ residuals (13 four-exchange exits)\\
$\mathsf B_0$ & $h=12$ & 4,620 residual mark configurations\\
$\mathsf B_0$ & $h=13$ & 742 terminal matrices, 3 representatives
\end{tabular}
\refstepcounter{table}\label{tab:v025-bridge}
\par\smallskip Table~\thetable: Internal transition checks; not counts of distinct full spaces.
\end{center}
The entire low $\mathsf B_1$ band $h\le3$ also has a direct argument. If no single exchange gives $r'=2$, there is an empty noncontact W-column (at most $2h\le6$ columns are occupied). At this column the one-exchange identity forces the endpoints of the unique $AAW$ to have AAA degrees at most one (their mutual pair is unavailable), and every other A-row to have AAA degree in $\{0,2,3\}$. If a nonendpoint has degree three, it meets every other A-point, so all rows are active and both endpoints have degree one. With $j$ nonendpoint rows of degree three the incidence sum is $12+j$, divisible by three. Since this branch assumes $j\ge1$, divisibility forces $j=3$. This is impossible: an endpoint of degree one meets only two other points, yet all three degree-three rows would have to meet it. Thus no row can have degree three. If no row has degree three and there is a nonempty AAA family, at least five points are active (degree two requires four distinct neighbours). Writing $b$ for the number of degree-two rows and $e$ for active endpoints, the conditions $2b+e\equiv0\pmod3$, $b\le5$, $e\le2$, $b+e\ge5$ yield $(b,e)=(4,1)$ or $(5,2)$. The first makes every degree-two row meet the sole endpoint, contradicting its degree one. Accordingly either $p=0$ or $p=4$ with the displayed profile. The case $p=0$ requires $q=12-h\ge9$, impossible since each W-point is on at most three pure triples, so $3q\le24$.

Normalise the unique AAW to $\{0,1,7\}$. A noncontact W-vertex $y$ of mark-degree one would, by interchanging it with either endpoint, yield $r'=2-c_{xy}$. Excluding $r'=2$ requires both incidences despite there being just one mark, impossible. The contact must be occupied, because exchanging an empty contact with a nonendpoint of AAA degree two gives $r'=2$. Consequently $h=0,1,2$ impossible under the no-single-exchange assumption: for one or two edges the simple mark graph has at least two leaves, at most one contact. At $h=3$ it must be a triangle, with the contact in it. The two AAW endpoints cannot hold marks touching the contact (pair ownership), nor the remaining mark (the exchange identity with a noncontact endpoint of degree two on W would give $r'=2$ if $c_{xy}=1$). The triangle's marks have distinct rows by pair-linearity. Hence normalise to $278,379,489$. There must be an AAA triple meeting an endpoint $x\in\{0,1\}$ and a row $y\in\{2,3\}$: otherwise the two endpoint AAA triples use only pairs from $\{4,5,6\}$, and the other two AAA triples both contain rows 2 and 3 to supply their degree two, repeating pair $23$. Exchange $x,y$ for 8,9. The AAA contribution is $a_x+a_y-2=1$; the old AAW contributes zero; one of $278,379$ contributes one and the other zero; $489$ lies entirely on the new A-side; and no WWW owns pair $89$, which belongs to $489$. Thus the new count is two. This gives a direct argument for all $h\le3$ without the 1,035-test replay, which is retained as a separate corroborating computation.

For $r=0$ with $h\le3$, absence of a good single exchange forces the pure $A$ triples to form a Fano system; the finite $W$-pack checks use a retained Fano line and a four-subset of $W$. At $r=0,h=12$, the remaining configurations require twelve distinct $W$ pairs to be owned by the sole $WWW$ triple, which can own only three. In the $r=0,h=13$ slice, none of the three remaining matrix representatives admits a compatible row pairing. These are structural terminal obstructions rather than failed colouring searches.

The syntactic allocation ledger used for the candidate assembly enumerates nonincreasing seven-entry row profiles with entries at most four and pure-split arithmetic constraints. It records 630 keys for $r=0$, 495 for $r=1$ and 1,134 for $r=2$ (2,259 in total). All have a route under the candidate obligations, but these keys are not in bijection with realised spaces and cannot be interpreted as a percentage of a proof. The exact-two classifier at the pinned source has 23 named bands and 108 gap closures (the named bands comprise 213 profile--shore keys, so there are 321 such keys altogether). The Boolean witness flag of a gap is record metadata, not a geometric hypothesis. The $r=2$ colouring obligations remain logically independent; one scoped theorem is added below.

\paragraph{Formal transport and certificate obligations.}
The formal model represents a packing by a finite set of three-element subsets of $\mathrm{Fin}(15)$ and a cut by its seven-element $A$-side. For a bijection $e:V\to V$, $e(T\cap A)=e(T)\cap e(A)$ preserves intersection cardinalities and hence $r$. A successful cut in a normalised representative can therefore be mapped back by $e^{-1}$ to the original packing. The bijection must preserve the entire packing, including both its internal triples and crossing triples, rather than only its incidence profile. An additional exactness lemma must identify decoded point masks with their finite sets and numeric counts with the corresponding cardinalities. The cardinality test applies to the entire decoded packing.

A kernel-oriented certificate requires (i) exhaustive normalisation, (ii) exact exchange identities, (iii) inductive coverage of the column-mask and row-pairing search with a justified certificate for each prune, (iv) exhaustive WWW ownership and bank-membership checks, and (v) exact literal witness cuts, transported to the original input. A large certificate may be partitioned into disjoint prefixes and checked in bounded chunks using a proved soundness theorem, rather than relying on an untrusted native evaluator. A hash provides artifact identity and cannot substitute for completeness of the search or mathematical soundness.

An additive Lean interface has been prepared against the source of the existing weak-cut theorem and exact-two classifier, with the two transitions and the exact-two closures as named propositions. Its proof of the conditional assembly discards the exchange-radius field altogether. The source and a compilation input containing 30 pinned Git blobs were independently reproduced on 23 December (independent AI-assisted check). Lean 4.37.1 with the pinned Mathlib built \texttt{ExactTwoBridge} (2,010 jobs) and \texttt{RegisteredColourAssembly} (2,014 jobs) offline. The three assembly declarations, including \texttt{Pack.colour\_via\_exact\_two\_bridge}, depend only on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The subsequent network-isolated recompilation completed 2,016 jobs (Lean 4.37.1, the same Mathlib pin and standard axioms). The input manifest has 57 checked root hashes and 16 checked weak-cut hashes. The weak-cut assertion $\mathsf U$ is a theorem, not an extra assumption. The two transitions and exact-two band/gap closures remain named hypotheses of this particular Lean assembly, even where separate mathematical or scoped formal results are reported above. In particular this is a kernel-checked conditional assembly, not a proof of the complete pure profile. Even after checking the interface, the transition certificates and each local colouring obligation remain to be formalised or otherwise independently verified. The pure-profile result is not the full order-15 problem.

\paragraph{Small-$p$ arguments and historical checks for the zero-to-positive bridge.} The short arguments below also appear in the analytic route or its independent checks. The old finite reductions are described only as historical corroboration; a pending check of one of those reductions is not a condition of the analytic theorem.
Suppose $r=0$ and $p\le3$, with $p$ pure $AAA$ triples, $h$ marked $AWW$ triples and $q$ pure $WWW$ triples, $p+h+q=13$. Write $a_x$ for the AAA incidence of row $x$, $b_y$ for the degree of $y$ in the simple W-mark graph, and $c_{xy}$ for the mark incidence. The single-swap count is $r'=a_x+b_y-c_{xy}$. We seek $r'\in\{1,2\}$, assuming no single exchange succeeds. The following independently checked argument replaces the small-$p$ census.

If $p=0$, a mark degree 1, 2 or 3 permits a successful single exchange (respectively a nonincident row, any row, or an incident row). All active mark vertices thus have degree at least four. Their count $s$ satisfies $5\le s\le6$ when $h>0$, because $4s\le2h\le26$. If $h=0$, $q=13$ is impossible on eight vertices. For $s=5$, $h=10$ and the graph is $K_5$. For $s=6$, $h=12$ or $13$, with at least four degree-four vertices. For any degree-four vertex $v$ and isolated $u$, remove two distinct incident rows of $v$ and add $u,v$ to $A$. The new count is $2$ plus the indicator that $uv$ is owned by a WWW triple; there is no mark on $uv$. If no such two-exchange succeeds, all these pairs must be WWW-owned: at least $15,12,8$ for $h=10,12,13$ respectively, exceeding $3q=9,3,0$.

If $p=1,2$, there is both a row of AAA incidence zero and a row of incidence one. A W mark degree 0 or 1 permits a successful single swap with the incidence-one row; degree 2 permits one with the incidence-zero row. Hence all eight degrees are at least three, $h\ge12$. This is impossible for $p=2$. For $p=1$ it forces $h=12$, $q=0$, every degree three; each mark-owner set must be exactly the three vertices of the unique AAA triple, since swapping with an incidence-zero owner gives $2$. Choose a nonmarked W-pair and exchange two points of that AAA triple with its endpoints. Precisely one marked row remains at each endpoint, giving $r'=2$.

For $p=3$, an incidence-one row exists by the sum of nine incidences. If an incidence-zero row exists the preceding argument gives $h\ge12$, impossible. Otherwise the only incidence profiles are $(1^5,2^2)$ and $(1^6,3)$. A mark degree two must have both of its distinct owner rows of incidence greater than one: an incident incidence-one row would give $r'=2$. The latter profile therefore forces all mark degrees at least three, impossible. In the former let $x,z$ be the two incidence-two rows. They share exactly one AAA triple by their four incidences across three triples and linearity. Removing $x,z$ leaves exactly two AAA triples that meet the old $A$ in two surviving points. All mark degrees are at least two; at least $L=24-2h$ vertices have degree two, and each has owner set $\{x,z\}$. This forces $h\ge8$. Inside this set the mark graph uses at most two matchings, so at most $L$ pairs are marked. For any nonmarked pair there, exchange its endpoints with $x,z$; the new count is two, unless the pair is WWW-owned. Thus failure forces at least $\binom L2-L$ WWW-owned pairs. For $h=8,9,10$, these lower bounds are $20,9,2$, exceeding $3q=6,3,0$ respectively.

This argument proves the transition from $r=0$ to $r=1$ or $2$ in at most two exchanges for $p\le3$, independently of the exact-two colouring obligation. No claim is made for $p\ge4$ by this proof.

\paragraph{Additional zero-crossing reductions.} In the $r=0$ bridge, suppose $p=4$ and no single exchange gives $r'=1$ or $2$. If both an incidence-zero and an incidence-one $A$-row exist, $b_y=0,1,2$ are all forbidden by the one-swap identity, contrary to $h\le9$. If a zero row exists but no incidence-one row, support at most six forces $a=(0,2^6)$. Write $z$ for the zero row. Every W mark-degree is one or at least three, and every degree-one mark has owner $z$. If there are $t$ leaves, $2h\ge t+3(8-t)$, so $t\ge12-h$. For any pair of leaves that is marked, remove two degree-two $A$-points sharing an AAA, and add this pair. The two-swap formula gives $2+2-2=2$. For any unmarked pair of leaves, remove $z$ and a degree-two row; the count is $2+d_{uv}$. Hence if all exchanges fail every pair of leaves is WWW-owned, impossible since $\binom{12-h}{2}>3(9-h)=3q$.

When every $a_x>0$, the sum of twelve incidences, $a_x\le3$, and $\sum_x\binom{a_x}{2}\le\binom42$ give only $(1^2,2^5)$ and $(1^3,2^3,3)$. In profile $(1^2,2^5)$ the AAA intersection graph is $K_4$ minus an edge, with representative $012,034,135,246$. Its only degree-two row without a degree-one AAA neighbour is row $0$, at the intersection of the two AAA not containing a degree-one row. In profile $(1^3,2^3,3)$ the three lines through the degree-three centre partition the other six points into pairs, and the fourth AAA selects one point from each pair; a representative is $012,034,056,135$. Here every degree-two row has a degree-one AAA neighbour, and the sole exceptional high row is the degree-three centre. No single swap implies $b_y\ge2$ everywhere and that degree-two mark columns have both owners of AAA degree greater than one. At least $L=24-2h\ge6$ columns have degree two. Suppose a mark joins two such columns $u,v$, with common owner $x$ and respective other owners $i,j\ne x$. If either other owner, say $i$, has degree two and shares an AAA with a degree-one row $\ell$, remove $i,\ell$ and add $u,v$. The AAA contribution is one and the mark contribution $4-\mathrm{loss}-2$, with loss one or two; hence the count is one or two. Otherwise both other owners are the exceptional centre. Remove the centre and a low neighbour (degree-three centre) or a high neighbour other than $x$ (degree-two centre); the AAA contribution is two, the mark contribution $4-2-2=0$. Thus the $L$ columns cannot have a mark joining them, requiring $2L\ge12>h$ distinct marks. This gives $\mathsf B_0$ for $p\le4$ by at most two exchanges; the internal adversarial audit reproduced both arguments; a separate AI-assisted geometric review subsequently checked the one- and two-swap identities and the four-line classifications. The bound on WWW-owned pairs is $3q$ because each pure WWW owns three pairs and no two triples own the same pair.

For $p=5$ the support must be seven and the incidence sum fifteen together with $\sum\binom{a_x}{2}\le10$ leaves $(2^6,3)$ or $(1,2^4,3^2)$. The second forces $b_y\ge2$, hence $h\ge8$. In the first, $b_y\ge1$ and every leaf has the sole centre of degree three as owner. A leaf cannot connect by a mark to another leaf: removing two degree-two points on a common AAA gives new count $2+2-2=2$. Nor can it connect to a degree-two marked column with owners centre and $i$: remove $i$ and a degree-two AAA neighbour of $i$ distinct from the centre (its noncentral line provides one). The count is $2+3-1-2=2$. Consequently all leaves connect to distinct vertices of mark-degree at least three under the centre's matching. Writing $t,v$ for their respective numbers, $t\le v$ and $2h\ge t+2(8-t-v)+3v\ge16$. This excludes the no-success state for $h\le7$. The separate geometric audit verified the owner and neighbour arguments in this range. Thus for $p=4$, or $p=5$ with $h\le7$, a one- or two-point exchange reaches $r\in\{1,2\}$. \emph{Historical finite route (not a premise of the analytic theorem).} The exact $p=5,h=8$ case also admits a smaller finite reduction: the mark graph is a union of cycles on $8-t$ vertices with $t$ pendant leaves attached at distinct cycle vertices (including $t=0$); the preceding inequality is equality. For any one of the five AAA lines, sum the number of marks at its three owners; the sum over all five lines is at most $3h=24$, so some line owns at most four marks. Retain that AAA line and add four W vertices. The new AAW count is the number of its owned marks crossing that W-set plus the number of other marks fully inside it. A finite internal check of 9,454 abstract cycle-and-pendant configurations with at most four designated edges found a set giving one or two in every case. The coordinating replay reproduced the count exactly. That historical computation is not the analytic proof of this band. The supplement proves it by a separate cycle-and-pendant argument, without using the finite output. The $p=6,7$ cases admit an analogous new abstract reduction, independent of enumerating full AAA geometries. Retain one AAA with at most $\lfloor3h/p\rfloor$ marks owned through its three points and choose four W points. Count marks owned by retained rows crossing the chosen W set, other marks completely inside it, and WWW triples meeting it in precisely two points. For $p=6$ the pure A leave has three edges and every leave degree is even, so it is a triangle and the AAA profile is $(2^3,3^4)$. Absence of a successful single exchange forces all eight W columns occupied; hence $h\ge4$. For $p=7$ all $h=0,\ldots,6$ enter the abstract test. Independently generated WWW orbit representatives are used for each $q=13-p-h$, then all distinct uncovered W mark sets and binary retained-owner labels of size at most $\lfloor3h/p\rfloor$ are tested. For $q=0$, a pair of non-retained marks (which exists in these bands) can be normalized to adjacent or disjoint W edges. The internal report checks $2,581,197$ abstract configurations for $p=6$ and $1,268,451$ for $p=7$; the coordinating replay reproduced these totals exactly and compared all seven WWW core domains ($q=0,\ldots,6$) by labelled set equality with the expanded orbit representatives. The sole failure is a seven-edge star with all marks nonretained in $p=6,h=7,q=0$. Every leaf would require an owner of AAA degree three, else a swap gives $r'=2$; the incident marks at the star centre require seven distinct owners but only four exist. The abstract computation and earlier detailed geometry certificates provide comparison data. The analytic supplement treats the same allocations directly and does not rely on an external acceptance of these computations. These are counts of abstract indexed inputs, not realizations or progress percentages.

\paragraph{An analytic argument for $\mathsf B_1$ at $h=4$.} Suppose no single exchange succeeds, with $T=017$. If an empty noncontact W-column exists, the incidence argument above gives zero or $(1,1,2^5)$; zero would give $q=8$, so every W-point has three pure triples and at most one mark incidence, forcing all columns occupied. If only contact is empty, the seven other columns have six leaves and one degree-two vertex. The swap identity allows endpoints in $\{0,2\}$ and others in $\{0,1,3\}$. Any zero nonendpoint owns all six leaves, forcing two incident marks of the same owner at the degree-two vertex. If none is zero and some $a_x=3$, both endpoints have degree two and the sum $9+2j$ forces three degree-three rows, impossible for a degree-one row which must meet all three. If there is no degree-three row, all five nonendpoints have degree one and divisibility forces both endpoints to have degree two, requiring eight endpoint-to-nonendpoint adjacencies despite each of the five nonendpoints being able to meet at most one endpoint. Hence this case is impossible. Otherwise all eight columns are leaves. Contact excludes an endpoint of degree zero; a degree-one endpoint would own all seven noncontacts but not the contact, contrary to even row incidence. Both endpoints have degree two. A zero nonendpoint must own all eight columns, forcing profile $2202222$. Without a zero, a nonendpoint of degree one must own only the contact, again odd; the sum $14+j$ of AAA incidences forces $j=1$ or four degree-three rows. The four profiles are therefore $1122222$, $2202222$, $2222223$, $2223333$, with endpoints occupying the first two positions.

In $1122222$ no noncontact vertex can be a leaf, and a contact leaf would have a nonendpoint owner of degree two, giving a successful one-swap. A simple four-edge graph without leaves is a four-cycle, with contact on it (otherwise the swap with a nonendpoint of degree two succeeds). Owners are nonendpoints, since any endpoint owner at a degree-two noncontact column gives a successful swap. A repeated owner $y$ owns opposite edges; choose a marked edge through contact not owned by $y$. Remove $y$ and a second nonendpoint AAA neighbour different from that edge's owner, and add the edge. AAA contributes two, the old AAW contributes zero, and both adjacent mark owners are removed, while the full edge's owner is retained. The other contributions vanish. If all four owners are distinct, the two endpoint AAA lines have at least three distinct nonendpoint neighbours so one endpoint shares an AAA with a marked owner $y$. Bring in an edge avoiding contact adjacent to the edge owned by $y$ and remove that endpoint and $y$. AAA contributes one, just one adjacent mark contributes one, and all other contributions vanish.

In $2202222$ the matching of marks has the zero row as owner. In $2222223$ both the endpoints and all but one nonendpoint have AAA degree two; no endpoint owns a mark. In either profile take a marked W-pair avoiding contact and remove an endpoint and an AAA neighbour of degree two distinct from that mark's owner. Such a neighbour exists since the endpoint has four distinct AAA neighbours, at most one of degree three, and cannot meet the other endpoint or a zero row. AAA contributes two; the full marked edge becomes AAA and all other contributions vanish.

For $2223333$, the four degree-three rows belong to an AAA with every other point. All eighteen pairs involving a high row are therefore owned by the six AAA. Each of the three low rows $0,1,2$ determines a perfect matching of the four high rows, and these matchings partition the six high pairs (the Fano-minus-line configuration). Retain two lows and two highs. Exactly two AAA meet the retained set in two points if and only if the high pair is in a matching of one of the retained lows. The admissible high pairs for a fixed low pair form a four-cycle, not all six pairs. For low pairs $02$ and $12$ the union is all six. The contact mark has a high owner, and the other marks have owners among high rows and row $2$: if row $0$ or $1$ owned a noncontact mark, swapping that row for the incident noncontact column would give $r'=3-c_{xy}=2$; if row $2$ owned the mark at contact $7$, its swap with $7$ would likewise give $r'=3-c_{27}=2$. For two marks of distinct owners, choose a full edge $f$ and either singleton endpoint of the other edge $g$, retaining the owner of $f$ and removing that of $g$. If contact enters, keep lows $01$; otherwise use $02$ or $12$. With two high owners, either orientation works: the four-cycle allows including one prescribed high and excluding a distinct high. With low and high owners, use the low-owned edge in full if neither edge contains contact, and the high-owned edge in full if it does. These choices give two cuts (one per singleton), each with contributions AAA two, AAW and AWW zero. If both fail, the sole source of extra AAW is WWW, requiring at least two distinct WWW-owned cross-pairs between those marked edges. Four or more distinct-owner edge pairs would require eight pairs but $q=2$ owns six. The only other multiplicity pattern is $3+1$, requiring all six WWW-owned pairs to cross between the singly owned edge and the other six vertices, which cannot contain a WWW triangle. If all four marks have the same owner, it is high. Choose three W vertices avoiding contact and meeting each marked edge at most once: take a WWW triple avoiding contact if available; otherwise both WWW contain contact, and the graph of forbidden pairs on the seven noncontacts has at most five edges (three marked pairs and two WWW remnants), so its complement has a triangle by Mantel. Select that triangle. Use lows $02$ or $12$ and an admissible high pair excluding the shared owner. Again only the AAA contribution of two remains.

This completes the $h\le4$ transition by at most three exchanges, with internal cross-review of the repaired proof. For independent corroboration, the last profile has 500 owner assignments and 352 unordered compatible WWW pairs on a fixed marked matching, with 364 possible retained-four/entering-three cuts satisfying the AAA and AAW conditions. All 176,000 combinations pass the literal check. The analytic proof does not depend on these counts. A separate AI-assisted geometric audit verified the four profiles and corrected Fano argument and reproduced the literal check, conditional only on the already audited small-$h$ incidence argument used in the empty-column branch. In the pair-budget argument, forced cross-pairs for distinct unordered pairs of matching edges are disjoint because each W vertex belongs to exactly one marked edge. Formal kernel instantiation is still outstanding.

\paragraph{First simplifications for $h=5$.} In the dominant $p=6$ Fano-minus-line profile, all W points must be marked, and the mark graph is one of $K_{1,3}\sqcup2K_2$, $P_4\sqcup2K_2$ or $2P_3\sqcup K_2$. With three contact orbits in each graph, the internal local shape check and separate Python replay test 16,300 owner words, of which all but four admit two disjoint entering W triples whose AAA contributions are two and other non-WWW contributions zero. The single WWW cannot block both. The four exceptional words admit three entering sets sharing the contact with disjoint two-point petals; one WWW cannot meet each in exactly two points. For profile $2202222$, every leaf must have the zero-degree row as owner. A vertex cannot have two such leaf neighbours, so only $P_4\sqcup2K_2$ remains. Choose an isolated marked edge not containing contact: its owner is the zero row, and removing an endpoint and an AAA-neighbour of degree two as in $h=4$ gives exact two. In $2222223$, a noncontact isolated marked edge similarly suffices. If the sole isolate contains the contact (in $2P_3\sqcup K_2$), its owner is the unique degree-three row. Remove two AAA-adjacent nonendpoint degree-two rows and bring the isolated contact edge; such adjacent rows exist because each degree-two row has four AAA neighbours, at most two endpoints and one degree-three row. Both old AAW endpoints remain and the contact enters, so the old AAW vanishes and only AAA contributes two. These are candidate analytic subcases, not a complete analytic proof of $h=5$; the earlier certificate remains part of the assembly.

\paragraph{Semantic interface to the original pure profile.} A linear space on a fifteen-point set whose lines have cardinalities two or three and whose triple count is thirteen has a pair-linear family of thirteen triples. The two-point lines are exactly the pairs not contained in any of those triples, by unique pair ownership. Thus after a bijective relabelling of its points to $\mathrm{Fin}(15)$ its line set is exactly $\mathcal P.\mathrm{complete}$; restricting or pulling back proper colourings gives equivalence. Conversely, every such pack completed by uncovered pairs has the pure line sizes and $79$ lines. The count $3t+u=105$ shows the same equivalence for a pure size-two-or-three space with $t+u=79$. A space with $79$ lines but larger lines is not included. In the formulation by fifteen cliques of size fifteen with pairwise intersection at most one, membership sets of vertices of multiplicity two or three form the uncovered pairs and triples; missing pairs can be adjoined and the resulting colouring restricted to the original shared vertices. Private vertices of each clique use its unused colours. This proves the equivalence in the restricted multiplicity class, not the general conjecture. A separate Lean 4.37.1 module independently compiled the equivalence between the original fifteen-vertex hypergraph statement and all completed linear spaces, the implication from the original statement to the pure pack statement, and the exact image of pack completion (lines of sizes two and three, exactly thirteen triples). Only the standard axioms were reported. The reverse implication from the pack statement to all completed linear spaces is a separate, unresolved reduction: a space with larger lines or a different number of triples need not lie in the image. No full order-15 theorem is inferred.

\subsection{Local $W$-side certificates and high-cut guards}\label{sec:v025-w}
All statements in this subsection concern the eight-point $W$ geometry of a fixed $7\mid8$ cut. A mark is a distinct pair of $W$-vertices (a virtual line before its transfer); marks assigned to one row form a matching. A $WWW$ triple replaces its three constituent pairs. The certificates below establish local palette premises, not a simultaneous colouring of the $A$-side and genuine cross-pairs.

For $q=0$, label $W$ bijectively by $\mathbb F_2^3$ and colour each pair $uv$ by the nonzero vector $u+v$. This is a one-factorisation of $K_8$ using seven ordinary hues, leaving an eighth hue unused. Under a uniformly random labelling, two prescribed disjoint pairs have equal hue with probability $1/5$. For three prescribed disjoint pairs, all three hues coincide with probability $1/15$: conditional on the first two pairs having equal hue, the remaining four labels consist of two pairs of that same hue, and the third pair has this hue with probability $1/3$. Thus a triple row is not rainbow with probability $3/5-3/15+1/15=7/15$. The union bound proves that two triple rows can simultaneously be rainbow, since $14/15<1$; it also covers one triple row and two double rows, since $7/15+2/5=13/15<1$. These arguments apply even when different rows share vertices. In particular, they suffice for the rainbow-only conditions in the $3311111$ and $3221111$ wide-row cases; they do not prove any supplementary cap, deferral or Hall condition.

For $q\in\{5,6\}$, the ordinary two-double bank fixes the first row to $01,23$ and normalises the ordered second row under its setwise stabiliser. There are exactly seven representatives: $02,13$; $45,67$; $04,56$; $04,15$; $04,25$; $02,45$; $02,14$. Enumerating pair-linear $WWW$ families avoiding all four marked pairs, then quotienting by the stabiliser of both marked rows, yields $19\,550$ labelled families and $2\,635$ representatives for $q=5$, and $4\,640$ labelled families and $645$ representatives for $q=6$. A finite backtracking verifier produced a proper eight-hue colouring for each of the $3\,280$ representatives, with both double rows rainbow. The two rows were kept ordered throughout; sharing a hue across different rows was allowed.

The corresponding cyclic $q=2$ bank treats the two $WWW$ triples separately according to whether they are disjoint or secant. There are respectively $721$ and $2\,001$ labelled families, reduced to $135$ and $331$ representatives under the same ordered-row normalisation. All $466$ representatives admit the required cyclic colouring, with both double rows rainbow, the reserved hue absent from every mark and from the lines incident with any point outside the two $WWW$ triples. The cyclic construction uses labels in $\mathbb Z_7\cup\{\infty\}$, with ordinary pair hue $4(i+j)\pmod7$ for finite distinct labels and hue $i$ for $\infty i$, followed by triple replacements. A triple-row-only cyclic $q=2$ bank similarly covers $180$ secant and $204$ disjoint labelled cases (nine and five orbits), and an ordinary triple-row-only bank for $q=3,\ldots,8$ covers respectively $43,92,88,31,5,1$ orbit representatives. These single-row banks cannot be substituted for a multiple-row compatibility condition.

A further bank has an ordered triple row and double row, with five distinct marked pairs disjoint within each row but not necessarily across the rows. Canonicalise the pure $WWW$ core under permutations of eight points, then quotient the triple matching under its stabiliser and the double matching under the stabiliser of both. For ordinary $q=0,\ldots,5$, the numbers of representative colourings are $7,71,542,1933,3024,1722$ (7,299 in total). The cyclic $q=2$ supplement has 383 secant and 159 disjoint representatives. All 7,841 witnesses passed a literal ownership, proper-colouring and within-row rainbow test, with the reserved-hue exclusion at every pure-unsupported point in the cyclic cases. The raw count 195,051 is a count of marked configurations on representatives of the pure cores, not of all labelled spaces. A separate independent replay reconstructed the full stabiliser domains and verified the literal witnesses of both new multi-row banks (7,841 and 3,746), including the exact cyclic conditions on all poor vertices.

\paragraph{High $h=11$ cases.} The guards in the high-cut constructions are not interchangeable. In particular the $k=6$ wide $2222111$ and $k=7$ case $4322$ require a no-three-identical-unordered-hue-pairs guard (the 601,114 bank); the $k=7$ case $3332$ instead uses a cap of three on the number of rows containing any hue (banks 601,114 and 470,432 for profiles $2222$ and $3222$, respectively). The quad-deferral cells in $4411100$ and $4421000$ have two alternating types of ordered perfect matchings and 64 ordered contact pairs per type; disjoint deferrals and rainbow conditions are separately checked. Exceptional literal packs in the $K_4$-plus-star $333$, $3332$, and $4331$ cases address different residual domains and must not be identified solely by palette profile.

\paragraph{Independent $h=11,k=8$ certificate.} In the $443$ case fix the first quad matching $P=\{01,23,45,67\}$. Since the second quad matching $Q$ is edge-disjoint from $P$, their union consists of either one alternating 8-cycle or two alternating 4-cycles. Representatives are $Q=\{07,12,34,56\}$ and $Q=\{02,13,46,57\}$. For each type there are 164 triple-row matchings of three disjoint marks avoiding $P\cup Q$, and $8^2=64$ ordered contact pairs (including equality). Together these are $2\cdot164\cdot64=20\,992$ exact normalised cells. We enumerated the 30 distinct XOR one-factorisations, and all contact-feasible quad-deferral plans (40 distinct plans per alternating type, over all contacts). For each cell the verifier requires distinct marked deferrals for each special, no reuse of a deferred mark, rainbow on both surviving double rows and on the triple row, and \emph{different ordinary XOR hues on the two quad marks deferred to hue 8}; the last condition is the foreign-reserve guard, not a consequence of rainbow on the surviving rows. All 20,992 cells have a witness. Counting valid plan--factorisation pairs per cell gives ranges 48--110 for the alternating 8-cycle and 56--136 for the two alternating 4-cycles. The standalone verifier retains a literal plan and factorisation per cell and checks the guards directly. This proves the specified $W$-side premise only; any full-colouring theorem additionally needs the corresponding $A$-side construction, transport and cross-pair extension.

\subsection{Independent checks of the local $A$-palette banks}\label{sec:v025-a}
For a fixed $7\mid8$ cut let $A=\{0,\ldots,6\}$, let $Q$ be its two omitted projected AAW pairs (when distinct), and let $\mathcal T_A$ be the pair-linear family of pure triples avoiding $Q$. The genuine ordinary $A$-lines are $\mathcal T_A$ and the pairs of $A$ not owned by $Q\cup\bigcup_{T\in\mathcal T_A}\binom T2$. A slot at a row forbids its prescribed hue on every ordinary line meeting that row. In all checks below the palette has eight hues; prescribed slots are rainbow within a row and each hue occupies at most four slots. Slots encode colour restrictions and need not themselves be virtual W-pairs (a genuine cross reservation has the same effect). The finite verifications use restricted-growth strings modulo hue renaming and complete list-colouring search; counts are normalised auxiliary palette inputs, not counts of fifteen-point spaces.

\paragraph{Common projections and the saturated $A221$ bank.} In the $A311$ bank with three prescribed slots on the common projected vertex and one on each other row, take $Q=\{01,02\}$. The stabiliser fixing row 0 and preserving $Q$ has order 48. For $p=|\mathcal T_A|=0,\ldots,5$, the numbers of pure-triple orbit representatives are $1,4,13,18,14,4$; there are 9,948 canonical slot assignments per representative (including the cap of four). Independent complete search accepted all 537,192 cases. For $p=6$ the six pure triples form a Fano plane minus line $012$; the guarded $A311$ domain has 9,438 accepted patterns and six unguarded failures. For the saturated $A221$ bank (two slots on each of two designated double rows and one elsewhere) use the explicit six triples $034,056,135,146,236,245$. The sole remaining genuine pair is $12$. The eight-element stabiliser of the six triples and $Q$ gives double-row pair representatives $01,03,12,13,34,35$. For each there are 12,816 canonical nine-slot strings, of which 11,856 use at least four distinct hues. Since all six pure triples meet pairwise, enumerate a hue for pair $12$ and then solve their six-list matching problem, forbidding that hue on the four triples incident with $1$ or $2$. Independent replay accepted all 71,136 guarded cases and identified 16 failures without the min-four-hues guard. In each failing case all six triples forbid exactly the same three slot hues and hence have only five possible hues in total. The guard cannot be dropped. In the particular $h=5$, profile $32$, $p=6,q=0$ case, a useful independent guard argument is to fix a legal deferral of the original triple mark and apply the XOR probability bound to the original triple and double rows, making both rainbow. Hue 7 is absent everywhere on the ordinary pairs. The deferred pair exposes its old hue $c$ after deletion, at a noncontact endpoint $w$ (it avoids its own contact and the other contact can exclude at most one endpoint). Choose the five noncontact reserve columns to include $w$, using the conditional Hall construction. If the two retained doubles use at least three hues, ensure a reservation of the universally free hue 7. Otherwise their two hues omit $c$ by the original triple rainbow; recolour the reservation at $w$ to $c$ if it is absent from the reservations, and assign hue 7 to a different reserve if necessary, without removing the last $c$. Both hues are free where applied, no retained mark occupies them in the two-hue case, and unused slot capacity is available. This ensures at least four distinct slot hues under the stated geometry, not an unrestricted $A221$ result.

\paragraph{Two guards that are genuinely necessary.} The larger $A321$ bank cannot replace AAW-incidence of the triple-slot row by mere incidence with a pure triple. For example take $Q=\{35,36\}$ and $\mathcal T_A=\{013,024,056,126,145\}$, with row hue sets
\[(\{0,1,2\},\{1,2\},\{0\},\{3\},\{3\},\{0\},\{3\}).\] This is pair-linear, respects the slot cap, and the triple-slot row 0 belongs to pure triples, but not to an omitted projection. All five pure triples meet pairwise and each forbids $\{0,1,2,3\}$; five pairwise intersecting lines cannot be coloured from the remaining four hues. The broad $A321$ bank for $p\le5$ therefore retains the incidence guard (the narrower, high-$h$ $p=2$ supplement has its own more restrictive projection relation). Similarly the unrestricted $A222$ bank is false even with $p=0$. Take $Q=\{35,46\}$, use double-row slots $\{0,1\},\{0,1\},\{1,2\}$ on rows 0,1,2 and hue 7 at all four singleton rows 3,4,5,6. Each double row has six incident genuine pairs and only six available hues, so all three require a pair of hue 7. That hue is forbidden at all four singleton rows, and its pairs would have to be a matching covering the three vertices of a triangle, impossible. This is why the constructive W-reserve steps explicitly guarantee that the four singleton slot hues are not identical when invoking the general $A222$ bank. These examples refute only the indicated eight-hue local stages, not the existence of fifteen-colourings of the original spaces.

\paragraph{High-band transport and scope.} Static independent scrutiny of the pinned $h=9$, $k=2,\ldots,6$ proofs checked the directed W-reservation, both-shore Hall matchings and their alternating-component union. For the eleven profiles at $k=3,4,5$, together with the $4320000$ profile at $k=6$ (twelve profiles in total), a small independent abstract check considered 1,995 unordered distinct projected-pair assignments (excluding quadruple-row endpoints) and both hue orderings; every assignment admits the stated deferral plan and the required A311/A321 guard. This check is not a W-geometry census. The $3330000$ residual normalisation and exact literal-witness verifier were reviewed statically, not rerun in full. At $h=11,k=8$ a separate independent complete search covered the two special A reserve banks: the $3221111$ slot profile has eight omitted-pair orbits and 1,247 strings per orbit; $3222111$ has three orbits and 5,744 strings per orbit (including the additional omitted special pair 03). Normalise the triple row to 0, the retained quadruple rows to 1,2, the foreign reserve row to 3, and the three common reserves to 4,5,6. The first eight or nine slots are row-rainbow strings over at most seven hue classes of capacity four; the last three share the new eighth hue. Quotient by $S_{\{1,2\}}\times S_{\{4,5,6\}}$. Direct complete MRV search accepted all $9,976+17,232=27,208$ guarded palettes. No new W guard count is inferred. High-band declarations use their pinned high catalogues; in particular a high $A311$ incidence guard is not interchangeable with the low common-projection bank. These are independent finite checks and static proof audits of the stated conditional local colouring constructions; they do not certify every cut, assert external acceptance, or claim a Lean kernel proof.

\paragraph{Four-row reservation correction.} In the $h=7,k=4$ common reduction every vacant row has exactly six genuine $W$ neighbours after the two special stages, each loss being either a crossing contact or a matched genuine pair. The two losses are distinct. Hence for $1\le |S|\le3$, $|N(S)|\ge6\ge2|S|-1$; for the full four-row set the separately proved union bound $|N(S)|\ge7$ supplies $2|S|-1$. The cut inequality $4-|S|+\lceil |N(S)|/2\rceil\ge4$ now holds for all subsets. The union bound alone would not prove the smaller-subset inequalities. The five-row reservation argument likewise uses the separate eight ordinary, two special and five final hues, with the cyclic poor-point condition and the exact slot capacities; its formal geometry and fusion fields remain named proof obligations. The high $43$ branch partitions the actual lines into ordinary, special and residual sets: the ordinary set contains the pure lines, genuine internal pairs, retained lifts and one genuine reserve per vacancy. Each special consists of its exception, deferred lifts and an allowed genuine-cross matching deleting all touching vertices. The residual set contains only remaining genuine cross-pairs. The second matching and reserves must avoid the previously used actual edges. Transfer a retained lift's virtual mark hue to the actual lift, remove deferred marks, and demand every reserve hue be free at the actual $W$ endpoint. This is the palette separation used in the fusion, with formal transport still to be checked. This correction was checked separately, not compiled as a space-colouring theorem.

\paragraph{Bank transport and exact guard counterexamples.} For a fixed cut, identify the eight $W$ points with $\mathrm{Fin}(8)$. The ordinary model consists of pure WWW triples and all pairs not owned by them. It partitions the W pairs, including projected AWW marks as virtual two-point lines. The projection of distinct AWW lines is injective by pair-linearity, and marks in one row are pairwise disjoint. A proper model colouring pulls back along the inverse bijection, with each retained mark replaced by its original AWW line and each deferred mark deleted (not reinserted as a genuine pair). The incidence multiset of ordinary hues at a W point is unchanged except for deleted marks. If $m_c$ retained marks have hue $c$, their $2m_c$ endpoints are distinct and the number of columns free for $c$ is at most $8-2m_c$. A reservation matching must also enforce the capacity $4-m_c$ explicitly. In the cyclic banks the distinguished hue seven remains absent on poor vertices and on marked lines, without arbitrary hue permutation. The audited two-double ordinary bank has 9,103 representatives for $q=0,\ldots,6$, with the 466 cyclic $q=2$ representatives separate; the triple-plus-double ordinary range $q=0,\ldots,5$ has 7,299 with 542 separate cyclic cases. These are counts in the W model only.

On A, remove pairs owned by the pure AAA lines, the two projected AAW pairs and any genuine A-pair already assigned a special hue (for example 03 in one $h=11,k=8$ branch). The remaining ordinary A-lines consist of the AAA lines and uncovered A-pairs. The slots at each A row are precisely the hues of actual retained AWW lines and genuine ordinary cross reservation pairs meeting that row. A slot bank colours these ordinary A-lines while avoiding the union of slots at their incident A points. Row rainbow, the required global hue cap and any additional guards must hold for the actual hue multiset. If the ordinary W incidences and reservations are proper, this composes without new conflicts: reservations of one hue form a matching and avoid every W point already carrying that hue, while distinct reservation hues at the same A row must use distinct genuine pairs. In the $h=11,k=8$ foreign-hue case the two deferred XOR hues are distinct; each has at most three retained marks so one foreign reservation preserves capacity four. For the common hue seven the three reservations form a matching. This is a set-theoretic transport interface, not a proof of every bank nor a kernel-level closure. For the $h=7,k=2$ special-matching step, Hall saturation of each of the two specified shores can be combined in the same available graph by alternating-component fusion; this avoids relying on the order of greedy assignments.

The no-three-identical-double guard is essential for the unrestricted auxiliary A11 bank. On seven rows $0,\ldots,6$ omit pairs $45,46$, with no AAA, and prescribe slot sets $S_0=S_1=S_2=\{0,1\}$, $S_3=\{0,2\}$, $S_4=\{2\}$, $S_5=S_6=\{7\}$. Each row is rainbow and every hue has at most four prescribed slots. There are nineteen ordinary pairs. Hue zero can occur only on pair 56, while hue one can use two pairs only by using 34 and 56; together they cover at most two. Hues two and seven cover at most two each, and hues three through six at most three each, a total of eighteen, impossible. Similarly, four double rows all prescribed $\{0,1\}$ and singleton reserves seven at rows 4,5,6 with the same omissions yield at most one pair across hues zero and one together, at most two with seven, and at most three each for the other five hues: eighteen. These are failures of relaxed palette hypotheses, not counterexamples to EFL or to the actual guarded W--A construction.

\subsection{High-excess cuts with ten $AWW$ triples: proof dependencies and independent checks}
For a fixed $7\mid8$ cut with precisely two $AAW$ triples and $h=10$ $AWW$ triples, put $k=h-s$, where $s$ is the number of occupied $A$ rows. The pair-linearity condition makes the marks in each row a matching on $W$, so $3\le k\le7$. The five bands have respectively $3,4,5,5,2$ row profiles, and there is exactly one pure triple. The possible exception intersections are disjoint, $A$-common, and $W$-common; the last has disjoint projected $A$ pairs. These give 57 profile--intersection keys (not 57 spaces); each key allows either pure distribution. The cited immutable local proofs address these bands, but the present independent review is not a fresh replay of all their certificates.

For $k=3$, the adjacent-projection input reports 6,025,400 actual-profile hue patterns, of which 174 have all four singleton slots in one hue. The W-side inequality excludes precisely this bad pattern type; a quadruple row cannot be exceptional, since its four marks cover $W$. The $k=4,5$ proofs use one or two genuine crossing-edge reservations respectively, and guarded ordinary A-slot profiles from the pinned nine- and ten-slot catalogues. Deferred marks retain their original pair ownership. The final matching argument uses the fact that four degree-six W-vertices force a quadruple-row missing-neighbour pattern: with $b$ denoting the number of W-vertices on at least two marks, $10\le\binom b2+8-b$, and equality at $b=4$ forces six high--high and four low--high marks. If a four-vertex Hall obstruction has the same retained missing A-row, that row must be quadruple, yet it is deleted by the second deferral. This rules out that obstruction. These analytical implications were checked against the proof texts, not against a census of completed spaces.

For $k=6,7$, independent finite enumeration reproduces all 128 two-quadruple deferral cells (two union-cycle types and 64 ordered exceptional contacts), all 210 projection-pair plans for profile $3322000$, and all 195 projection-pair plans for $3331000$ in which a triple row is exceptional. In the $2222$ ordinary W-guard, fixing the first double row and imposing distinct marks leaves 601,114 unordered choices of three other double rows. Every choice is row-rainbow in at least one of the 30 XOR factorizations modulo hue renaming, with at most three marks of each hue. The $3331000$ common-contact star residual has 15 possible singleton marks and three projection matchings; it gives 1,125 AAA and 468 WWW pure-triple placements, hence 1,593 normalized geometries. For $4330000$, fixing the quadruple matching leaves 272 possible triple-row matchings; testing ordered edge-distinct pairs and ordered contacts gives 3,218,432 tests. The 96 failures of the two-deferral-per-hue plan all have a common contact and form one orbit under the quadruple stabiliser and triple-row interchange. The remaining pure-triple choices are 25 AAA and 8 WWW, giving 33 normalized geometries. These counts verify normalisation and auxiliary guards, not the literal colourings of the residual geometries.

The manifests of the reviewed proof documents agree with the downloaded files. The cited A-slot sources and receipts (including the cap-three and three-reserve variants), and the complete 1,593- and 33-element residual witness tables, remain explicit dependencies pending fresh independent replay. The documented control examples must not be used as exhaustive coverage. A formal transport to the fixed-cut colouring predicate must preserve projected-pair deletions, actual slot hues and row roles, and use the exact residual normalisation maps; no kernel-level or external-auditor acceptance is asserted here. This local result has no implication of cut existence, complete $m=79$ coverage without the other bands, or a solution of EFL for arbitrary orders.
\subsection{Sufficient colouring conditions for arbitrary orders}\label{sec:v025-general}
We record the following explicit sufficient conditions, without claiming their novelty or that they cover all linear spaces. Let $\mathcal L$ be the lines of size at least three in a linear space on $n$ points, and let $G$ be the simple graph whose edges are the genuine two-point lines. Put
\[
 r_v=|\{L\in\mathcal L:v\in L\}|,\qquad
 w_v=\sum_{L\ni v,\ L\in\mathcal L} (|L|-1),\quad
 R=\max_v r_v,\quad w=\min_v w_v.
\]
Pair-linearity gives $d_G(v)=n-1-w_v$. Suppose that the intersection graph of $\mathcal L$ has a proper colouring from a palette $C$ of $t$ colours. Denote by $U(v)$ the colours of the long lines incident with $v$. Each genuine edge $uv$ has the available list $C\setminus(U(u)\cup U(v))$, of size at least $t-2R$. After colouring a subgraph $F$ of $G$ from these lists, all remaining genuine edges can be coloured with a disjoint palette of $n-t$ colours whenever $\Delta(G-F)\le n-t-1$, by Vizing's theorem~\cite{vizing}. In particular, if $t\le w$, no preliminary subgraph is needed.

\begin{proposition}[Recycling colour classes]\label{prop:v025-recycle}
Suppose the long-line intersection graph is properly coloured with $t\le n$ colours. Put $w=\min_v\sum_{L\ni v,\,|L|\ge3}(|L|-1)$ and $R=\max_v|\{L\ni v:|L|\ge3\}|$. If $t\le w$, or if $s=t-w>0$ and $t-2R\ge2s-1$, the space is $n$-colourable. For $s=2$ the latter condition can be weakened to $t-2R\ge2$.
\end{proposition}
\begin{proof}
The genuine-pair graph $G$ has maximum degree $n-1-w$. By Vizing's theorem it has an edge-colouring with at most $q=n-w$ colours; add empty classes to obtain exactly $q$. If $t\le w$, put these classes in a palette disjoint from the long-line colours. Otherwise $1\le s=t-w\le q$. Select any $s$ of the matching classes and let $F$ be their union. An edge $uv$ of $F$ has a list of at least $t-2R$ long-line colours unused at both endpoints. Since $\Delta(F)\le s$, it has at most $2s-2$ adjacent edges, so lists of size $2s-1$ suffice by greedy colouring. When $s=2$, $F$ consists of paths and even cycles (its two original matching colours alternate). Lists of size two suffice on paths by greed, and on even cycles by alternating if all lists are equal, or by starting with a colour absent from the last adjacent list and proceeding greedily otherwise. In either case recolour $F$ from the long-line palette and use distinct fresh colours for the untouched $q-s=n-t$ matching classes. This uses at most $n$ colours as required.
\end{proof}
This independently reviewed argument permits empty classes, including when $G$ is empty, and $t=n$. For the regular $k\ge4,r\ge k$ range in Corollary~\ref{cor:v025-uniform}, $t-2r-(2s-1)=(k-4)(r+1)+4\ge0$, relaxing its order threshold to $n\ge kr-k+1$. The proposition subsumes the earlier factor sufficient condition; the older argument is retained in archived version 0.26. No claim of bibliographic novelty is made.

\begin{proposition}[One-unit deficit without an incidence bound]\label{prop:v025-one-unit-strong}
If the long-line intersection graph has a proper colouring from $t=w+1\le n$ colours, then the whole space is $n$-colourable.
\end{proposition}
\begin{proof}
Let $\Delta=n-t=\Delta(G)$ and $S=\{v:d_G(v)=\Delta\}$. If $\Delta=0$, the genuine-pair graph is empty. Otherwise each vertex of $S$ lies on at most $\lfloor w/2\rfloor$ long lines, since every long line contributes at least two to $w_v=w$. Thus every edge of $G[S]$ has a common available old colour, as at most $2\lfloor w/2\rfloor<t$ are forbidden. Colour the edges of a maximal matching $M$ of $G[S]$ independently from these lists. In $G-M$, the vertices still of degree $\Delta$ are independent. If the maximum degree has dropped, Vizing gives at most $\Delta$ fresh colours; the case $\Delta=1$ is also immediate. Otherwise suppose more than $\Delta$ colours are needed. An edge-minimal subgraph $K$ with this property has maximum degree $\Delta$ and chromatic index $\Delta+1$. Choose a vertex $x$ of degree $\Delta$ in $K$ and a neighbour $y$. Then $d_K(y)<\Delta$, since the degree-$\Delta$ vertices of $G-M$ are independent. Vizing's adjacency lemma~\cite{vizing-adjacency} forces $x$ to have at least $\Delta-d_K(y)+1$ neighbours of degree $\Delta$ other than $y$, a contradiction. Hence $G-M$ takes $\Delta=n-t$ fresh colours, as required.
\end{proof}
The same conclusion holds if the long-line intersection graph is colourable with at most $w+1$ hues: pad the palette or use the disjoint-palette case. This stronger sufficient criterion was independently checked; it does not assert such a long-line colouring exists for every space.

\paragraph{Earlier sufficient criteria.}\label{prop:v025-one-deficit}\label{prop:v025-factor}
The earlier one-unit argument used Gallai--Edmonds and an incidence bound, and the general factor argument regularised the genuine graph before selecting factors. Both are subsumed by Propositions~\ref{prop:v025-recycle} and~\ref{prop:v025-one-unit-strong}; we use the shorter results directly. The detailed earlier arguments remain in archived version 0.26.

\begin{corollary}[Uniform regular long lines]\label{cor:v025-uniform}
Suppose every long line has size $k\ge3$ and every point belongs to exactly $r$ long lines. If $r\le k$, the space is $n$-colourable. Furthermore, if $k\ge4$, $r\ge k$, and $n\ge kr-k+1$, it is $n$-colourable.
\end{corollary}
\begin{proof}
The intersection graph of long lines has maximum degree at most $k(r-1)$, hence admits $t=kr-k+1$ colours for $r\ge1$ ($r=0$ is immediate from Vizing for $n\ge2$, and trivial for $n=1$). Here $w=(k-1)r$ and $R=r$. For $r\le k-1$ apply $t\le w$. For $r=k$, pair-linearity gives $n\ge w+1=t$ and Proposition~\ref{prop:v025-one-unit-strong} applies. In the remaining stated range set $s=t-w=r-k+1$ and note that $t\le n$. Since
\[
 t-2r-(2s-1)=(k-4)(r+1)+4\ge0,
\]
Proposition~\ref{prop:v025-recycle} applies directly.
\end{proof}

\begin{corollary}[Four-regular ternary long lines]\label{cor:v025-r4}
If every long line has size three and every point belongs to exactly four long lines, the space is $n$-colourable.
\end{corollary}
\begin{proof}
Pair-linearity implies $n\ge9$ and incidence counting implies $3\mid n$. If $n=9$, there are twelve long triples and no genuine pairs. Each triple intersects exactly nine others, so the disjointness graph on triples is 2-regular. A union of cycles on twelve vertices has a matching of size at least four (each cycle of length $m\ge3$ contributes $\lfloor m/2\rfloor\ge m/3$). Choose three matching edges, give each disjoint pair a shared colour, and give the other triples distinct colours, using nine colours.

For $n\ge12$, greedily use $t=10$ long-line colours. The genuine graph $G$ is $d=n-9\ge3$ regular. It has a 2-factor: if $d$ is even, use 2-factorisation; if $d$ is odd, it has a perfect matching, as follows. If not, Tutte's theorem yields a vertex set $S$, $|S|=b$, with $q\ge b+2$ odd components of $G-S$ (parity strengthens $q>b$). Here $b\ge1$, since each component of an odd-regular graph has even order. An odd component of order $c\le d$ sends at least $c(d-c+1)\ge d$ edges to $S$; any larger odd component has order at least $d+2$ and sends at least one edge to $S$ (by the parity of $dc$). If there are at most two larger components, at least $b$ small ones consume all $db$ possible edges to $S$, contradicting the presence of the remaining odd components (or there are more than $b$ small ones). Thus there are at least three larger components and $n\ge3(d+2)+1=3d+7$, contradicting $n=d+9$ and $d\ge3$. Removing a perfect matching leaves an even-regular graph, which has a 2-factor.

Every edge of that 2-factor has an available list of size at least two. Each cycle admits a proper list-colouring: a list of size at least three can be left until last; if all lists have size two but are not identical, begin with a colour absent from the last adjacent list and proceed greedily; equal two-element lists suffice on even cycles. Equal two-element lists on an odd cycle are impossible here, because adjacent used sets $U(v)$ would be complementary four-subsets of the remaining eight colours. Thus the whole 2-factor is properly coloured. Its removal leaves a $(d-2)$-regular graph, which Vizing colours with at most $d-1=n-10$ fresh colours.
\end{proof}
The only external ingredients in these proofs are standard graph-theoretic results (Hall, Gallai--Edmonds, Tutte, and Vizing). The claims concern the explicit long-line hypotheses above, not the universal EFL conjecture or the completeness of any finite census. Separate internal mathematical reviews found no defect in these deductions. Their bibliographic priority has not been established.

\paragraph{A general exterior extension via integral flow.} Let an $m$-point support contain every long line, properly coloured with $t\le m$ old hues, and let $z$ further points be outside all long lines. All pairs from an exterior point are genuine. In the availability bipartite graph between old hues $C$ and core points $X$, join a hue and a point when that hue is unused by long lines at the point. Put $w(v)=\sum_{L\ni v,\,|L|\ge3}(|L|-1)$ as above and $\ell_v=\max(0,t-w(v))$. For $Y\subseteq X$ and $D\subseteq C$, write $d_Y(c)$ and $d_D(v)$ for the corresponding availability degrees. A bipartite subgraph with left degrees exactly $z$ and right degrees between $\ell_v$ and $z$ exists if and only if
\[
 z|D|\le\sum_{v\in X}\min(z,d_D(v)),\qquad
 \sum_{v\in Y}\ell_v\le\sum_{c\in C}\min(z,d_Y(c))
\]
for all $D,Y$, provided $\ell_v\le z$. Necessity is direct. The first Hall flow condition alone yields a left-saturating integral flow, and the second yields an integral flow meeting the right lower bounds with both upper capacities $z$. Start with the latter and augment on simple residual source-to-sink paths until attaining the former's full value. Every intermediate right vertex has unchanged flow to the sink, and the terminal right vertex increases its flow, so no right lower bound is lost. Integrality and unit internal capacities give the claimed subgraph. By bipartite edge colouring its edges can be labelled by the $z$ exterior points with no repeated label at a hue or core vertex. Assign the corresponding old hue to each genuine cross pair. Every exterior point then sees $t$ old hues, and every core point at least $\ell_v$ additional old hues. The remaining genuine graph has maximum degree at most $m+z-t-1$ and takes $m+z-t$ fresh hues by Vizing. This equivalence is for the prescribed cross-colouring strategy, not an arbitrary EFL colouring.

A useful variant omits one old hue from the left demands and colours a maximal matching in the complete exterior graph with it, leaving at most one exterior point at the higher residual degree $m+z-t$. All core vertices are below that degree if the same right-degree lower bounds $\ell_v$ are met, so the maximum-degree vertices of the remainder are independent and the one-unit adjacency-lemma argument applies. The selected left hues must still satisfy both Hall inequalities for their reduced availability graph; the variant is not unconditional. These sufficient conditions arise from the same extension method and have received internal mathematical review.

\subsection{Further candidate regular subclasses (research notes)}\label{sec:v025-candidate-regular}
\emph{The palette and sparse-factor arguments below have received mathematical review; the exceptional $(6,16,3)$ branch remains a research direction, and bibliographic priority has not been established. These general sufficient conditions are not additions to the order-15 coverage register without an explicit crosswalk.} Let the long-line packing be $k$-uniform and $r$-regular on $n$ points, $w=(k-1)r$, and let $G$ be the graph of genuine pairs, regular of degree $d=n-1-w$. A proper long-line colouring with $t$ hues gives each $G$-edge a list of at least $t-2r$ available old hues. If $s=t-w>0$, any such list-coloured spanning subgraph of minimum degree $s$ leaves residual degree at most $d-s=n-t-1$, so $n-t$ fresh hues suffice by Vizing.

\paragraph{Candidate palette improvement.} For $r\ge k+1$, the long-line intersection graph has degree $k(r-1)$ and clique number at most $\max\{r,1+k(k-1)\}$. Indeed a clique without a common point, on fixing a line $e$, has at most $k$ lines through each point of $e$: select a clique line omitting that point and use its $k$ distinct intersections. Brooks therefore permits $t=k(r-1)$. The related $r=k+1$ bound is discussed in the preprint of Bretto, Faisant and Hennecart~\cite{bretto-faisant-hennecart}; no priority is asserted here. For $r=k+j$, the dense orders missed by an $n\ge t$ criterion have $n=w+h$, $1\le h<j$; necessarily $k\mid j(h-j)$ from $k\mid nr$. For $j=2$ this eliminates all missed orders for $k\ge3$.

For ternary packings with $r\ge6$ a candidate stronger palette bound is $t=3r-4$. At $r=6$, partition the degree-15 intersection graph into two parts each of maximum degree 7; at $r\ge7$, use bounds $r,2r-4$. Such a partition exists by minimising $\sum_i(e(H[V_i])-d_i|V_i|)$, since $\Delta(H)\le d_1+d_2+1$ forces an improving move whenever a part violates its bound. Each part's clique number is at most its bound, so Brooks gives total $t$. Here $s=r-4$.

\paragraph{Small ternary degrees.} For $r=5$ take $t=12$, $s=2$, $d=n-11$. Feasibility implies $n\equiv0\pmod3$, $n\ge12$. For $r=6$ take $t=14$, $s=2$, $d=n-13$ and first assume $n\ge14$. At $d=1$ all genuine pairs form a matching and are coloured from the old hues. At positive even $d$ take a 2-factor. For odd $d\ge3$ a perfect matching can first be removed except possibly $(r,n,d)=(6,16,3)$, by the Tutte count in the proof of Corollary~\ref{cor:v025-r4}. A 2-factor has edge lists of size at least two; an odd cycle with all lists the same two-element set is impossible by complementary forbidden-set parity. Thus the remaining residual-degree bound follows in the ordinary branches. The exceptional $n=16$ candidate proof reduces the Tutte obstruction to three five-vertex components attached to one cut vertex and uses a mixed path/triangle covering with two cross bridges. That detailed exceptional argument still needs independent verification. The pure STS(13) case at $r=6,n=13$ has classical catalogue results; these should be cited from the primary source before incorporating an all-orders statement.

\paragraph{Sparse ternary factor bounds.} The latest candidate sufficient thresholds with $r\ge6$, $t=3r-4$, $s=r-4$ are $n\ge6r-8$ for even $n$ and $n\ge10r-7$ for odd $n$. These improve the earlier $t=3r-3$ bounds $n\ge6r-6$ (even) and $n\ge12r-15$ (odd); the refined constructions have received a positive mathematical review of their inequalities and factor arguments, with the clarifications below. Bibliographic priority and formal verification remain separate. For $n=2N$ take a maximum balanced cut of $G$. Swapping opposite vertices $u,v$ changes the cut by $2d-2(c_u+c_v)+2\mathbf1_{uv\in E(G)}$, where $c_u,c_v$ are the cross-degrees. Maximality gives $c_u+c_v\ge d+\mathbf1_{uv\in E(G)}\ge d$. A balanced bipartite graph on $N+N$ with all such sums $\ge N+s-1$ and $s\le N/2$ admits an $s$-factor: for a flow cut $S\subseteq A,T\subseteq B$ put $x=|S|$, $z=|B\setminus T|$, $\delta=x+z-N>0$. Averaging opposite degree sums gives $e(S,B\setminus T)(1/x+1/z)\ge s-1+\delta$, hence $e\ge N\delta(s-1+\delta)/(N+\delta)$ by $xz\ge N\delta$. For $\delta=1$ integrality gives $e\ge s$; for $\delta\ge2$, $N(\delta-1)\ge s\delta$ gives $e\ge s\delta$. These are all flow cuts. Here $N\ge3r-4$ ensures the premises. Galvin colours the $s$-factor from its lists~\cite{galvin}.

For odd $n=2N+1$, remove any point, and let $J$ on the other $2N$ points have the genuine edges whose forbidden $r$-sets intersect. The graph of disjoint forbidden sets is triangle-free because $t<3r$. For disjoint sets at $u,v$, their overlap-degree sum is at least $2N-2$, whence $d_J(u)+d_J(v)\ge2N-2-4r$. In a maximum balanced cut of $J$, opposite cross-degree sum is at least half the total degrees. If both sides have fewer than $s$ vertices with cross-degree $\ge s+1$, opposite low vertices cannot have disjoint sets when $N\ge2r+2s+2$. Then every low vertex has at least $N-s+1-2r>s$ good cross-neighbours, contradiction. Choose the side with $s$ high vertices as $A$; append the removed point to $B$. Each high vertex chooses $s+1$ good cross-neighbours; the load $k_v$ at $v\in B$ is at most $s$. Low $A$ (size $M=N-s$) now needs degree $s$, and $B$ has residual capacities $b_v=s-k_v$ summing to $sM$. These demands admit a genuine-edge flow if $M\ge4r$: for a cut $S,Z$ put $x=|S|,z=|Z|,\delta=x+z-M$. Its required flow is $sx-\sum_{B\setminus Z}b_v=sx-sM+\sum_Z b_v\le\min(sx,sz,s\delta)$. The edge lower bounds are $e(S,Z)\ge x(z-c)$ and $e(S,Z)\ge z(x-c)$, with $c=2r$, because every vertex on either shore has at most $c$ nongenuine neighbours on the other. Thus the following numerical argument is symmetric in $x,z$ even though the capacity network need not be; assume $x\le z$. Positive demand implies $x+z>M\ge2c$, so $z>c$ and $e(S,Z)\ge x(z-c)$. For $z\ge c+s$ this suffices; otherwise $x(z-c-s)\ge z(z-c-s)$ and $z(z-c-2s)+sM\ge0$ (monotone for $z\ge c\ge2s$, nonnegative at $c$), proving $e\ge s\delta$. Thus all cuts pass. This flow uses only edges from the low vertices of $A$ to $B$ and cannot repeat any of the earlier high-vertex edges. The final bipartite factor has degree $s+1$ at the designated high vertices and $s$ elsewhere; high incident edges have lists of size at least $s+1$, and the rest at least $s$. The Borodin--Kostochka--Woodall local list-edge-colouring theorem applies~\cite{bkw}. $N\ge5r-4$ ensures both numerical conditions. Residual Vizing completes the proposed subclasses.

\emph{Methodological limitation.} Arbitrary nonbipartite minimum-degree factors with only $s$ available hues per edge cannot be assumed list-colourable. Related avoidance-edge-colouring and rank-three list-colouring bounds are conjectural. We do not use them in the verified propositions above.

\subsection{Supplementary artifact register}\label{sec:v025-artifacts}
The names below identify historical working artifacts; a filename or digest does not imply public availability or complete proof. The standalone \LaTeX{} source compiles without them. The accompanying source archive includes an artifact index distinguishing public material from archival items not distributed. An independent replay is not journal refereeing.
\begin{longtable}{@{}p{0.25\linewidth}p{0.14\linewidth}p{0.48\linewidth}@{}}
Artifact & Status & SHA-256\\\hline
\endhead
\url{Erdos-19-v0.29-B0-analytic-proof.md} & with source & {\tiny\ttfamily 1c7d10b668be942312d31df7ae854911f66fec410f375054c0fea177c103c486}\\
\url{r1swap-h7.zip} & recorded & {\tiny\ttfamily 191846748067ff58aab3d16dc30da5d509794446916ac39cdf887c9d568b110a}\\
\url{r1swap-h8.zip} & recorded & {\tiny\ttfamily 963feca15742b295a3643dfa0b4ce13f49cf801ac895efe37fb71cb6c422415b}\\
\url{r1swap-h9.zip} & recorded & {\tiny\ttfamily b8d97dff1d5f28b3641c7bc19e9adc8bb937c9a9e81a61fbdff24c4c93d081f7}\\
\url{r1swap-h10-12.zip} & recorded & {\tiny\ttfamily 938f0cb2491553e35b33d7eb35412021527cd211f683b5581b16d93374e6c8c4}\\
\url{r0swap-h0-3.zip} & recorded & {\tiny\ttfamily 7d0da2d1fd34d269adcd8bbcd2d361718c1a8626b2a50376d72f1ab5d681a320}\\
\url{r0swap-h4-6.zip} & recorded & {\tiny\ttfamily 7908c866bcfcb4fe9f39ad132a1e6b45c21aec3435e37c13ab3f83f02dcf6c9f}\\
\url{r0swap-h7-9.zip} & recorded & {\tiny\ttfamily e345aa45935f13cece833c52298bbe19a1a94c3d51bda20fbc7c68ad925981da}\\
\url{r0swap-h10-13.zip} & recorded & {\tiny\ttfamily 5e1b1a8217ea9ca12138c77d6d3b4aa1345dc70bb6d80f9478a14be445b72489}\\
\url{w-triple-double.zip} & recorded & {\tiny\ttfamily 0614bd8689f5ae60fbc5b54a361d0fe4c284b3029952fea897c847c709d27bab}\\
\url{w-two-doubles-supp.zip} & recorded & {\tiny\ttfamily a9d4383d3e169f4c5580388751ebdddf9e859c340ea95f362b364786d39fc4aa}\\
\url{a221p6.zip} & recorded & {\tiny\ttfamily 635bcf2c8a1b2668df547f3073b8ecbce223111d1ffabe9b748170f888e5fe66}\\
\url{lean-r2-pinned-compilation-input.zip} & recorded & {\tiny\ttfamily de3827247153cc44823e3a8ba83adc69ce560b8c71de7f5217439f337296f52d}\\
\url{h11k8-w-guard/verify.py} & recorded & {\tiny\ttfamily 6f6c490416e08f2126316c815aabe9f32414807488aea1317d9f6d1dc8872f0f}\\
\url{h11k8-w-guard/witnesses.json} & recorded & {\tiny\ttfamily e00f3dde3e61cd5ef1b9ea54979500686929a5b302450c7fcaf0c38b3cd7b93e}\\
\url{h11k8-a-guard/verify.py} & source & {\tiny\ttfamily 4abbec1766e338ec823689529e470a2ab85ef73fd0665b994894e125af17211c} \\
\url{B0-p4-p5.md} & recorded & {\tiny\ttfamily 6b76446121d032b978bc2bd00f1178234ae9f63927d4cce404e144ae4c044f31} \\
\url{B1-h4-analytic-repaired.zip} & recorded & {\tiny\ttfamily 63fdf72f5e6f4ba7fc78e1539993bcbfcf64e514b0c53dc5a9b1b80771f01178} \\
\url{b0-w-only.zip} & recorded & {\tiny\ttfamily ffd1293b60761cdf909db524a621a0deb12c80fa58bc751a442acc242e8da2f7} \\
\url{b1-h5-shapes.zip} & recorded & {\tiny\ttfamily 5a4665d63290dcf7f1d0c905e527b9feb7cf0add108e1c58e91c35ca6e8313ff} \\
\url{h11k8-a-guard.zip} & recorded & {\tiny\ttfamily fa391250e42a9e709d731edf0bf22c587a2232e468e38e39d791e4a16bab3544} \\
\end{longtable}

\paragraph{Audit ledger clarification (23 December).} The v2 conservative historical triage has 626 previously stated whole-key colourability predicates, eleven previous exclusion predicates pending independent replay, 31 arithmetically excluded keys, 25 conditional unions of geometric predicates, and 1,322 keys not mapped in this pass. These are not a current unresolved count; negative external Boolean declarations alone are never counted as exclusions. Two new arithmetic exclusions are an exact single-quintet $z=1,T=19,Q=4$ and single-sextet $z=0,T=20,Q=5$: the nonanchor pair budget saturates all exterior pairs and anchor-exterior contacts. Each anchor row must partition nine exterior contacts into groups of two or three, hence needs a lifted quadruple. The five or six required quadruples exceed four or five respectively. The 25 conditional unions await verification of each geometric predicate.

The frozen 2,015 historical arithmetic keys give 1,915 external positive declarations at their own support $h=15-z$, 45 external negatives at their own support but positives at $h=15$, and 55 external negatives at $h=15$. The latter two groups are the 100 own-support negatives, not independently certified exclusions. At support 15 the total is 1,960 positive and 55 negative external declarations. Splitting a point of degree at least two into an unused point in one long line preserves pair-linearity and the type, and permits increasing support to $h$ whenever the ambient size and total incidences are at least $h$. This does not transfer colourability between realizations.

\clearpage
\section{Public companion update for order 15}\label{sec:public-companion-update}
This section incorporates the public record available at the 24 December 2026 evidence cut. It distinguishes a count of geometries, an exhaustive proof for a specified geometry, and a replay of a proof or of an index. They do not measure the same domain.

\subsection{Eight quadruples: census and public extension certificates}
Consider fifteen points with exactly eight quadruples and no larger lines. A \emph{base} consists of the eight quadruples alone. They use distinct point pairs, so any two quadruples meet in at most one point. To obtain a complete space over a fixed base, choose any compatible pair-linear triple packing on unused pairs, then take every still unused pair as a two-point line. The \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-q8-independent-geometry-census-2026-12-24}{independent public geometry census} finds 3,679 isomorphism classes of bases. Their numbers at quadruple support 12, 13, 14, and 15 are respectively 1, 21, 409, and 3,248. This is not a count of completed spaces.

The \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-q8-public-census-crosswalk-2026-12-24}{public census-to-certificate crosswalk} is a fixed archive with two snapshots, containing 2,259 and 2,260 distinct bases respectively. Its replay regenerates the census and joins the listed certificate geometries by typed incidence isomorphism. It does not rerun the colouring proofs. Three further public releases, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-q8-two-cut-uniform-certificate-2026-12-24}{two-cut certificate}, the \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-q8-one-split-uniform-extension-certificate-2026-12-24}{additional one-split certificate}, and the \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-q8-rank-3482-one-split-uniform-certificate-2026-12-24}{one-split certificate for census rank 3,482}, each cover every compatible extension over one base. The three geometries have distinct canonical census keys of support 15, all outside the frozen 2,260 snapshot. Thus the public sources cited here account for \textbf{2,263 of 3,679 bases} at this evidence cut; the crosswalk file itself still contains 2,260 in its larger snapshot. Of the 1,416 bases outside this tally, no claim is made about whether other results settle their extensions.

To check the three additions without rerunning the colourings, verify the crosswalk manifest, use its larger table's \texttt{census\_key} column as the ordered census roster, and check that the roster has the representative-file digest in \texttt{census.tsv}. Compile \texttt{q8-join.cpp} with the publicly pinned census source. Feed it the three \texttt{geometry.g6} rows, each preceded by a label and a tab, and check that its three distinct keys have empty certificate entries in \texttt{q8-join-2260.tsv}. The full proof for each new base is a separate \texttt{sh verify.sh} replay from its own ZIP. A uniform proof covering many suffixes is not a separate literal-colouring test for each suffix.

\subsection{Exactly 27 triples and no larger lines}
Let $G$ be the graph of unused pairs of a pair-linear packing of 27 triples on 15 points. It has 24 edges and $d_G(v)=14-2r(v)$, where $r(v)$ is the number of triples through $v$. An abstract profile is a nonincreasing graphical sequence of 15 even degrees in $[0,14]$ with sum 48. Enumerating the sequences in this box and applying the Erd\H{o}s--Gallai inequalities gives 167 abstract profiles. In order of maximum degree $4,6,8,10,12,14$, their counts are $4,32,64,45,19,3$. This enumeration does not decide whether the complement of any particular graph decomposes into triangles.

The following public releases have disjoint profile scopes:
\begin{center}
\begin{tabular}{@{}rlr@{}}
Maximum degree & Scope of public proof & Profiles\\\hline
4 & \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta4-2026-12-24}{All profiles} & 4\\
6 & \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta6-six-profiles-2026-12-24}{Six specified profiles}; \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta6-d6m32-2026-12-24}{d6m32}, \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta6-d6m33-2026-12-24}{d6m33}, \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta6-d6m34-2026-12-24}{d6m34} & 9\\
8 & \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta8-one-mark-2026-12-24}{Exactly one mark}; \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta8-three-marks-2026-12-24}{exactly three marks} & 24\\
10, 12, 14 & \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-t27-delta10-12-14-2026-12-24}{All profiles} & 67\\\hline
 & Total in these public scopes & 104
\end{tabular}
\end{center}
A mark here is a vertex of leave degree at least six. The graph profile $(6^8,0^7)$ is impossible for a leave of the stated kind: all 24 leave edges lie among the eight nonisolated vertices, which leaves only $\binom82-24=4$ pairs there for triples to own. Those vertices have 32 incidences with the 27 triples. A triple meeting the eight vertices in $s$ points owns at least $s-1$ pairs among them, so the triples would need at least $32-27=5$ such pairs. The other 62 abstract profiles, 22 at maximum degree six and 40 at eight, are outside the public scopes listed here. This is not a count of realizable profiles, counterexamples, or open cases, and the public files listed here do not by themselves give a union proof. Section~\ref{sec:coverage-dec25} describes the subsequent combined audit. The linked archives state separately whether an audit regenerated its underlying bank or only checked the supplied bank and proofs.

\subsection{The pure 79-line case: proof map and kernel boundary}
The \href{https://github.com/nicogarrr/erdos-19-efl-n15/releases/tag/order15-m79-pure-proof-map-2026-12-24}{public proof map for the pure 79-line case} gives a computer-assisted proof for fifteen points, thirteen triples, and 66 genuine pairs. Its two inputs are separate. First, eight public coverage archives partition the support and maximum triple-degree cases and supply a $7\mid8$ cut with exactly two $\mathrm{AAW}$ and at least eight $\mathrm{AWW}$ triples, except for two specified $\mathrm{STS}(9)$ extensions. Second, 21 local bands establish colourability from such a cut. The two exceptions are an added triple disjoint from the nine points or meeting them in one point.

The publicly pinned Lean theorem \texttt{Pack.colour\_of\_high\_r2\_or\_literal\_sts9} checks the implication from the coverage and local-colouring premises, the literal colourings of both exceptions, and their transport by relabelling. It does not discharge the two premises in Lean. The map's \texttt{REPRODUCE.md} gives the pinned inputs and separates checking manifest identity, replaying finite cases, and reviewing the analytic arguments. This supplements the conditional architecture in Section~\ref{sec:v025-bridge}; it is neither full kernel formalisation of the pure case nor a proof of all order 15.
\section{Order-15 coverage update: 25 December 2026}\label{sec:coverage-dec25}
We report an additional case-by-case audit of pure triple packings on 15 points. Let $t$ be the number of triples, let $z$ be the number of points lying in no triple, and complete the packing by taking each unused pair as a line. The resulting space has $105-2t$ lines. An audited case below refers to all completions with the stated parameters. In contrast, a degree profile is a graphical degree sequence of the leave, and need not be the leave of any triple packing. The mathematical summaries in this section state the coverage of the audits; they do not provide all of the case proofs, enumerator outputs or colouring certificates needed for a public end-to-end replay.

\subsection{Analytic assemblies for one outside point}
For $z=1$, the interior leave $H$ is the graph of genuine pairs on the 14 points covered by triples. Its degrees are odd, with $d_H(v)=13-2r(v)$ where $r(v)$ is the triple degree. Call a vertex high if $d_H(v)\ge7$. Constructions first colour the triples and the interior pairs and then extend to the star at the outside point. Whenever the interior and exterior arguments share a pairing of triples, the audit checks that the same pairing can be used in both.
\begin{itemize}
\item $t=24$: the interior leave has 19 edges. Four high vertices would force at least $4\cdot7-\binom42=22$ incident edges. The cases with zero, one, two or three high vertices were reviewed separately. In the three-high case the degree sum is odd and at most $19+3=22$, so every high vertex has degree seven. The assembled result covers exactly $(24,1)$, without a census.
\item $t=23$: the leave has 22 edges and five high vertices would force 25. Four high vertices give equality in the corresponding bound of 22, so all have degree seven, induce a clique and meet every interior pair. With three high vertices, set $D$ equal to their degree sum and $e$ equal to the number of internal edges among them. Then $21\le D\le22+e$, with $D$ odd and $0\le e\le3$. This gives eight branches in $(D,e)$: $D=21$ with $e=0,1,2,3$; $D=23$ with $e=1,2,3$; and $D=25$ with $e=3$. The last branch has two degree patterns, $(7,7,11)$ and $(7,9,9)$. A shared extension argument uses Hall's condition for the outside star and a pairing of the other 22 triples after choosing one distinguished triple whose sum of interior leave degrees is at most nine. This assembly includes the compatible interior constructions for all eight branches and the separate cases with zero, one, two or four high vertices. It requires no census.
\item $t=22$: interior and exterior arguments cover zero to four high vertices. Two low-degree patterns cover the case of five high vertices. Six would force at least $6\cdot7-\binom62=27$ incident edges, more than the 25 available. The independent analytic review covered the matching compatibility and the arithmetic partition, not a formal proof in Lean.
\end{itemize}

\subsection{Profile assemblies for 27 and 28 triples}
For $t=27$ the leave has 24 edges, with even degrees $d(v)=14-2r(v)$. At most one vertex can lie outside the triple support: the 81 pairs owned by triples exceed the 78 pairs on 13 points. The 167 graphical degree sequences split into 164 with $z=0$ and three with $z=1$. The verified coverage assembly uses public cases for the three sequences with $z=1$. For $z=0$ the disjoint allocation is 101 public cases, 59 further profiles covered by regenerated banks and checked certificates, three further profiles treated by orbit quotients and coefficient checks, and one analytic exclusion. The exclusion in the full assembly is an independent incidence count. These are profile counts, not numbers of colourings or of geometries. The earlier count of 104 profiles in Section~\ref{sec:public-companion-update} measures only the listed public files, not this combined audit.

An independent comparison found all 167 graphical sequences in a larger list of 270 candidate sequences. Its selected subset of 173 contained 140 of the 167 graphical sequences and 33 nongraphical ones, omitting 27 graphical sequences. A zero in the degree sequence is not an outside point: an outside point has leave degree 14. A separate review reproduced the maximum-degree-14 case for $z=1$ from the pinned public inputs (seven recipes, 1,643 Hall subsets), and matched the regenerated per-representative receipt for the three $z=0$ high profiles (26 orbits, 26 coefficients and 50,033 labelled leaves). It did not regenerate the full maximum-degree-14 input stream from scratch, repeat the remaining private banks or replay the whole combined assembly.

For $(t,z)=(28,0)$ the leave has 21 edges. The combined audit covers five blocks of graphical profiles, classified by maximum leave degree:
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\hline
Maximum degree & 4 & 6 & 8 & 10 & 12 & Total\\
Profile count & 5 & 31 & 36 & 20 & 6 & 98\\\hline
\end{tabular}
\end{center}
Here too a profile is a degree sequence, not a geometry. This assembly does not assert coverage of other triple counts or of families with larger lines.

\subsection{Direct colourings for selected 79-line cases}
For $t=13$ there are 66 genuine pairs. Let $d$ be the maximum triple degree. In the direct check of $(z,d)=(0,7)$ there were 227,898 rooted representatives and one literal colouring checked for each. The same number counts unrooted classes here. A second degree-seven centre necessarily shares one triple with the first. On the 12 points outside that triple, the two pencils give disjoint perfect matchings. Rotating each component of their alternating union and swapping the two centres gives an automorphism. Thus the eligible roots in each unrooted class lie in one orbit. There cannot be a third degree-seven centre because the two pencils already contain all 13 triples.

\paragraph{Full support, maximum triple degree six.}
In the 25 December 2026 evidence cut, the direct verification covers every pure 79-line space with $(z,d)=(0,6)$. Write a \emph{root} for a point in six triples. Three roots would require at least $3\cdot6-\binom32=15$ distinct triples by pair-linearity, but only 13 are present. Thus a space has either one root or exactly two.

For a unique root, its pencil of six triples covers that point and twelve other points. The two remaining points are called exterior to the pencil; they are not outside the triple support. Delete the pencil and let $d_{\mathrm{res}}$ be the maximum degree among the remaining triples. It is at most five because every non-root point originally has degree at most five. For $d_{\mathrm{res}}\le4$, let $s$ count the remaining triples meeting at least one of the two exterior points, counting a triple once if it meets both. The following four cases partition the profile.

\begin{center}
\begin{tabular}{@{}lrl@{}}\hline
Case & Checked & Counting unit\\\hline
Exactly two roots & 285,915 & Literal marked forms\\
One root, $d_{\mathrm{res}}=5$ & 52,880 & Classes\\
One root, $d_{\mathrm{res}}\le4$, $s\le3$ & 25,276,502 & Representatives in six signatures\\
One root, $d_{\mathrm{res}}\le4$, $s\ge4$ & 17,960,143 & Representatives in thirteen signatures\\\hline
\end{tabular}
\end{center}

The producer supplied colourings and an independent auditor reviewed coverage and checked the witnesses. There were no unresolved representatives in any of the four cases. The two-root replay accounted for 1,371 marked forms without a common triple and 284,544 with one. In the $d_{\mathrm{res}}=5$ case the independent key sets agreed exactly, with no duplicates, and every external colouring was checked without executing the external search code. The low-$s$ count includes signature $111$ (547,329 representatives) once. The high-$s$ audit replayed all 13 signatures and checked all 97 fragments, using a separately written colouring checker. The nauty/Traces comparison for the corresponding census replays does not constitute a second unrelated isomorphism engine for the whole profile.

The counts use different units, and are not added to give an unmarked class count. A valid colouring of a marked representative colours the underlying space after the marks are forgotten. This is a complete direct computer-assisted check for $(0,6)$; the separate direct audit for the full 79-line domain remains partial. It does not supersede the earlier cut-based proof map of Appendix~\ref{sec:public-companion-update}, certify the whole domain by direct enumeration, or close order 15 or Erd\H{o}s Problem~19. No row is removed from A11 by this refinement.

\subsection{Remaining obligations and other limited checks}
After discharging six parameter rows, $(24,1)$, $(23,1)$, $(27,1)$, $(27,0)$, $(22,1)$ and $(28,0)$, the arithmetic register contains 1,127 obligations, 21 of them in the residual pure-triple group. An obligation is a parameter row not retired by the register's criteria; it is not an isomorphism class, a known realizable geometry or a verified open counterexample.

In $(t,z)=(21,1)$ the branches with six or seven high vertices have compatible interior and exterior constructions. For zero to five high vertices the interior induction was reviewed with the triple colouring fixed, including the initial application of the bipartite list-colouring bound and the degree-seven, degree-nine and degree-eleven addition steps. The exterior review covers all but two patterns of the deficient 12-leaf Hall case: five blocking normal colours with one pair in a nonblocking normal colour of load one, or four blocking normal colours with two to four pairs coloured by nonblocking normal colours. This does not retire $(21,1)$.

A distinct review checked three local degree-seven increments under the inductive hypotheses used in those constructions. Those checks neither verify the full degree-seven programme nor give a minimum point-graph degree of eight. Neither the audited coverage above nor the remaining-register count proves the general order-15 case or resolves Erd\H{o}s Problem~19.

\end{document}